\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}
\usepackage{fancyvrb}
\usepackage[hidelinks,pdfauthor={Sahibzada Allahyar, Theodoros Yianni},pdftitle={Infinitely many small prime gaps of 180 or less},pdfcreator={LaTeX},pdfproducer={}]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{hypothesis}{Hypothesis}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\newcommand{\claim}{\emph{Claim.} }
\newcommand{\status}{\emph{Status.} }
\usetikzlibrary{positioning,arrows.meta}

\newcommand{\lean}[1]{\texttt{#1}}
\let\origus\_
\renewcommand{\_}{\origus\allowbreak}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\ep}{e_p}
\newcommand{\Loss}{\mathrm{Loss}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\Rem}{\mathrm{Rem}}
\newcommand{\Tg}{\mathrm{Tg}}
\makeatletter
\newcommand{\sref}[1]{\@ifundefined{sr@#1}{\textbf{??}}{\@nameuse{sr@#1}}}
\newcommand{\defsref}[2]{\@namedef{sr@#1}{#2}}
\makeatother
\newcommand{\Supp}[1]{Supplement, \S\sref{#1}}
\defsref{app:errors}{S5}
\defsref{app:numerics}{S12}
\defsref{app:trust}{S4}
\defsref{err:ball}{S5.2}
\defsref{err:fp}{S5.1}
\defsref{err:jackson}{S5.3}
\defsref{err:price}{S5.11}
\defsref{err:reuse}{S5.13}
\defsref{err:shared}{S5.14}
\defsref{err:software}{S5.15}
\defsref{err:transfer}{S5.4}
\defsref{fig:skeleton}{S1}
\defsref{lem:three-smooth}{S11.1}
\defsref{pf:debit}{S7.5}
\defsref{pf:schur}{S7.6}
\defsref{pf:transfer}{S7.4}
\defsref{rem:excess}{S14.1}
\defsref{rem:existential}{S8.1}
\defsref{rem:prime-scales}{S13.1}
\defsref{sec:build}{S3}
\defsref{sec:concordance}{S1}
\defsref{sec:dist-details}{S11}
\defsref{sec:faithful}{S3.3}
\defsref{sec:faithful-numerical}{S9}
\defsref{sec:four-bounds}{S14}
\defsref{sec:imported-items}{S15}
\defsref{sec:model}{S13.1}
\defsref{sec:n9}{S10}
\defsref{sec:numerical-fields}{S4.1}
\defsref{sec:proofs}{S7}
\defsref{sec:routes}{S6}
\defsref{sec:tables}{S2}
\defsref{supp:certificate}{S13.6}
\defsref{supp:classes}{S13.5}
\defsref{supp:diagonal}{S13.7}
\defsref{supp:dist-parameters}{S11.6}
\defsref{supp:fields}{S8}
\defsref{supp:main-term}{S13.9}
\defsref{supp:regularity}{S13.4}
\defsref{supp:restriction}{S13.5}
\defsref{supp:separately}{S3.2}
\defsref{supp:tables}{S1.2}
\defsref{supp:three-bounds}{S13.11}
\defsref{supp:triangle}{S13.8}
\defsref{tab:cutoffs}{S8}
\defsref{tab:glossary}{S10}
\defsref{tab:imported}{S13}
\defsref{tab:middle}{S3}
\defsref{tab:notation}{S9}
\defsref{tab:targets}{S2}
\defsref{tab:terminal}{S12}
\defsref{thm:formal}{S1.1}

\title[Infinitely many small prime gaps of 180 or less]{Infinitely many small prime gaps of 180 or less}
\author{Sahibzada Allahyar}
\address{Sahibzada Allahyar, Fastino Labs, San Francisco, USA}
\email{smaa4@cantab.ac.uk}
\author{Theodoros Yianni}
\address{Theodoros Yianni, Royal Holloway, University of London, United Kingdom}

\begin{document}

\begin{abstract}
We give a sieve criterion that detects a gap between primes smaller than the diameter of the underlying tuple: from
the weighted count of primes in the translates we subtract the weighted number of translates in which a pair of
shifts farther apart than the target gap are both prime, and bound this number by an upper-bound sieve. For an
admissible $39$-tuple of diameter $182$ the criterion gives a conditional result: if four analytic hypotheses A1--A4
and fourteen explicit numerical inequalities (N1)--(N14) hold, then infinitely many pairs of consecutive primes
differ by at most $180$. A1 and A3 are theorems of Deligne, and A2 holds with some constant by a theorem of Birch
and Bombieri. A4, which the bound $182$ also assumes, is the subject of a companion paper by the first author, which presents a proof. The inequalities (N1)--(N14)
are supported by computations with written error analyses, and some of their inputs still require justification. The
deduction from A1--A4 and (N1)--(N14) is checked in the Lean~4 proof assistant.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $p_1=2<p_2=3<\cdots$ be the primes, and let
\[
H_1=\liminf_{n\to\infty}\,(p_{n+1}-p_n)
\]
be the smallest gap between consecutive primes that occurs infinitely often. A bound $H_1\le D$ means that
infinitely many pairs of consecutive primes differ by at most $D$; it does not bound every gap. The twin prime
conjecture is the statement $H_1=2$. Upper bounds for $H_1$ are the work of many hands.
\begin{itemize}
\item Goldston, Pintz and Y\i ld\i r\i m \cite{gpy} showed that $H_1<\infty$ would follow from a level of
distribution above $1/2$ for the primes. Bombieri, Friedlander and Iwaniec \cite{bfi} had obtained estimates
beyond level $1/2$ for special residue classes, and Motohashi and Pintz \cite{motohashi-pintz} showed that
estimates restricted to smooth moduli (moduli without large prime factors) would suffice. Zhang \cite{zhang2014}
proved such an estimate in 2013, and with it $H_1<\infty$.
\item The multidimensional sieve of Maynard \cite{maynard2015} and Tao, and the Polymath
project \cite{polymath8a,polymath8b}, reduced the bound to $246$ in 2014.
\item Building on Stadlmann's distribution estimates for smooth moduli \cite{stadlmann2023}, three
bounds appeared within a few days of each other in 2026, all in preprints: $186$ by OpenAI \cite{openai186}, $240$ by
Stadlmann \cite{stadlmann}, and $212$ by Charton, Hong, Lau, Ono, Remy, Siu, Swaminathan, Thorner and Xie
\cite{axiom212}. The bounds $186$ and $212$ were released with formal verifications in Lean.
\item A further bound $H_1\le182$, in work of Sharifi with OpenAI \cite{sharifi182}, uses an
additional estimate for exponential sums, Proposition~3.1 of \cite{astra31}, as a hypothesis.
\end{itemize}

\subsection*{The criterion}
Let $\mathcal H=\{h_0<\dots<h_{k-1}\}$ be a fixed set of nonnegative integers, which we also call a
\emph{tuple}. We call $\mathcal H$ \emph{admissible} if it misses at least one residue class modulo every prime. For example, $\{0,2,4\}$ is not
admissible: it meets every residue class modulo $3$. For an integer $n$, the set
$n+\mathcal H=\{n+h_0,\dots,n+h_{k-1}\}$ is called a \emph{translate} of $\mathcal H$, and $h_{k-1}-h_0$ is the
\emph{diameter} of $\mathcal H$. Admissibility is a property of the fixed offsets $h_i$; the primes we count are
among the shifted values $n+h_i$. The sieve of Maynard and Tao \cite{maynard2015,polymath8b} detects at least two
primes in a translate of an admissible tuple.

Write $\mathbf 1_{\mathbb P}(m)$ for the indicator of the primes: it is $1$ if $m$ is prime and $0$ otherwise.
Assign each translate $n+\mathcal H$ a nonnegative weight $\omega(n)$. If
\begin{equation}\label{eq:gpy}
\sum_{x\le n<2x}\Big(\sum_{i}\mathbf 1_{\mathbb P}(n+h_i)-1\Big)\omega(n)>0
\end{equation}
for arbitrarily large $x$, then $H_1\le h_{k-1}-h_0$. Indeed, the inner sum counts the primes in $n+\mathcal H$. If
a translate contains no prime, its term in \eqref{eq:gpy} is negative, and if it contains exactly one prime, its
term is zero; a nonnegative weight cannot make either term positive. A positive total therefore forces some
$n\ge x$ for which $n+\mathcal H$ contains at least two primes. These primes lie between $n+h_0$ and $n+h_{k-1}$, so
their separation is at most the diameter. They need not be consecutive primes, but a pair of consecutive primes
between them has a gap no larger. Since $n\ge x$ and $x$ can be taken arbitrarily large, such gaps occur infinitely
often. For this implication any nonnegative weights suffice; the sieve method supplies weights for which the
positivity in \eqref{eq:gpy} can be proved, and Section~\ref{sec:weight} describes ours.

In every application of this criterion to $H_1$ that we know of, the gap obtained is the diameter of the tuple. The
point of this paper is a criterion that gives a gap \emph{below} the diameter. Fix $D$, and call a pair of shifts
\emph{long} if they are more than $D$ apart. If a translate contains at least two primes and they do not all lie in
long pairs, then it contains two primes at distance at most $D$. Counting, it suffices to show
\begin{equation}\label{eq:ours}
\sum_{x\le n<2x}\Big(\sum_{i}\mathbf 1_{\mathbb P}(n+h_i)-1-\sum_{\{i,j\}\ \mathrm{long}}\mathbf 1_{\mathbb P}(n+h_i)\mathbf 1_{\mathbb P}(n+h_j)\Big)\omega(n)>0
\end{equation}
for arbitrarily large $x$ (Proposition~\ref{prop:detection}). Each long pair costs an upper bound for the weighted
number of translates in which both of its shifts are prime. When a long pair consists of the two endpoints $h_0$ and
$h_{k-1}$, the two endpoint divisors of the sieve weight are $1$ on the translates in which both endpoints are prime,
and an upper-bound sieve bounds this cost by an explicit integral $\mathcal P$ of the weight
(Proposition~\ref{prop:endpoint}, which holds for any profile; Section~\ref{sec:model-short} carries out the
computation for a simple weight). The criterion is therefore useful for tuples with few long pairs.

We apply it to the admissible tuple of $39$ shifts and diameter $182$ of \cite{sharifi182}, in which $0$ and $182$ are
the only shifts more than $180$ apart. Our main result is a conditional application of the criterion.

\begin{theorem}[conditional]\label{thm:main}
Assume Hypotheses~\ref{hyp:A1}--\ref{hyp:A4} of Section~\ref{sec:hypotheses} and the fourteen numerical
inequalities \textup{(N1)--(N14)} of Section~\ref{sec:fields}. Then there are infinitely many $n$ with
$p_{n+1}-p_n\le180$. That is, $H_1\le180$.
\end{theorem}

\emph{The assumptions.} Theorem~\ref{thm:main} assumes the analytic hypotheses A1--A4, stated in
Section~\ref{sec:hypotheses}, and the numerical inequalities (N1)--(N14), stated in Section~\ref{sec:fields}.

A1 and A3 are Deligne's bounds for hyper-Kloosterman sums \cite{deligne-weil2,katz-gkm}.

A2 bounds a correlation of Kloosterman sums. Birch and Bombieri proved this bound with an absolute constant in the
appendix to \cite{fi-1985}. The constant $8$ is established by Fouvry, Kowalski and Michel \cite[Prop.~2]{fkm-fi},
and the Lean statement of A2 uses it. The mathematical argument requires only a bound with some fixed absolute
constant, and the particular value does not affect the resulting bound on prime gaps (Remark~\ref{rem:status}).

A4 is stated as Proposition~3.1 of \cite{astra31}. The proof of the earlier bound $H_1\le182$ \cite{sharifi182}
also uses this hypothesis, while the bound $186$ of \cite{openai186} does not. A proof of A4 is presented in the
companion paper \cite[Theorem~1.1]{allahyar-fourier}; Remark~\ref{rem:A4} explains how that theorem gives A4 and
what is known without it.

The numerical inequalities (N1)--(N14) concern one fixed sieve weight; Definition~\ref{def:numerical} names their
conjunction \textsf{Numerical}. They are supported by computations with written error analyses. Some numerical
inputs still require justification: the identification of the stored prices with the defined ones in the
restriction-loss computations, the finite enclosures behind the transfer estimates, the provenance of several stored
intermediate results, and two identifications in the check of (N9). Section~\ref{sec:weak} describes them. The Lean
version of Theorem~\ref{thm:main} takes A1--A4 and all fourteen numerical inequalities as assumptions
(Remark~\ref{rem:formal}).

\emph{Comparison with the bound $182$.} The numerical inputs of \cite{sharifi182} have a similar logical status: its
Lean theorem takes $262$ numerical integral inequalities as premises, and \cite[\S13.1]{sharifi182} describes their
recomputation as computational evidence that does not supply Lean proofs. Those inequalities are supported by ball
arithmetic in Arb and exact rational arithmetic \cite[\S10.3]{sharifi182}, with a final margin of more than
$0.000065213759$ in the normalization of \cite{sharifi182}. Our support differs in two respects: several of our
computations use IEEE double precision with written error budgets, and our final margin is about one part in a
million (Proposition~\ref{prop:numerical}).

\subsection{The analytic hypotheses}\label{sec:hypotheses}
Throughout this subsection, $p$ denotes a prime and $\Fp=\mathbb Z/p\mathbb Z$.

\begin{definition}[Additive character]\label{def:ep}
For $x\in\Fp$, define
\[
\ep(x)=\exp\Big(\frac{2\pi i x}{p}\Big).
\]
Any integer representative of $x$ may be used in this expression.
\end{definition}

\begin{definition}[Kloosterman sums]\label{def:kloosterman}
For $t,a\in\Fp$, define
\[
\Kl_3(t)=\frac1p\sum_{u,v\in\Fp^\times}\ep\Big(u+v+\frac{t}{uv}\Big)
\qquad\text{and}\qquad
S(a)=\sum_{x\in\Fp^\times}\ep\Big(x+\frac ax\Big).
\]
Here $\Fp^\times$ denotes the nonzero elements of $\Fp$. Division in these sums is division in the finite field.
\end{definition}

The meanings assigned below to $A$, $B$, $C$, $K$, $Z$, $P$, $m$, $n$, $h$, $k$ and $\alpha$ apply only in this
subsection and in \Supp{app:numerics}.

\begin{hypothesis}[Deligne; Katz {\cite[Thm.~4.1.1]{katz-gkm}}]\label{hyp:A1}
$|\Kl_3(c)|\le 3$ for every prime $p$ and every $c\in\Fp^\times$.
\end{hypothesis}

\begin{hypothesis}[Birch--Bombieri {\cite{fi-1985}}, with the constant of Fouvry--Kowalski--Michel {\cite[Prop.~2]{fkm-fi}}]\label{hyp:A2}
For every prime $p$ and all $A,B\in\Fp^\times$, including $A=B$,
\[
\Big|\sum_{t\ne0,-1}S(A/t)\,S\big(B/(t+1)\big)\Big|\le 8p^{3/2}.
\]
\end{hypothesis}

\begin{hypothesis}[Deligne; Katz {\cite[Thm.~4.1.1]{katz-gkm}}]\label{hyp:A3}
For every prime $p$ and every $c\in\Fp^\times$,
\[
\Big|\sum_{u,v,w\in\Fp^\times}\ep\Big(u+v+w+\frac{c}{uvw}\Big)\Big|\le 4p^{3/2}.
\]
\end{hypothesis}

The last hypothesis concerns a two-variable Fourier transform built from correlations of $\Kl_3$. For
$A,B,\alpha,m,n\in\Fp^\times$ put
\[
C(A,B)=\sum_{h\in\Fp^\times}\Kl_3(Ah)\overline{\Kl_3(Bh)}\,\ep(h),\qquad
K_{m,n}(r_1,r_2)=C\Big(\frac{\alpha r_2}{m r_1^2},\frac{\alpha r_1}{n r_2^2}\Big)\quad(r_1r_2\ne0),
\]
with $K_{m,n}=0$ when $r_1r_2=0$. For $m,m',n,n'\in\Fp^\times$ set
\[
\mathcal V=K_{m,n}\,\overline{K_{m',n}}\,K_{m',n'}\,\overline{K_{m,n'}},\qquad
\widehat{\mathcal V}(h,k)=\sum_{r_1,r_2\in\Fp}\mathcal V(r_1,r_2)\,\ep(hr_1+kr_2).
\]

\begin{hypothesis}[{\cite[Prop.~3.1]{astra31}}; see {\cite[Thm.~1.1]{allahyar-fourier}}]\label{hyp:A4}
There are $C_4>0$, $\Delta_4\in\mathbb N$ and $p_0$ such that for every prime $p>p_0$ and all
$\alpha,m,m',n,n'\in\Fp^\times$ the following hold.
\begin{enumerate}
\item If $m\ne m'$ and $n\ne n'$, there is a set $Z\subset\Fp^2$ with $|Z|\le \Delta_4$ and
\[|\widehat{\mathcal V}(h,k)|\le C_4p^3\big(1+\sqrt p\,\mathbf 1_Z(h,k)\big)\quad\text{for all }(h,k).\]
\item Otherwise there is a nonzero polynomial $P$ over $\overline{\Fp}$ of total degree at most $\Delta_4$ with
\[|\widehat{\mathcal V}(h,k)|\le C_4p^3\big(1+\sqrt p\,\mathbf 1_{P(h,k)=0}+p\,\mathbf 1_{(h,k)=(0,0)}\big)\quad\text{for all }(h,k).\]
\end{enumerate}
\end{hypothesis}

\begin{remark}[Normalisations and constants]\label{rem:status}
A1 uses Katz's normalisation \cite[Thm.~4.1.1]{katz-gkm}, while A3 is stated in unnormalised form.

The constant $8$ in A2 does not affect the bound on prime gaps. A2 enters only the distribution theorems of
\cite{openai186} (items I9 and I11 of Appendix~\ref{app:imported}), where it gives the bound $9\sqrt p$ for a twisted
correlation of $\Kl_3$ at a prime. Over a squarefree modulus $q$ these local bounds multiply to $9^{\omega(q)}\sqrt q$,
and for the moduli $q\le x^{O(1)}$ that occur the factor $9^{\omega(q)}$ is $O_\varepsilon(x^{\varepsilon})$ and is
absorbed. Any absolute constant in place of $8$ would change only the base $9$ and would be absorbed in the same way.
The Lean statement of A2, however, uses the constant $8$.
\end{remark}

\begin{remark}[The role of Hypothesis~\ref{hyp:A4}]\label{rem:A4}
Theorem~1.1 of the companion paper \cite{allahyar-fourier} concerns the same sum $\widehat{\mathcal V}$ and gives A4,
with $p_0\ge3$.
Its case of distinct indices is case~(1). In its case of a repeated index the exceptional set is contained in
$\{\Omega=0\}\cup Z$, for a nonzero polynomial $\Omega$ and a finite set $Z$ whose degree and size are bounded by a
constant $N$;
the polynomial $P=\Omega\cdot\prod_{(z_1,z_2)\in Z}(h-z_1)$ is nonzero, has degree at most $2N$ and vanishes on this
set, which gives case~(2) with $\Delta_4=2N$.

Without A4, the general stratification results of Katz--Laumon \cite{katz-laumon} and Fouvry--Katz
\cite{fouvry-katz}, made uniform by quantitative sheaf theory \cite{qst}, give the weaker conclusion that
$|\widehat{\mathcal V}|$ is $O(p^3)$ off a curve and $O(p^{7/2})$ on it, except at a bounded set of points where only
the trivial bound $O(p^4)$ is known. A single such point in case~(1) would make the resulting estimate trivial. In the
formal proof Hypothesis~\ref{hyp:A4} is a premise of the dense Type~III theorems, but it is needed only for
$5{,}520$ of the $21{,}763$ Type~III parameter choices in our argument (Section~\ref{sec:distribution}). The
remaining choices use only Hypotheses~\ref{hyp:A1}--\ref{hyp:A3}, as in \cite{openai186}. The supplement reports a
heuristic numerical test of A4 for primes up to $1009$ (\Supp{app:numerics}).
\end{remark}

\subsection{The numerical condition and the formal statement}\label{sec:numerical-condition}

\begin{definition}[Numerical condition]\label{def:numerical}
We write \textsf{Numerical} for the condition that all fourteen inequalities \textup{(N1)--(N14)} of
Section~\ref{sec:fields} hold. These inequalities concern the fixed sieve weight used in this paper.
\end{definition}

The supporting computations use exact integer and rational arithmetic, ball arithmetic and IEEE double precision.
Their error analyses are given in the supplement (Supplement, \S\S\sref{app:trust} and~\sref{app:errors}) but have
not been machine-checked. Section~\ref{sec:weak} identifies the numerical inputs that still require justification.

\begin{remark}[Archived data]\label{rem:tables}
Statements (N9)--(N14), and the definition of the profile $F$ on which all fourteen depend, refer to stored data. The
spline coefficients, knots and restriction tables are stored in \texttt{lean/proof/frozen\_band\_tables.json} in
the archived release \cite{release}. The same release contains the schedule for (N9) and the constants for
(N12)--(N14). Their locations in the Lean sources are listed in Supplement, \S\sref{sec:concordance}.

We use the Lean definitions in the archived release \cite{release} for the function $F$ defined in
Section~\ref{sec:spline}, the restriction defining $G$ in Section~\ref{sec:restriction}, and the numerical
inequalities (N1)--(N14) stated in Section~\ref{sec:fields}. Supplement, \S\sref{sec:faithful-numerical} checks that
the printed inequalities agree with their Lean definitions.
\end{remark}

\begin{remark}[The formal statement]\label{rem:formal}
The implication in Theorem~\ref{thm:main} is proved in Lean~4, with A1--A4 and \textsf{Numerical} supplied as
assumptions. From these inputs, the formal proof establishes the multidimensional sieve, the required distribution
estimates, and the passage from the sieve inequality to the prime-gap bound.

The proof uses only the three standard axioms of Lean's logic, in addition to the stated assumptions.
\Supp{thm:formal} displays the formal statement. Supplement, \S\sref{sec:faithful-numerical} matches the printed
inequalities (N1)--(N14) with their Lean definitions, and Supplement, \S\sref{sec:faithful} compares the formal
statements of A1--A4 with those of Section~\ref{sec:hypotheses}.
\end{remark}

\subsection{Outline of the proof}\label{sec:results}
\emph{Relation to earlier work.} Subtracting prime-pair events in a detection inequality, and paying for them with
an upper-bound sieve, is not new. Banks, Freiberg and Maynard \cite[\S4.2, Lemma~4.5(iii) and the deduction of
Theorem~4.3]{bfm} subtract, for each of $8m+1$ blocks of a large tuple, the pairs of primes inside the block, and
bound each pair by a Selberg upper bound with the two divisors $d_j=d_\ell=1$; they use this to place single primes
in distinct blocks. Maynard \cite[\S\S5--6, (6.2), (6.13), Proposition~6.1]{maynard-dense} subtracts weighted counts
of atypical events, bounded by an upper-bound sieve, so that the primes found are consecutive. We are not aware of
an earlier use of a subtracted prime-pair event to obtain a gap strictly below the diameter of the tuple. The proof
of $H_1\le6$ under the generalized Elliott--Halberstam conjecture \cite[Thm.~1.4(xii)]{polymath8b} uses the usual
criterion \cite[Lemma~3.4]{polymath8b} with a sieve function on an enlarged simplex \cite[Thm.~3.14]{polymath8b};
no event is subtracted there, but, as in \eqref{eq:ours}, the prime sums are bounded below rather than evaluated
\cite[\S5.3]{polymath8b}.

\emph{The weight.} The weight $\omega(n)$ is the square of a signed sieve sum. Its coefficients are values of the
\emph{restricted profile} $G$, evaluated at data that record the sizes of the prime factors of the sieve variables
(Section~\ref{sec:band-law}). The profile $G$ is obtained from a fixed function $F$, the \emph{spline profile} of
Section~\ref{sec:spline}, which is constructed from cubic B-splines: polynomial pieces of degree at most three joined
at specified knots. The \emph{restriction} of Section~\ref{sec:restriction} keeps $F$ where every required
distribution estimate applies and sets it to zero elsewhere; the result is $G$. Hypothesis A4 is needed for $5{,}520$
of the $21{,}763$ parameter ranges on which a Type~III estimate is used (Section~\ref{sec:distribution}). As in the
work of Baker and Irving \cite{baker-irving}, the primes at each shift are bounded below with the help of minorants
of the kind used in Harman's sieve \cite{harman}, combined by a dual certificate (Section~\ref{sec:ledger}).

\emph{The numerical inequality and the restriction loss.} Let $F$ be the spline profile, before the restriction is
applied, and write $M=\|F\|^2$ for its mass, as defined in Section~\ref{sec:masses}; $M$ is positive, and we measure
all other quantities in units of $M$. The criterion \eqref{eq:ours} requires the prime contribution, after
subtracting the endpoint-pair cost, to exceed the total weight. For the unrestricted profile $F$ the total weight is
$M$ and this contribution is at least $1.0011666\,M$ (Section~\ref{sec:uncut}), an initial surplus of
$0.0011666\,M$. This is an intermediate estimate, because the weight we use is built from $G$, and two corrections
remain. Passing from $F$ to $G$ costs at most $0.001121271547\,M$ (Section~\ref{sec:loss}). The grid computation
prices the single-prime terms at stored reference prices, and correcting for the difference from the prices of the
lower bound costs at most $0.0000443013\,M$ (Lemma~\ref{lem:debit-deleted} and
Theorem~\ref{thm:terminal-arithmetic}). The surplus that remains is
\[
0.0011666\,M-0.001121271547\,M-0.0000443013\,M=1.027153\times10^{-6}M>0,
\]
so, under the assumptions of Theorem~\ref{thm:main}, the criterion gives infinitely many pairs of consecutive primes
with gap at most $180$. Section~\ref{sec:numerical} carries out this reduction from \textsf{Numerical}. Restricting a
fixed weight to the domain of the available estimates and bounding the cost of the restriction separates the
optimization of the weight from the arithmetic.

\emph{The cost of the endpoint pair.} One might instead use the $38$-tuple $\{h_0,\dots,h_{37}\}$, which is
admissible and has diameter $180$, with the usual criterion \eqref{eq:gpy}. The subtraction keeps the $39$th shift
at the price of the endpoint cost. For our weight the trade is lopsided. By the column sums of
Table~\ref{tab:columns}, which bound the grid quantities of $F$, the single-prime term $\rho\,\mathcal I_{38}$ of the
last shift is about $1452218/98747690\approx1.47\%$ of $M$, while the endpoint cost $\mathcal P$ is about
$151252/98747690\approx0.15\%$ of $M$. The final surplus is only $1.027153\times10^{-6}M$, so the $39$th shift is
indispensable for this weight, and its contribution exceeds its cost by a factor of almost ten.

\emph{What is proved where.} The deduction of Theorem~\ref{thm:main} from A1--A4 and \textsf{Numerical} is
checked in Lean~4 (Section~\ref{sec:lean}). On the page, the criterion, the endpoint cost, the combination of the three
sieve estimates and the numerical reduction are proved in full from the imported statements
(Sections~\ref{sec:structure}, \ref{sec:key}, \ref{sec:mass-endpoint} and~\ref{sec:numerical}). The dual certificate
is described schematically in Section~\ref{sec:ledger}; the standard main-term computation, the distribution
statements of Section~\ref{sec:distribution} and the remaining finite bookkeeping are outlined, and for them the formal
proof is the proof of record. The supplement (Sections S1--S15, at the end of this paper) contains the full statements (N1)--(N14), the
derivation of the four numerical bounds from them, the proofs of the new analytic steps, the description of the
stored data, the concordance with the Lean proof, the build record, the error analyses and a heuristic numerical test
of Hypothesis~\ref{hyp:A4}. Section~\ref{sec:certificate} describes the numerical condition and its support, and
Section~\ref{sec:conclusion} lists the limitations.

\section{The criterion and the structure of the proof}\label{sec:structure}

Section~\ref{sec:detection} states the detection criterion for an arbitrary tuple with few long pairs.
Section~\ref{sec:tuple} specializes it to our tuple and names the sieve weight to which it is applied.
Section~\ref{sec:skeleton} lists the statements from which Theorem~\ref{thm:main} follows. Nothing in this section
uses Hypotheses A1--A4.

\subsection{Conventions}\label{sec:conventions}
Throughout, $x$ is a large real parameter and $I_x=[\lceil x\rceil,\lfloor 2x\rfloor]\cap\mathbb Z$. We
write $\mathbf 1_{\mathbb P}$ for the indicator function of the primes.

\emph{Prime scales.} Some limits in $x$ are taken along the filter $\mathcal L$ of prime values of $x$ tending to
infinity: a set belongs to $\mathcal L$ if it contains all sufficiently large primes. This filter is cofinal in
$x\to\infty$. The reason for this choice is the following. For prime $x$ and rational $\theta\notin\mathbb Z$ the
number $x^{\theta}$ is irrational. So no prime factor or product of prime factors of an integer ever equals one of
the finitely many rational cutoffs $x^{\theta}$ used below. Strict and non-strict comparisons with cutoffs therefore
agree. Statements made ``for all sufficiently large $x$'' hold for all large real $x$.

\emph{The presieve.} As usual, the integers $n$ are restricted to one residue class modulo a product $W$ of small
primes, so that no $n+h_i$ has a prime factor dividing $W$. Put $w=w(x)=\lfloor\log\log\log x\rfloor$, as in
\cite{openai186,sharifi182-lean}. Let $W=W(x)$ be the product of the primes $p\le w$ and of the prime divisors of the
differences $h_j-h_i$ of the tuple considered. Thus $w\to\infty$ and, since $\prod_{p\le w}p\le4^{w}$, we have
$W\le C(\log\log x)^{2}$ with a constant $C$ depending only on the tuple; in particular $W\le x^{10^{-8}}$ for large
$x$. The residue class $b_0\bmod W$ is chosen by the Chinese remainder theorem so that $(b_0+h_i,W)=1$ for every
$i$; this is possible because the tuple is admissible.

\subsection{A detection criterion for tuples with few long pairs}\label{sec:detection}
Let $\mathcal H=\{h_0<h_1<\dots<h_{k-1}\}$ be a tuple of nonnegative integers and let $D\ge0$. A pair $\{i,j\}$ of
indices is \emph{long} if $|h_j-h_i|>D$; let $\mathcal E$ be the set of long pairs. For $n\in\mathbb N$ put
\[
N(n)=\sum_{i=0}^{k-1}\mathbf 1_{\mathbb P}(n+h_i),\qquad
B_{e}(n)=\mathbf 1_{\mathbb P}(n+h_i)\,\mathbf 1_{\mathbb P}(n+h_j)\quad(e=\{i,j\}\in\mathcal E).
\]
Thus $N(n)$ counts the primes in the translate $n+\mathcal H$, and $B_e(n)$ detects a long pair of primes in it.

\begin{lemma}\label{lem:combinatorial}
If $N(n)-1-\sum_{e\in\mathcal E}B_e(n)>0$, there are primes $q<q'$ with $n\le q$ and $q'-q\le D$. In particular there
are consecutive primes $p_m<p_{m+1}$ with $p_m\ge n$ and $p_{m+1}-p_m\le D$.
\end{lemma}

\begin{proof}
Let $\Sigma$ be the set of shifts $h$ with $n+h$ prime, so $|\Sigma|=N(n)$, and $\sum_eB_e(n)$ is the number of long
pairs inside $\Sigma$. If every pair of elements of $\Sigma$ were long, then $\sum_eB_e(n)=\binom{N(n)}2\ge N(n)-1$,
contrary to the hypothesis. So $\Sigma$ contains $h<h'$ with $h'-h\le D$; take $q=n+h$ and $q'=n+h'$. For the second
statement let $p_m=q$; then $p_{m+1}\le q'$.
\end{proof}

The following weighted form is a pigeonhole argument, standard since \cite{gpy}; the only new feature is the
subtracted long pairs.

\begin{proposition}[Weighted detection]\label{prop:detection}
Let $\omega_x(n)\ge0$ be weights. Let $Y_0,\dots,Y_{k-1}$, $Y_{\mathrm{mass}}$ and $Y_e$ \textup{(}$e\in\mathcal E$\textup{)}
be real numbers with
\[
Y_{\mathrm{mass}}+\sum_{e\in\mathcal E}Y_e<\sum_{i=0}^{k-1}Y_i .
\]
Suppose that for every $\varepsilon>0$ the following inequalities hold for all $x$ in a set belonging to
$\mathcal L$:
\begin{align*}
\sum_{n\in I_x}\mathbf 1_{\mathbb P}(n+h_i)\,\omega_x(n)&\ge Y_i-\varepsilon\qquad(0\le i<k),\\
\sum_{n\in I_x}\omega_x(n)&\le Y_{\mathrm{mass}}+\varepsilon,\\
\sum_{n\in I_x}B_e(n)\,\omega_x(n)&\le Y_e+\varepsilon\qquad(e\in\mathcal E).
\end{align*}
Then $\liminf_{n\to\infty}(p_{n+1}-p_n)\le D$.
\end{proposition}

\begin{proof}
Put $K=k+|\mathcal E|+2$ and take $\varepsilon=(\sum_iY_i-Y_{\mathrm{mass}}-\sum_eY_e)/K$. The $K-1$ displayed
inequalities hold simultaneously on a set belonging to $\mathcal L$, which contains arbitrarily large primes $x$.
For such $x$ they give
\[
\sum_{n\in I_x}\Big(N(n)-1-\sum_eB_e(n)\Big)\,\omega_x(n)\ \ge\ \sum_iY_i-Y_{\mathrm{mass}}-\sum_eY_e-(K-1)\varepsilon=\varepsilon>0 .
\]
Since $\omega_x\ge0$, some $n\in I_x$ has $N(n)-1-\sum_eB_e(n)>0$, and Lemma~\ref{lem:combinatorial} gives consecutive
primes at distance at most $D$, the smaller of which is at least $x$. As $x$ is arbitrarily large, the
conclusion follows.
\end{proof}

With $\mathcal E=\emptyset$ this is the usual criterion \eqref{eq:gpy}. Each long pair costs an upper bound $Y_e$ for
the weighted number of translates in which both of its shifts are prime. When the long pair consists of the two
endpoints of the tuple, Proposition~\ref{prop:endpoint} below supplies such a bound for any \emph{profile}, the
function that determines the sieve weight (Section~\ref{sec:band-law}). Its proof uses only that, when both shifts of
the pair are prime, the sieve divisors at these two shifts equal $1$; so it applies to any pair of shifts.

\subsection{The tuple}\label{sec:tuple}
Let
\[
\begin{aligned}
\mathcal H=\{h_0<h_1<\dots<h_{38}\}=\{&0,6,14,20,24,26,30,36,42,44,50,54,62,66,\\
&72,80,84,86,92,96,104,110,114,120,126,132,134,\\
&140,146,150,152,156,162,164,170,174,176,180,182\}.
\end{aligned}
\]
This is the $39$-tuple of diameter $182$ of \cite[\S12]{sharifi182}. We use two properties of it. Both are finite checks.
\begin{itemize}
\item \emph{Admissibility.} The tuple misses a residue class modulo every prime $p\le37$, and every prime $p\ge41$
has more than $39$ residue classes.
\item \emph{One long pair.} For $D=180$ the only long pair is $\{h_0,h_{38}\}=\{0,182\}$, because
$2\le h_i\le180$ for $1\le i\le37$.
\end{itemize}
So $\mathcal E=\{\{0,38\}\}$, and we write $B(n)=B_{\{0,38\}}(n)=\mathbf 1_{\mathbb P}(n)\,\mathbf 1_{\mathbb P}(n+182)$.
For this tuple Proposition~\ref{prop:detection} is formalised (\Supp{sec:concordance}). We apply it with the weight
\[
\omega_x(n)=\mathbf 1_{n\equiv b_0\,(W)}\,\mathfrak C_x^{-1}A_G(x,n)^2 .
\]
Here $A_G$ is the sieve amplitude, a signed Maynard--Tao sieve sum built from the restricted profile $G$
(Sections~\ref{sec:amplitude} and~\ref{sec:restriction}), and $\mathfrak C_x$ is the normalizing unit in
\eqref{eq:units}. The numbers required by Proposition~\ref{prop:detection} are then supplied as follows: $Y_i$ by the
single-prime lower bound of Proposition~\ref{prop:single}, $Y_{\mathrm{mass}}$ by the ordinary mass of
Proposition~\ref{prop:ordinary}, and $Y_{\{0,38\}}$ by the endpoint cost of Proposition~\ref{prop:endpoint}.

\subsection{The logical skeleton}\label{sec:skeleton}
Theorem~\ref{thm:main} follows from five statements. The first is the criterion. The next three are estimates for
the weight $\omega_x$ of Section~\ref{sec:tuple}; each bounds one of the sums in Proposition~\ref{prop:detection} by
an explicit integral of $G$. The last is a numerical inequality between these integrals.
\begin{enumerate}
\item[(1)] Detection, Proposition~\ref{prop:detection}.
\item[(2)] The single-prime lower bound: at each shift, the weighted number of primes is at least
$\rho\,\mathcal I_i(G)$ (Proposition~\ref{prop:single}). This is the only statement that uses A1--A4.
\item[(3)] The ordinary mass: the total weight $\sum_{n\in I_x}\omega_x(n)$ is at most $\|G\|^2$
(Proposition~\ref{prop:ordinary}).
\item[(4)] The endpoint pair: the weight of the $n$ with $n$ and $n+182$ both prime is at most $\mathcal P(G)$
(Proposition~\ref{prop:endpoint}).
\item[(5)] The inequality $\|G\|^2+\mathcal P(G)<\rho\sum_i\mathcal I_i(G)$ under \textsf{Numerical}
(Proposition~\ref{prop:numerical}).
\end{enumerate}
The bounds in (2)--(4) hold up to an arbitrary $\varepsilon>0$ for all large $x\in\mathcal L$, as
Proposition~\ref{prop:detection} requires. Here $G$ is the \emph{restricted profile}: a fixed function of the prime factorizations of the sieve
variables, obtained from the spline profile $F$ of Section~\ref{sec:spline} by removing the configurations on which a
required distribution estimate is not available (Section~\ref{sec:restriction}). The quantities $\|G\|^2$,
$\mathcal P(G)$ and $\mathcal I_i(G)$ are explicit integrals of $G$: the ordinary mass and the endpoint cost
(Section~\ref{sec:masses}) and the single-prime functional (Section~\ref{sec:functional}). Statements (1)--(4) give
Theorem~\ref{thm:terminal}; with (5) they give Theorem~\ref{thm:main} (Section~\ref{sec:deduction}); the dependencies
are shown in Supplement, Figure~\sref{fig:skeleton}.

Appendix~\ref{app:imported} lists every imported result. The parts specific to this paper are the criterion and the
endpoint cost, the restriction and the bound for its cost (Sections~\ref{sec:restriction} and~\ref{sec:loss}), the
twelve higher minorants (Section~\ref{sec:minorants}), the dual certificate (Section~\ref{sec:certificate-data}) and
the numerical inequality (Section~\ref{sec:numerical}).

\subsection{Notation}\label{sec:notation}
Supplement, Tables~\sref{tab:notation} and~\sref{tab:glossary}, list the symbols used in more than one subsection
and relate the terms specific to this paper to standard sieve terminology. The symbols of Hypotheses A1--A4 are used
only in Section~\ref{sec:hypotheses}. The letter $p$ always denotes a prime and $p_n$ the $n$th prime.

\section{The sieve weight and its restriction}\label{sec:weight}

This section defines the weight $\omega_x$ of Section~\ref{sec:tuple} and the three quantities $\|G\|^2$,
$\mathcal P(G)$ and $\mathcal I_i(G)$ that appear in the key propositions of Section~\ref{sec:key}: the weight is
built from a profile (Sections~\ref{sec:band-law}--\ref{sec:amplitude}), the spline profile $F$
(Section~\ref{sec:spline}) and its restriction $G$ (Section~\ref{sec:restriction}), and the three quantities are
integrals of $G$ (Sections~\ref{sec:masses} and~\ref{sec:functional}). The section contains definitions and one regularity lemma, and it uses no hypothesis. The amplitude and
the law $\nu$ are those of \cite{sharifi182} (Appendix~\ref{app:imported}, items I1 and I2). The restriction, and the
functionals of Section~\ref{sec:functional}, are specific to this paper. All tables referred to as \emph{stored} are
finite tables of integers or rationals in the release \cite{release} (Remark~\ref{rem:tables}); the supplement
describes them in full (\Supp{supp:tables}).

\subsection{Scales and the one-site law}\label{sec:band-law}
The dual variables of the sieve weight (Section~\ref{sec:amplitude}) are functions of the sizes of the prime
factors of the sieve variables. This subsection fixes the scale on which these sizes are measured and the law that
describes them in the limit. Fix
\[
\rho=0.2624989,\qquad R=x^{\rho},\qquad \kappa=0.1668/\rho ,\qquad
\Lambda_x=\frac{\phi(W)}{W}\log x,\qquad \Lambda_R=\rho\,\Lambda_x .
\]
By item I5, $\Lambda_R$ is asymptotic to the harmonic sum $\sum\mu^2(r)/\phi(r)$ over $r\le R$ coprime to $W$. It
normalizes the dual variables of Section~\ref{sec:amplitude} and the harmonic measures below.

\begin{definition}[Roots and the root cap]
The variables $r$ of the sieve, which index the dual variables of Section~\ref{sec:amplitude}, are called
\emph{roots}. Every prime factor of a root will be at most $R^{\kappa}=x^{0.1668}$; we call $0.1668$ the
\emph{root cap}.
\end{definition}

So the sieve sees only primes up to $x^{0.1668}$: at a shift where the integer has no prime factor up to
$x^{0.1668}$, only the sieve divisor $1$ contributes (Section~\ref{sec:rows}).

\begin{definition}[Mark]
Let $R=x^{\rho}$. The \emph{mark} of a prime $p$ is $\log p/\log R$.
\end{definition}

The mark measures the size of $p$ on the scale set by $R$. A prime with mark $t$ satisfies $p=R^{t}$. Since
$R^{\kappa}=x^{0.1668}$, the prime factors of roots have marks in $(0,\kappa]$.

\begin{definition}[Bands]
Fix the rational division points $0=m_0<m_1<\dots<m_{217}=\kappa$. We call the intervals $(m_{b-1},m_b]$
\emph{bands}. A prime belongs to band $b$ when its mark lies in that interval.
\end{definition}

The last division point is $m_{217}=\kappa=1668000/2624989$. We call the set of division points the \emph{mesh}. It
consists of $0$, $\kappa$, the cut points of the cutoff classes (the classes of the largest mark) of
Section~\ref{sec:spline}, and the positive thresholds below $\kappa$ of the restriction tests of
Section~\ref{sec:restriction}.

We group the prime factors of a squarefree integer $r$ by their marks. The band vector records the sum of the marks
in each band.

\begin{definition}[Band vector]
Let $r$ be squarefree with all prime factors at most $x^{0.1668}$. Its \emph{band vector} is
$\beta(r)=(\beta_1(r),\dots,\beta_{217}(r))\in\mathbb R_{\ge0}^{217}$, where
\[
\beta_b(r)=\sum_{\substack{p\mid r\\ m_{b-1}<\log p/\log R\le m_b}}\frac{\log p}{\log R}\qquad(1\le b\le217).
\]
\end{definition}

So the $b$-th coordinate is the sum of the marks of the prime factors of $r$ in band $b$, not the number of these
prime factors. Each prime factor of $r$ lies in exactly one band, so
\[
\sum_{b=1}^{217}\beta_b(r)=\frac{\log r}{\log R}.
\]
For any $\beta\in\mathbb R_{\ge0}^{217}$ we call $\sum_b\beta_b$ its \emph{total}, and, for a mesh point $m_b$, we
call $\sum_{b'>b}\beta_{b'}$ its \emph{band mass strictly above $m_b$}. For $\beta=\beta(r)$ the latter is the sum
of the marks greater than $m_b$ of the prime factors of $r$.

\emph{The one-site law.} The law $\nu$ describes the band vectors of the roots in the limit, and lets us replace
sums over roots by integrals. Let $\nu$ be $e^{\gamma}\kappa$ times the law of the band vector of a Poisson point process on
$(0,\kappa]$ with intensity $dv/v$; here $\gamma$ is Euler's constant. Thus $\nu$ has total mass $e^{\gamma}\kappa$.
Under $\nu$ the total has density $\mathrm{Dk}(t/\kappa)\,dt$, where $\mathrm{Dk}\le1$ is Dickman's function (we
write $\mathrm{Dk}$ rather than the usual $\rho$, which here denotes the scale). The measure $\nu$ is the limit of the
harmonic measures
\[
\Lambda_R^{-1}\sum_{\substack{r\ \text{squarefree},\ (r,W)=1\\ p\mid r\,\Rightarrow\, p\le x^{0.1668}}}
\frac{[\beta(r)]}{\phi(r)}
\]
in the sense of \cite[(2.1)--(2.2), (2.12)]{sharifi182} (item I1). Here $[\beta]$ denotes the unit point mass at
$\beta$. If all marks are required to be at most $\eta_0$, the restricted measure is $e^{\gamma}\eta_0$ times the
Poisson law with cutoff $\eta_0$, and its total has density $\mathrm{Dk}(t/\eta_0)\,dt$.

\begin{definition}[Configurations, sites and radius]
We write $\nu^{k}$ for the $k$-fold product measure. A point $y=(y_j)\in(\mathbb R^{217})^{k}$ is a
\emph{configuration}; its components $y_j$ are indexed by \emph{sites}. The total of site $j$ is the total
$\sum_by_{j,b}$ of $y_j$, and the \emph{radius} of $y$ is $\xi(y)=\rho\sum_{j,b}y_{j,b}$.
\end{definition}

If $y$ is the band data of roots $r_1,\dots,r_k$, then $x^{\xi(y)}=\prod_jr_j$, so the radius is the logarithm of
the product of the roots in units of $\log x$. When the square of the amplitude is expanded, two root tuples of radii
$\xi$ and $\xi'$ produce moduli at most $Wx^{\xi+\xi'}$; so the radius determines which distribution estimates are
needed (Section~\ref{sec:coverage}).

\begin{definition}[Profiles]
A \emph{profile} is a bounded measurable function $\Phi:(\mathbb R^{217})^{39}\to\mathbb R$ that is continuous
$\nu^{39}$-almost everywhere. Site $i$ of $\Phi$ corresponds to the shift $h_i$. Sites $0$ and $38$ are the
\emph{endpoint sites} and sites $1,\dots,37$ the \emph{interior sites}.
\end{definition}

A profile plays the role of the smooth function of the Maynard--Tao sieve: the dual variables of the sieve weight
are its values at the band vectors of the roots (Section~\ref{sec:amplitude}). The conditions on $\Phi$ are those
under which the imported limit theorems, items I2 and I3, apply.

\subsection{The amplitude}\label{sec:amplitude}
The amplitude turns a profile into a signed sieve sum. The weight $\omega_x$ of Section~\ref{sec:tuple} is its
square, restricted to the class $b_0\bmod W$ and normalized.

Let $\Phi$ be a profile. For squarefree $r_0,\dots,r_{38}$ whose product is squarefree, coprime to $W$ and
composed of primes at most $x^{0.1668}$, put $y_{\mathbf r}=\Lambda_R^{-39}\,\Phi(\beta(r_0),\dots,\beta(r_{38}))$,
and put $y_{\mathbf r}=0$ for all other $\mathbf r$. The \emph{amplitude} is the Maynard--Tao sieve weight with these
dual variables \cite{maynard2015,polymath8b}:
\[
A_\Phi(x,n)=\sum_{\substack{d_0,\dots,d_{38}\\ d_i\mid n+h_i}}\lambda_{\mathbf d},\qquad
\lambda_{\mathbf d}=\Big(\prod_{i}\mu(d_i)d_i\Big)\sum_{\mathbf r:\ d_i\mid r_i}
\frac{y_{\mathbf r}}{\prod_i\phi(r_i)} .
\]
Here $\mu$ is the M\"obius function. This is the sampled amplitude of \cite[(2.9)--(2.12)]{sharifi182} (item I2),
with $B_R=\Lambda_R$ and $k=39$. For a profile $\Psi$ on $(\mathbb R^{217})^{38}$ and a site $i$, we write
$A^{(i)}_\Psi(x,n)$ for the amplitude built in the same way from the $38$ shifts $h_j$, $j\ne i$. It is used in
Section~\ref{sec:ledger}, where on a prime hit at $n+h_i$ only the divisor $d_i=1$ contributes and the site $i$ is
summed out (Section~\ref{sec:gram}).

\emph{Units.} The amplitude is signed. Only its square enters the weight. The normalizing units are
\begin{equation}\label{eq:units}
\mathfrak C_x=\frac{x}{W \Lambda_R^{39}},\qquad
\mathfrak P_x=\frac{x}{\phi(W)\,\log x\,\Lambda_R^{38}},\qquad \frac{\mathfrak P_x}{\mathfrak C_x}=\rho .
\end{equation}
Here $\mathfrak C_x$ is the unit of the ordinary mass and $\mathfrak P_x$ the unit of a single-prime count. The
identity for their ratio follows from $\Lambda_R=\rho\Lambda_x$. The ratio $\rho$ is applied exactly once, when the
single-prime counts are compared with the ordinary mass (Section~\ref{sec:deduction}).

\subsection{The spline profile \texorpdfstring{$F$}{F}}\label{sec:spline}
As in the fixed-profile argument of \cite{sharifi182}, we use one fixed profile $F$, the \emph{spline profile},
given by a stored table of rationals. So every numerical input is a finite statement about it. The profile is
constructed using cubic B-splines, which are built from polynomial pieces of degree at most three joined at specified
knots. It is signed: its values may be negative. The profile $F$ depends on the $39$ band vectors only through three
kinds of statistic, defined in turn below: the grid indices of the sites, the class of the largest mark, and power
sums of the site totals.

\emph{Radial grid.} The site totals are discretized on a grid. Define
\[
\vartheta=\frac{1399373467}{172031279104000},\qquad t_*=131072\,\vartheta .
\]
The grid cells have width $\vartheta$. The parameter $t_*$ is the scale of the endpoint shape $\varsigma_1$ in the
formula for $F$ below; it satisfies $\rho\,t_*=0.2798746934$, the radius threshold of the radius bound at the end of
this subsection. For site $i$ let $t_i$ be its total, $j_i=\lfloor t_i/\vartheta\rfloor$ its \emph{grid index} and
$\bar t_i=(j_i+\tfrac12)\vartheta$ the midpoint of its grid cell. Put $J=\sum_ij_i$, the \emph{index sum}. Since
$j_i\vartheta\le t_i<(j_i+1)\vartheta$, the radius satisfies $\rho\vartheta J\le\xi<\rho\vartheta(J+39)$.

\emph{Cutoff classes.} The second statistic records the size of the largest mark. There are $37$ \emph{cutoff
classes}, indexed by $c\in\{0,\dots,36\}$. Class $c$ has an \emph{upper grid index} $N_c$, increasing in $c$ from
$N_0=45067$ to $N_{36}=78116$ (\Supp{supp:classes}). A configuration belongs to class $c$ if $c$ is least such that
no mark at any of its sites exceeds $N_c\vartheta$. The class is read off from the band vectors by the tests ``the
band mass strictly above $m_b$ is less than $m_b/2$''; such a test holds exactly when no mark exceeds $m_b$. The
largest class allows marks below the root cap.

The stored tables use $44$ fine classes: the $37$ cutoff classes defined above and seven additional classes. The
additional classes are merged into cutoff classes as follows.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Additional upper indices & Assigned cutoff class\\
\midrule
$9764$, $19529$, $29293$, $39058$ & $0$\\
$48822$ & $10$\\
$58587$ & $17$\\
$68351$ & $36$\\
\bottomrule
\end{tabular}
\end{center}
Each additional fine class uses the same data as its assigned cutoff class.

These assignments respect the ordering of the upper indices:
\[
39058<N_0,\qquad N_9<48822<N_{10},\qquad N_{16}<58587<N_{17},\qquad N_{35}<68351<N_{36}.
\]
That is, in the order of upper indices, no cutoff class lies between an additional fine class and its assigned
cutoff class.

\emph{Components and the ceiling.} The profile $F$ has three \emph{components} $l\in\{0,1,2\}$, with cutoffs
$46567=N_7$, $58332=N_{15}$ and $78116=N_{36}$. Component $l$ is \emph{active} on class $c$ if $N_c$ is at most its
cutoff. Thus all three components are active on the classes $c\le7$, components $1$ and $2$ on the classes
$8\le c\le15$, and component $2$ alone on the classes $16\le c\le36$. The \emph{ceiling} is the step function
\[
J_{\max}(c)=\begin{cases}
130964,&0\le c\le8,\\ 130825,&9\le c\le23,\\ 129997,&24\le c\le26,\\ 125536,&27\le c\le30,
\end{cases}\qquad
J_{\max}(c)=\begin{cases}
124707,&31\le c\le33,\\ 123370,&c=34,\\ 117732,&c=35,36,
\end{cases}
\]
and $F$ will vanish unless $J\le J_{\max}(c)$. So the ceiling bounds the index sum, and with it the radius, on the
support of $F$; the bound is smaller for classes that allow larger marks.

The ceiling is nonincreasing along the $37$ cutoff classes. An additional fine class receives the ceiling of its
assigned cutoff class, and by the order just described this extension is nonincreasing along all $44$ fine classes
ordered by their upper indices; the formal proof checks this for each adjacent pair (\Supp{sec:concordance}). We
call the ceiling \emph{hereditary} for the following reason: removing a site from a configuration can only lower its
fine class and its index sum, so the condition $J\le J_{\max}(c)$ is inherited by every retained configuration (the
configuration of the remaining $38$ sites; Section~\ref{sec:erasures}). Lemma~\ref{lem:debit-deleted} uses this.

\emph{Changing classes.} A class $c$ is \emph{changing} if $c=36$ or if the set of active components or the value of
the ceiling differs between $c$ and $c+1$. The set of changing classes is
\[
\mathcal C=\{7,\,8,\,15,\,23,\,26,\,30,\,33,\,34,\,36\}.
\]
On the other $28$ classes the coefficients of $F$, as a function of the grid indices, are the same for $c$ and
$c+1$. Section~\ref{sec:uncut} uses this: at a class that is not changing, the class-by-class mass and endpoint
terms of the numerical computation vanish.

\emph{Formula.} The third statistic consists of power sums of the interior site totals. Put
\[
\psi(t)=\frac{21/200}{1+t/100}+\frac{179/200}{1+907t/5}.
\]
Let the three endpoint shapes be $\varsigma_0=1$, $\varsigma_1(t)=(t/t_*)^2$ and $\varsigma_2(t)=1/(1+300t)$. Let
$\mathsf P_r=\sum_{i=1}^{37}\bar t_i^{\,r}$ be the power sums of the interior sites, and let
$\mathrm{Sp}_0,\dots,\mathrm{Sp}_{29}$ be the cubic B-splines on $34$ fixed rational knots
$\varkappa_0\le\dots\le\varkappa_{33}$. Then
\[
F=\Big(\prod_{i=0}^{38}\psi(\bar t_i)\Big)\sum_{a,b,l,\mathfrak q,k}\mathfrak c_{ab l\mathfrak q k}\,
\mathrm{Sp}_k\big((J+\tfrac{39}2)\vartheta\big)\,\varsigma_a(\bar t_0)\,\varsigma_b(\bar t_{38})\,
39^{\Sigma\mathfrak q-|\mathfrak q|}\prod_{r\in\mathfrak q}\mathsf P_r .
\]
Here $a,b\in\{0,1,2\}$ select the endpoint shapes at sites $0$ and $38$, $l$ runs over the components active on the
class $c$ of the configuration, and $\mathfrak q$ runs over the $11$ multisets of integers at least $2$ with sum
$\Sigma\mathfrak q\le6$, namely
\[
\emptyset,\ \{2\},\ \{3\},\ \{4\},\ \{2,2\},\ \{5\},\ \{2,3\},\ \{6\},\ \{2,4\},\ \{3,3\},\ \{2,2,2\};
\]
$|\mathfrak q|$ is the cardinality. We set $F=0$ when $J>J_{\max}(c)$ and when some mark exceeds
$N_{36}\vartheta$. There are $3\cdot3\cdot3\cdot11\cdot30=8{,}910$ dyadic rational coefficients
$\mathfrak c_{ab l\mathfrak q k}$. In words, $F$ is the product of a factor $\psi(\bar t_i)$ at every site with a
polynomial in the power sums of the interior sites, whose coefficients are cubic splines in the scaled index sum
$(J+\tfrac{39}2)\vartheta$; they depend on the endpoint sites through the shapes $\varsigma_a$ and $\varsigma_b$,
and on the class through the active components.

\emph{The two normalizations.} The B-spline $\mathrm{Sp}_k$ is the cubic B-spline with knots
$\varkappa_k,\dots,\varkappa_{k+4}$, given by the Cox--de~Boor recursion (a repeated knot contributes zero); a cubic
B-spline needs five consecutive knots, so $34$ knots carry $34-4=30$ of them, and $F$ uses the variable
$(J+\tfrac{39}2)\vartheta$ only on $[\varkappa_3,\varkappa_{33})$ and vanishes outside it. The factor
$39^{\Sigma\mathfrak q-|\mathfrak q|}=\prod_{r\in\mathfrak q}39^{r-1}$ rescales each power sum to
$39^{r-1}\mathsf P_r$: if the $39$ site totals were all equal to $T/39$, this would be $\tfrac{37}{39}T^r$. So each of
the eleven products has the size of $T^{\Sigma\mathfrak q}$, and the coefficients of different multisets are of
comparable size. The factor is a choice of normalization of the coefficients: dropping it and multiplying each
coefficient by $39^{\Sigma\mathfrak q-|\mathfrak q|}$ gives the same function. Both normalizations are those of the
formal definition (\Supp{sec:concordance}).

Two features of the formula matter later. The profile $F$ depends on the interior sites only through symmetric
power sums, so it is symmetric in the interior sites. It distinguishes the two endpoint sites.

\emph{The radius bound.} The ordinary Selberg square estimate, item I3 of Appendix~\ref{app:imported}, and
Proposition~\ref{prop:endpoint} apply to profiles whose radius is at most $0.2798746934=1399373467/5000000000$ on
their support; this is the radius threshold in their formal statements. On the support of $F$ we have
$J\le130964$, so
\[
\xi\le\rho\,(130964+39)\,\vartheta<0.2798746934<\tfrac12 .
\]
So $F$, and every profile supported where $F$ is, satisfies this condition.

\subsection{Erasures and labels}\label{sec:erasures}
When $n+h_i$ is prime, only the divisor $d_i=1$ contributes at site $i$, and in the limit the root at that site is
integrated out against $\nu$ (Section~\ref{sec:gram}). So the single-prime counts and the endpoint count are
expressed through integrals of a profile over one or two of its sites. We call these integrals erasures.

\begin{definition}[Erasures]
For a profile $\Phi$, a site $i$ and $y\in(\mathbb R^{217})^{38}$, write $y\oplus_iz$ for the configuration with $z$
inserted at site $i$. The \emph{single erasure} at site $i$ is $\mathcal E_i\Phi(y)=\int\Phi(y\oplus_iz)\,d\nu(z)$.
We call $y$ the \emph{retained configuration} and $z$ the \emph{insertion}. For $r\in(\mathbb R^{217})^{37}$ the
\emph{endpoint erasure} is $\mathcal E_{0,38}\Phi(r)=\iint\Phi(a,r,b)\,d\nu(a)\,d\nu(b)$, with the endpoint sites in
the first and last slots.
\end{definition}

\emph{Labels.} The lower bound for primes at $n+h_i$ in Section~\ref{sec:ledger} splits the erasure
$\mathcal E_i\Phi$ into $521$ pieces according to a label of the retained configuration, and assigns to each piece
its own coefficients. The labels are read from a stored table. Fix a site $i$. The retained configuration $y$
determines its own fine class $c'$ (Section~\ref{sec:spline}) and the \emph{retained index}
$J_i=\sum_{k\ne i}j_k$, which equals $J-j_i$ for the full configuration.

\begin{definition}[Layout and labels]
The \emph{layout} is a stored table $\mathrm{Lay}$ which assigns to a fine class $c'$ and an integer $n$ either a
number in $\{0,\dots,520\}$ or no value; it is piecewise constant in $n$, and its intervals of constancy are called
\emph{runs}. Each $s\in\{0,\dots,520\}$ has a stored \emph{upper radius} $\xi_s$. The \emph{label} of $y$ is
\[
\ell_i(y)=\mathrm{Lay}(c',J_i+1)\in\{0,\dots,520\}
\]
if $J_i\le J_{\max}(c')$, this value is defined, and $\rho(J_i+38)\vartheta\le\xi_s$ for
$s=\mathrm{Lay}(c',J_i+1)$; otherwise we say that the label is \emph{undefined} and put $\ell_i(y)=170$ by
convention.
\end{definition}

Thus the labels partition the retained configurations at site $i$ into $521$ sets. Since
$\xi(y)<\rho\vartheta(J_i+38)$, we have $\xi(y)\le\xi_s$ whenever $\ell_i(y)=s$ is a defined label. For a label $s$
write $\Phi_{i,s}=\Phi\cdot\mathbf 1_{\ell_i=s}$, so that $\mathcal E_i\Phi$ is the sum of the $521$ pieces
$\mathcal E_i\Phi_{i,s}$.

\subsection{The restriction}\label{sec:restriction}
The lower bound of Section~\ref{sec:ledger} needs a distribution estimate for the moduli that arise from the
configurations in the support of the profile. We now define the restricted profile $G$ by deleting from $F$ the
configurations on which some required distribution estimate is not available. The definition is a finite list of
inequalities between sums of marks and stored thresholds; the supplement gives it in full (\Supp{supp:restriction}).

\emph{The restriction tests.} The \emph{test at site $i$} reads only the retained configuration $y$ at site $i$. Its
label and a \emph{radial bucket} of its total (a discretization of the total of $y$; \Supp{supp:restriction})
select, through stored tables, a \emph{key}, which is a list of thresholds attached to fixed mesh points, the
\emph{edges}. The test passes if the following three conditions hold:
\begin{itemize}
\item the label of $y$ is defined and the key is defined;
\item the retained total is at most a stored radial ceiling; the ceilings are such that a retained configuration
that passes has radius at most $0.2801$;
\item at each of the $172$ \emph{active} edges, the mesh points in $(0,\kappa)$ at which a test is made, the retained
band mass strictly above the edge, summed over the $38$ retained sites, is at most the threshold of the key at that
edge.
\end{itemize}

\begin{definition}[Restricted profile]
Define
\[
G=F\cdot\mathbf 1\{\text{all $39$ tests pass}\},\qquad D=F-G .
\]
We call $G$ the \emph{restricted profile} and $D$ the \emph{deleted part}.
\end{definition}

All thresholds are positive. Every test compares a finite sum of marks with a positive level. If
$G(y\oplus_iz)\ne0$, the test at site $i$ passes, so the label of $y$ at site $i$ is defined.

\emph{Purpose of the restriction.} If a configuration passes all tests, then for every pair of label groups (the
collections of labels of Section~\ref{sec:certificate-data}) paired by a nonzero entry of the dual certificate, every
compatible pair of divisors (Section~\ref{sec:gram}) has least common multiple in a modulus band on which the
relevant distribution estimate holds (Section~\ref{sec:coverage}). We remove failing configurations from the whole
profile rather than from individual erasures: on a prime hit at $n+h_i$ only $d_i=1$ contributes, so the same
amplitude $A_G(x,n)$ serves all $39$ single-prime counts as well as the mass and endpoint counts.

The imported limit theorems apply to profiles. The following lemma shows that all the functions built so far are
profiles in this sense, for the appropriate number of sites.

\begin{lemma}[Regularity]\label{prop:regularity}
The functions $F$, $G$ and $D$, their label restrictions $\Phi_{i,s}$, and the erasures $\mathcal E_i\Phi_{i,s}$
and $\mathcal E_{0,38}\Phi$ for $\Phi\in\{F,G,D\}$ are bounded, measurable and continuous almost everywhere
for the relevant product of copies of $\nu$.
\end{lemma}

The values of these functions are determined by finitely many comparisons of linear forms in the marks with
positive constants, and each comparison has a $\nu$-null boundary; the proof is in \Supp{supp:regularity}. At prime
scales no mark equals an internal mesh point (Section~\ref{sec:conventions}), so the sampled amplitude reads the same
tests as the profile (Supplement, Remark~\sref{rem:prime-scales}).

\subsection{Masses, deletion groups and energies}\label{sec:masses}
\emph{Ordinary mass.} For a profile $\Phi$ the \emph{ordinary mass} is $\|\Phi\|^2=\int\Phi^2\,d\nu^{39}$. By
Proposition~\ref{prop:ordinary}, $\|G\|^2$ bounds the total weight $\sum_{n\in I_x}\omega_x(n)$, up to an
arbitrarily small error. Put $M=\|F\|^2$, the
\emph{mass of $F$}. Since $G$ and $D$ have disjoint supports,
\begin{equation}\label{eq:split}
M=\|G\|^2+\|D\|^2 .
\end{equation}
Moreover $M>0$; this is formalised, and it also follows from (N1), which gives $100^{39}M\ge94.17312$
(Section~\ref{sec:loss}); the factor $100^{39}$ is the normalization of the grid computation of
Section~\ref{sec:uncut}. Dividing by $M$ needs only $M>0$; Section~\ref{sec:loss} also uses the lower bound
$100^{39}M\ge94.17312$.

\emph{Deletion groups.} Section~\ref{sec:loss} bounds the cost of the restriction separately on pieces of the
deleted part.

\begin{definition}[Deletion groups]
Each configuration in the support of $D$ is assigned to a group according to its highest failing edge over all $39$
sites: the \emph{low group} $\Omega_0$ (the $14$ lowest active edges), $22$ \emph{middle groups}
$\Omega_1,\dots,\Omega_{22}$ and the \emph{high group} $\Omega_{23}$, whose configurations have exactly two marks
above the lowest high edge (\Supp{supp:restriction}).
\end{definition}

The sets $\Omega_g$ are disjoint and invariant under permutations of the sites, and
\[
D=\sum_{g=0}^{23}D_g,\qquad D_g=\mathbf 1_{\Omega_g}F,\qquad \|D\|^2=\sum_g\|D_g\|^2 .
\]

\emph{Cell edges.} The weighted energies below contain the factor $(0.4999-\xi)^{-1}$, and the endpoint cost
contains its square; these factors come from the upper-bound sieve (Sections~\ref{sec:model-short} and~\ref{sec:upper}). We evaluate it at an upper bound for the
radius that depends only on the grid indices. For $y\in(\mathbb R^{217})^{38}$ let
$\bar\xi(y)=\min\big(0.2801,\rho\vartheta(J_i+38)\big)$ be the upper edge of the grid cell of $y$; then
$\bar\xi\ge\xi$, since every retained configuration with a nonzero insertion has $\xi\le0.2801$. For a configuration
$r=(r_1,\dots,r_{37})$ of the $37$ interior sites, with grid indices $j_1,\dots,j_{37}$, put
$\bar\xi_{37}(r)=\rho\vartheta\big(\sum_{k=1}^{37}j_k+37\big)$. Since each site total is less than
$(j_k+1)\vartheta$, we have $\bar\xi_{37}\ge\xi$; unlike $\bar\xi$, it is not capped. On the support of
$\mathcal E_{0,38}\Phi$ for $\Phi\in\{F,G,D\}$ the index sum is at most $130964$, so
$\bar\xi_{37}\le\rho\vartheta\cdot131001<0.28$ there.

\begin{definition}[Energies]
For a profile $\Phi$, a site $i$ and a label $s$ put
\[
E_{i,s}(\Phi)=\int(\mathcal E_i\Phi_{i,s})^2\,d\nu^{38},\qquad
U_{i,s}(\Phi)=\int\frac{(\mathcal E_i\Phi_{i,s})^2}{0.4999-\bar\xi(y)}\,d\nu^{38}(y),
\]
the \emph{energy} and the \emph{weighted energy} of the label-$s$ erasure at site $i$.
\end{definition}

Section~\ref{sec:ledger} bounds the weighted number of primes at $n+h_i$ from below by a linear combination of these
energies.

\begin{definition}[Endpoint cost]
The \emph{endpoint cost} of a profile is
\[
\mathcal P(\Phi)=\int\frac{2\rho^2}{(0.4999-\bar\xi_{37}(r))^2}\,\big(\mathcal E_{0,38}\Phi(r)\big)^2\,d\nu^{37}(r),
\]
the integrand being $0$ where $\mathcal E_{0,38}\Phi(r)=0$.
\end{definition}

By Proposition~\ref{prop:endpoint}, $\mathcal P(G)$ bounds the weight of the $n$ with $n$ and $n+182$ both prime;
Section~\ref{sec:model-short} explains the shape of the integrand.

\subsection{The single-prime functional}\label{sec:functional}
The lower bound of Section~\ref{sec:ledger} weights the two energies of each label by a fixed pair of integers.

\begin{definition}[Prices and the single-prime functional]
Each label $s\in\{0,\dots,520\}$ carries a pair of integers $(a_s,b_s)$ with $b_s\le0$, its \emph{price}. Put
$L_0=10^{14}$. For a profile $\Phi$ and a site $i$ the \emph{single-prime functional} is
\[
\mathcal I_i(\Phi)=\frac1{L_0}\sum_{s=0}^{520}\big(a_sE_{i,s}(\Phi)+b_sU_{i,s}(\Phi)\big).
\]
\end{definition}

So $L_0$ is a common denominator, and the price of $s$ gives the coefficients $a_s/L_0$ and $b_s/L_0$ of the two
energies of label $s$. The prices are part of the stored data; Section~\ref{sec:prices} explains the conditions that
they satisfy. Four labels, $170$--$173$, carry the price $(L_0,0)$. The functional $\mathcal I_i(G)$ is the constant
in the lower bound for the weighted number of primes at $n+h_i$, in units of $\mathfrak P_x$
(Proposition~\ref{prop:single}); in the units $\mathfrak C_x$ of the ordinary mass it becomes
$\rho\,\mathcal I_i(G)$, by \eqref{eq:units}.

\section{The key propositions and the proof of Theorem~\ref{thm:main}}\label{sec:key}

This section states the four propositions on which the proof rests and deduces Theorem~\ref{thm:main} from them and
from Proposition~\ref{prop:detection}. The propositions are proved in
Sections~\ref{sec:ledger}--\ref{sec:numerical}. Throughout, the weight is
$\omega_x(n)=\mathbf 1_{n\equiv b_0\,(W)}\,\mathfrak C_x^{-1}A_G(x,n)^2$, with $G$ the restricted profile of
Section~\ref{sec:restriction} and $\mathfrak C_x$, $\mathfrak P_x$ the units of \eqref{eq:units}.

Proposition~\ref{prop:detection} needs three kinds of bound for this weight: a lower bound for the weighted number
of primes at each shift, an upper bound for the total weight $\sum_{n\in I_x}\omega_x(n)$, and an upper bound for
the weight of the translates in which both $n$ and $n+182$ are prime. Section~\ref{sec:three} gives each of them as
an explicit integral of $G$ (Sections~\ref{sec:masses} and~\ref{sec:functional}). Section~\ref{sec:key-numerical} gives the
inequality between these integrals that the criterion requires.

\subsection{The three sieve estimates}\label{sec:three}

\begin{proposition}[Single-prime lower bound]\label{prop:single}
Assume A1--A4. For every shift $h_i$ and every $\varepsilon>0$, for all sufficiently large $x\in\mathcal L$,
\[
\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}\mathbf 1_{\mathbb P}(n+h_i)\,A_G(x,n)^2
\ \ge\ \mathcal I_i(G)-\varepsilon .
\]
\end{proposition}

\begin{proposition}[Ordinary mass]\label{prop:ordinary}
For every $\varepsilon>0$ there is $x_0(\varepsilon)$ such that, for all $x\ge x_0(\varepsilon)$ and every
integer $b$,
\[
\frac1{\mathfrak C_x}\sum_{\substack{n\in I_x\\ n\equiv b\,(W)}}A_G(x,n)^2\le\|G\|^2+\varepsilon .
\]
\end{proposition}

\begin{proposition}[Endpoint pair]\label{prop:endpoint}
Let $\Phi$ be a profile with $\xi\le0.2798746934$ on its support. For every $\varepsilon>0$ there is
$x_0(\Phi,\varepsilon)$ such that, for all real $x\ge x_0(\Phi,\varepsilon)$ and every integer $b$,
\[
\frac1{\mathfrak C_x}\sum_{\substack{n\in I_x\\ n\equiv b\,(W)}}\mathbf 1_{\mathbb P}(n)\,
\mathbf 1_{\mathbb P}(n+182)\,A_\Phi(x,n)^2\le\mathcal P(\Phi)+\varepsilon .
\]
In particular this holds for $\Phi=G$ and $b=b_0$.
\end{proposition}

The bound of Proposition~\ref{prop:endpoint} holds for all large $x$, not only along the filter $\mathcal L$, and
uniformly in the residue $b$; the formal statement has the same generality (\Supp{sec:concordance}).
Proposition~\ref{prop:single} is the main work of the paper and the only place where A1--A4 are used; it is proved
in Section~\ref{sec:ledger} from the distribution estimates of Section~\ref{sec:distribution}.
Proposition~\ref{prop:ordinary} follows from the ordinary Selberg square estimate of \cite{sharifi182} and needs no
distribution estimate. Proposition~\ref{prop:endpoint} is an upper-bound sieve estimate. Both are proved in
Section~\ref{sec:mass-endpoint}.

\subsection{The numerical inequality}\label{sec:key-numerical}
The criterion requires the sum of the lower bounds for the primes to exceed the sum of the two upper bounds. In the
units $\mathfrak C_x$ of the ordinary mass, the lower bound at the shift $h_i$ is $\rho\,\mathcal I_i(G)$, by
\eqref{eq:units}. The following proposition gives the required inequality with a positive excess. The excess is
stated as a multiple of the mass $M=\|F\|^2$ of the spline profile, which is positive (Section~\ref{sec:masses}).

\begin{proposition}[Numerical inequality]\label{prop:numerical}
Assume \textup{(N1)--(N14)}. Then
\[
\rho\sum_{i=0}^{38}\mathcal I_i(G)-\|G\|^2-\mathcal P(G)\ \ge\ 1.027153\times10^{-6}\,M\ >\ 0 .
\]
\end{proposition}

This is proved in Section~\ref{sec:numerical}. The proof does not evaluate the left side on $G$ directly. It
evaluates the corresponding expression on the profile $F$ (before the restriction of Section~\ref{sec:restriction})
and bounds the change from $F$ to $G$. Theorem~\ref{thm:terminal-arithmetic} lists the constants that enter.

\subsection{Deduction of the main theorem}\label{sec:deduction}
The following theorem isolates the analytic part of the argument. It assumes A1--A4 and no numerical statement, and
it shows that the inequality of Proposition~\ref{prop:numerical} is all that remains to be proved.

\begin{theorem}[Terminal implication]\label{thm:terminal}
Assume A1--A4. If
\begin{equation}\label{eq:margin}
\|G\|^2+\mathcal P(G)<\rho\sum_{i=0}^{38}\mathcal I_i(G),
\end{equation}
then $\liminf_n(p_{n+1}-p_n)\le180$.
\end{theorem}

\begin{proof}
By \eqref{eq:units} the single-prime counts are measured in units of $\mathfrak P_x=\rho\,\mathfrak C_x$. So
Proposition~\ref{prop:single} gives, for every $\varepsilon>0$ and all sufficiently large $x\in\mathcal L$,
\[
\sum_{n\in I_x}\mathbf 1_{\mathbb P}(n+h_i)\,\omega_x(n)\ \ge\ \rho\,\mathcal I_i(G)-\rho\,\varepsilon
\ \ge\ \rho\,\mathcal I_i(G)-\varepsilon ,
\]
since $0<\rho<1$. Propositions~\ref{prop:ordinary} and~\ref{prop:endpoint} give
$\sum_{n\in I_x}\omega_x(n)\le\|G\|^2+\varepsilon$ and $\sum_{n\in I_x}B(n)\,\omega_x(n)\le\mathcal P(G)+\varepsilon$
for all sufficiently large $x$. The set of sufficiently large primes belongs to $\mathcal L$. These are therefore
the hypotheses of Proposition~\ref{prop:detection}, with $k=39$, $D=180$ and $\mathcal E=\{\{0,38\}\}$
(Section~\ref{sec:tuple}), and
\[
Y_i=\rho\,\mathcal I_i(G),\qquad Y_{\mathrm{mass}}=\|G\|^2,\qquad Y_{\{0,38\}}=\mathcal P(G).
\]
The condition of that proposition is \eqref{eq:margin}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume A1--A4 and (N1)--(N14). Proposition~\ref{prop:numerical} gives \eqref{eq:margin}, with excess at
least $1.027153\times10^{-6}M$. Theorem~\ref{thm:terminal} then gives $\liminf_n(p_{n+1}-p_n)\le180$.
\end{proof}

In the formal proof the terminal implication has further finite hypotheses on the dual certificate, the covers,
the densities, the mesh and the modulus coverage (Sections~\ref{sec:coverage}--\ref{sec:prices}). All of them
are proved in Lean, so they do not appear in the statement of Remark~\ref{rem:formal} (\Supp{sec:concordance}).
The excess is small compared with the individual terms; Section~\ref{sec:weak} lists the smallest margins of the
numerical inequalities, and the supplement compares the excess with the allowances in the four bounds
(Supplement, Remark~\sref{rem:excess}).

\section{Distribution estimates}\label{sec:distribution}

This section states the estimates for arithmetic progressions that the proof of Proposition~\ref{prop:single}
uses. When the square of the amplitude is summed against the primes at $n+h_i$, or against a minorant of them, the
sum splits into sums over residue classes to moduli built from the sieve divisors. An asymptotic formula for it
therefore needs equidistribution in these classes. The estimates concern fourteen arithmetic functions: the
indicator of the primes and thirteen minorants of it. For each function we need equidistribution in residue classes
to moduli in prescribed ranges. The section uses Hypotheses A1--A4 and the imported results I4--I12 of
Appendix~\ref{app:imported}. Its conclusions are used in Sections~\ref{sec:gram} and~\ref{sec:coverage}, and nowhere
else. The proofs are formalised; we give them in outline, and the supplement writes them out, with the parameters,
the counts of parameter choices (Section~\ref{sec:coherent}) and the new combinatorial lemma (Supplement, \S\S\sref{sec:dist-details}
and~\sref{sec:routes}). For them the formal proof is the proof of record.

Table~\ref{tab:distribution} summarizes what is proved. The \emph{ordinary range} consists of the moduli
$q\le x^{\theta}$ with $\theta<\tfrac12$. The \emph{dense bands} are ranges of larger moduli, restricted to moduli
with many divisors in the sense of Section~\ref{sec:coherent}. That estimates beyond the exponent $\tfrac12$ are
available for special residues goes back to \cite{bfi}, and that smooth moduli suffice for bounded gaps to
\cite{motohashi-pintz,zhang2014}.

\begin{table}[htbp]\small
\begin{tabular}{@{}llp{5.2cm}ll@{}}
\toprule
Function & Moduli & Estimate & Uses & Section\\
\midrule
all fourteen & ordinary range & Bombieri--Vinogradov & --- & \ref{sec:ordinary}\\
$f_{\mathrm P}$ & dense bands & theorems of \cite{openai186} (I9) & A1, A2 & \ref{sec:prime-dense}\\
$f_0$ & dense bands & theorem of \cite{sharifi182} (I8) & A1--A4 & \ref{sec:minorants}\\
$f_1,\dots,f_{12}$ & dense bands & assembled in Sections~\ref{sec:minorants}--\ref{sec:typeIII} & A1--A4 & \ref{sec:minorants}\\
\bottomrule
\end{tabular}
\caption{The distribution estimates. Hypothesis A4 is needed for only part of the dense bands of the minorants
(Section~\ref{sec:typeIII}).}\label{tab:distribution}
\end{table}

\subsection{The fourteen functions}\label{sec:rows}
A minorant $f\le\mathbf 1_{\mathbb P}$ can satisfy distribution estimates in ranges of moduli where none is known
for the primes. The dual certificate of Section~\ref{sec:ledger} combines the following functions to bound the primes from below.

For $0<a<1$ let $\Pi_5(a)$ be the set of products of five distinct primes whose two largest prime factors have
product less than $x^{a}$. For $a'<a$ let $\Pi_3(a',a)$ be the set of products of three distinct primes in
$(x^{a'},x^{a})$. The functions are
\[
f_{\mathrm P}=\mathbf 1_{\mathbb P},\qquad
f_0=\mathbf 1_{\mathbb P}-24\cdot\mathbf 1_{\Pi_5(a_0)},\qquad
f_k=\mathbf 1_{\mathbb P}-24\cdot\mathbf 1_{\Pi_5(a_k)}-2\cdot\mathbf 1_{\Pi_3(a'_k,a_k)}\quad(1\le k\le12),
\]
with $a_0=0.41361$ and the cutoffs $0.4136852001\le a_k\le0.4165652001$ and $a'_k>0.1668$ of
(Supplement, Table~\sref{tab:cutoffs}). We call $f_{\mathrm P}$ the \emph{prime function}, $f_0$ the \emph{sharp
minorant} and $f_1,\dots,f_{12}$ the \emph{higher minorants}. These are minorants of $\mathbf 1_{\mathbb P}$ of the
kind constructed by Harman's sieve \cite{harman}; $f_0$ is the sharp minorant of \cite[(4.1)]{sharifi182}, and the
multiplicities $24$ and $2$ are the numbers of times the sieve identity of item I7 counts a product of five,
respectively three, primes. Each function is bounded by $27$ in absolute value. Each minorant has a third
parameter, its \emph{one-factor threshold} $\theta^{\mathrm{sm}}_k$, with $\theta^{\mathrm{sm}}_0=0.34941$: the
exponent $\log N/\log x$ above which a smooth factor $n\mapsto\psi(n/N)$, with $\psi$ a smooth bump
(\Supp{supp:dist-parameters}), is handled by a \emph{one-factor estimate}, an estimate for a convolution
$\alpha*\psi$ with that single smooth factor (item I7).

\emph{Support.} For $n\ge x$ in $\Pi_5(a)$ the inequality $0.1668+2a<1$ forces every prime factor above $x^{0.1668}$,
and $a'_k>0.1668$. Hence, on the support of each of the fourteen functions, the detected integer $n+h_i$ has no
prime factor up to the root cap, and its divisor $d_i$ equals $1$.

\emph{Events and densities.} The dual certificate is balanced event by event (Section~\ref{sec:certificate-data});
the events are defined as follows. The fourteen
functions are signed combinations of $26$ disjoint sets of integers, the \emph{events}: the primes (the \emph{prime
event}, $e=\mathrm P$), the original five-prime event $\Pi_5(a_0)$, and, for each $k$, the triples and the further
five-prime products that first qualify at level $k$. We write $\chi_e$ for the indicator of the event $e$ times its
multiplicity ($1$, $2$ or $24$), and $f_k=\sum_e\sigma_{ke}\chi_e$ with signs $\sigma_{ke}\in\{1,0,-1\}$; this
identity holds at every integer. Each function has a limiting density on $[x,2x]$ in units of $x/\log x$, and
Section~\ref{sec:ledger} uses thirteen rational enclosures $[\mathfrak d_k^-,\mathfrak d_k^+]$ of the densities
$\mathfrak d_k$ of the minorants; they are proved in Lean.

\subsection{Coherent estimates and dense divisibility}\label{sec:coherent}
The definitions are those of \cite{polymath8a}. The first is the form of equidistribution that the sieve needs; the
second describes the moduli to which it is needed beyond the ordinary range.

\begin{definition}[Coherent estimate]
For an arithmetic function $f$ supported on $[x,2x]$ and $(a,q)=1$ put
\[
\Delta(f;q,a)=\sum_{n\equiv a\,(q)}f(n)-\frac1{\phi(q)}\sum_{(n,q)=1}f(n).
\]
A \emph{coherent estimate} on a family $\mathcal Q$ of squarefree moduli is a bound
$\sum_{q\in\mathcal Q}|\Delta(f;q,a_q)|\ll_A x(\log x)^{-A}$ for every $A$, uniform over residues $a_q$ that are
reductions of a single residue class.
\end{definition}

\begin{definition}[Dense divisibility]
Every squarefree $q$ is $0$-tuply $y$-densely divisible. For $j\ge1$, $q$ is \emph{$j$-tuply $y$-densely
divisible} if for all $i,k\ge0$ with $i+k=j-1$ and all $1\le K\le yq$ there is a factorization $q=q_1q_2$ with
$K/y\le q_1\le K$, $q_1$ $i$-tuply and $q_2$ $k$-tuply $y$-densely divisible.
\end{definition}

Dense divisibility relaxes smoothness of the modulus. It provides factorizations of the modulus at every scale,
which the bilinear and Type~III arguments use.

\begin{definition}[Carrier, schedule and parameter choice]
The \emph{carrier} is the product of the primes $p\le x^{0.1668}$ with $p\nmid W$. The \emph{schedule} of one of the
fourteen functions is a finite list of modulus bands $[x^{\theta_0},x^{\theta_1}]$, each with an order
$j\in\{1,2,3\}$ and parameters $(\varpi,\delta)$, on which the function is to satisfy a coherent estimate for
$j$-tuply $x^{\delta}$-densely divisible moduli; we call $\delta$ the \emph{width}. The stored schedule gives, at
each band endpoint, a width for each order, and the width $0$ means that the order is not used there. A
\emph{parameter choice} is one such band, order and positive width at one endpoint of one function.
\end{definition}

All moduli that occur in the sieve are products of $W$ and a divisor of the carrier. Every parameter inequality is
checked in exact rational arithmetic, with a safety margin, in Lean or by a program of the release \cite{release}
(\Supp{supp:dist-parameters}).

\subsection{The ordinary range}\label{sec:ordinary}
For every fixed $\theta<\tfrac12$, all fourteen functions satisfy the Bombieri--Vinogradov estimate on all moduli
$q\le x^{\theta}$, with an arbitrary primitive residue at each modulus: for $f_{\mathrm P}$ by
\cite{bombieri-vinogradov}, and for a minorant by covering the support of its exceptional terms with boxes of
products of primes and applying item I4.

\subsection{The prime function on dense moduli}\label{sec:prime-dense}
On its dense bands $f_{\mathrm P}$ uses the distribution theorems of \cite{openai186} for orders one, two and three
(item I9), which extend \cite{zhang2014,polymath8a,stadlmann2023,stadlmann}. They assume A1 and A2, and not A3 or A4.
All $2{,}656$ parameter choices of $f_{\mathrm P}$ satisfy their conditions.

\subsection{The thirteen minorants on dense moduli}\label{sec:minorants}
A sieve identity writes a minorant, on integers without small prime factors, as a signed sum of six \emph{sifted
functions} (item I7). Each counts the integers $p_1\cdots p_jm$ with at most three primes $p_1,\dots,p_j$ in
prescribed ranges and a cofactor $m$ free of prime factors below $x^{1-2a_k}$; these are the functions to which
Harman's method applies. Integers whose prime factorization is \emph{balanced}, that is, some product of their
prime factors lies roughly between $x^{a_k}$ and $x^{1-a_k}$ (the exact margins are in \Supp{sec:dist-details}),
are treated directly as bilinear sums. A higher minorant has one further term, a convolution of three prime
indicators. The Heath-Brown identity \cite{heath-brown} decomposes it into pieces with a long smooth factor, a
balanced factorization, or three smooth factors. The last case is the new one: a combinatorial lemma (Supplement,
Lemma~\sref{lem:three-smooth}) shows that the three smooth factors then have lengths $N_i\gg x^{1/5}$ and
$N_1N_2N_3\gg x^{3/4+3\sigma_*/2}$, which are the length hypotheses of the \emph{sampled} Type~III theorems I11 and
I12. Here $\sigma_*=\tfrac23(\tfrac14-\upsilon)$, where $x^{\upsilon}$ is the explicit bound that the lemma gives for
the product of the remaining factors; the parameter conditions of these theorems are bounds on $\sigma_*$
(\Supp{sec:routes}). The sampled theorems are the fine-band forms of the Type~III estimate: each gives a coherent
estimate on the moduli of one band of ratio $1+O(x^{-\varepsilon})$ and asks of the three smooth factors only lower
bounds on their lengths of this kind, not the two-sided length conditions of \cite{polymath8a}. For each higher
minorant these estimates combine into a coherent estimate on every scheduled band, for any subset of the scheduled
moduli and any residue class coprime to the carrier. For the sharp minorant $f_0$ the dense distribution theorem of
\cite{sharifi182} (item I8) applies to all $2{,}942$ of its parameter choices.

\subsection{Bilinear and incidence estimates}\label{sec:bilinear}
The thirteen minorants have $21{,}763$ parameter choices on their dense bands: $2{,}942$ for $f_0$ and $18{,}821$ for
$f_1,\dots,f_{12}$. Each is covered by an imported bilinear estimate, either the bilinear range of
\cite[Prop.~2.16]{openai186} (item I10) or the incidence Type~II estimate (item I6), which assumes A3, joined to the
bilinear range of \cite{polymath8a}, and by an imported Type~III estimate; what is checked is that their parameter
conditions hold at each choice (\Supp{sec:routes}).

\subsection{Type III estimates}\label{sec:typeIII}
The sampled Type~III theorem of \cite{openai186} (item I11) uses only A1 and A2 and covers $16{,}243$ of the
$21{,}763$ choices. The sampled theorem of \cite{sharifi182-lean} (item I12) takes A4 as its local input and covers
all of them, in particular the remaining $5{,}520$. In the formal proof A4 is a premise of the dense Type~III theorems
for all of their parameter choices; separating the $16{,}243$ choices that do not need it would not remove A4 from the
final statement.

\section{The dual certificate and the single-prime lower bound}\label{sec:ledger}

This section proves Proposition~\ref{prop:single}. It uses the distribution estimates of
Section~\ref{sec:distribution} and the definitions of Section~\ref{sec:weight}. We give a schematic account of the
dual certificate; the sizes of the stored data and the three bounds behind the coefficients $\alpha_s,\beta_s$ are in
\Supp{supp:certificate}, the ingredients of the upper bounds of Section~\ref{sec:upper} are proved
there (\Supp{sec:proofs}), and the main-term computation of Section~\ref{sec:gram} is standard and is given in
outline; for it the formal proof is the proof of record.

\emph{Idea of the proof.} On a prime hit at $n+h_i$ the amplitude $A_G(x,n)$ is a sum of $521$ pieces, one for each
label. We need a lower bound for the sum of its square over primes $n+h_i$. A direct asymptotic is not available,
because the primes are not known to be equidistributed to all the moduli that occur.

Instead we use a fixed table of integer matrices, the \emph{dual certificate}, which satisfies an exact linear
identity, \eqref{eq:balance}. Paired with the Gram matrices of the label amplitudes, the identity expresses the
quadratic form over the primes through three kinds of terms:
\begin{itemize}
\item quadratic forms against the fourteen functions of Section~\ref{sec:rows}, which have asymptotic formulas by
Section~\ref{sec:distribution} (Sections~\ref{sec:gram} and~\ref{sec:coverage});
\item quadratic forms against nonnegative functions, for which an upper bound suffices (Section~\ref{sec:upper});
\item a remainder, bounded by a diagonal-dominance argument (Section~\ref{sec:grouped}).
\end{itemize}
The result is a lower bound that is a linear combination of the energies $E_{i,s}$ and $U_{i,s}$; the prices
$(a_s,b_s)$ are chosen below its coefficients (Section~\ref{sec:prices}). In the language of linear programming, the
certificate is a dual feasible point for the problem of bounding the prime quadratic form from below by the available
asymptotics and upper bounds.

\subsection{The dual certificate}\label{sec:certificate-data}
Recall that $L_0=10^{14}$ (Section~\ref{sec:functional}). The certificate works with groups of labels and with
nonnegative combinations of the events of Section~\ref{sec:rows}.

\begin{definition}[Label groups and resources]
The $517$ labels other than $170$--$173$ are collected into \emph{label groups} $\mathsf g$, each with a fixed
\emph{reference mass} $\mu_{\mathsf g}>0$; the four labels $170$--$173$ are \emph{ungrouped}. Put
$\hat\mu_{\mathsf g}=\lfloor L_0\sqrt{\mu_{\mathsf g}}\rfloor$ and $\hat\mu=(\hat\mu_{\mathsf g})_{\mathsf g}$. A
\emph{resource} is one of finitely many fixed nonnegative combinations $\chi_u=\sum_e\varkappa_{ue}\chi_e$ of the
event functions, with $\varkappa_{ue}\in\tfrac1{24}\mathbb Z_{\ge0}$. The \emph{prime resource} is $\chi_{\mathrm P}$.
\end{definition}

The denominator $24$ is the least common multiple of the multiplicities of the events. The label groups index the
matrices of the certificate. The resources are the nonnegative functions for which the certificate uses upper
bounds (Section~\ref{sec:upper}).

\begin{definition}[Dual certificate]
The \emph{dual certificate} consists of integer data: a symmetric matrix $A_k$ on the label groups for each of the
fourteen functions, with the density interval of the function; for each resource $u$ an integer matrix $Z_u$ with
rows indexed by the label groups; and for each event $e$ a symmetric integer \emph{residual matrix} $\Res_e$ and two
integer matrices $\Res_e^{\pm}$. Put $O_{\mathrm P}=\hat\mu\hat\mu^{\mathsf T}/L_0^2$ for the prime event, $O_e=0$ for
the other events, and $\widehat Z_u=Z_uZ_u^{\mathsf T}/L_0^2$. For every event $e$ the certificate satisfies the exact
\emph{balance identity}
\begin{equation}\label{eq:balance}
\frac{\Res_e}{24L_0^2}=O_e-\sum_k \sigma_{ke}\frac{A_k}{L_0}+\sum_u \varkappa_{ue}\widehat Z_u .
\end{equation}
\end{definition}

The roles of the terms are as follows. After pairing with Gram matrices (Section~\ref{sec:grouped}), $O_{\mathrm P}$
gives the quadratic form over the primes that is to be bounded from below, the $A_k$ give main terms, the
$\widehat Z_u$ give terms bounded from above, and the residuals give the remainder. The residual $\Res_e$ is defined
by \eqref{eq:balance} from the other terms; it has integer entries because $24\varkappa_{ue}\in\mathbb Z$, so the
balance and the symmetry of $\Res_e$ hold by construction. The matrices $\Res_e^{\pm}$ are integer approximations to
square-root factors of the positive and negative parts of $32^2\Res_e$. No property of them is assumed: the argument
uses only the integer \emph{remainder}
\begin{equation}\label{eq:remainder}
\Rem_e=32^2\Res_e+\Res_e^{-}(\Res_e^{-})^{\mathsf T}-\Res_e^{+}(\Res_e^{+})^{\mathsf T}.
\end{equation}

\subsection{From distribution to Gram matrices}\label{sec:gram}
This subsection evaluates the main terms, the quadratic forms against one of the fourteen functions; it is where the
distribution estimates enter. Fix a shift $h_i$, one of the fourteen functions $f$ with density $\mathfrak d_f$, and
two bounded functions $\Phi,\Psi$ on $(\mathbb R^{217})^{39}$ whose erasures $\mathcal E_i\Phi$, $\mathcal E_i\Psi$
are measurable and almost everywhere continuous. Since $d_i=1$ on the support of $f(n+h_i)$, only divisors on the
$38$ retained sites contribute to
\[
\mathrm{Mo}_x(f;\Phi,\Psi)=\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}f(n+h_i)\,
A^{(i)}_{\mathcal E_i\Phi}(x,n)\,A^{(i)}_{\mathcal E_i\Psi}(x,n).
\]
A pair of divisor tuples $(d_j)_{j\ne i}$, $(d'_j)_{j\ne i}$ is \emph{compatible} if each $d_j$ divides the
$j$-th coordinate of a root tuple on which $\Phi$ does not vanish, likewise $d'_j$ for $\Psi$, and
$(d_j,d'_k)=1$ for $j\ne k$. Its modulus is $W\operatorname{lcm}(\prod_jd_j,\prod_jd'_j)$. Suppose that, for $x$
in a set belonging to $\mathcal L$, the modulus of every compatible pair lies in a family on which $f$ has a
coherent estimate. Then
\begin{equation}\label{eq:gram-limit}
\lim_{x\in\mathcal L}\mathrm{Mo}_x(f;\Phi,\Psi)=\mathfrak d_f\int\mathcal E_i\Phi\cdot\mathcal E_i\Psi\,d\nu^{38}.
\end{equation}
This is the standard main-term computation of the sieve, done for signed profiles: expand the two amplitudes,
replace each inner sum over a residue class by its expected value using the coherent estimate, and evaluate the
principal term prime by prime; the diagonal approximation is the harmonic inner product
$\sum_{\mathbf r}y_{\mathbf r}y'_{\mathbf r}/\prod_j\phi(r_j)$ of the two arrays $y,y'$ of dual variables, which
converges to the integral by item I2 (\Supp{supp:main-term}). Distinct labels have disjoint
supports, so for $\Phi=G_{i,s}$ and $\Psi=G_{i,s'}$ with $s\ne s'$ the limit is zero.

\subsection{Coverage of the modulus bands}\label{sec:coverage}
The statement of Section~\ref{sec:gram} requires a coherent estimate on the modulus of every compatible pair; this
is the reason for the restriction. A retained configuration that passes its test (Section~\ref{sec:restriction})
satisfies three bounds read from its key: its total is at most the radial ceiling, which bounds its radius; the
class of its largest mark bounds that mark; and the thresholds of the key are bounded in terms of these two numbers
and one further stored number, the \emph{threshold level} of the key. The radial ceilings bound the size of the
modulus of a compatible pair, and the largest marks and the thresholds bound how its prime factors are distributed,
which decides its dense divisibility. For each nonzero entry of each matrix $A_k$ and each pair of keys of retained
configurations that pass the restriction tests, a finite search finds a scheduled parameter choice whose band and
dense-divisibility parameters dominate the two radial ceilings, the two bounds for the largest mark and the two
threshold levels. The search covers all $1{,}634{,}243$ nonzero ordered entries, and the result is formalised. For
every pair involving one of the four ungrouped labels the radii of the two configurations have sum at most
$0.4998702<\tfrac12$, so the pair is covered by the ordinary range.

\subsection{Upper bounds for the exceptional events}\label{sec:upper}
In the paired identity \eqref{eq:paired} below, the resource terms enter with a negative sign, and the residual
terms are bounded with the same tool. Both need upper bounds for quadratic forms against the event and resource
functions, which are nonnegative. These bounds come from an upper-bound sieve. Let $V_s(x,n)=A^{(i)}_{\mathcal E_iG_{i,s}}(x,n)$ be the amplitude of the erasure restricted to label $s$, and
for a label group put $v_{\mathsf g}=\mu_{\mathsf g}^{-1/2}\sum_{s\in\mathsf g}V_s$. Let $\chi$ be an event function
$\chi_e$ or a resource function $\chi_u$. Each $\chi$ other than the prime event and the prime resource has a stored
table of positive rationals $K_\chi(s)$, $0\le s\le520$, its \emph{cost}, which depends on $s$ only through
$\xi_s$. Then, for every real vector $\mathbf v$ indexed by the label groups,
\begin{multline}\label{eq:signed-column}
\limsup_{x\in\mathcal L}\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}\chi(n+h_i)\,
\Big(\sum_{\mathsf g}\mathbf v_{\mathsf g}v_{\mathsf g}(x,n)\Big)^2\\
\le\sum_{\mathsf g}\frac{\mathbf v_{\mathsf g}^2}{\mu_{\mathsf g}}\sum_{s\in\mathsf g}
\begin{cases}U_{i,s},& \chi\ \text{prime event or prime resource},\\
K_\chi(s)\,E_{i,s},&\text{otherwise},\end{cases}
\end{multline}
with $E_{i,s}=E_{i,s}(G)$ and $U_{i,s}=U_{i,s}(G)$. One dominates $\chi$ by a sum over divisors $m\mid n+h_i$ (a
\emph{cover}), evaluates the resulting sums by a divisor-restricted moment estimate with an auxiliary sieve weight
that equals $1$ on the support of $\chi$, and, for the prime event, splits the retained configurations into radial
slices of width $1/20000$, which produces the weight $1/(0.4999-\xi)$ and hence $U_{i,s}$. Distinct radial cells and
labels have disjoint retained supports, so the bound holds for signed $\mathbf v$. The proof is given in full in
\Supp{sec:proofs}; Lean proves that the stored costs dominate the resulting constants.

\subsection{The lower bound for the grouped labels}\label{sec:grouped}
We now pair the balance identity with Gram matrices of the group amplitudes and bound each term. For a function
$\chi$ on the integers let $\Gr_\chi$ be the symmetric matrix on the label groups with entries
\[
\Gr_\chi[\mathsf g,\mathsf h]=\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}\chi(n+h_i)\,
v_{\mathsf g}(x,n)\,v_{\mathsf h}(x,n).
\]
Write $\Gr_e=\Gr_{\chi_e}$, $\Gr_u=\sum_e\varkappa_{ue}\Gr_e$, $\Gr^{(k)}=\sum_e\sigma_{ke}\Gr_e$ and
$[A,H]=\sum_{\mathsf g,\mathsf h}A_{\mathsf g\mathsf h}H_{\mathsf g\mathsf h}$. If $\chi\ge0$ then $\Gr_\chi$ is positive
semidefinite. Pairing \eqref{eq:balance} with $\Gr_e$ and summing over the events gives
\begin{equation}\label{eq:paired}
[O_{\mathrm P},\Gr_{\mathrm P}]=\sum_k\frac{[A_k,\Gr^{(k)}]}{L_0}-\sum_u[\widehat Z_u,\Gr_u]
+\sum_e\frac{[\Res_e,\Gr_e]}{24L_0^2}.
\end{equation}
The left side is
\[
\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}\mathbf 1_{\mathbb P}(n+h_i)
\Big(\sum_{\mathsf g}\frac{\hat\mu_{\mathsf g}}{L_0}v_{\mathsf g}(x,n)\Big)^2 .
\]
We bound the three sums on the right from below as $x\to\infty$ in $\mathcal L$:
\begin{itemize}
\item the main terms by \eqref{eq:gram-limit} and Section~\ref{sec:coverage}, taking for each density the end of
its interval that gives the smaller term, according to the sign of the diagonal entries of $A_k$;
\item the resource terms by \eqref{eq:signed-column} applied to the columns of $Z_u$;
\item the residual terms by writing $32^2\Res_e$ through \eqref{eq:remainder}, making $\Rem_e$ diagonally dominant by
adding a nonnegative diagonal, and applying \eqref{eq:signed-column} to the columns of $\Res_e^-$ and to the
coordinate vectors.
\end{itemize}
A last term accounts for the rounding of $L_0\sqrt{\mu_{\mathsf g}}$ to $\hat\mu_{\mathsf g}$. Collecting the
coefficients gives
\begin{equation}\label{eq:grouped-lower}
\liminf_{x\in\mathcal L}\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}\mathbf 1_{\mathbb P}(n+h_i)
\Big(\sum_{s\ \mathrm{grouped}}V_s(x,n)\Big)^2\ \ge\ \sum_{s\ \mathrm{grouped}}\big(\alpha_sE_{i,s}+\beta_sU_{i,s}\big)
\end{equation}
with explicit rational coefficients $\alpha_s$ and $\beta_s$ (\Supp{supp:three-bounds}). It remains to compare these
coefficients with the prices, and to add the four ungrouped labels.

\subsection{Comparison with the prices}\label{sec:prices}
The prices $(a_s,b_s)$ are integers chosen so that $a_sE+b_sU\le L_0(\alpha_sE+\beta_sU)$. On the support of
$\mathcal E_iG_{i,s}$ we have $0\le\bar\xi\le\xi_s$, so $E_{i,s}/0.4999\le U_{i,s}\le E_{i,s}/(0.4999-\xi_s)$. The
difference is linear in $(E,U)$, so it is nonnegative for every pair $(E,U)$ satisfying these bounds as soon as
\[
\frac{a_s}{L_0}+\frac{b_s/L_0}{0.4999-\xi}\ \le\ \alpha_s+\frac{\beta_s}{0.4999-\xi}\qquad\text{at }\xi=0\text{ and at }\xi=\xi_s .
\]
These $1{,}034$ comparisons for the $517$ grouped labels hold and are proved in Lean; the smallest surplus is about
$6.49\times10^{-14}$, at label $175$ and $\xi=0$. The four ungrouped labels carry the price $(L_0,0)$.

\subsection{Proof of Proposition~\ref{prop:single}}\label{sec:single-proof}
\emph{Step 1: decomposition.} On a prime hit only $d_i=1$ contributes (Section~\ref{sec:rows}), so
$A_G(x,n)=\sum_{s=0}^{520}V_s(x,n)$ whenever $n+h_i$ is prime. The functions $G_{i,s}$ and their erasures are
regular by Lemma~\ref{prop:regularity}.

\emph{Step 2: grouped labels.} By \eqref{eq:grouped-lower} and Section~\ref{sec:prices}, the square of the sum
over the $517$ grouped labels has normalized sum over the primes at least
$L_0^{-1}\sum_{s\ \mathrm{grouped}}(a_sE_{i,s}+b_sU_{i,s})-\varepsilon$ for large $x\in\mathcal L$.

\emph{Step 3: ungrouped labels.} Expand the square of the full sum. The terms involving one of the four ungrouped
labels are evaluated by \eqref{eq:gram-limit} with $f=f_{\mathrm P}$ in the ordinary range
(Section~\ref{sec:coverage}). Here the convention of Section~\ref{sec:erasures} does not intervene: if
$G(y\oplus_iz)\ne0$, the test at site $i$ passes, so the label of $y$ is defined (Section~\ref{sec:restriction}).
Undefined labels therefore do not occur on the support of $\mathcal E_iG$, and the piece $\mathcal E_iG_{i,170}$
consists only of retained configurations whose defined label is $170$; the formal proof shows the same, since the
label it attaches to a retained configuration of a nonzero value of $G$ is the stored layout value
(\Supp{sec:concordance}). Of the $521^2-517^2=4{,}152$ ordered pairs of labels concerned, the $4{,}148$ off-diagonal
limits vanish because the supports are disjoint, and the four diagonal terms contribute their energies with
coefficient one, which is the price $(L_0,0)$.

\emph{Step 4: cell edges.} Since $b_s\le0$ and $\bar\xi\ge\xi$, using $\bar\xi$ in $U_{i,s}$ only lowers the
bound. Steps 2 and 3 together give the lower bound $\mathcal I_i(G)-\varepsilon$. \qed

\section{The ordinary mass and the endpoint pair}\label{sec:mass-endpoint}

This section proves Propositions~\ref{prop:ordinary} and~\ref{prop:endpoint}. Neither uses a distribution estimate
or any of A1--A4. The first follows from an imported estimate. The second is the estimate that pays for the
endpoint term in the detection inequality; we first show where its shape comes from in a simple model.

\subsection{A model computation}\label{sec:model-short}
Take a tuple $h_1<\dots<h_k$ and let $A(n)$ be the Maynard--Tao amplitude with dual variables
\[
y_{\mathbf r}=B^{-k}F_0(\log r_1/\log x,\dots,\log r_k/\log x),\qquad B=\frac{\phi(W)}W\log x,
\]
where $F_0\ge0$ is bounded and continuous on $\{\sum_ju_j\le\theta\}$, $\theta<\tfrac12$. We call
$\sum_{\mathbf r}y_{\mathbf r}^2/\prod_j\phi(r_j)$ the \emph{harmonic norm} of the array $y$. By
\cite[Lemma~5.1]{maynard2015}, $\sum_{n\equiv b_0\,(W)}A(n)^2$ is asymptotic to $x/W$ times the harmonic norm,
that is, $\sum_{n\equiv b_0\,(W)}A(n)^2\sim(x/W)B^{-k}\int F_0^2$.

\emph{Fibre sums.} The \emph{fibre} of an interior tuple $\mathbf t=(t_2,\dots,t_{k-1})$ is the set of tuples
$(a,\mathbf t,b)$; its \emph{fibre sum} $\mathsf I(\mathbf t)$ is the sum of $y_{\mathbf r}/\prod_j\phi(r_j)$ over the
fibre, and its \emph{harmonic mass} $\mathsf V(\mathbf t)$ is the sum of $1/\prod_j\phi(r_j)$ over the fibre. If
$n+h_1$ and $n+h_k$ are both prime, every divisor $d_1\mid n+h_1$, $d_k\mid n+h_k$ below $x$ is $1$, so $A(n)$ depends
on $y$ only through the fibre sums. Among the arrays with the same fibre sums, the one that is constant on each fibre
has the least harmonic norm, $\sum_{\mathbf t}\mathsf I(\mathbf t)^2/\mathsf V(\mathbf t)$. By positivity and the same
lemma applied to this array, with its support enlarged to products up to $x^{\theta'}$, $\theta'<\tfrac12$, the sum
of $A(n)^2$ over $n\equiv b_0\ (W)$ with $n+h_1$, $n+h_k$ prime is at most
$(1+o(1))(x/W)\sum_{\mathbf t}\mathsf I(\mathbf t)^2/\mathsf V(\mathbf t)$.

\emph{The triangle.} If $\prod_jt_j=x^{\xi}$, the enlarged fibre contains the triangle $ab\le x^{\theta'-\xi}$, of
harmonic mass $\sim B^2(\theta'-\xi)^2/2$ times $1/\prod_j\phi(t_j)$, so the bound is at most
\[
(1+o(1))\frac xW\,B^{-k}\int\frac{2}{(\theta'-\xi(\mathbf t))^2}\Big(\int\!\!\int F_0(u,\mathbf t,v)\,du\,dv\Big)^2d\mathbf t .
\]
In units of $\log R=\rho\log x$ the triangle has area $(\theta'-\xi)^2/(2\rho^2)$; with $\theta'$ just below $\tfrac12$
this is the factor $2\rho^2/(0.4999-\xi)^2$ in the endpoint cost $\mathcal P$.

\emph{No singular series.} No singular series appears: every prime that divides $182$
or is at most $w$ divides $W$, and for $p>w$ the local factors differ from those of the ordinary mass by $O(p^{-2})$
(\Supp{sec:model}). The proof below makes each step uniform and passes to dual variables sampled from a profile
(Section~\ref{sec:amplitude}).

\subsection{Proof of Proposition~\ref{prop:ordinary}}
The ordinary Selberg square estimate (item I3 of Appendix~\ref{app:imported}) states: if $\Phi$ is a profile with
$\xi\le0.2798746934$ on its support, then for every $\varepsilon>0$ there is $x_0$ such that for all $x\ge x_0$ and
every integer $b$,
\[
\Big|\sum_{\substack{n\in I_x\\ n\equiv b\,(W)}}A_\Phi(x,n)^2-\|\Phi\|^2\,\mathfrak C_x\Big|\le\varepsilon\,\mathfrak C_x .
\]
The function $G$ is a profile by Lemma~\ref{prop:regularity}. Its support is contained in that of $F$, on which
$\xi<0.2798746934$ by Section~\ref{sec:spline}. So the estimate applies to $\Phi=G$, and its upper half is
Proposition~\ref{prop:ordinary}. \qed

\subsection{Proof of Proposition~\ref{prop:endpoint}}
The argument is the new ingredient that pays for the endpoint term of \eqref{eq:ours}. We give it in full, from the
imported items I2, I3 and I5; it is also formalised, for a general profile. It makes the model computation uniform.
Steps 1 and 2 replace the dual variables by their averages over the fibres, which does not change the amplitude when
both endpoints are prime. Step 3 bounds the resulting sum by the harmonic norm of the averaged array. Steps 4 and 5
bound the fibre masses from below by a triangle, which produces the factor $2\rho^2/(0.4999-\xi)^2$. Steps 6 and 7
pass to the limit, and step 8 replaces the radius by the cell edge $\bar\xi_{37}$.

\begin{proof}
Let $\Phi$ be a profile with $\xi\le0.2798746934$ on its support, and put $\mathsf M=\sup|\Phi|$. Throughout,
$\mathbf r=(r_0,\dots,r_{38})$ denotes a tuple of positive integers and $\mathsf h(\mathbf r)=1/\prod_j\phi(r_j)$ is its
harmonic weight. A tuple is \emph{legal} if $\prod_jr_j$ is squarefree, coprime to $W$ and at most $x^{0.49995}$; we
call $0.49995$ the \emph{lift cutoff}, and write $\mathcal T$ for the set of legal tuples. Its \emph{interior} is
$\mathbf t=(r_1,\dots,r_{37})$, and the \emph{fibre} $\mathcal T(\mathbf t)$ of $\mathbf t$ is the set of legal tuples
with interior $\mathbf t$. A tuple is a \emph{carrier tuple} if each coordinate is a squarefree divisor of the carrier
(Section~\ref{sec:coherent}). Let $y_{\mathbf r}$ be the dual variables of $\Phi$ (Section~\ref{sec:amplitude}). They
vanish unless $\mathbf r$ is a carrier tuple with squarefree product, they vanish off $\mathcal T$ because
$\xi<0.28$ on the support of $\Phi$, and $|y_{\mathbf r}|\le\mathsf M\Lambda_R^{-39}$.

\emph{Step 1: fibre averages.} Put $\mathsf V(\mathbf t)=\sum_{\mathbf r\in\mathcal T(\mathbf t)}\mathsf h(\mathbf r)$
and $\mathsf I(\mathbf t)=\sum_{\mathbf r\in\mathcal T(\mathbf t)}y_{\mathbf r}\mathsf h(\mathbf r)$, and let
$\tilde y_{\mathbf r}=\mathsf I(\mathbf t)/\mathsf V(\mathbf t)$ for $\mathbf r\in\mathcal T(\mathbf t)$ and
$\tilde y_{\mathbf r}=0$ off $\mathcal T$. Then $|\tilde y_{\mathbf r}|\le\mathsf M\Lambda_R^{-39}$, $\tilde y$ is
supported on $\mathcal T$, and
$\sum_{\mathbf r}\tilde y_{\mathbf r}^2\mathsf h(\mathbf r)=\sum_{\mathbf t}\mathsf I(\mathbf t)^2/\mathsf V(\mathbf t)$.
If $d_0=d_{38}=1$, the coefficient $\lambda_{\mathbf d}$ of Section~\ref{sec:amplitude} is
$(\prod_j\mu(d_j)d_j)\sum_{\mathbf t:\,d_j\mid t_j}\mathsf I(\mathbf t)$, since the conditions $d_0\mid r_0$,
$d_{38}\mid r_{38}$ are empty. So it is the same for $\tilde y$ as for $y$.

\emph{Step 2: both endpoints prime.} Let $n\in I_x$ with $n$ and $n+182$ prime. Every coordinate of a legal tuple
is at most $x^{0.49995}<n$, so $d_0\mid n$ and $d_{38}\mid n+182$ with $d_0\mid r_0$, $d_{38}\mid r_{38}$ force
$d_0=d_{38}=1$. By step~1, $A_\Phi(x,n)=A_{\tilde y}(x,n)$, where $A_{\tilde y}$ is the amplitude built from $\tilde y$.

\emph{Step 3: the square estimate.} We use the uniform diagonal form of the ordinary Selberg square (item I3):
\emph{let $0<\theta<\tfrac12$ and $\mathsf M\ge0$ be fixed. Then, uniformly over all arrays $z$ supported on tuples with
squarefree product coprime to $W$ and at most $x^{\theta}$, with $|z_{\mathbf r}|\le\mathsf M\Lambda_R^{-39}$, and over
all residues $b$,}
\begin{equation}\label{eq:I3-diagonal}
\sum_{\substack{n\in I_x\\ n\equiv b\,(W)}}A_z(x,n)^2=\frac xW\sum_{\mathbf r}z_{\mathbf r}^2\mathsf h(\mathbf r)+o(\mathfrak C_x).
\end{equation}
This is \cite[Lemma~5.1]{maynard2015}, whose error terms depend on the array only through its supremum and its
support, and \cite[Proposition~3.4]{openai186}; the supplement checks that its hypotheses hold in our setting
(\Supp{supp:diagonal}). Here $z=\tilde y$ and $\theta=0.49995$: by step~1, $\tilde y$ is supported on legal tuples
and bounded by $\mathsf M\Lambda_R^{-39}$. By step~2 and positivity,
\[
\sum_{\substack{n\in I_x,\ n\equiv b\,(W)\\ n,\,n+182\ \text{prime}}}A_\Phi(x,n)^2\ \le\
\sum_{\substack{n\in I_x\\ n\equiv b\,(W)}}A_{\tilde y}(x,n)^2
=\frac xW\sum_{\mathbf t}\frac{\mathsf I(\mathbf t)^2}{\mathsf V(\mathbf t)}+o(\mathfrak C_x),
\]
uniformly in $b$.

\emph{Step 4: enlarging the fibres.} Let $\mathcal U$ be the set of tuples whose coordinates are separately squarefree
and coprime to $W$, with product at most $x^{0.49995}$; thus $\mathcal T\subseteq\mathcal U$. Let $\mathsf V^+(\mathbf t)$
be the harmonic mass of the fibre of $\mathbf t$ in $\mathcal U$, so $\mathsf V^+\ge\mathsf V$. Since
$|\mathsf I(\mathbf t)|\le\mathsf M\Lambda_R^{-39}\mathsf V(\mathbf t)$,
\[
\frac{\mathsf I^2}{\mathsf V}-\frac{\mathsf I^2}{\mathsf V^+}=\frac{\mathsf I^2(\mathsf V^+-\mathsf V)}{\mathsf V\mathsf V^+}
\le\mathsf M^2\Lambda_R^{-78}\,\frac{\mathsf V}{\mathsf V^+}\,(\mathsf V^+-\mathsf V)\le\mathsf M^2\Lambda_R^{-78}\,(\mathsf V^+-\mathsf V).
\]
This bound is not uniform in $\mathbf t$ in any useful sense, but it sums well:
\[
\sum_{\mathbf t}\frac{\mathsf I(\mathbf t)^2}{\mathsf V(\mathbf t)}\le\sum_{\mathbf t}\frac{\mathsf I(\mathbf t)^2}{\mathsf V^+(\mathbf t)}
+\mathsf M^2\Lambda_R^{-78}\sum_{\mathbf r\in\mathcal U\setminus\mathcal T}\mathsf h(\mathbf r).
\]
A tuple of $\mathcal U\setminus\mathcal T$ has two coordinates divisible by a common prime $p>w$. Summing over the
$\binom{39}2$ pairs of coordinates and over $p$, and dropping the remaining conditions,
\[
\Lambda_R^{-39}\sum_{\mathbf r\in\mathcal U\setminus\mathcal T}\mathsf h(\mathbf r)\le\binom{39}2\sum_{p>w}\frac1{(p-1)^2}
\Big(\Lambda_R^{-1}\sum_{\substack{r\le x^{0.49995}\\ (r,W)=1}}\frac{\mu^2(r)}{\phi(r)}\Big)^{39}\longrightarrow0,
\]
because the bracket tends to $0.49995/\rho$ by item I5 and $w\to\infty$. Since $(x/W)\Lambda_R^{-39}=\mathfrak C_x$, the
last term of the previous display contributes $o(\mathfrak C_x)$ after multiplication by $x/W$; the convergence is
very slow, but only the limit is used (\Supp{supp:triangle}).

\emph{Step 5: the triangle.} Fix $\mathbf t$ with $\prod_{j=1}^{37}t_j=x^{\xi}$ squarefree and $0\le\xi\le0.2801$. Every pair
$(a,b)$ of squarefree integers coprime to $W$ with $ab\le x^{0.49995-\xi}$ gives a tuple $(a,\mathbf t,b)\in\mathcal U$, and
distinct pairs give distinct tuples, so
$\mathsf V^+(\mathbf t)\ge\Lambda_R^2\,\mathrm{Tri}(x,0.49995-\xi)\prod_{j}\phi(t_j)^{-1}$, where
\[
\mathrm{Tri}(x,z)=\Lambda_R^{-2}\sum_{ab\le x^{z}}\frac{\mu^2(a)\mu^2(b)\mathbf 1_{(ab,W)=1}}{\phi(a)\phi(b)}.
\]
We claim that, for all large $x$, simultaneously for all $\xi\in[0,0.2801]$,
\begin{equation}\label{eq:triangle}
\mathrm{Tri}(x,0.49995-\xi)\ \ge\ \frac{(0.4999-\xi)^2}{2\rho^2}.
\end{equation}
This follows from item I5 by covering the triangle $ab\le x^{0.49995-\xi}$ from inside by $N-2$ disjoint rectangles of
width $10^{-5}$ in the exponent, $N=\lfloor(0.49995-\xi)/10^{-5}\rfloor$, with finitely many limits taken uniformly in
$\xi$; the difference between the lift cutoff $0.49995$ and $0.4999$ pays for this grid
(\Supp{supp:triangle}).

\emph{Step 6: assembly.} Since $y$ vanishes off carrier tuples, $\mathsf I(\mathbf t)=0$ unless $\mathbf t$ is a carrier
tuple, and for a carrier tuple $\mathbf t$
\[
\mathsf I(\mathbf t)=\Lambda_R^{-39}\,\frac{\mathsf Q(\mathbf t)}{\prod_j\phi(t_j)},\qquad
\mathsf Q(\mathbf t)=\sum_{a,b}\frac{\Phi(\beta(a),\beta(\mathbf t),\beta(b))}{\phi(a)\phi(b)},
\]
the sum being over the pairs $(a,b)$ of squarefree divisors of the carrier with $(a,\mathbf t,b)\in\mathcal T$. By
steps~3--5, the left side of Proposition~\ref{prop:endpoint} is at most
\[
\Lambda_R^{-41}\sum_{\mathbf t}\frac{2\rho^2}{(0.4999-\xi(\mathbf t))^2}\,\frac{\mathsf Q(\mathbf t)^2}{\prod_j\phi(t_j)}+o(1),
\]
uniformly in $b$, where the sum is over the carrier tuples $\mathbf t$ with $\mathsf Q(\mathbf t)\ne0$; for these,
$\xi(\mathbf t)\le0.2798746934$ by the hypothesis on the support of $\Phi$.

\emph{Step 7: limit.} Put $\mathsf P(\xi)=2\rho^2(0.4999-\min(\xi,0.2798746934))^{-2}$, a bounded continuous
function, which equals the factor of step~6 wherever $\mathsf Q(\mathbf t)\ne0$. We show that
\[
\Sigma_x=\Lambda_R^{-41}\sum_{\mathbf t}\mathsf P(\xi(\mathbf t))\,\frac{\mathsf Q(\mathbf t)^2}{\prod_j\phi(t_j)}
\ \longrightarrow\ \int\mathsf P(\xi(r))\,(\mathcal E_{0,38}\Phi(r))^2\,d\nu^{37}(r),
\]
the sum being over carrier tuples $\mathbf t$. A legal tuple has squarefree product, so its coordinates are pairwise
coprime; thus $\mathsf Q(\mathbf t)$ is the sum of $\Phi(\beta(a),\beta(\mathbf t),\beta(b))/(\phi(a)\phi(b))$ over the
carrier pairs $(a,b)$ for which $a$, $b$ and the $t_j$ are pairwise coprime. This is where the coprimality of $a$ and
$b$ to $\mathbf t$ enters. Expanding the square,
\[
\Sigma_x=\Lambda_R^{-41}\sum_{(\mathbf t,a,b,a',b')\in\mathcal B}
\frac{\Psi(\beta(\mathbf t),\beta(a),\beta(b),\beta(a'),\beta(b'))}{\prod_j\phi(t_j)\,\phi(a)\phi(b)\phi(a')\phi(b')},
\]
with $\Psi(r,u,v,u',v')=\mathsf P(\xi(r))\,\Phi(u,r,v)\,\Phi(u',r,v')$, where $\mathcal B$ is the set of carrier
$41$-tuples in which $\mathbf t,a,b$ are pairwise coprime and $\mathbf t,a',b'$ are pairwise coprime. The function
$\Psi$ is a profile on $41$ sites: it is bounded and measurable, and it is continuous almost everywhere because
$\mathsf P$ and $\xi$ are continuous and the two maps $(r,u,v,u',v')\mapsto(u,r,v)$ and $\mapsto(u',r,v')$ carry
$\nu^{41}$ to $\nu^{39}$, so that the preimages of the null discontinuity set of $\Phi$ are null. Let
$\mathcal B_0\subseteq\mathcal B$ be the set of carrier $41$-tuples whose $41$ coordinates are pairwise coprime.

\emph{The main part.} By item I2 with $k=41$, applied in linear form,
\[
\Lambda_R^{-41}\sum_{\mathcal B_0}\frac{\Psi(\beta(\cdot))}{\prod\phi}\ \longrightarrow\ \int\Psi\,d\nu^{41}
=\int\mathsf P(\xi(r))\Big(\iint\Phi(u,r,v)\,d\nu(u)\,d\nu(v)\Big)^2d\nu^{37}(r),
\]
the equality by Fubini's theorem; the right side is the claimed limit. (Item I2 is stated for squares: the sum of
$\Phi(\beta(\cdot))^2/\prod\phi$ over carrier tuples with pairwise coprime coordinates tends to $\int\Phi^2$. The linear
form follows by applying it to $(\Psi+c)^{1/2}$ and to $c^{1/2}$ with $c=\sup|\Psi|$, and subtracting.)

\emph{The collisions.} A tuple of $\mathcal B\setminus\mathcal B_0$ has two coordinates with a common prime factor $p$.
By the definition of $\mathcal B$ one of them is $a$ or $b$ and the other is $a'$ or $b'$, and $p>w$ is a prime of the
carrier. If $\Psi\ne0$ at the tuple then every coordinate is at most $x^{0.28}$, by the hypothesis on the support of
$\Phi$. Writing the two coordinates as $pr$ and $pr'$ and dropping all other conditions,
\[
\Lambda_R^{-41}\sum_{\mathcal B\setminus\mathcal B_0,\ \Psi\ne0}\frac{|\Psi|}{\prod\phi}
\le4\sup|\Psi|\sum_{p>w}\frac1{(p-1)^2}\Big(\Lambda_R^{-1}\sum_{\substack{r\le x^{0.28}\\(r,W)=1}}\frac{\mu^2(r)}{\phi(r)}\Big)^{41}
\longrightarrow0 ,
\]
because the bracket tends to $0.28/\rho$ by item I5 and $w\to\infty$. Hence $\Sigma_x$ has the claimed limit. No
step used that $x$ is prime, and every error term is uniform in $b$.

\emph{Step 8: cell edges.} On the support of $\mathcal E_{0,38}\Phi$ we have $\xi\le0.2798746934$ and
$\xi\le\bar\xi_{37}\le\xi+37\rho\vartheta<0.28$. So replacing $\min(\xi,0.2798746934)=\xi$ by $\bar\xi_{37}$ only
increases the bound, which becomes $\mathcal P(\Phi)$. The same signed profile is used at the prime hit and in both
copies of the erasure.
\end{proof}

\section{The numerical inequality}\label{sec:numerical}

This section proves Proposition~\ref{prop:numerical}: under (N1)--(N14), the inequality \eqref{eq:margin}
holds with excess at least $1.027153\times10^{-6}M$. It uses the definitions of Section~\ref{sec:weight} and the
statements (N1)--(N14) (Section~\ref{sec:fields} and \Supp{supp:fields}), and no arithmetic of primes.

\emph{Idea of the proof.} We do not evaluate the two sides of \eqref{eq:margin} on $G$ directly. Instead we compare
$G$ with the profile $F$ (before the restriction of Section~\ref{sec:restriction}). The quadratic forms of $F$ were
computed on a fine grid. We then bound separately the effect of the deleted part $D=F-G$ and the effect of a change
of prices. There are three steps.
\begin{enumerate}
\item \emph{Reduction} (Section~\ref{sec:reduction}). The inequality \eqref{eq:margin} follows from an inequality
\eqref{eq:reduced} between three quantities: a quadratic form $\mathcal N(G)$ at a second set of prices, the ordinary
mass $\|G\|^2$, and a correction $\Xi(G)$ for the change of prices.
\item \emph{Arithmetic} (Section~\ref{sec:arithmetic}). Theorem~\ref{thm:terminal-arithmetic} derives
\eqref{eq:reduced} from four bounds, \eqref{eq:uncut}--\eqref{eq:deleted}; the constants are collected in Supplement, Table~\sref{tab:terminal}.
\item \emph{The four bounds} (Sections~\ref{sec:loss}--\ref{sec:uncut}). Each is derived from (N1)--(N14).
\end{enumerate}

\emph{Normalization and the numbers.} All quantities in this section are compared with the mass $M=\|F\|^2$ of
the spline profile. Dividing by $M$ needs only $M>0$ (Section~\ref{sec:masses}); Section~\ref{sec:loss} also uses the
lower bound $100^{39}M\ge94.17312$ from (N1), in the budget for the restriction loss. After division by $M$ the requirement becomes an
inequality between ratios whose target exceeds $1$: the prime contribution, after subtracting the endpoint-pair cost,
must exceed the total weight, that is, the ordinary mass. For $F$, at the second set of prices, the contribution is
at least $1.0011666\,M$ against the mass $M$, an initial surplus of $0.0011666\,M$ \eqref{eq:uncut}. This surplus is intermediate: the restriction to $G$ costs at
most $0.001121271547\,M$ \eqref{eq:loss}, the change of prices costs at most $0.0000443013\,M$, and a surplus of
$1.027153\times10^{-6}M>0$ remains (Theorem~\ref{thm:terminal-arithmetic}).

The reduction and the arithmetic are proved in full here. The derivations of the four bounds are formalised; this
section states their structure and the supplement writes them out (\Supp{sec:four-bounds}), with the perturbation
arguments proved in \Supp{sec:proofs}. For the remaining bookkeeping (the integer comparisons of Table~\ref{tab:loss}
and Supplement, Table~\sref{tab:middle}) the formal proof is the proof of record. The substantial part is the bound
\eqref{eq:loss} for the effect of the restriction (Section~\ref{sec:loss}), which accounts for almost all of the available room.

\subsection{Reference prices and the reduction}\label{sec:reduction}
\emph{Reference prices.} The prices of Section~\ref{sec:functional} are constrained by the dual certificate
(Section~\ref{sec:prices}). The computation on the grid uses a second set of stored prices
$(a^{\mathrm{ref}}_s,b^{\mathrm{ref}}_s)$ for the labels, the \emph{reference prices}; a correction term pays for
the difference. Put
\[
\pi_s=\frac1{L_0}\Big(a_s+\frac{b_s}{0.4999-\bar\xi}\Big),\qquad
\pi^{\mathrm{ref}}_s=\frac1{L_0}\Big(a^{\mathrm{ref}}_s+\frac{b^{\mathrm{ref}}_s}{0.4999-\bar\xi}\Big).
\]
These are functions of the retained configuration. With them,
$\mathcal I_i(\Phi)=\sum_s\int\pi_s\,(\mathcal E_i\Phi_{i,s})^2\,d\nu^{38}$.

\emph{The reference numerator and the repricing correction.} For a profile $\Phi$ define
\begin{align*}
\mathcal N(\Phi)&=\rho\sum_{i=0}^{38}\sum_s\int\pi^{\mathrm{ref}}_s\,(\mathcal E_i\Phi_{i,s})^2\,d\nu^{38}
-\mathcal P(\Phi),\\
\Xi(\Phi)&=\rho\sum_{i=0}^{38}\sum_s\int\max\big(0,\pi^{\mathrm{ref}}_s-\pi_s\big)\,(\mathcal E_i\Phi_{i,s})^2\,d\nu^{38}.
\end{align*}
We call $\mathcal N$ the \emph{reference numerator} and $\Xi$ the \emph{repricing correction}. Since
$\pi^{\mathrm{ref}}_s\le\pi_s+\max(0,\pi^{\mathrm{ref}}_s-\pi_s)$ pointwise,
\begin{equation}\label{eq:reprice}
\rho\sum_i\mathcal I_i(G)\ \ge\ \mathcal N(G)+\mathcal P(G)-\Xi(G).
\end{equation}
Hence \eqref{eq:margin} follows from
\begin{equation}\label{eq:reduced}
\mathcal N(G)-\|G\|^2-\Xi(G)>0 .
\end{equation}

\emph{The restriction loss.} Define
\[
\Loss=\mathcal N(F)-\mathcal N(G)-\|D\|^2 .
\]
We call $\Loss$ the \emph{restriction loss}. By \eqref{eq:split},
\begin{equation}\label{eq:excess-identity}
\mathcal N(G)-\|G\|^2-\Xi(G)=\mathcal N(F)-M-\Loss-\Xi(G).
\end{equation}
So \eqref{eq:reduced} holds as soon as $\mathcal N(F)-M$ exceeds $\Loss+\Xi(G)$. Section~\ref{sec:arithmetic}
derives this from four bounds, and Sections~\ref{sec:loss}--\ref{sec:uncut} prove the bounds.

\subsection{The arithmetic}\label{sec:arithmetic}
The correction $\Xi(G)$ is bounded through $\Xi(F)$ and $\Xi(D)$. The following lemma bounds $\Xi(D)$ by the
deleted mass $\|D\|^2$; it uses the hereditary ceiling of Section~\ref{sec:spline}, and its proof is a Schur test
with a finite check.

\begin{lemma}[Repricing on the deleted part]\label{lem:debit-deleted}
$\Xi(D)\le0.01815\,\|D\|^2$.
\end{lemma}

\begin{proof}
Fix a site $i$. For a retained configuration $y$ write $c'$ for its fine class and $J_i=J_i(y)$ for its retained
index (Section~\ref{sec:erasures}); we keep the letter $j_i$ for the grid index of site $i$ itself. Let $s$ be the
label of $y$, and put $\Delta\pi^{+}(y)=\max(0,\pi^{\mathrm{ref}}_s-\pi_s)$. Since $\pi_s$ and $\pi^{\mathrm{ref}}_s$
depend on $y$ only through $s$ and $\bar\xi(y)=\min(0.2801,\rho\vartheta(J_i+38))$, and $s$ is determined by
$(c',J_i)$, we may write $\Delta\pi^{+}=\Delta\pi^{+}(c',J_i)$.
\begin{enumerate}
\item \emph{Schur test.} If $D(y\oplus_iz)\ne0$ then $F(y\oplus_iz)\ne0$, so the full configuration has class $c\ge c'$ and
index sum $J_i+j_i(z)\le J_{\max}(c)\le J_{\max}(c')$, because $J_{\max}$ is nonincreasing along the $44$ fine classes
(Section~\ref{sec:spline}). Hence the inserted site has
grid index $j_i(z)\le J_{\max}(c')-J_i$, and in particular $J_i\le J_{\max}(c')$. Since the density of a site total
under $\nu$ is at most $1$, the set of such insertions has $\nu$-measure at most $(J_{\max}(c')-J_i+1)\vartheta$. By
the Cauchy--Schwarz inequality,
\[
(\mathcal E_iD_{i,s}(y))^2\le(J_{\max}(c')-J_i+1)\,\vartheta\int D(y\oplus_iz)^2\,d\nu(z).
\]
\item \emph{A finite check.} We claim that for every fine class $c'$ and every integer $0\le n\le J_{\max}(c')$,
\begin{equation}\label{eq:debit-run}
39\,\rho\,\Delta\pi^{+}(c',n)\,(J_{\max}(c')-n+1)\,\vartheta\le0.01815 .
\end{equation}
We first say which runs are used. Fix $c'$. The label of a retained configuration with retained index $n$ is
$\ell_i=\mathrm{Lay}(c',n+1)$ when $n\le J_{\max}(c')$ and the radius condition $\rho(n+38)\vartheta\le\xi_s$ holds for
$s=\mathrm{Lay}(c',n+1)$, and the undefined label $170$ otherwise (Section~\ref{sec:erasures}). The check uses the runs of the
stored layout $\mathrm{Lay}(c',\cdot)$, cut off at $n=J_{\max}(c')$. On such a run $[n_-,n_+]$ the label function
$\ell_i$ takes at most two values: the value $s$ of the run, and $170$. Since $\Delta\pi^{+}=0$ for the label $170$
(its reference price does not exceed its price; this is verified in Lean), it suffices to bound $\Delta\pi^{+}$ for the
label $s$ on the run. On such a run
\[
\pi^{\mathrm{ref}}_s-\pi_s=\frac1{L_0}\Big((a^{\mathrm{ref}}_s-a_s)+\frac{b^{\mathrm{ref}}_s-b_s}{0.4999-\bar\xi}\Big)
\]
is an affine function of $1/(0.4999-\bar\xi)$, which is nondecreasing in $n$; so $\Delta\pi^{+}(c',\cdot)$ is monotone on the
run, and its supremum over the run is $\max(\Delta\pi^{+}(c',n_-),\Delta\pi^{+}(c',n_+))$. The factor $J_{\max}(c')-n+1$ is
largest at the left end $n_-$. Hence \eqref{eq:debit-run} holds on the whole run as soon as
\[
39\,\rho\,\max\big(\Delta\pi^{+}(c',n_-),\Delta\pi^{+}(c',n_+)\big)\,(J_{\max}(c')-n_-+1)\,\vartheta\le0.01815 ,
\]
that is, as soon as two inequalities hold, each pairing one end value of $\Delta\pi^{+}$ with the left-end length.
This is what the formal proof checks, run by run, for all $44$ fine classes, in exact integer arithmetic. (Checking
each end value against its own length would not suffice, since the length decreases along the run while
$\Delta\pi^{+}$ may increase.) The same check confirms, for each adjacent pair, that $J_{\max}$ is nonincreasing along
the $44$ fine classes ordered by their upper grid indices, that is, along the merged order of the seven additional fine
classes and the $37$ cutoff classes; step~1 uses this monotonicity. It also confirms that every run whose left end is at
most $85{,}897$ carries a label whose two prices agree, so that $\Delta\pi^{+}(c',n)=0$ for $n\le85{,}897$.
\item \emph{Summation.} By definition
\[
\Xi(D)=\rho\sum_i\sum_s\int\Delta\pi^{+}(c',J_i)\,(\mathcal E_iD_{i,s})^2\,d\nu^{38}.
\]
Insert step~1, then
\eqref{eq:debit-run} with $n=J_i$, and use that the labels partition the retained configurations and that
$\int\!\!\int D(y\oplus_iz)^2\,d\nu(z)\,d\nu^{38}(y)=\|D\|^2$. Each site contributes at most $(0.01815/39)\|D\|^2$, so
$\Xi(D)\le0.01815\,\|D\|^2$.
\end{enumerate}
\end{proof}

In the theorem below, \eqref{eq:uncut} is the initial surplus of $F$ at the reference prices, \eqref{eq:loss}
bounds the cost of the restriction, \eqref{eq:debit-F} the repricing correction of $F$, and \eqref{eq:deleted} the
deleted mass, which enters the repricing correction of $D$ through Lemma~\ref{lem:debit-deleted}.

\begin{theorem}[Terminal arithmetic]\label{thm:terminal-arithmetic}
Suppose that
\begin{align}
\mathcal N(F)&\ge 1.0011666\,M,\label{eq:uncut}\\
\Loss&\le 0.001121271547\,M,\label{eq:loss}\\
\Xi(F)&\le 0.000024\,M,\label{eq:debit-F}\\
\|D\|^2&\le 0.00017\,M.\label{eq:deleted}
\end{align}
Then $\Xi(G)\le0.0000443013\,M$ and
\[
\begin{aligned}\mathcal N(G)-\|G\|^2-\Xi(G)&\ge(1.0011666-1-0.001121271547-0.0000443013)\,M\\&=1.027153\times10^{-6}\,M>10^{-6}M .\end{aligned}
\]
In particular \eqref{eq:margin} holds.
\end{theorem}

\begin{proof}
\emph{The correction for $G$.} We have $\mathcal E_iG_{i,s}=\mathcal E_iF_{i,s}-\mathcal E_iD_{i,s}$ and
$(\alpha-\beta)^2\le\frac{27}{20}\alpha^2+\frac{27}7\beta^2$ for real $\alpha,\beta$, so
\[
\Xi(G)\le\tfrac{27}{20}\,\Xi(F)+\tfrac{27}{7}\,\Xi(D).
\]
With Lemma~\ref{lem:debit-deleted}, \eqref{eq:debit-F} and \eqref{eq:deleted},
\[
\Xi(G)\le\big(\tfrac{27}{20}\cdot0.000024+\tfrac{27}{7}\cdot0.01815\cdot0.00017\big)M
=0.00004430121\ldots M\le0.0000443013\,M .
\]

\emph{The margin.} Insert \eqref{eq:uncut}, \eqref{eq:loss} and the bound for $\Xi(G)$ into
\eqref{eq:excess-identity}. The constant is $0.0011666-0.001121271547-0.0000443013=1027153\cdot10^{-12}$. Since
$M>0$, \eqref{eq:reduced} follows, and with it \eqref{eq:margin} by \eqref{eq:reprice}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:numerical}]
Assume (N1)--(N14). Sections~\ref{sec:loss}--\ref{sec:uncut} derive the four bounds
\eqref{eq:uncut}--\eqref{eq:deleted} from them. Theorem~\ref{thm:terminal-arithmetic} gives
$\mathcal N(G)-\|G\|^2-\Xi(G)\ge1.027153\times10^{-6}M$. By \eqref{eq:reprice},
\[
\rho\sum_i\mathcal I_i(G)-\|G\|^2-\mathcal P(G)\ \ge\ \mathcal N(G)-\|G\|^2-\Xi(G),
\]
and $M>0$ by Section~\ref{sec:masses}.
\end{proof}

\subsection{The restriction loss}\label{sec:loss}
This subsection proves \eqref{eq:loss} and \eqref{eq:deleted}. In it, a \emph{unit} is $10^{-12}M$.

\emph{Idea.} The loss $\Loss$ is a quadratic expression in the deleted part $D$. Its terms that are quadratic
in $D$ are bounded by multiples of $\|D\|^2$, by Schur's test. Its cross term with $F$ is split over the $24$
deletion groups and bounded group by group, by Young's inequality. This leaves, for each group, a mass
$\|D_g\|^2$ and a norm of $\mathcal AF$ on $\Omega_g$, and these are the numbers supplied by (N9)--(N14).

\emph{An identity.} Write $\mathcal N(\Phi)=\langle\Phi,\mathcal A\Phi\rangle$ with
$\mathcal A=\mathcal A^{\mathrm s}-\mathcal A^{\mathrm e}$, where $\mathcal A^{\mathrm s}$ is the single-prime
operator at the reference prices and $\mathcal A^{\mathrm e}$ the endpoint operator, so that
$\langle\Phi,\mathcal A^{\mathrm s}\Phi\rangle$ is the first term in the definition of $\mathcal N(\Phi)$ and
$\langle\Phi,\mathcal A^{\mathrm e}\Phi\rangle=\mathcal P(\Phi)$. We call $\mathcal AF$ the \emph{field} of $F$.
Both operators are symmetric, and $G=F-D$, so
\[
\Loss=2\langle D,\mathcal AF\rangle-\langle D,\mathcal A^{\mathrm s}D\rangle+\langle D,\mathcal A^{\mathrm e}D\rangle-\|D\|^2 .
\]

\emph{Two estimates for the whole deleted part.} The following two estimates hold for $D$ itself, and so keep
all interactions between different deletion groups. Both are Schur tests of the kind used in
Lemma~\ref{lem:debit-deleted}, with finite checks done in Lean (\Supp{pf:schur}). The second uses the \emph{Schur
weight}, defined for a configuration $X$ of the $39$ sites by
\[
\Upsilon(X)=\rho\sum_{i=0}^{38}\mathsf w_-(X\ \text{with site $i$ removed}),\qquad
\mathsf w_-(y)=\max\big(0,-\pi^{\mathrm{ref}}_s(y)\big)\,(J_{\max}(c')-J_i+1)\,\vartheta ,
\]
where $s$, $c'$ and $J_i$ are the label, the fine class and the retained index of the retained configuration $y$.
By step~1 of the proof of Lemma~\ref{lem:debit-deleted}, the factor $(J_{\max}(c')-J_i+1)\vartheta$ bounds the
$\nu$-measure of the insertions $z$ with $D(y\oplus_iz)\ne0$; so $\Upsilon$ is the weight that Schur's test attaches
to the negative part of the reference prices.
\begin{itemize}
\item \emph{Pair term.} $\langle D,\mathcal A^{\mathrm e}D\rangle=\mathcal P(D)\le0.3135\,\|D\|^2$. Fix the interior
sites, with index sum $n$. Since $J\le130964$ on the support of $F$, the endpoint grid indices of a deleted
configuration satisfy $j_0+j_{38}\le130964-n$. This triangle has $\nu^2$-measure at most
$\vartheta^2(130966-n)^2/2$, and its measure times the factor $2\rho^2/(0.4999-\bar\xi_{37})^2$ of $\mathcal P$ is at
most $0.3135$ for every $n$; the bound follows by the Cauchy--Schwarz inequality.
\item \emph{Single term.} $-\langle D,\mathcal A^{\mathrm s}D\rangle\le\int\Upsilon\,D^2\,d\nu^{39}$, by the bound of
step~1 of that proof. Moreover $\int\Upsilon D_g^2\le1.999022\,\|D_g\|^2$ for every $g$.
\end{itemize}

\emph{Splitting over the groups.} Split $\langle D,\mathcal AF\rangle=\sum_g\langle D_g,\mathcal AF\rangle$ and
$\int\Upsilon D^2=\sum_g\int\Upsilon D_g^2$. Since $0.3135-1=-0.6865$, this gives
\begin{equation}\label{eq:loss-groups}
\Loss\le\sum_{g=0}^{23}\Loss_g,\qquad
\Loss_g=2\langle D_g,\mathcal AF\rangle+\int\Upsilon D_g^2\,d\nu^{39}-0.6865\,\|D_g\|^2 .
\end{equation}

\emph{The two outer groups.} For $g=0$ and $g=23$, Young's inequality
$2\langle D_g,\mathcal AF\rangle\le t\|D_g\|^2+t^{-1}\|\mathbf 1_{\Omega_g}\mathcal AF\|^2$ and
$1.999022-0.6865=1.312522$ give
\begin{equation}\label{eq:outer-young}
\Loss_g\le(t_g+1.312522)\,\|D_g\|^2+t_g^{-1}\|\mathbf 1_{\Omega_g}\mathcal AF\|^2,
\end{equation}
and we take $t_0=3/5$ and $t_{23}=7$.

\emph{The middle groups.} For $1\le g\le22$, write $\mathcal AF=\mathcal A^{\mathrm s}F-\mathcal A^{\mathrm e}F$ and
apply Young's inequality to the endpoint part only:
\begin{equation}\label{eq:middle-young}
\Loss_g\le\mathcal J_g+t_g\|D_g\|^2+t_g^{-1}\|\mathbf 1_{\Omega_g}\mathcal A^{\mathrm e}F\|^2,\qquad
\mathcal J_g=2\langle D_g,\mathcal A^{\mathrm s}F\rangle+\int\Upsilon D_g^2-0.6865\,\|D_g\|^2 .
\end{equation}
We call $\mathcal J_g$ the \emph{joint term} of group $g$.

\emph{The budget.} The statements (N9)--(N14) bound the masses $\|D_g\|^2$, the images
$\|\mathbf 1_{\Omega_g}\mathcal AF\|^2$ on the two outer groups, and, on the middle groups, the joint terms
$\mathcal J_g$ and the endpoint images $\|\mathbf 1_{\Omega_g}\mathcal A^{\mathrm e}F\|^2$. The bounds of (N9) and (N12)
are absolute, not multiples of $M$; the \emph{mass floor} $94.17312\le100^{39}M$, a consequence of (N1), converts
them into multiples of $M$. Inserting these bounds in \eqref{eq:outer-young} and \eqref{eq:middle-young}
gives the budget of Table~\ref{tab:loss}, and summing it gives \eqref{eq:loss} and \eqref{eq:deleted}. The deduction,
including the passage from the approximating objects of (N10), (N11), (N13) and (N14) to the actual fields, is
written out in \Supp{sec:four-bounds}; its integer comparisons are proved in Lean.

\begin{table}[htbp]\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Group & $\|D_g\|^2\le$ & $\|\mathbf 1_{\Omega_g}\mathcal AF\|^2\le$ & $\Loss_g\le$\\
\midrule
low, $g=0$ & $3{,}647{,}432$ & $1{,}375{,}543$ & \\
high, $g=23$ & $4{,}135{,}470$ & $206{,}889{,}941$ & \\
low and high together & & & $73{,}200{,}257$\\
middle, $1\le g\le22$ (sum) & $160{,}362{,}542$ & --- & $1{,}047{,}071{,}290$\\
\midrule
total & $168{,}145{,}444$ & & $1{,}120{,}271{,}547$\\
\midrule
bound used in Theorem~\ref{thm:terminal-arithmetic} & $170{,}000{,}000$ & & $1{,}121{,}271{,}547$\\
difference & $1{,}854{,}556$ & & $1{,}000{,}000$\\
\bottomrule
\end{tabular}
\caption{The budget for the restriction loss, in units of $10^{-12}M$. The total of the last column,
$1{,}120{,}271{,}547$, is at most the bound $1{,}121{,}271{,}547$ of \eqref{eq:loss}; the difference is $10^{6}$ units,
that is, $10^{-6}M$. The total of the first column is at most the bound $0.00017\,M$ of \eqref{eq:deleted}. The
image bounds in the middle column are budget constants for the actual field; the computed constants of (N10)
and (N11) are $1{,}196{,}124$ and $179{,}904{,}296$.}\label{tab:loss}
\end{table}

\subsection{The repricing correction of \texorpdfstring{$F$}{F}}\label{sec:debit}
This subsection proves \eqref{eq:debit-F}. The bound is first proved for the grid law of Section~\ref{sec:uncut}
and then transferred to $\nu$ (\Supp{pf:debit}).

Let $\Xi^{\mathrm g}_i$ be the grid version of the site-$i$ term of $\Xi(F)$ and $M^{\mathrm g}$ the grid mass. The
$37$ interior sites have equal terms, because $F$ is symmetric in the interior coordinates. Statements
(N6)--(N8) bound $100^{39}\Xi^{\mathrm g}_1$, $100^{39}\Xi^{\mathrm g}_0$ and $100^{39}\Xi^{\mathrm g}_{38}$; with (N1) an exact
computation gives $\sum_i\Xi^{\mathrm g}_i\le0.000023998\,M^{\mathrm g}$. The transfer to $\nu$ costs a factor at
most $(1.00002/0.99998)^2$, which gives the bound $0.000024\,M$ of \eqref{eq:debit-F} (\Supp{sec:four-bounds}).

\subsection{The unrestricted quotient}\label{sec:uncut}
This subsection proves \eqref{eq:uncut}, the lower bound $\mathcal N(F)\ge1.0011666\,M$. After division by $M$
the target is $\mathcal N(F)/M\ge1.0011666$. We bound a grid version of this ratio from below, class by class, and
then pass from the grid to $\nu$.

\emph{The grid law.} The \emph{grid law} is the image of $\nu$ under the map that records the grid index of a
site, among $130{,}965$ radial cells of width $\vartheta$, and the class of its largest mark; in the computation it is
represented by a verified table of $57$-bit numbers.

\emph{Class-by-class decomposition.} For a class $c$ let $F^{[c]}$ be the function of the grid indices given by the
formula of Section~\ref{sec:spline} with the active components and the ceiling of class $c$, and $F^{[37]}=0$. Let
$\mathsf G_c$ be the grid law of $39$ sites restricted to the configurations of class at most $c$, with each one-site
measure multiplied by $100$. Put
\[
\mathfrak m(c)=\int\big((F^{[c]})^2-(F^{[c+1]})^2\big)\,d\mathsf G_c ,
\]
and define $\mathfrak s_i(c)$ and $\mathfrak p(c)$ in the same way from the site-$i$ term of the single-prime part of
$\mathcal N$ at the reference prices, including the factor $\rho$, and from the endpoint cost $\mathcal P$. Write
$\mathfrak m$, $\mathfrak s_i$ and $\mathfrak p$ for the grid mass, the grid single-prime term at site $i$ and the grid
endpoint cost of $F$, each multiplied by $100^{39}$. Since $F=F^{[c]}$ on configurations of class exactly $c$,
summation by parts over the classes gives
\[
\mathfrak m=\sum_c\mathfrak m(c),\qquad \mathfrak s_i=\sum_c\mathfrak s_i(c),\qquad \mathfrak p=\sum_c\mathfrak p(c).
\]
By the interior symmetry it suffices to treat $i=1$, $i=0$ and $i=38$. If $c$ is not a changing class then
$F^{[c]}=F^{[c+1]}$, so $\mathfrak m(c)=\mathfrak p(c)=0$.

\emph{Per-class targets.} Let $\Tg(c,r)$, $0\le c\le36$, $0\le r\le4$, be the table of integers printed in
Supplement, Table~\sref{tab:targets}, in units of $2^{-20}$. The
five columns correspond to $\mathfrak m$, $\mathfrak s_1$, $\mathfrak s_0$, $\mathfrak s_{38}$ and $\mathfrak p$.
The proof uses only the entries of the table; the rule by which they were chosen is recorded in \Supp{sec:tables}.
Table~\ref{tab:columns} gives the column sums, which are proved in Lean.

\begin{table}[htbp]\small
\begin{tabular}{@{}clrl@{}}
\toprule
Column $r$ & Quantity & Column sum of $\Tg$ & Direction\\
\midrule
$0$ & $\mathfrak m$ & $98{,}747{,}690$ & upper bound\\
$1$ & $\mathfrak s_1$ & $2{,}597{,}671$ & lower bound\\
$2$ & $\mathfrak s_0$ & $1{,}452{,}218$ & lower bound\\
$3$ & $\mathfrak s_{38}$ & $1{,}452{,}218$ & lower bound\\
$4$ & $\mathfrak p$ & $151{,}252$ & upper bound\\
\bottomrule
\end{tabular}
\caption{Column sums of the table of per-class targets, in units of $2^{-20}$.}\label{tab:columns}
\end{table}

\emph{From the targets to \eqref{eq:uncut}.} The comparisons of the grid quantities with the targets are either
proved in Lean (at the classes that are not changing, and at the classes $0$, $3$ and $35$ for the single-prime
terms) or are among (N1)--(N5). Summing them gives the bound
\[
\frac{37\mathfrak s_1+\mathfrak s_0+\mathfrak s_{38}-\mathfrak p}{\mathfrak m}\ \ge\ Q'
\]
for the grid quotient, the grid version of $\mathcal N(F)/M$, with an explicit rational $Q'\approx1.00120826$. A
perturbation lemma passes from the grid law to $\nu$ at a cost of $4.1655\times10^{-5}$. Thus $Q'$ exceeds the
target $1.0011666$ by more than the cost of the transfer, which gives \eqref{eq:uncut}. The details are in \Supp{sec:four-bounds}; the perturbation lemma is proved in
\Supp{pf:transfer}.

\section{The numerical condition, its support and the formal proof}\label{sec:certificate}

\subsection{The fourteen statements}\label{sec:fields}
The condition \textsf{Numerical} (Definition~\ref{def:numerical}) is the conjunction of fourteen inequalities
(N1)--(N14) about the spline profile $F$ and the deleted parts $D_g$ of Section~\ref{sec:masses}. In plain terms they
say the following; the notation is that of Sections~\ref{sec:weight} and~\ref{sec:numerical}. The supplement states
them in full (\Supp{supp:fields}) and matches each with its Lean definition (\Supp{sec:faithful-numerical}), which is
the definition we use (Remark~\ref{rem:tables}).
\begin{enumerate}
\item[(N1)] At each of the nine changing classes, the grid mass $\mathfrak m(c)$ of $F$ lies in a stated interval of
length $3\cdot2^{-27}$.
\item[(N2)] At each changing class, the grid endpoint cost $\mathfrak p(c)$ is at most a stated value.
\item[(N3)--(N5)] At each of the $34$ classes other than $0$, $3$ and $35$, the grid single-prime terms
$\mathfrak s_i(c)$ at an interior site, at the first site and at the last site are at least stated values.
\item[(N6)--(N8)] At the same three sites, the grid repricing correction $\Xi^{\mathrm g}_i$ is at most $1.025$ times
a stated rational.
\item[(N9)] The mass of $F$ on the high deletion group, split over $444$ stored panels of grid cells and weighted by
explicit bounds for the probability of the two high marks, is at most a stated integer multiple of a fixed unit on
each panel.
\item[(N10), (N11)] On events containing the low and the high deletion group, the field $\mathcal AF$ is within a
stated distance in $L^2$ of a function whose square integral is at most a stated constant.
\item[(N12)] The mass $\|D_g\|^2$ of each of the $22$ middle deletion groups is at most a stated constant.
\item[(N13), (N14)] For each middle group, the endpoint image $\mathbf 1_{\Omega_g}\mathcal A^{\mathrm e}F$ and the
joint single-prime term $\mathcal J_g$ of Section~\ref{sec:loss} are bounded in the same approximate form as in
(N10).
\end{enumerate}
(N1)--(N8) are finite statements about grid sums of $F$; (N9)--(N14) concern integrals against $\nu^{39}$ and
refer to stored tables. The existential form of (N10), (N11), (N13) and (N14) does not strengthen the hypothesis
(Supplement, Remark~\sref{rem:existential}).

\subsection{Support, margins and remaining justification}\label{sec:weak}
The inequalities (N1)--(N14) are hypotheses of Theorem~\ref{thm:main}. Each is supported by stored
\emph{enclosures}, intervals asserted to contain the exact values, which come from exact integer and rational
computations, ball arithmetic at $160$ and $256$ bits, the Arb library, and IEEE double-precision (binary64) kernels
with a priori error budgets. Checker programs re-derive each inequality from the stored enclosures in exact rational
arithmetic, and verify by exact comparison that the main inputs (the spline, the grid, the cutoffs and the prices of
the main cutoff computations) equal the Lean definitions. The enclosures themselves rest on written error analyses,
which the supplement gives item by item (Supplement, \S\S\sref{app:trust}, \sref{app:errors} and~\sref{sec:n9}); these
analyses are not machine-checked. Table~\ref{tab:fields} gives, for each inequality, the kind of support, its smallest
margin and, for the inequalities supported in binary64, the size of the floating-point error budget. Each margin
compares the endpoint of a computed enclosure with the constant in the inequality, in the direction the inequality
needs.

\emph{Floating-point budgets.} The binary64 kernels behind (N10)--(N14) charge the rounding allowances of
Table~\ref{tab:fp}, with unit roundoff $\mathsf u=2^{-53}$ (Supplement, \S\S\sref{err:fp} and~\sref{err:jackson}).

\begin{table}[htbp]
\small
\begin{tabular}{>{\raggedright}p{5.2cm}>{\raggedright\arraybackslash}p{8.2cm}}
\toprule
Operation & Rounding allowance\\
\midrule
Fast Fourier transform & $18\mathsf u$ per stage, at most $24$ stages, plus a reserve $8\mathsf u$; in all at most
$440\mathsf u\approx4.9\times10^{-14}$\\
Signed dot products & less than $2^{-39}\approx1.8\times10^{-12}$ per block, and a factor $1+2^{-38}$ per block
reduction\\
Angular products & less than $2^{-43}$\\
Positive sums & factor $1+2^{-28}$\\
Reductions for omitted frequencies & $2^{-26}\approx1.5\times10^{-8}$\\
Jackson kernel (N12): values at one site & $64\mathsf u$\\
Jackson kernel (N12): signed scatter & $578\mathsf u\approx6.4\times10^{-14}$\\
Jackson kernel (N12): Gram entries & $2^{-146}$ per entry\\
\bottomrule
\end{tabular}
\caption{Rounding allowances of the binary64 kernels.}\label{tab:fp}
\end{table}

Each allowance is relative to the sum of magnitudes against which it is charged, so it covers full cancellation; it
is added to the computed bound, so each margin in Table~\ref{tab:fields} is room left after the budget. The largest
allowance, $2^{-26}$, is smaller than the smallest relative margin among (N10)--(N14), $0.0037\%$ for (N11), by a
factor of more than $2{,}000$. Because the allowances are relative to sums of magnitudes and not to the computed
results, this comparison is exact for the positive reductions and only indicative for signed sums; the margins do not
protect against an error in the form of the analyses.

\begin{table}[htbp]
\small
\begin{tabular}{>{\raggedright}p{1.7cm}>{\raggedright}p{2.9cm}>{\raggedright}p{5.1cm}>{\raggedright\arraybackslash}p{3.0cm}}
\toprule
Statement & Support & Smallest margin, and what it compares & Floating-point budget\\
\midrule
(N1) & exact rationals and $256$-bit balls & $1.01$ units of $2^{-27}$: computed upper end against $\mathsf{lo}(7)+3$ & none\\
(N2) & exact integer replay & $1.8\times10^{-5}$ relative: computed upper end against $\Tg(7,4)$ & none\\
(N3)--(N5) & $256$-bit balls & $7.3\times10^{-6}$ relative: computed lower end against $\Tg(15,1)$ in (N3); $1.61\times10^{-5}$
in (N4), (N5) & none\\
(N6)--(N8) & $256$-bit balls & $2.4\%$: computed upper end against $1.025\,\mathsf d_i$ & none\\
(N9) & exact integers; two input identifications not machine-checked & $4.4\times10^{-10}$ relative (row 83): the two
sides of the integer form of the inequality & none\\
(N10), (N11) & binary64 & $0.04\%$ and $0.0037\%$: computed bound for $\int Y_g^2$ against $\mathsf k^{\mathrm{img}}_g$ &
FFT, dot and angular products; at most $2^{-26}$\\
(N12) & binary64 & $5\%$: $\mathsf r_g$ is $1.05$ times the computed total, rounded up & Jackson kernel, FFT, dot products;
at most $2^{-26}$\\
(N13) & binary64 & $0.29\%$: computed bound against $\mathsf k^{\mathrm{pair}}_g$ & FFT, dot and angular products; at most $2^{-26}$\\
(N14) & binary64 & at least $10{,}000$ units of $10^{-12}M$ on every row: computed bound against
$\mathsf k^{\mathrm{joint}}_g$ & FFT, dot and angular products; at most $2^{-26}$\\
\bottomrule
\end{tabular}
\caption{Support, smallest margins and floating-point budgets of (N1)--(N14). The last column gives the kernels and
the largest relative rounding allowance; ball and exact computations carry no floating-point budget. All error
analyses behind the support are written but not machine-checked. The further room between the computed constants of
(N10)--(N14) and the budget constants of Table~\ref{tab:loss} is computed in Section~\ref{sec:loss}; for the two
outer images it is $4.35\%$.}\label{tab:fields}
\end{table}

\emph{Inputs that still require justification.} Most items of the support are established by the written
arguments of the supplement. The following four inputs are at present assumed rather than justified, and must be
established before (N1)--(N14) can be regarded as proved. In addition, like any computation, the support assumes
the correctness of the software used (GMP, FLINT, Arb, the C compiler and Python's rational arithmetic;
\Supp{err:software}), and the $160$- and $256$-bit computations, used as cross-checks of each other, share
polynomial routines that are not checked independently (\Supp{err:shared}). They record missing justification, not known errors: no
inequality is known to fail.
\begin{enumerate}
\item[(i)] \emph{Prices in the restriction-loss computations.} The computations behind the restriction loss use
stored prices, which must equal the prices in the definitions, including the endpoint multiplier and $\rho$. For the
main cutoff computations an exact comparison proves this; for the restriction-loss computations there is no such
comparison, and the identity is assumed (\Supp{err:price}). The transfer estimates used for (N10), (N11), (N13) and
(N14) depend on it.
\item[(ii)] \emph{Finite inputs to the transfer estimates.} The field-norm transfer bounds are derived by a
Cauchy--Schwarz argument from a separate certificate of per-cell Dickman enclosures for the bin masses. The finite
enclosures of that certificate, and their applicability to the actual bin laws, are assumed
(\Supp{err:transfer}).
\item[(iii)] \emph{Provenance of stored intermediate results.} The angular intermediates behind (N1), the
middle-group single and pair computations, the low-image cases and the high rows enter through stored files whose
hashes and manifests are checked. Hashes identify the files but do not show that their contents are valid outputs of
the required computations; this is assumed (\Supp{err:reuse}). Auditable generation records with the required error
guarantees, or a reproduction from the specified inputs, would establish it.
\item[(iv)] \emph{Two identifications in (N9).} The exact integer program for (N9) re-derives both sides of every row
from the Lean sources, except that it does not check that its one-site moment words and its interior evaluation equal
the corresponding Lean definitions (\Supp{sec:numerical-fields}). These two identifications need a written argument
or an exact check.
\end{enumerate}

\emph{Written but not machine-checked arguments.} Some items are justified only by written arguments that no
program checks: the error analyses of the binary64 kernels behind (N10)--(N14) and of the Jackson-kernel bounds for
the middle masses (Supplement, \S\S\sref{err:fp} and~\sref{err:jackson}), for which byte-identical reruns show
reproducibility but not correctness; and the identity by which the angular sums behind (N3)--(N8) are regrouped by
set partitions (\Supp{err:ball}). The other written assumptions (endpoint symmetry, one-site domination, support,
Schur price and region containments and the high-edge bins) are listed in the supplement with their arguments
(\Supp{app:trust}).

\emph{Smallest margins.} Row $83$ of (N9) holds with relative margin $4.4\times10^{-10}$; the computed bound behind
(N11) is within $0.0037\%$ of $\mathsf k^{\mathrm{img}}_{23}$; and the single-site comparisons (N2)--(N5) have
relative margins between $7.3\times10^{-6}$ and $1.8\times10^{-5}$. An error in an analysis of the size of these
margins would invalidate the corresponding inequality. The release \cite{release} gives the commands that rerun every
computation.

\begin{remark}[No part of \textsf{Numerical} is proved in Lean]\label{rem:outside}
The final theorem takes all fourteen statements as hypotheses, as described in Remark~\ref{rem:formal}, and our
claims rely on nothing more. The release also contains a few Lean files, outside the build, that formalize parts of
the arithmetic behind (N1), (N2) and (N9); they do not prove any of these statements, and we make no claim based on
them (\Supp{supp:separately}).
\end{remark}

\subsection{What the formal proof checks}\label{sec:lean}
The Lean~4 proof assistant checks the implication
$\text{A1}\wedge\text{A2}\wedge\text{A3}\wedge\text{A4}\wedge\textsf{Numerical}\Rightarrow
\liminf_{n\to\infty}(p_{n+1}-p_n)\le180$ in the form described in Remark~\ref{rem:formal}. Every proof is checked by Lean's kernel; no declaration in the
dependency closure uses an unproved placeholder, adds an axiom or trusts compiled code. The formal statement, the
toolchain, the build and the kernel replay are described in Supplement, \S\S\sref{sec:concordance} and~\sref{sec:build}, and the sources are in the release \cite{release}. The formal proof is the proof of record for the
routine bookkeeping steps that are only outlined in Sections~\ref{sec:distribution}--\ref{sec:numerical}.

A reader who accepts the result relies on the Lean kernel; on the faithfulness of the formal statements of A1--A4 to
the published statements (\Supp{sec:faithful}) and of the formal definition of \textsf{Numerical} to (N1)--(N14)
(\Supp{sec:faithful-numerical}); on Hypotheses A1 and A3, which are theorems of Deligne; on A2, which holds with some constant by a theorem of
Birch and Bombieri and with the constant $8$ of the formal statement by \cite[Prop.~2]{fkm-fi}
(Remark~\ref{rem:status}); on Hypothesis~\ref{hyp:A4}, for which a proof is presented in \cite{allahyar-fourier};
and on the inequalities (N1)--(N14), with the support described in Section~\ref{sec:weak}.
The imported results of Appendix~\ref{app:imported} are not hypotheses of the formal theorem: the upstream
libraries are recompiled and their proofs are kernel-checked in the build. Their status as mathematical texts is
recorded in Section~\ref{sec:limitations}.

\section{Conclusion}\label{sec:conclusion}

\subsection{Summary}
The detection inequality \eqref{eq:ours} gives a gap below the diameter of the tuple at the price of an
upper-bound sieve estimate for the endpoint pair. Assuming three theorems from the literature, one estimate for exponential sums over finite fields
(Hypothesis~\ref{hyp:A4}, for which a proof is presented in the companion paper \cite{allahyar-fourier}), and fourteen explicit numerical
inequalities supported by computations, it gives $H_1\le180$. Under the same analytic hypotheses the previous bound
was $182$ \cite{sharifi182}. The deduction is checked by the Lean kernel.

Two features of the argument are not tied to the value $180$: the criterion \eqref{eq:ours} applies to any
admissible tuple with few long pairs, and restricting a fixed weight to the domain of the available distribution
estimates, with a bound for the cost of the restriction, may be reused with other estimates.

\subsection{Limitations and unrefereed inputs}\label{sec:limitations}
The result is conditional, and several of its inputs have not been refereed. We list them here in one place.
\begin{enumerate}
\item \textbf{Hypothesis~\ref{hyp:A4}.} The estimate is stated in \cite{astra31}, and a proof is presented in
the companion paper \cite{allahyar-fourier}; neither has been refereed. The general stratification theorems give only
a weaker statement (Remark~\ref{rem:A4}). The heuristic numerical test in \Supp{app:numerics} is consistent with
A4 but proves nothing.
\item \textbf{The numerical condition.} (N1)--(N14) are hypotheses of Theorem~\ref{thm:main}. Their support
consists of computations re-checked in exact arithmetic and of written error analyses that are not
machine-checked. Four inputs still require justification (Section~\ref{sec:weak}).
\item \textbf{Hypothesis~\ref{hyp:A2}.} With some absolute constant, A2 is a theorem of Birch and Bombieri
\cite{fi-1985}. The constant $8$ of the formal statement is established in the note \cite[Prop.~2]{fkm-fi}, which to
our knowledge has not been published in a refereed venue. The argument does not use the value of the constant
(Remark~\ref{rem:status}), but the formal statement does not cover other constants.
\item \textbf{Imported statements.} The statements I1--I13 of Appendix~\ref{app:imported} come from
\cite{sharifi182}, its companion articles, the preprint \cite{openai186} and the Lean libraries of
\cite{sharifi182-lean,openai186}; none of these has been refereed (Appendix~\ref{app:imported}). Their proofs are
kernel-checked in our build, so they are not hypotheses of the formal theorem; a reader who relies on the written
argument instead of the formal proof relies on these texts.
\end{enumerate}
The bound $186$ of the preprint \cite{openai186} does not use Hypothesis~\ref{hyp:A4}.

\subsection{Further work}
Refereeing of the proof of Hypothesis~\ref{hyp:A4} in \cite{allahyar-fourier} would settle the principal analytic
input of this result and of the bound $182$. Establishing the four inputs listed in Section~\ref{sec:weak}, by
written proofs or exact computations, would leave only the standing assumptions on software stated there; proving them in Lean, within
the build of the final theorem, would also make them formally checked. Only $5{,}520$ of the $21{,}763$ parameter ranges use Hypothesis~\ref{hyp:A4};
applying \eqref{eq:ours} with distribution estimates that use only A1--A3 would require a new weight and new
computations, which we have not carried out, and we do not know what bound it gives. Finally, \eqref{eq:ours} can be
applied to other admissible tuples, and analogous inequalities are available for bounded intervals containing more
than two primes \cite{maynard2015,polymath8b}.

\section*{Data and code availability}
The Lean sources of the formal proof, the build record, the stored numerical certificates and the programs that
check them are available in the Zenodo record \cite{release}, DOI \href{https://doi.org/10.5281/zenodo.24430219}{10.5281/zenodo.24430219}.
The supplement (Sections S1--S15) is included at the end of this paper.

\section*{Funding}
This work was funded by Fastino Labs.

\section*{Competing interests}
The first author is affiliated with Fastino Labs, which funded this work. The authors declare no other competing
interests.

\appendix
\section{Imported statements and their status}\label{app:imported}
This appendix lists the results that the paper takes from \cite{sharifi182}, its two companion articles,
\cite{openai186} and other unpublished sources, and their status.

\emph{Sources and versions.} We write [M] for \cite{sharifi182}, [Kl] for \cite{astra31} and [Inc] for the second
companion article \cite{inc} of [M], \emph{Incidence operators and intervals containing many primes}, all three in the
versions dated 18 September 2026, which are posted together in one file at the address given in the bibliography. The
formal statements are those of the Lean libraries \cite{sharifi182-lean}, at the commit given in the bibliography,
and \cite{openai186}. Locators in \cite{openai186} refer to the preprint dated 30 August 2026 at the address given in
the bibliography, which writes $B_x$ for our $\Lambda_x$; where the formal statement differs from the text, we say
so and rely on the formal one. In the statements below $k=39$ unless said otherwise, $B_R=\Lambda_R$, and $\varpi,\delta$ are the parameters of
Section~\ref{sec:coherent}; we write $\varpi$ where the sources write $\omega$.

The thirteen imported statements I1--I13 are restated in full, each with its locator, in \Supp{sec:imported-items}; Table~\sref{tab:imported} there lists them with their status. I1 and I2 are the one-site
law and the sampled amplitude, I3 the ordinary Selberg square, I4 the estimates for products of prime intervals, I5
the sharp auxiliary weight, I6 the incidence Type~II estimate, I7 and I8 the parametric and the sharp Harman minorant,
I9 the distribution of the primes on densely divisible moduli, I10 the bilinear ranges, I11 and I12 the sampled
Type~III estimates, and I13 the norm bound for the erasure operators.

\emph{Status.} Hypotheses A1 and A3 are refereed results \cite{katz-gkm,deligne-weil2}; A2 is a refereed result with
an unspecified constant \cite{fi-1985} and, with the constant $8$, a result of an unrefereed note \cite{fkm-fi}; A4 is Proposition~3.1 of \cite{astra31}, and a proof is presented in the companion paper \cite{allahyar-fourier}; neither has been refereed. The multidimensional sieve, the Bombieri--Vinogradov
theorem, dense divisibility and the Type~I/II ranges of \cite{polymath8a}, the Heath-Brown identity and Harman's
decomposition are refereed. The tuple and I1, I2, I8 and I13 come from [M], and I6, I7 from [Inc], which are
unrefereed; I3--I5 come from [M] and the preprint \cite{openai186}; I9 and I10 come from that preprint; I11 is
available only as a formal statement; I12 comes from [Kl], unrefereed. Every imported statement except A1--A4 is
kernel-checked in our build (I6 assuming A3, I8 assuming A1--A4, I9 assuming A1 and A2, I12 assuming A4), and I13 is
used only in the supplement.

\clearpage
\begingroup

\setcounter{section}{0}\setcounter{table}{0}\setcounter{figure}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\thetable}{S\arabic{table}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\theequation}{S\arabic{equation}}
\begin{center}\large\bfseries Supplement\end{center}
\noindent This supplement to the paper contains the concordance between the paper and the formal proof in Lean~4 and the description of the stored data
(\S\ref{sec:concordance}), the tables of constants used in the paper (\S\ref{sec:tables}), the build record
(\S\ref{sec:build}), the list of the assumptions on which the numerical support rests (\S\ref{app:trust}), the
written error analyses and finite comparisons behind those assumptions (\S\ref{app:errors}), the verification of
the parameter conditions of the bilinear and Type~III estimates (\S\ref{sec:routes}), full proofs of the new
analytic steps that the paper outlines (\S\ref{sec:proofs}), the full statements (N1)--(N14)
(\S\ref{supp:fields}) and the faithfulness of their formal definitions (\S\ref{sec:faithful-numerical}), the cube
weights of (N9) (\S\ref{sec:n9}), the details of the distribution estimates (\S\ref{sec:dist-details}), a heuristic
numerical test of Hypothesis~A4 (\S\ref{app:numerics}), further details of the endpoint cost, the weight, the
restriction and the dual certificate (\S\ref{sec:further}), the derivation of the four bounds of
Section~\ref{sec:numerical} (\S\ref{sec:four-bounds}) and the imported statements (\S\ref{sec:imported-items}). References of the form ``Section~\ref{sec:spline}'', ``Proposition~\ref{prop:endpoint}'' or ``(\ref{eq:loss})'' are
to the main text; references of the form ``\S\ref{err:jackson}'' or ``Table~\ref{tab:targets}'' are to this supplement. The notation is that of
the paper.

\section{Concordance with the formal proof}\label{sec:concordance}

Table~\ref{tab:concordance} lists, for the statements and definitions of the paper, the Lean declarations and files
that formalise them. Names beginning \texttt{Trial} are Lean files of the accompanying release \cite{release}, and
names beginning \texttt{check\_} or \texttt{build\_} are programs of the release. All declarations whose names do
not begin with \lean{PrimeGap186} or \lean{PrimeGap182} are in the namespace \lean{PrimeGap180}.

\subsection{The final theorem}\label{thm:formal}
The statement described in Remark~\ref{rem:formal} of the paper is the following theorem, in the file
\texttt{TrialFinalGap180.lean}:
\begin{verbatim}
theorem PrimeGap180.h1_le_180_of_numerical
    (prime  : PrimeGap180.Distribution.ClassicalPrimeBounds)          -- A1, A2
    (rank4  : PrimeGap182Audit.AllIncidenceRankFourBounds)            -- A3
    (prop31 : PrimeGap182.TypeIII.HasFiniteExceptionalTypeIIIInput)   -- A4
    (numerical : PrimeGap180.ReceiptGap.Numerical) :
    PrimeGap186.primeGapLiminf <= (180 : EReal)
\end{verbatim}
In this statement, A1--A4 are inequalities between explicit finite sums over $\mathbb Z/p\mathbb Z$;
\textsf{Numerical} is a single structure with fourteen fields, which are (N1)--(N14); and the conclusion is that the
$\liminf$ of $p_{n+1}-p_n$, taken in the extended reals, is at most $180$. Its proof uses no axioms beyond
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The theorem
\lean{PrimeGap180.h1\_le\_180\_of\_numerical} is
\lean{ReceiptGap.gap\_of\_cited} applied to A1--A4, the comparisons \lean{PriceBindings.frozen\_endpoints} of
Section~\ref{sec:prices} and \textsf{Numerical}. The quantity \lean{PrimeGap186.primeGapLiminf} in its conclusion is
defined in the upstream library (\texttt{vendor/primegaps186/PrimeGaps186.lean}, from \cite{openai186}).

\subsection{Stored data}\label{supp:tables}
The spline coefficients, the knots and the restriction tables of Sections~\ref{sec:spline}--\ref{sec:restriction} are
stored in the file \texttt{lean/proof/frozen\_band\_tables.json} of the archived release \cite{release}, of $496{,}772$ bytes, with SHA-256
\texttt{78552788\ldots0de6ef} (in full,
\texttt{785527884ca340d8\allowbreak ca12909f3076b422\allowbreak fddf4922e234cdd3\allowbreak a574f74bc70de6ef}).
Lean reads this file as \lean{FrozenData.tables}, and an independent exporter checks it against the source data
(\texttt{TrialFrozenData180.lean}). The schedule of (N9) is \lean{HighPanelSchedule.data} in
\texttt{TrialHighPanelSchedule180.lean}. The integer data of the dual certificate of Section~\ref{sec:certificate-data} are
embedded in the proof (\texttt{TrialPackedLedger180.lean}). The table $\Tg$ of Section~\ref{sec:uncut} is
\lean{SlackUncut.target'}; (N2) reads its column $4$ as \lean{RoundedCaps.target}, which equals it by
\lean{outer\_cols}. The constants of (N12)--(N14) are listed in Table~\ref{tab:middle}. The constants $\mathsf r_g$ of (N12) are
\lean{SlackRows.absolute} in \texttt{TrialSlackRows180.lean}. The constants $\mathsf k^{\mathrm{pair}}_g$ of (N13)
and $\mathsf k^{\mathrm{joint}}_g$ of (N14) are \lean{RestorationRows.rows} in \texttt{TrialRestorationRows180.lean}.
The masses, budget constants, Young parameters and costs of the same table are \lean{SlackRows.rows}.

{\small
\begin{longtable}{@{}>{\raggedright}p{3.9cm}>{\raggedright\arraybackslash}p{9.9cm}@{}}
\caption{Concordance between the paper and the formal proof.}\label{tab:concordance}\\
\toprule
Paper & Formal counterpart\\
\midrule
\endfirsthead
\toprule
Paper & Formal counterpart\\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:main}, Remark~\ref{rem:formal} & \lean{PrimeGap180.h1\_le\_180\_of\_numerical} in \texttt{TrialFinalGap180.lean}; see \S\ref{thm:formal}.\\
\textsf{Numerical}, (N1)--(N14) & \lean{PrimeGap180.ReceiptGap.Numerical} in \texttt{TrialReceiptGap180.lean}; the fields are named in Table~\ref{tab:roles}. (N1) is \lean{CoarseMassTargets.Bounds}; the ceilings of (N6)--(N8) are \lean{SlackDebit.coreCeiling}, \lean{SlackDebit.firstCeiling} and \lean{SlackDebit.lastCeiling}; a row of (N9) is \lean{HighScheduledPhysical.RowPaid} (\texttt{TrialHighScheduledPhysical180.lean}); (N10), (N11), (N13), (N14) are \lean{CertifiedBudget.LowImage}, \lean{CertifiedBudget.HighImage}, \lean{CertifiedBudget.MiddlePair} and \lean{CertifiedBudget.MiddleJoint} (\texttt{TrialCertifiedBudget180.lean}).\\
Prime scales $\mathcal L$ (\S\ref{sec:conventions}) & \lean{PrimeGap180.Detection.primeScales} in \texttt{TrialGap180.lean}, which also proves that it is cofinal.\\
The tuple (\S\ref{sec:tuple}) & The upstream constant \lean{tuple182}. The two properties are the facts \lean{tuple182\_endpoints} used in \texttt{TrialGap180.lean}.\\
Lemma~\ref{lem:combinatorial}, Proposition~\ref{prop:detection} & For the tuple of \S\ref{sec:tuple}: \lean{PrimeGap180.Detection.primeGapLiminf\_le\_of\_moments} in \texttt{TrialGap180.lean}. Its conclusion is \lean{PrimeGap186.primeGapLiminf} $\le180$.\\
Mesh (\S\ref{sec:band-law}) & \lean{FrozenProfile.mesh} in \texttt{TrialFrozenProfile180.lean}.\\
Amplitude (\S\ref{sec:amplitude}) & \lean{sampledSelbergRoot} applied to \lean{sample tuple182}, in \texttt{TrialArchivedGap180.lean}.\\
Spline $F$ (\S\ref{sec:spline}) & \lean{FrozenData.splineQ} in \texttt{TrialFrozenData180.lean}: the Cox--de~Boor recursion of degree three on the $34$ stored knots, giving $30$ B-splines, used on $[\varkappa_3,\varkappa_{33})$. The factor $39^{\Sigma\mathfrak q-|\mathfrak q|}$ is in \lean{FrozenProfile.amplitude} (\texttt{TrialFrozenProfile180.lean}). The monotonicity of $J_{\max}$ along the $44$ fine classes is \lean{DebitRunData.limits\_checked}. The radius bound is in \texttt{TrialOrdinaryProfile180.lean}.\\
Labels (\S\ref{sec:erasures}) & The radius bound for labels is in \texttt{TrialNativeRadius180.lean}. An undefined label is sent to $170$ by \lean{FrozenProfile.decodeLabel}. On the support of $G$ every label is defined: \lean{FrozenProfile.retained\_receipt} and \lean{FrozenProfile.label\_of\_receipt} (\texttt{TrialFrozenProfile180.lean}) show that the label of a retained configuration of a nonzero value of $G$ is the stored layout value; this is used in step~3 of the proof of Proposition~\ref{prop:single}.\\
Lemma~\ref{prop:regularity} & Proved for the parametrized tables (\lean{FrozenProfile.restored}, \texttt{TrialFrozenProfile180.lean}; \texttt{TrialFixedBandLookup180.lean}) and specialized to the data file (\texttt{TrialFrozenData180.lean}).\\
Remark~\ref{rem:prime-scales} & \texttt{TrialPrimeAmplitude180.lean}.\\
(\ref{eq:split}), $M>0$ (\S\ref{sec:masses}) & \lean{PrimeGap180.Restoration.ordinary\_split} and \lean{PrimeGap180.PositiveMass.positive}.\\
Deletion groups (\S\ref{sec:masses}) & \lean{PrimeGap180.StructuralRun.deleted\_mass}; the invariance is in \texttt{TrialStructuralGate180.lean}.\\
Cell edges (\S\ref{sec:masses}) & \lean{FrozenProfile.accepted\_descendant} in \texttt{TrialFrozenProfile180.lean}.\\
Endpoint cost $\mathcal P$ (\S\ref{sec:masses}) & \lean{PrimeGap180.NumericalAccount.pairFor} in \texttt{TrialNumericalAccount180.lean}.\\
(\ref{eq:margin}), Theorem~\ref{thm:terminal} & The inequality (\ref{eq:margin}) is \lean{PrimeGap180.Terminal.Margin} and the theorem is \lean{PrimeGap180.Terminal.gap\_of\_frozen\_margin} (\texttt{TrialTerminal180.lean}). Besides the margin, its hypotheses are the distribution input and finite checks of the dual certificate, covers, densities, mesh and modulus coverage. The distribution input is assembled from A1--A4 by \lean{PrimeGap180.SourceSchedule.inputs\_of\_local\_fourier}. The finite checks are discharged by Lean theorems (\lean{PrimeGap180.SlackUncut.gap}, \texttt{TrialSlackUncut180.lean}; \lean{PrimeGap180.ReceiptGap.gap}, \texttt{TrialReceiptGap180.lean}).\\
Proposition~\ref{prop:numerical}, Theorem~\ref{thm:main} & The chain is \lean{PrimeGap180.ReceiptGap.gap\_of\_cited}. The four inputs (\ref{eq:uncut})--(\ref{eq:deleted}) are \lean{PrimeGap180.ReceiptGap.receipts}, \lean{caps} and \lean{debit}.\\
Table~\ref{tab:cutoffs} & \lean{PrimeGap180.PriceEvents.topTicks} and \lean{lowTicks} in \texttt{TrialPriceEvents180.lean}.\\
Support (\S\ref{sec:rows}) & \texttt{TrialLiteralSupport180.lean}.\\
Events (\S\ref{sec:rows}) & \texttt{TrialPriceEvents180.lean} and \texttt{TrialPhysicalPrices180.lean}.\\
Densities (\S\ref{sec:rows}) & The limits are in \texttt{TrialDensityPrefix180.lean} and \texttt{TrialHigherMeans180.lean}. The thirteen enclosures are \lean{PrimeGap180.DensitySimplex.physical\_density\_integrals} in \texttt{TrialDensityVerified180.lean}.\\
Schedules (\S\ref{sec:coherent}) & \texttt{TrialPhysicalBand180.lean} and \texttt{TrialBookRows180.lean}. The parameter inequalities not checked in Lean are checked by \texttt{check\_distribution\_routes.py}.\\
Ordinary range (\S\ref{sec:ordinary}) & Proved for the actual shifted higher minorants in \texttt{TrialHigherOrdinary180.lean} and \texttt{TrialOrdinaryCuts180.lean}.\\
Prime function (\S\ref{sec:prime-dense}) & \texttt{TrialPrimeDistribution180.lean}; the precise support hypothesis is in \texttt{TrialSupportedMoment180.lean}.\\
Finite identity (\S\ref{sec:minorants}) & Verified on every squarefree rough integer in \texttt{TrialSiftedIndices180.lean}.\\
Assembly, term (2) (\S\ref{sec:minorants}) & The coefficient identity is in \texttt{TrialRetainedIdentity180.lean}.\\
Sifted families (\S\ref{sec:minorants}) & At the twelve higher cutoffs Lean instantiates the nine relevant modules of the development of \cite{sharifi182} (\texttt{TrialSiftedFamilies180.lean}, written by \texttt{build\_sifted\_families.py}).\\
Three-prime convolution (\S\ref{sec:minorants}) & \texttt{TrialRetainedTriple180.lean}.\\
Central boxes (\S\ref{sec:minorants}) & \texttt{TrialCentralCuts180.lean} and \texttt{TrialSignedCentral180.lean}.\\
Repeated primes (\S\ref{sec:minorants}) & \texttt{TrialRoughCollisions180.lean}.\\
Dense distribution theorems (\S\ref{sec:minorants}) & Higher minorants: \texttt{TrialHigherDense180.lean} and \texttt{TrialFrozenHigherDense180.lean}. Sharp minorant: \texttt{TrialSharpDense180.lean}.\\
Incidence estimate (\S\ref{sec:bilinear}) & \lean{source\_bilinear\_of\_rank\_four} in \texttt{TrialIncidence180.lean}.\\
Lemma~\ref{lem:three-smooth} & \texttt{TrialSlotSelection180.lean}; the inequalities at the thirteen cutoffs are checked by \texttt{check\_slot\_selection.py}.\\
Type~III routes (\S\ref{sec:typeIII}) & Lean checks the selection lemma and the specializations of both sampled theorems to the three selected factors (\texttt{TrialSlotSelection180.lean} and the files written by \texttt{build\_sampled\_slot\_proof.py}). The dense Type~III theorems are in \texttt{TrialSharpDense180.lean} (sharp minorant) and \texttt{TrialRetainedTriple180.lean} (higher minorants).\\
(\ref{eq:balance}) & Lean reconstructs each residual from the other terms (\texttt{TrialLedgerIdentities180.lean}, \texttt{TrialFrozenLedger180.lean}).\\
(\ref{eq:gram-limit}) (\S\ref{sec:gram}) & \texttt{TrialSignedMoment180.lean}, \texttt{TrialSectorMoment180.lean} and \texttt{TrialAffineLimit180.lean}.\\
Coverage (\S\ref{sec:coverage}) & \lean{SourceCoverageCertificate.checked}, \lean{ResolvedCertificate.checked} and \lean{FrozenMesh.checked}, with the modulus families accepted by the distribution theorems (\texttt{TrialFrozenPairGate180.lean}, \texttt{TrialFrozenGuardArchive180.lean}).\\
(\ref{eq:signed-column}) (\S\ref{sec:upper}) & \texttt{TrialMarkedPartition180.lean}. Lean proves the costs $K_e(s)$ at the $49$ radii and the covers (\lean{TablePrices.kernels}, \lean{FrozenFiveCovers.checked}).\\
Covers (\S\ref{sec:upper}, step 1; \S\ref{pf:covers}) & \texttt{TrialFiveTableCover180.lean}, \texttt{TrialTripleHingePrice180.lean} and \texttt{TrialAdjacentPartition180.lean}; the bin tables are checked by \lean{FrozenFiveCovers.checked}, the hinge inequality is \texttt{TrialTripleHingeCover180.lean}, and the reciprocal masses are in \texttt{TrialClippedPairMass180.lean}, \texttt{TrialTripleHingeMass180.lean} and \texttt{TrialFiveMarkMass180.lean}.\\
Moment estimate (\S\ref{sec:upper}, step 2; Theorem~\ref{thm:marked-moment}) & \lean{PrimeGap180.Marked.marked\_mixed\_moment} in \texttt{TrialMarkedMoment180.lean}; the application with the auxiliary weight is \lean{Sector.marked\_cover\_upper} (\texttt{TrialMarkedCover180.lean}).\\
Prime event (\S\ref{sec:upper}, step 5; \S\ref{pf:slices}) & \lean{Sector.prime\_radial\_upper} in \texttt{TrialPrimeRadialPrice180.lean}.\\
Residuals (\S\ref{sec:grouped}) & \texttt{TrialExceptionalDual180.lean}.\\
(\ref{eq:grouped-lower}) (\S\ref{sec:grouped}) & \lean{PrimeGap180.Price.lower\_prime\_from\_columns} in \texttt{TrialDualCharges180.lean}.\\
Price comparisons (\S\ref{sec:prices}) & The $1{,}034$ comparisons form the hypothesis \lean{FrozenLedger.Endpoints}. Lean proves it (\lean{PrimeGap180.PriceBindings.frozen\_endpoints}, \texttt{TrialPriceFrozenEndpoints180.lean}).\\
Proposition~\ref{prop:single} (\S\ref{sec:single-proof}) & Step 1: \texttt{TrialPrimeAmplitude180.lean}. Step 3: \texttt{TrialResolvedPrime180.lean} and \texttt{TrialSingleShift180.lean}. Step 4: \lean{PrimeGap180.AdverseScore.physical\_margin\_of\_native}.\\
Proposition~\ref{prop:ordinary} & \texttt{TrialOrdinaryProfile180.lean}.\\
Proposition~\ref{prop:endpoint} & \lean{PrimeGap180.EndpointReindex.endpoint\_same\_profile} in \texttt{TrialEndpointReindex180.lean}; \texttt{TrialEndpointTriangle180.lean}. The theorem is stated for every measurable, bounded, almost everywhere continuous profile with $\xi\le0.2798746934$ on its support, for all sufficiently large real $x$ (the filter \texttt{atTop}) and every residue $b$, with the integral of $\mathsf P(\xi)(\mathcal E_{0,38}\Phi)^2$ as the bound. Steps 1--3: \lean{Endpoint.lift\_energy}, \lean{Endpoint.lift\_on\_primes} and \lean{Endpoint.prime\_pair\_upper} (\texttt{TrialEndpointFibre180.lean}), which applies the uniform diagonal square estimate \lean{selberg39\_uniform\_real\_diagonal\_radius} of \cite{sharifi182-lean} (item I3). Step 4: \lean{Endpoint.enlarge\_denominator} and \lean{EndpointPhysical.missing\_mass}, combined in \lean{EndpointPhysical.sampled\_pair\_unrestricted} (\texttt{TrialEndpointPhysical180.lean}). Step 5: \lean{EndpointVolume.physical\_triangle\_lower} and \lean{EndpointReindex.triangle\_in\_fibre}. Step 7: \lean{EndpointPhysical.physical\_pair\_limit}, an application of \lean{EndpointMoment.signed\_pair\_limit\_ae} (\texttt{TrialEndpointMoment180.lean}), which expands the square as a sum over $41$ coordinates and applies the restricted harmonic limit \lean{PrimeGap186.tendsto\_restricted\_harmonic\_pi\_sum} of the upstream library, as in the written step~7.\\
$\mathcal N$, $\Xi$, (\ref{eq:reprice}) (\S\ref{sec:reduction}) & $\mathcal N$ is \lean{PrimeGap180.NumericalAccount.numerator} and $\Xi$ is \lean{PrimeGap180.PhysicalDebit.debit}. The inequality (\ref{eq:reprice}) is \lean{PrimeGap180.AdverseScore.portable\_debit} and \lean{historical\_margin} in \texttt{TrialAdverseScore180.lean}.\\
$\Loss$, (\ref{eq:excess-identity}) & $\Loss$ is \lean{PrimeGap180.NumericalAccount.restoredLoss}.\\
Theorem~\ref{thm:terminal-arithmetic}, Lemma~\ref{lem:debit-deleted} & The run check of Lemma~\ref{lem:debit-deleted}, step 2, is \lean{DebitRunData.runCheck} with \lean{DebitRunCertificate.run\_sound}; it walks the runs of the stored layout (\lean{debitSectorRows}), cut off at $J_{\max}$, and treats the label $170$ by \lean{inactive\_rate}; the monotonicity of $J_{\max}$ over the $44$ fine classes is \lean{limits\_checked}. The splitting of $\Xi(G)$ is \lean{PrimeGap180.PhysicalDebit.split} in \texttt{TrialPhysicalDebit180.lean}. The bound for $\Xi(D)$ is \lean{PrimeGap180.DebitRunData.deleted} in \texttt{TrialDebitRunData180.lean}. The bound for $\Xi(G)$ is \lean{PrimeGap180.SlackMargin.direct} in \texttt{TrialSlackMargin180.lean}. The margin is \lean{PrimeGap180.SlackUncut.margin} in \texttt{TrialSlackUncut180.lean}. The script \texttt{check\_slack\_uncut.py} replays the same arithmetic in exact rationals.\\
Table~\ref{tab:terminal} & $\mathcal N(F)$: \lean{SlackUncut.uncutTarget} (\texttt{TrialSlackUncut180.lean}); $\Loss$: \lean{SlackBudget.removed} (\texttt{TrialSlackBudget180.lean}); $\Xi(F)$: \lean{SlackDebit.physical} (\texttt{TrialSlackDebit180.lean}); $\|D\|^2$: \lean{SlackBudget.removed\_mass} (\texttt{TrialSlackBudget180.lean}); $\Xi(D)$: \lean{DebitRunData.deleted} (\texttt{TrialDebitRunData180.lean}); $\Xi(G)$: \lean{SlackMargin.direct} (\texttt{TrialSlackMargin180.lean}); excess: \lean{SlackUncut.margin} (\texttt{TrialSlackUncut180.lean}).\\
Identity for $\Loss$ (\S\ref{sec:loss}) & \lean{PrimeGap180.SignedErasure.restored\_identity} in \texttt{TrialSignedErasure180.lean}.\\
Pair and single terms (\S\ref{sec:loss}) & Pair term: \lean{PrimeGap180.RemovedPairSupport.deleted\_pair} in \texttt{TrialRemovedPairSchur180.lean}. Single term: \lean{PrimeGap180.RestorationCharge.weight\_le}; \texttt{TrialNegativePhysical180.lean}. The bound $1.999022$: \lean{RestorationCharge.uniform\_group}.\\
(\ref{eq:loss-groups}) & \lean{PrimeGap180.RestorationCharge.grouped}.\\
(\ref{eq:outer-young}), (\ref{eq:middle-young}) & \lean{PrimeGap180.RestorationBudget.joint\_and\_pair}.\\
Mass floor \eqref{eq:floor} & \lean{PrimeGap180.ReceiptGap.floor}.\\
From (N10)--(N14) to Table~\ref{tab:loss} & \lean{PrimeGap180.CertifiedBudget.bounds} in \texttt{TrialCertifiedBudget180.lean}. The regions $\mathrm{Reg}_0$ and $\mathrm{Reg}_{23}$ are \lean{RestorationOuterEnergy.lowRegion} and \lean{highRegion} in \texttt{TrialRestorationOuterEnergy180.lean}.\\
Table~\ref{tab:loss}, (\ref{eq:loss}), (\ref{eq:deleted}) & Low group: \lean{LowAngularPayment.group\_zero}. Middle groups: the Young parameters are \lean{SlackRows.rows} and the sum is \lean{SlackRows.total} (\texttt{TrialSlackRows180.lean}). The bound (\ref{eq:loss}) is \lean{PrimeGap180.SlackBudget.payment} and \lean{removed}; (\ref{eq:deleted}) is \lean{PrimeGap180.SlackBudget.removed\_mass}.\\
(\ref{eq:debit-F}) (\S\ref{sec:debit}) & The grid bound is \lean{PrimeGap180.SlackDebit.margin} and \lean{of\_roles}. The transfer is \lean{PrimeGap180.DebitWeights.uncut24} and \lean{PrimeGap180.SlackDebit.physical}.\\
Grid quantities (\S\ref{sec:uncut}) & \lean{RoundedCaps.m}, \lean{RoundedCaps.s} and \lean{RoundedCaps.p}.\\
Table~\ref{tab:targets}, Table~\ref{tab:columns} & The table is \lean{SlackUncut.target'}. The column sums are proved by \texttt{decide} (\lean{sum\_mass'}, \dots, \lean{sum\_pair'}, \texttt{TrialSlackUncut180.lean}). The script \texttt{check\_slack\_uncut.py} recomputes the table from the rule of \S\ref{sec:tables}.\\
Proved comparisons (\S\ref{sec:uncut}) & \lean{InactiveCaps.full}, \lean{InactiveCaps.pair} and \lean{PositiveCap.bound}.\\
Grid quotient (\S\ref{sec:uncut}) & The sums are \lean{SlackUncut.five'}, \lean{activeFive'} and \lean{active'}. The computation is \lean{SlackUncut.weighted'} and the conclusion \lean{SlackUncut.native'}.\\
Transfer to $\nu$ (\S\ref{sec:uncut}; \S\ref{pf:transfer}) & Theorem~\ref{thm:drift} is \lean{erasure\_drift}, used in \lean{UncutDrift.conservative}. The comparison of the laws is in \texttt{TrialSiteLawComparison180.lean}. The constants are checked by \lean{PrimeGap180.UncutDrift.closed\_constants} and \lean{SlackUncut.drift'}. The transfer is \lean{PackedMetrics.uncut\_at}, applied in \lean{SlackUncut.physical'}; its hypotheses on the grid law are discharged by \lean{ShardScore.shard\_boxes}.\\
\end{longtable}}

\section{Tables of constants}\label{sec:tables}

\subsection{The per-class targets}
Table~\ref{tab:targets} prints the table $\Tg(c,r)$ of Section~\ref{sec:uncut} of the paper, in units of $2^{-20}$.
The five columns correspond to $\mathfrak m$, $\mathfrak s_1$, $\mathfrak s_0$, $\mathfrak s_{38}$ and $\mathfrak p$.
The proof uses only the entries of the table. For orientation, they were chosen as follows.
\begin{itemize}
\item The mass and endpoint columns $r=0,4$ are those of an outward-rounded table of computed enclosures.
\item The single-prime columns $r=1,2,3$ (sites $1$, $0$, $38$) are set as follows at each of the $34$ classes
other than $0$, $3$ and $35$. Let $v$ be $2^{20}$ times the lower end of the enclosure of $\mathfrak s_i(c)$. Then
\[
\Tg(c,r)=\big\lfloor v-\max(7.2\times10^{-6}|v|,\ \mathsf b_r(c))\big\rfloor ,
\]
with $\mathsf b_1(c)=2$ at the nine changing classes, $\mathsf b_1(c)=1/4$ at the other classes, and
$\mathsf b_2=\mathsf b_3=8$. At the classes $0$, $3$ and $35$ these entries are $0$.
\end{itemize}

{\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}{@{}rrrrrr@{\hspace{14pt}}rrrrrr@{}}
\caption{The per-class targets $\Tg(c,r)$, in units of $2^{-20}$.}\label{tab:targets}\\
\toprule
$c$ & $r=0$ & $1$ & $2$ & $3$ & $4$ & $c$ & $r=0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
\endfirsthead
\toprule
$c$ & $r=0$ & $1$ & $2$ & $3$ & $4$ & $c$ & $r=0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
\endhead
\bottomrule
\endfoot
0 & $0$ & $0$ & $0$ & $0$ & $0$ & 19 & $0$ & $1{,}262$ & $788$ & $788$ & $0$\\
1 & $0$ & $-1$ & $-9$ & $-9$ & $0$ & 20 & $0$ & $1{,}225$ & $776$ & $776$ & $0$\\
2 & $0$ & $18$ & $3$ & $3$ & $0$ & 21 & $0$ & $1{,}871$ & $1{,}175$ & $1{,}175$ & $0$\\
3 & $0$ & $0$ & $0$ & $0$ & $0$ & 22 & $0$ & $7$ & $-4$ & $-4$ & $0$\\
4 & $0$ & $3{,}172$ & $2{,}052$ & $2{,}052$ & $0$ & 23 & $36{,}178$ & $2{,}540$ & $1{,}702$ & $1{,}702$ & $156$\\
5 & $0$ & $727$ & $555$ & $555$ & $0$ & 24 & $0$ & $110$ & $60$ & $60$ & $0$\\
6 & $0$ & $28{,}375$ & $18{,}542$ & $18{,}542$ & $0$ & 25 & $0$ & $2{,}813$ & $1{,}814$ & $1{,}814$ & $0$\\
7 & $31{,}564{,}580$ & $845{,}489$ & $432{,}554$ & $432{,}554$ & $33{,}331$ & 26 & $1{,}005{,}407$ & $31{,}358$ & $21{,}637$ & $21{,}637$ & $3{,}778$\\
8 & $3{,}347$ & $7{,}005$ & $4{,}537$ & $4{,}537$ & $3$ & 27 & $0$ & $79$ & $121$ & $121$ & $0$\\
9 & $0$ & $-6{,}676$ & $-4{,}534$ & $-4{,}534$ & $0$ & 28 & $0$ & $-3{,}548$ & $-1{,}666$ & $-1{,}666$ & $0$\\
10 & $0$ & $49$ & $24$ & $24$ & $0$ & 29 & $0$ & $3{,}335$ & $3{,}136$ & $3{,}136$ & $0$\\
11 & $0$ & $200$ & $125$ & $125$ & $0$ & 30 & $164{,}185$ & $12{,}302$ & $11{,}296$ & $11{,}296$ & $1{,}676$\\
12 & $0$ & $9{,}406$ & $6{,}247$ & $6{,}247$ & $0$ & 31 & $0$ & $45$ & $22$ & $22$ & $0$\\
13 & $0$ & $1{,}096$ & $842$ & $842$ & $0$ & 32 & $0$ & $5{,}425$ & $4{,}947$ & $4{,}947$ & $0$\\
14 & $0$ & $1{,}396$ & $936$ & $936$ & $0$ & 33 & $485{,}160$ & $6{,}732$ & $2{,}152$ & $2{,}152$ & $2{,}671$\\
15 & $36{,}235{,}525$ & $965{,}390$ & $512{,}362$ & $512{,}362$ & $43{,}288$ & 34 & $2{,}922{,}024$ & $87{,}538$ & $52{,}838$ & $52{,}838$ & $11{,}790$\\
16 & $0$ & $2{,}077$ & $1{,}288$ & $1{,}288$ & $0$ & 35 & $0$ & $0$ & $0$ & $0$ & $0$\\
17 & $0$ & $880$ & $559$ & $559$ & $0$ & 36 & $26{,}331{,}284$ & $584{,}550$ & $374{,}239$ & $374{,}239$ & $54{,}559$\\
18 & $0$ & $1{,}424$ & $1{,}102$ & $1{,}102$ & $0$ &  &  &  &  &  & \\
\midrule
\multicolumn{6}{@{}l}{} & sum & $98{,}747{,}690$ & $2{,}597{,}671$ & $1{,}452{,}218$ & $1{,}452{,}218$ & $151{,}252$\\
\end{longtable}}

\subsection{The middle deletion groups}
Table~\ref{tab:middle} gives, for the $22$ middle groups $1\le g\le22$, the constants used in (N12)--(N14) and in
Section~\ref{sec:loss} of the paper. All entries except $\mathsf r_g$ and $t_g$ are in units of $10^{-12}M$. The column
$10^5\mathsf r_g$ gives the constant $\mathsf r_g$ of (N12), which is exact. The columns
$\mathsf k^{\mathrm{pair}}_g$ and $\mathsf k^{\mathrm{joint}}_g$ are the computed constants of (N13) and (N14).
The column ``mass'' is $\mathsf m_g$, the bound for $\|D_g\|^2$; the columns $\mathsf b^{\mathrm{pair}}_g$ and
$\mathsf b^{\mathrm{joint}}_g$ are the budget constants; $t_g$ is the Young parameter of (\ref{eq:middle-young});
and ``cost'' bounds $\Loss_g$. The rows satisfy
$\mathsf b^{\mathrm{joint}}_g+t_g\mathsf m_g+t_g^{-1}\mathsf b^{\mathrm{pair}}_g\le\mathrm{cost}_g$ (exact
arithmetic, proved in Lean), the masses total $160{,}362{,}542$ and the costs $1{,}047{,}071{,}290$.

{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}rrrrrrrrr@{}}
\caption{Constants of the middle deletion groups.}\label{tab:middle}\\
\toprule
$g$ & $10^5\mathsf r_g$ & $\mathsf k^{\mathrm{pair}}_g$ & $\mathsf k^{\mathrm{joint}}_g$ & mass $\mathsf m_g$ & $\mathsf b^{\mathrm{pair}}_g$ & $\mathsf b^{\mathrm{joint}}_g$ & $t_g$ & cost\\
\midrule
\endfirsthead
\toprule
$g$ & $10^5\mathsf r_g$ & $\mathsf k^{\mathrm{pair}}_g$ & $\mathsf k^{\mathrm{joint}}_g$ & mass $\mathsf m_g$ & $\mathsf b^{\mathrm{pair}}_g$ & $\mathsf b^{\mathrm{joint}}_g$ & $t_g$ & cost\\
\midrule
\endhead
\bottomrule
\endfoot
1 & $4.567084578039$ & $29{,}406$ & $52{,}762{,}757$ & $484{,}967$ & $38{,}228$ & $53{,}290{,}385$ & $0.280760$ & $53{,}562{,}704$\\
2 & $7.310305512962$ & $8{,}326$ & $28{,}356{,}540$ & $776{,}263$ & $10{,}824$ & $28{,}640{,}106$ & $0.118084$ & $28{,}823{,}434$\\
3 & $10.685806285149$ & $4{,}148$ & $19{,}656{,}625$ & $1{,}134{,}699$ & $5{,}393$ & $19{,}853{,}192$ & $0.068941$ & $20{,}009{,}646$\\
4 & $17.162129158835$ & $3{,}717$ & $18{,}706{,}334$ & $1{,}822{,}403$ & $4{,}833$ & $18{,}893{,}398$ & $0.051498$ & $19{,}081{,}097$\\
5 & $25.670787505399$ & $3{,}091$ & $20{,}249{,}794$ & $2{,}725{,}915$ & $4{,}019$ & $20{,}452{,}292$ & $0.038397$ & $20{,}661{,}629$\\
6 & $27.747411644601$ & $2{,}909$ & $20{,}467{,}913$ & $2{,}946{,}426$ & $3{,}782$ & $20{,}672{,}593$ & $0.035827$ & $20{,}883{,}718$\\
7 & $39.288241355321$ & $3{,}985$ & $26{,}857{,}765$ & $4{,}171{,}917$ & $5{,}181$ & $27{,}126{,}343$ & $0.035240$ & $27{,}420{,}382$\\
8 & $41.501372644753$ & $3{,}373$ & $28{,}386{,}459$ & $4{,}406{,}924$ & $4{,}385$ & $28{,}670{,}324$ & $0.031544$ & $28{,}948{,}349$\\
9 & $32.804221604748$ & $2{,}800$ & $23{,}518{,}904$ & $3{,}483{,}396$ & $3{,}640$ & $23{,}754{,}094$ & $0.032326$ & $23{,}979{,}302$\\
10 & $47.688910380824$ & $4{,}767$ & $30{,}782{,}556$ & $5{,}063{,}963$ & $6{,}198$ & $31{,}090{,}382$ & $0.034985$ & $31{,}444{,}707$\\
11 & $69.065308970825$ & $5{,}139$ & $43{,}643{,}636$ & $7{,}333{,}867$ & $6{,}681$ & $44{,}080{,}073$ & $0.030182$ & $44{,}522{,}781$\\
12 & $68.604787006006$ & $4{,}435$ & $41{,}906{,}551$ & $7{,}284{,}965$ & $5{,}766$ & $42{,}325{,}617$ & $0.028133$ & $42{,}735{,}520$\\
13 & $80.307759057473$ & $6{,}256$ & $47{,}001{,}145$ & $8{,}527{,}674$ & $8{,}133$ & $47{,}471{,}157$ & $0.030882$ & $47{,}997{,}866$\\
14 & $129.809480474185$ & $8{,}224$ & $73{,}984{,}739$ & $13{,}784{,}133$ & $10{,}692$ & $74{,}724{,}587$ & $0.027851$ & $75{,}492{,}389$\\
15 & $159.043194412049$ & $11{,}140$ & $93{,}861{,}223$ & $16{,}888{,}386$ & $14{,}482$ & $94{,}799{,}836$ & $0.029283$ & $95{,}788{,}932$\\
16 & $251.912558376677$ & $22{,}754$ & $152{,}841{,}995$ & $26{,}749{,}943$ & $29{,}581$ & $154{,}370{,}415$ & $0.033254$ & $156{,}149{,}505$\\
17 & $299.671425838367$ & $19{,}921$ & $177{,}530{,}555$ & $31{,}821{,}334$ & $25{,}898$ & $179{,}305{,}861$ & $0.028528$ & $181{,}121{,}470$\\
18 & $117.437104795761$ & $7{,}707$ & $74{,}605{,}111$ & $12{,}470{,}343$ & $10{,}020$ & $75{,}351{,}163$ & $0.028346$ & $76{,}058{,}137$\\
19 & $53.239411159395$ & $2{,}770$ & $33{,}640{,}566$ & $5{,}653{,}356$ & $3{,}601$ & $33{,}976{,}972$ & $0.025238$ & $34{,}262{,}334$\\
20 & $18.390449139971$ & $921$ & $12{,}418{,}109$ & $1{,}952{,}835$ & $1{,}198$ & $12{,}542{,}291$ & $0.024768$ & $12{,}639{,}028$\\
21 & $7.440155374227$ & $293$ & $4{,}829{,}021$ & $790{,}051$ & $381$ & $4{,}877{,}312$ & $0.021960$ & $4{,}912{,}012$\\
22 & $0.836084550514$ & $67$ & $565{,}105$ & $88{,}782$ & $88$ & $570{,}757$ & $0.031483$ & $576{,}348$\\
\midrule
sum & & & & $160{,}362{,}542$ & & & & $1{,}047{,}071{,}290$\\
\end{longtable}}

\section{Build record}\label{sec:build}
The final theorem is checked by Lean~4, version \texttt{4.34.0-rc2}, with the Mathlib revision pinned by
\cite{sharifi182-lean}. The quantity \lean{PrimeGap186.primeGapLiminf} in its conclusion is defined in the library
of \cite{openai186} as
\begin{verbatim}
noncomputable def primeGapLiminf : EReal :=
  Filter.liminf
    (fun n : Nat => (Nat.nth Nat.Prime (n + 1) : EReal)
                   - (Nat.nth Nat.Prime n : EReal))
    Filter.atTop
\end{verbatim}
that is, the $\liminf$ of the gaps between consecutive primes, in the extended reals; \texttt{Nat.nth Nat.Prime n}
is the prime with exactly $n$ smaller primes.

Lean checks every proof with a small trusted program, its \emph{kernel}. No declaration in the dependency closure
uses \texttt{sorry} (the placeholder that admits an unproved statement), introduces an axiom, or uses
\texttt{native\_decide} (which would trust compiled code instead of the kernel). All finite computations inside
Lean are checked by the kernel, using \texttt{decide +kernel} and exact rational arithmetic.

\subsection{Build and replay}
The closure of the final theorem consists of $1{,}868$ local modules, of which $854$ are produced
deterministically from committed data by the build tool, together with $125$ upstream targets. A clean
build on Linux compiled every module from source. The build tool rejects any module whose compiler output
reports \texttt{sorryAx} or an unexpected axiom. The kernel checker \texttt{leanchecker} then replayed the
four terminal modules, and \verb|#print axioms| was run on the final theorem. The build record
lists:
\begin{itemize}
\item the source commit;
\item a digest of all hand-written sources;
\item the hash of the build tool;
\item the printed statement of the theorem and of \textsf{Numerical};
\item the axiom list.
\end{itemize}
Reproduction instructions are in the accompanying release \cite{release}. A full build needs about $110$\,GB of
memory with eight parallel jobs and takes about three hours on $32$ cores.

\subsection{Statements proved separately}\label{supp:separately}
No part of \textsf{Numerical} is proved in Lean (Remark~\ref{rem:outside} of the paper). The release contains a few Lean files
that are not part of the build of the final theorem. Some formalize parts of the arithmetic behind the mass bound
(N1) at class~$36$ and the endpoint bound (N2) at class~$36$, and seven files in the folder of the checking programs
state the integer comparison behind a row of (N9), from which the program for (N9) reads its definitions. None of
these files proves any of (N1)--(N14), the release contains no record of their compilation, and we make no claim
based on them. The statements (N1)--(N14) are hypotheses of the final theorem.

\subsection{Faithfulness of the analytic hypotheses}\label{sec:faithful}
\begin{itemize}
\item \textbf{A1.} The bound $3$ is Deligne's bound for the rank-three hyper-Kloosterman sheaf, and the
normalization by $p^{-1}$ matches Katz \cite[Thm.~4.1.1]{katz-gkm} exactly. The formal statement sums
over triples of units with product $c$, which agrees with the display for $c\ne0$.
\item \textbf{A2.} The formal sum uses the unnormalized sums $S$. Each carries a factor $p^{1/2}$ relative
to the normalized $\Kl_2$ of \cite{fkm-fi}, so Proposition~2 of \cite{fkm-fi}, stated as $8p^{1/2}$,
gives $8p^{3/2}$. The range $t\ne0,-1$ and the case $A=B$ are as in \cite{fkm-fi}.
\item \textbf{A3.} This is the unnormalized form of $|\Kl_4|\le4$.
\item \textbf{A4.} The constants $C_4$, $\Delta_4$ and $p_0$ are existential and are never used numerically.
\end{itemize}

\section{What the numerical support assumes}\label{app:trust}
The checkers verify, in exact rational arithmetic, that the stored enclosures imply the Lean statements
of the fields. They do not re-derive those enclosures. The enclosures and the four
existential fields rest on the following items. Section~\ref{app:errors} gives the argument for each item, in
the subsection named after it.

\begin{enumerate}
\item \textbf{Floating-point kernels.} Binary64 error analysis of the FFT, scatter and dot-product
kernels. This assumes IEEE round-to-nearest and a strict C build. It is used by the outer-image and
middle-group computations (\S\ref{err:fp}).
\item \textbf{Native ball arithmetic.} The ball arithmetic of the $256$-bit native computations,
including the regrouping of the Gram contraction. Exact checks confirm that their inputs equal the Lean
definitions (\S\ref{err:ball}).
\item \textbf{Middle masses.} The Jackson kernel bounds for the middle-group masses, with their unit
round-off budgets (\S\ref{err:jackson}).
\item \textbf{Field-norm transfers.} Transfers between the actual sieve field and its tabulated
approximation: a Cauchy--Schwarz bound in terms of a one-site law perturbation $H=1.10001\cdot10^{-7}$
(\S\ref{err:transfer}).
\item \textbf{Endpoint symmetry.} The endpoint-swap estimate
$\|F-\tau F\|/\|F\|\le2.1\cdot10^{-9}$ (\S\ref{err:swap}).
\item \textbf{Spectral ceiling.} The ceiling $2.314$ for the signed operator on the first two low edges
(\S\ref{err:spectral}).
\item \textbf{One-site domination.} A product of tabulated one-site upper measures dominates the band law on
each middle group (\S\ref{err:bank}).
\item \textbf{Support containment.} The support of each middle group lies in its tabulated gate event
(\S\ref{err:support}).
\item \textbf{Schur prices.} The pointwise Schur prices dominate the Schur weight $\Upsilon$ on each
middle group (\S\ref{err:schur}).
\item \textbf{Region containment.} The regions of the two outer deletion groups lie in the events used by the
computations (\S\ref{err:region}).
\item \textbf{Price identity for the restriction loss.} The stored prices used by the computations for the
restriction loss equal the Lean prices. For the main cutoff computations this identity is checked exactly (\S\ref{err:price}).
\item \textbf{High-edge bins.} The high-edge two-mark computation applies no dyadic-to-true bin factor;
it uses continuum insertion bounds instead (\S\ref{err:highbins}).
\item \textbf{Reuse of stored intermediates.} Several large intermediate results are stored and reused,
with verified hashes, rather than recomputed (\S\ref{err:reuse}).
\item \textbf{Shared code.} The $160$- and $256$-bit computations, used as cross-checks of each other,
share polynomial routines (\S\ref{err:shared}).
\item \textbf{Software.} Correctness of GMP, FLINT, Arb, the C compiler and Python's rational
arithmetic (\S\ref{err:software}).
\end{enumerate}

Items~4, 5 and 7--10 appear in the Lean statement: they are conditions inside the four existential fields
of \textsf{Numerical}. Item~11 is a premise of the computations behind those fields, which are stated
against the Lean prices. Items~1--3, 6 and 12--15 lie inside the computed bounds; item~6, for example,
enters the computed bound of \texttt{lowImage}.

\subsection{The fields of \textsf{Numerical} and their roles}\label{sec:numerical-fields}
Table~\ref{tab:roles} lists the fields of \textsf{Numerical}, which are the statements (N1)--(N14) of
\S\ref{supp:fields}, and their roles in Section~\ref{sec:numerical} of the paper.

\begin{table}[h]\small
\begin{tabular}{@{}p{3.6cm}p{3.6cm}p{5.6cm}@{}}
\toprule
Field & Used for & Status\\
\midrule
\texttt{capMass} (N1) & mass floor; $\mathfrak m(c)$ at nine classes & computed\\
\texttt{pair} (N2) & $\mathfrak p(c)$ at nine classes & computed; exact integer replay\\
\texttt{core}, \texttt{first}, \texttt{last} (N3)--(N5) & $\mathfrak s_i(c)$ at $34$ classes & computed\\
\texttt{debitCore}, \texttt{debitFirst}, \texttt{debitLast} (N6)--(N8) & (\ref{eq:debit-F}) & computed\\
\texttt{highRows} (N9) & $\|D_{23}\|^2$ & computed in exact integers; two input identifications not checked\\
\texttt{lowImage}, \texttt{highImage} (N10), (N11) & $\|\mathbf 1_{\Omega_g}\mathcal AF\|^2$, $g=0,23$ & deduction of the image bound proved in Lean; decomposition computed\\
\texttt{middleRaw} (N12) & $\|D_g\|^2$, $1\le g\le22$ & computed\\
\texttt{middlePair}, \texttt{middleJoint} (N13), (N14) & $\|\mathbf 1_{\Omega_g}\mathcal A^{\mathrm e}F\|^2$ and $\mathcal J_g$, $1\le g\le22$ & deduction proved in Lean; decomposition computed\\
\bottomrule
\end{tabular}
\caption{The fields of \textsf{Numerical} and where they are used.}\label{tab:roles}
\end{table}

Here ``computed'' means supported by a computation with written but not machine-checked error bounds, whose
stored output is re-checked against the field in exact rational arithmetic (Section~\ref{sec:certificate} of the paper); it does not
mean proved. For \texttt{highRows} the program re-derives both sides of each of the $444$ rows exactly from the Lean
sources, but does not check that its one-site moment words and its interior evaluation equal the corresponding
Lean definitions. The final theorem takes every field as a hypothesis.

\section{Error analyses and finite comparisons}\label{app:errors}
This section gives the written arguments behind the items of Section~\ref{app:trust}, one subsection per item.
None of them is checked by Lean or by the checker programs, except where we say so. It is used only to support
\textsf{Numerical}; the deduction of Theorem~\ref{thm:main} from \textsf{Numerical} does not depend on it.

Each subsection has the same form. It opens with a \emph{Claim}, which states exactly what is asserted. The
argument follows. It closes with a \emph{Status}, which says whether the claim is checked by a program or rests on
the written argument. After the notation, we first recall the precise form of the four existential fields, since
several claims are conditions inside them.

\subsection*{Notation}
We use the notation of Sections~\ref{sec:weight} and~\ref{sec:numerical} of the paper: the spline $F$, the deleted parts
$D_g=\mathbf 1_{\Omega_g}F$, $M=\|F\|^2$, the operator $\mathcal A=\mathcal A^{\mathrm s}-\mathcal A^{\mathrm e}$ at the reference
prices, and the Schur weight $\Upsilon$ of Section~\ref{sec:loss}. In
addition:
\begin{itemize}
\item $j_i=\lfloor t_i/\vartheta\rfloor$ is the grid index of site $i$ and $J=\sum_ij_i$, as in
Section~\ref{sec:spline}. A \emph{grid cell} is the set of site totals with a given grid index.
\item $J_*=130964$ is the largest value of $J$ on the support of $F$, and $c_{\min}=45067$ is the least upper grid
index of a cutoff class. We write $\vartheta_\rho=\rho\vartheta$.
\item Below index $c_{\min}$ the grid law of Section~\ref{sec:uncut} and $\nu$ give every grid cell the same
mass. Since $J\le J_*$, at most two sites of a supported configuration have $j_i\ge c_{\min}$.
\item Thresholds and edges are measured, as in Section~\ref{sec:restriction}, in units of $1/2624990$ of $\log R$; we
call this unit a \emph{gate unit}. One grid cell has width $\tau_\vartheta=2624990\,\vartheta\approx21.35$ gate
units. We write $\varkappa$ for an edge.
\item The \emph{dust} of a site below an edge $\varkappa$ is the set of its marks below $\varkappa$.
\item Budgets are measured in units of $10^{-12}M$.
\item The computations do not evaluate $\mathcal AF$. They evaluate the erasure fields of $F$ computed on the grid law,
tabulated at every grid index as binary64 midpoint--radius pairs, and integrate their squares against measures on
the continuum product space. We write $\mathcal A_{\mathrm{tab}}F$, $\mathcal A^{\mathrm s}_{\mathrm{tab}}F$ and
$\mathcal A^{\mathrm e}_{\mathrm{tab}}F$ for these \emph{tabulated fields}: the same formulas as $\mathcal AF$, $\mathcal A^{\mathrm s}F$ and
$\mathcal A^{\mathrm e}F$, with the one-site law of each inserted site replaced by the grid law.
\item A \emph{radial panel} is an interval of values of $J$ inside one knot span of the spline.
\item $\mathsf u=2^{-53}$ is the binary64 unit round-off and $\gamma_n=n\mathsf u/(1-n\mathsf u)$.
\end{itemize}

\subsection*{The four existential fields}
Four fields of \textsf{Numerical} assert the existence of approximating objects. We state them here, because
items 4, 5 and 7--10 of Section~\ref{app:trust} are conditions inside them.

\emph{The two outer groups.} For the low group ($g=0$) and the high group ($g=23$), Lean defines regions
$\mathrm{Reg}_0$ and $\mathrm{Reg}_{23}$ and proves that $\|\mathbf 1_{\Omega_g}\mathcal AF\|^2$ is at most the
integral of $(\mathcal AF)^2$ over $\mathrm{Reg}_g$. For $g=23$ the integral is over mark configurations, against
the corresponding Poisson law. The regions are as follows.
\begin{itemize}
\item $\mathrm{Reg}_0$ is the set where $F\ne0$, $J\ge102{,}994$ and the projected small-dust event of \S\ref{supp:fields}
holds: for some site $i$ with $j_i\le27{,}970$ and some low active edge at position $\mathfrak e$ gate units,
with next active edge $\mathfrak e'$,
$\sum_{k\ne i}\big(2624990((j_k+1)\vartheta-t_k)+\mathrm{dust}_k(\mathfrak e)\big)<2\mathfrak e'$.
\item $\mathrm{Reg}_{23}$ is the set where $F\ne0$, exactly two marks exceed $940{,}000$ gate units and
$J\ge102{,}994$.
\end{itemize}
The fields \texttt{lowImage} and \texttt{highImage} assert that there are a function $Y_g$ and an event
$\Omega^\sharp_g$ with
\[
\mathrm{Reg}_g\subseteq\Omega^\sharp_g,\qquad
\int_{\Omega^\sharp_g}(\mathcal AF-Y_g)^2\le\epsilon_g^2M,\qquad
\int_{\Omega^\sharp_g}Y_g^2\le\mathsf k^{\mathrm{img}}_g\cdot10^{-12}M,
\]
where $\epsilon_0=2.4726961\cdot10^{-7}+5.881\cdot10^{-10}$, $\epsilon_{23}=2.4726961\cdot10^{-7}$,
$\mathsf k^{\mathrm{img}}_0=1{,}196{,}124$ and $\mathsf k^{\mathrm{img}}_{23}=179{,}904{,}296$. In Lean these bounds
are written \lean{RestorationRows.ticks}~$N\cdot M$, where \lean{ticks}~$N=N/10^{12}$.

In the formal proof the regions are \lean{RestorationOuterEnergy.lowRegion} and \lean{highRegion} in
\texttt{TrialRestorationOuterEnergy180.lean}.

\emph{The middle groups.} For each middle group $1\le g\le22$, the field \texttt{middlePair} asserts that there are
a function $Y^{\mathrm e}$, finite measures $\nu^\sharp_g$ and events $\Omega^\sharp_g$ with
\[
\nu^\sharp_g\ge\nu^{39},\quad \{D_g\ne0\}\subseteq\Omega^\sharp_g,\quad
\int(\mathcal A^{\mathrm e}F-Y^{\mathrm e})^2\,d\nu^{39}\le(2.5\cdot10^{-7})^2M,\]\[
\int_{\Omega^\sharp_g}(Y^{\mathrm e})^2\,d\nu^\sharp_g\le\mathsf k^{\mathrm{pair}}_g\cdot10^{-12}M .
\]
The field \texttt{middleJoint} asserts that there are functions $Y^{\mathrm s}$ and $\Upsilon^\sharp_g$ with
\[
\begin{gathered}
\int(\mathcal A^{\mathrm s}F-Y^{\mathrm s})^2\,d\nu^{39}\le(2.5\cdot10^{-7})^2M,\qquad \Upsilon\le\Upsilon^\sharp_g\ \text{on}\ \{D_g\ne0\},\\
2\langle D_g,Y^{\mathrm s}\rangle+\int\Upsilon^\sharp_gD_g^2-0.6865\,\|D_g\|^2\le\mathsf k^{\mathrm{joint}}_g\cdot10^{-12}M .
\end{gathered}
\]
The constants $\mathsf k^{\mathrm{pair}}_g$ and $\mathsf k^{\mathrm{joint}}_g$ are fixed rows in Lean.

\emph{The fields do not strengthen the hypothesis.} Taking $Y_g=\mathcal AF$, $Y^{\mathrm e}=\mathcal A^{\mathrm e}F$, $Y^{\mathrm s}=\mathcal A^{\mathrm s}F$,
$\nu^\sharp_g=\nu^{39}$, $\Upsilon^\sharp_g=\Upsilon$ and the actual supports shows that each field is implied by the corresponding
bound for the actual field. So the decomposition does not strengthen \textsf{Numerical}.

\emph{The witnesses used.} The computations take
$Y_0=\mathcal A_{\mathrm{tab}}F$ with one endpoint obtained by interchange, $Y_{23}=\mathcal A_{\mathrm{tab}}F$,
$Y^{\mathrm e}=\mathcal A^{\mathrm e}_{\mathrm{tab}}F$ and $Y^{\mathrm s}$ equal to $\mathcal A^{\mathrm s}_{\mathrm{tab}}F$ with the last endpoint term replaced by
the interchanged first endpoint term.

\subsection{Floating-point kernels}\label{err:fp}
\claim Every result of the binary64 FFT, scatter and dot-product kernels differs from the exact value by at most
the error bound that the code adds to its enclosure.

\emph{Model.} The FFT, scatter and dot-product kernels behind the outer images, the middle singles and pair terms and
the Jackson masses run in IEEE binary64 with round-to-nearest, gradual underflow, a fixed order of operations and
floating-point contraction disabled. All bounds below are absolute, relative to a sum of magnitudes; the error of a
signed result need not be small compared with the result.

\emph{Fast Fourier transform.} Axes have size at most $8192$, so a two-dimensional transform has at most $24$ radix-two
stages. Each component of each twiddle factor is within $2\mathsf u$ of its exact value; this was checked against Arb
enclosures of the sine and cosine at rational angles for all $8{,}191$ distinct stage rotations. Multiplying $z$ by a
unit twiddle then errs by at most $2\sqrt2\mathsf u|z|$ from the twiddle and
$\sqrt2\gamma_2(1+2\sqrt2\mathsf u)|z|$ from rounding,
and with the butterfly addition a factor $1+12\mathsf u$ per stage covers every path. The code charges
$18\mathsf u$ per stage plus a reserve $8\mathsf u$, which also absorbs the declared relative error of the input. Positive sums of at most $2^{24}$
magnitudes use the factor $1+2^{-28}$.

\emph{Angular products.} For a product of at most $37$ site inputs $m_j$ with absolute errors $\epsilon_j$, put
$h_j=|m_j|+\epsilon_j$. Telescoping gives
$\big|\prod_j\tilde m_j-\prod_jm_j\big|\le\prod_jh_j\sum_j\epsilon_j/h_j$. Multiplicities are integers below
$2^{53}$ and at most $203$ set partitions occur. Charging eight roundings per complex product, $203$ additions and $40$
further operations gives relative rounding at most $\gamma_{8\cdot37+203+40}<2^{-43}$, which the code adds to the
propagated input error. Omitted frequencies are bounded by positive products of the largest absolute input plus its
error, with allowance $2^{-26}$ on reductions of at most $2^{22}$ positive terms.

\emph{Dot products.} The kernel accumulates $\operatorname{Re}(z_1z_2)$ by two real products and a subtraction,
whose magnitudes sum to at most $|z_1||z_2|$. On a block of at most $2048$ nodes the rounding is at most
$\gamma_{4\cdot2048+4}|z_1||z_2|<2^{-39}|z_1||z_2|$. The input radius adds
$\epsilon_1(|z_2|+\epsilon_2)+|z_1|\epsilon_2$, where $\epsilon_1,\epsilon_2$ are the radii of $z_1,z_2$.
Factors $1+2^{-38}$ cover the rounding of each positive block reduction and the accumulation over at most $4096$
blocks, and signed additions between blocks and stages charge the magnitudes of both addends.

\emph{Underflow.} Computing $|z|$ from the squares of its components can underflow; a direct evaluation fails, for
example, on the real number $2^{-538}$. The magnitude routine therefore switches below $2^{-500}$ to an outward sum of
component magnitudes. Above the switch one square is at least $2^{-1000}$, and losing the other changes the result by a
relative amount at most $2^{-74}$. A lost term of size at most $2^{-1022}$, multiplied by every further bound (37 site
bounds $\le4$, multiplicity $2^{53}$, $203$ partitions, endpoint and weight bounds $2^{7}$ and $2^{137}$, $2^{24}$
frequencies) contributes less than $2^{-719}$; the code adds $2^{-700}$ at intermediate angular operations and
$2^{-660}$ in the stage for omitted frequencies. The middle singles and pair computations, the low-image cases and the
high rows use this routine. The ordinary middle Gram matrices use the direct evaluation and receive a separately
proved correction of $2^{-150}$ per entry per signed stage; with at most $16$ stages this is $2^{-146}$ per entry,
added before the radial contraction.

\status This analysis is not machine-checked. A separate program checks only the twiddle calibration against Arb
and the rational budgets; byte-identical reruns show reproducibility, not correctness.

\subsection{Native ball arithmetic}\label{err:ball}
\claim The $160$-bit and $256$-bit computations return intervals that contain the exact per-class values $\mathfrak s_i(c)$
and the exact repricing corrections (fields \texttt{core}, \texttt{first}, \texttt{last}, \texttt{debitCore},
\texttt{debitFirst} and \texttt{debitLast}).

Throughout this subsection $\mathrm{prec}=160$ or $256$ is the significand budget.

\emph{Exact integer products.} Nonnegative polynomials with $n=131033$ coefficients are multiplied as big integers. A
binary64 coefficient $a_i\ge0$ of a polynomial with maximal binary exponent $E$ becomes the digit
$\hat a_i=\lfloor2^{\mathrm{prec}-E}a_i\rfloor<2^{\mathrm{prec}}$, and each digit has at least
$2\,\mathrm{prec}+\lfloor\log_2\min(n_a,n_b)\rfloor+1$ bits. Every
product coefficient is below $2^{2\,\mathrm{prec}}\min(n_a,n_b)$, so the integer product has no carries between digits. Returning the
leading $\min(53,k)$ bits of a $k$-bit digit gives a lower value $p$ of the exact quantized coefficient $q$ with
$p\le q\le(1+2^{-51})p+2^{-1072}$.

\emph{Interval propagation.} A positive polynomial $a$ is enclosed by a polynomial $a^*$ with
$a_i\le a^*_i\le(1+r_a)a_i+\epsilon_a$. With
$s_a=\mathrm{prec}-E_a$, $d_a=\epsilon_a+(1+r_a)\max(2^{-s_a},2^{-1020})$ and $N_a$ an upper bound for $\sum_ia_i$,
\[
(a^*\ast b^*)_j\le(1+r_a)(1+r_b)(q_a\ast q_b)_j+d_a(1+r_b)N_b+d_b(1+r_a)N_a+\min(n_a,n_b)\,d_ad_b .
\]
The code uses a relative allowance $2^{-50}$ for extraction, adds $2^{-1000}$ and expands by $1+2^{-44}$ and one
unit in the last place. An exhaustive check shows that every primitive interval (one-site angular powers of exponent
$0$ to $12$, endpoint products and insertions, at every grid index and all $37$ classes) has $\epsilon=0$ and
$r<2^{-44}$. If $r_a,r_b\le0.01$, a product has factor at most $(1+r_a)(1+r_b)(1+2^{-41})$, and a positive sum or
integer multiple the largest input factor times $1+2^{-41}$. A moment has at most $39$ primitive factors and fewer than
$300$ rounding factors per expanded term (at most $203$ partitions, $202$ additions and $38$ product nodes), so
\[
1+r\le(1+2^{-37})^{39}(1+2^{-41})^{300}<1.000001 ,
\]
which closes the induction. A signed row $x\pm r$ is convolved as the three positive rows $x_+$, $x_-$ and $r$; the
re-centring of a signed sum $z$ errs by at most $2^{-50}(|z|+2^{-1000})$.

\emph{Scalar contraction.} At each grid index a group of at most $m=4096$ terms with signed centres $x_j,y_j$ is
contracted against a moment $k$ (radius $r_k$) and a price $w$ (radius $r_w$). With
$\mathsf M=\sum_j|x_jy_j|$, $\mathsf E=\sum_j[r_{x,j}(|y_j|+r_{y,j})+|x_j|r_{y,j}]$, $\mathsf V=|kw|$ and
$\mathsf R=|w|r_k+r_w(k+r_k)$, the exact enclosure radius is $\mathsf E(\mathsf V+\mathsf R)+\mathsf M\mathsf R$. The
code adds $4(m+64)\mathsf u(\mathsf M+\mathsf E)(\mathsf V+\mathsf R)$, which dominates the forward error $\gamma_{m+40}$ of
every path, inflates the radius by $1+2^{-36}$ and one unit in the last place, and adds $2^{-480}$ per index for
subnormal errors, whose total is below $2^{-600}$. The final sum over groups is exact rational arithmetic.

\emph{Telescoping and regrouping.} Over descending cutoff classes, with prior cumulative field $\Phi'$, increment
$\Delta\Phi$ and prices $p_c$, $p_{\mathrm{prev}}$, the price expansion adds
$p_c\Delta\Phi(2\Phi'+\Delta\Phi)+(p_c-p_{\mathrm{prev}})\Phi'^2$; this is
summation by parts in the maximal mark. The angular contraction groups the assignments of signature positions to sites
by set partitions, with multiplicity the number of placements into distinct interior sites, and sums each endpoint row
over the shape of the other endpoint. That these regroupings reproduce the Lean sum over terms and assignments is a
written argument and is not checked.

\status The interval analysis is a written argument. The program \texttt{check\_worker\_inputs.py} proves exactly that the inputs equal the Lean definitions:
the $8{,}910$ coefficients and $34$ knots, the grid columns of all $37$ classes, every entry of the nine tabulated
erasure-field arrays ($165$ rows by $131{,}033$ indices; each exact Lean increment lies inside the ball, within $31\%$
of the radius increment from the centre) and all prices at every index. It does not check the contraction. The pair
and full-mass arrays are not compared with Lean; the pair is covered by an exact integer replay and the mass by a
separate exact-rational computation.

\subsection{Middle masses}\label{err:jackson}
\claim For each middle group $g$, the tabulated total is an upper bound for $100^{39}\|D_g\|^2$. The field
\texttt{middleRaw} bounds $100^{39}\|D_g\|^2$ by $1.05$ times this tabulated total, rounded up.

\emph{Composition of the total.} For each
cutoff class and group the total takes the smaller of two computed upper bounds. The Jackson kernel below supplies
$80.1\%$ of the total. Gram matrices with an ellipsoid or baseline radial contraction supply the rest; their
positive definiteness is verified in Arb by strict diagonal dominance after congruence, and their contraction radius is
$2^{-146}$ (\S\ref{err:fp}).

\emph{Kernel.} Put $n_1=128$, $n_2=2048$, $m=n_2/4$ and
$\mathrm{Dir}_m(\theta)=\sum_{v=0}^{m-1}e^{2\pi iv\theta}$. A configuration
with true total index $J$ gives the residue $k\bmod n_2$ the weight
\[
\mathrm{Jk}(k,J)=\frac{|\mathrm{Dir}_m((k-J/n_1)/n_2)|^4}{n_2\mathsf c_0},\qquad
\mathsf c_f=\sum_v(m-|v|)_+(m-|f-v|)_+ .
\]
Thus $\mathrm{Jk}\ge0$, its frequencies satisfy $|f|\le1022<n_2/2$, and $\sum_k\mathrm{Jk}(k,J)=1$ for every
integer $J$. Each panel bound is
divided by the capture constant: for all $128$ residues of $J$ modulo $n_1$ and $\beta=38$,
\[
\sum_{|n_1k-J|\le384}\mathrm{Jk}(k,J)\,e^{\beta\vartheta(n_1k-J)}\ \ge\ \frac{8958097510993955}{2^{53}}\approx0.99455,
\]
enclosed in $224$-bit Arb arithmetic. The dust and flag differences are taken from one nonnegative upper one-site
measure (\S\ref{err:bank}), so the accepted angular Gram matrix of each panel is positive semidefinite even after
periodic folding, and residues outside the capture range contribute nonnegative terms. On the captured residues the
spline
lies in the convex hull of the panel's Bernstein controls, so the baseline, centred and ellipsoid bounds dominate its
square; for the ellipsoid, a positive definite $K$ with $K_{ii}=1$ gives $x_i^2\le x^{\mathsf T}K^{-1}x$.

\emph{Phase and arithmetic.} Write $j=n_1k+r$, $s=\operatorname{round}(4r/n_1)$, $\theta=4r/n_1-s\in[-\tfrac12,\tfrac12]$
and $z=e^{-2\pi if/(4n_2)}$. The factor $z^{\theta}$ is the even cosine series in $y=(2-z-z^{-1})/4$ plus
$\theta(z-z^{-1})/2$ times the sine series; both coefficient sequences have modulus at most one and $y<0.147$, so
truncation after degree $22$ errs by at most $1.5(0.147)^{23}/(1-0.147)<1.25\cdot10^{-19}$. The $6{,}528$ resulting
signed taps were reproduced independently, and the largest row sum of their absolute values is below $2.075$. The
$2{,}488{,}335$ site fields agree with $224$-bit Arb values to within $64\mathsf u$ relatively. The signed scatter (at most
$128$, then at most $102$ terms) fits in an allowance of $578\mathsf u$ measured against the absolute site mass times the tap
row norm, so it tolerates full cancellation. The budgets of \S\ref{err:fp} then apply.

\emph{Event.} The event of each group is the one of \S\ref{err:support}; for all $85$ middle edges the next active edge
lies exactly $10{,}000$ gate units higher, which gives the occupied band used by the kernel. An exhaustive replay checked
$78{,}769{,}296$ and $40{,}679{,}424$ gate comparisons for the two groupings used.

\status Written argument, with the finite checks named above. The $32$ Jackson computations were re-executed once and reproduced all $1{,}276$ panels. The ellipsoid
part is computed from stored Gram matrices. The joint charges of \S\ref{err:schur} use the Jackson
totals themselves, without the factor $1.05$.

\subsection{Field-norm transfers}\label{err:transfer}
\claim For every measurable event $E$, the actual field $\mathcal AF$ and its tabulated approximation
$\mathcal A_{\mathrm{tab}}F$ satisfy
$\|\mathbf 1_E(\mathcal AF-\mathcal A_{\mathrm{tab}}F)\|<2.4726961\cdot10^{-7}\,\|F\|$. The precise statement
is displayed below.

\emph{Input.} Let $u_b$ and $v_b$ be the grid and true masses of mark bin $b$ in a grid cell. They agree below index
$c_{\min}$. On common positive bins a separate certificate of per-cell Dickman enclosures gives $|v_b/u_b-1|\le9.3\cdot10^{-6}$
and $\sum_b(v_b-u_b)^2/u_b\le(1.1\cdot10^{-7})^2$, hence
\[
\textstyle\sum_b(v_b-u_b)^2/v_b\le H^2,\qquad H=1.10001\cdot10^{-7}.
\]
The finite enclosures of that certificate are assumptions of this item.

\emph{Precise statement.} For every measurable event $E$,
\[
\frac{\|\mathbf 1_E(\mathcal AF-\mathcal A_{\mathrm{tab}}F)\|}{\|F\|}\le\epsilon_s+\epsilon_p
<2.4726961\cdot10^{-7},\qquad \epsilon_s=1.619885\,H,\quad \epsilon_p=0.314\,(2H+H^2).
\]
Here $\epsilon_s$ bounds the single-site part and $\epsilon_p$ the endpoint part. Both sides use the same grid cells, site totals, angular factors, support and prices; only the bin masses of the
inserted coordinates differ, and they are exact functions on the continuum product space. Arithmetic errors in the
tabulation are covered by \S\S\ref{err:fp}--\ref{err:ball}.

\emph{Single-site part.} A changed insertion has index at least $c_{\min}$, so it leaves a retained index at most
$J_*-c_{\min}=85897$. Every price sector on that range has coefficients $(L_0,0)$, so the reference price is $1$.

At a fixed output configuration apply Cauchy--Schwarz over the $39$ sites and the changed inserted index, whose
weighted lengths total at most $39\vartheta_\rho(J_*-c_{\min}+1)$, and then over the mark bin with weights $v_b$,
which gains the factor $H^2$. Integrate over the output.

At a fixed input at most two sites have $j_i\ge c_{\min}$. With one such site the reverse length is at most
$\vartheta_\rho(J_*+1)$. With two sites $j_i,j_k$ it is at most
$\vartheta_\rho[2(J_*+1)-2J+j_i+j_k]\le2\vartheta_\rho(J_*-c_{\min}+1)$, which also bounds the first
case. Hence the single-site error is at most
\[
\begin{aligned}
\sqrt{39\vartheta_\rho(J_*-c_{\min}+1)\cdot2\vartheta_\rho(J_*-c_{\min}+1)}\,H\,\|F\|
&=\sqrt{78}\,\vartheta_\rho\,(J_*-c_{\min}+1)\,H\,\|F\|\\
&=1.619885\,H\,\|F\|.
\end{aligned}
\]

\emph{Endpoint part.} For a fixed pair of inserted indices, writing $u=v+(u-v)$ at both sites shows that
$(u\otimes u-v\otimes v)/\sqrt{v\otimes v}$ has norm at most $2H+H^2$. At retained index $s$ the triangle of
admissible index pairs times the endpoint multiplier is
\[
\frac{\vartheta_\rho^2(J_*-s+1)(J_*-s+2)}{(0.4999-\vartheta_\rho(s+37))^2}\le0.31304<0.314 ,
\]
since the ratio decreases in $s$. The same fibre Cauchy--Schwarz argument gives the error $0.314(2H+H^2)\|F\|$.

\emph{Use.} With $\epsilon_s=1.78189\cdot10^{-7}$ and $\epsilon_p=6.9081\cdot10^{-8}$, the sum is $2.4727\cdot10^{-7}$.
The outer transfers take $\epsilon_{23}=\epsilon_s+\epsilon_p$ and $\epsilon_0=\epsilon_s+\epsilon_p+5.881\cdot10^{-10}$
(\S\ref{err:swap}). For the middle groups $\epsilon_p\le2.5\cdot10^{-7}$ bounds $\|\mathcal A^{\mathrm e}F-Y^{\mathrm e}\|/\|F\|$, and
$\epsilon_s+5.881\cdot10^{-10}=1.788\cdot10^{-7}\le2.5\cdot10^{-7}$ bounds $\|\mathcal A^{\mathrm s}F-Y^{\mathrm s}\|/\|F\|$. Since the
transfers are stated against the Lean fields, they also assume the price identity of \S\ref{err:price}.

\status Written argument. The checker \texttt{certify\_numerical\_middle.py} reproduces the constants only.

\subsection{Endpoint symmetry}\label{err:swap}
Let $\tau$ exchange the endpoint sites $0$ and $38$.

\claim Under the grid law and under $\nu^{39}$, $\|F-\tau F\|<2.1\cdot10^{-9}\|F\|$.

\emph{Computation.} The cutoff-class restrictions and the support of $F$ are invariant under $\tau$, so $F-\tau F$
comes from the antisymmetric part of the coefficients in the endpoint shapes $(a,b)$. On each of $84$ radial panels the
exact cubic Bernstein controls of the antisymmetric coefficients are formed, and the largest absolute control over the
three possible active components is taken as an envelope. Its square is integrated against the unrestricted positive
site law, which only increases the integral. A panel ending at total radius $R'$ uses the factor
$e^{\beta R'}\prod_ie^{-\beta t_i}\ge1$ with the best of $19$ nonnegative tilts $\beta$; integrals of squared interior
power sums are expanded by set partitions; the $99$ channel norms are combined by Minkowski's inequality; and monotone
factors on groups of eight grid cells take their endpoint values. The result is $100^{39}\|F-\tau F\|^2<2\cdot10^{-16}$.
Any lower bound $100^{39}M>46$ then gives the claim; the floor $94.17312$ of Section~\ref{sec:loss} suffices.

\emph{Operator bound.} Each single-endpoint erasure operator at the reference prices has norm below $0.28$: on a fibre a
positive price is at most one and acts on insertions of length at most $u_*=131072\,\vartheta$, which gives at most
$\rho u_*<0.28$,
and a negative price contributes at most $2/39$. For the tabulated operator, one changed site has forward length at most
$85898\,\vartheta_\rho$ and reverse length at most $130965\,\vartheta_\rho$, so the norm grows by at most
$\vartheta_\rho\sqrt{85898\cdot130965}\,H<0.227H$. Hence $\|\mathcal A_{b,\mathrm{tab}}\|\le0.28(1+H)$.

\emph{Use.} The computations obtain the last-endpoint term from the first by interchange: they use $\tau X_a(F)$ in
place of $X_b(F)$, where $X_a,X_b$ are the tabulated endpoint erasures. By equivariance the error is
$X_b(F-\tau F)$, of norm at most $0.28(1+H)\cdot2.1\cdot10^{-9}\|F\|=5.8800\cdot10^{-10}\|F\|<5.881\cdot10^{-10}\|F\|$.
This enters $\epsilon_0$ and the middle singles transfer (\S\ref{err:transfer}). The high group evaluates both
endpoints and needs no interchange.

\status The norm computation is a finite native computation and the operator bound a written argument; neither is
in Lean.

\subsection{Spectral ceiling}\label{err:spectral}
\claim On the grid space and on $L^2(\nu^{39})$, the spectrum of $\mathcal A$ restricted to the support of $F$
lies in $[-2.314,\,1.0518]$, so $\|\mathcal AF\|\le2.314\|F\|$.

\emph{Upper end.} Put $T=(J_*+39)\vartheta$. On the support the totals of the $39$ sites sum to at most $T$, and the
marginal density of a site total is at most one: for the continuum because $\mathrm{Dk}\le1$, for the grid law
after spreading each cell's mass uniformly over the cell. For a retained configuration let
$R_i=T-\sum_{j\ne i}t_j$ and $w_i=R_i+38t_i$. Then $\sum_iw_i=39T$ and $\int_0^{R_i}dt_i/w_i=\log(39)/38$, so weighted
Cauchy--Schwarz gives $\sum_i\mathcal E_i^*\mathcal E_i\le39T\log(39)/38$ for the erasure operators restricted to the
support \cite[Lemma~2.1]{sharifi182}. Every positive reference price is at most one, so dropping the endpoint part and
the negative prices gives $\mathcal A\le39\rho T\log(39)/38<1.0518$ (with the rational upper bound $3.663562$ for
$\log39$).

\emph{Lower end.} The negative single-prime part is at least $-\int\Upsilon\,\Phi^2\ge-2\|\Phi\|^2$ by the fibre Schur
bound with $\Upsilon\le2$, and the endpoint part is at most $0.3135\|\Phi\|^2$ by the triangle bound of
\S\ref{err:transfer}. Hence $\mathcal A\ge-2.3135>-2.314$.

\emph{Use.} On the first two low edges the conditional probabilities $p_1\le5.36556777\cdot10^{-8}$ and
$p_2<7.14\cdot10^{-15}$ of \S\ref{err:region} hold with weight $(\mathcal AF)^2$, so these edges contribute at most
$(p_1+p_2)\,2.314^2M\le2.874\cdot10^{-7}M$, about $24\%$ of $\mathsf k^{\mathrm{img}}_0$.

\status Written argument. Lean proves the analogous bounds $1.999022$ and $0.3135$ only for the deleted part $D$
(Section~\ref{sec:loss}); it proves neither the upper end nor the bound for $\mathcal AF$.

\subsection{One-site domination}\label{err:bank}
\claim For each middle group the product $\nu^\sharp_g$ of tabulated one-site upper measures satisfies
$\nu^\sharp_g\ge\nu^{39}$.

\emph{One-site law.} Split a site at a positive edge $\varkappa$ and restrict it to a cutoff $c$. By the description
of $\nu$ in Section~\ref{sec:band-law}, the dust below $\varkappa$ has total of density
$\mathrm{Dk}(d/\varkappa)$, and the
marks in $(\varkappa,c]$ form an independent configuration with $n$-mark measure $\frac1{n!}\prod_idu_i/u_i$. Divide $(\varkappa,c]$
into bands $I$, each with a two-bit flag $b(I)$ (an occupied band and a band above the class boundary). For a flag
$f$ let $g_f$ be the density of the total $y$ of the large marks whose flags have union $f$; there is a unit atom at
$y=0$ for the empty configuration. On $y>0$,
\[
y\,g_f(y)=\sum_{I:\,b(I)=f}\mathbf 1_I(y)+\sum_{I,h:\ h\vee b(I)=f}\int_{y-\sup I}^{y-\inf I}g_h(t)\,dt .
\]
To prove it, multiply the $n$-mark integral by $y=\sum_iu_i$; by symmetry each of the $n$ summands contributes equally,
and $u_i\,du_i/u_i=du_i$. All terms are nonnegative, so the exchange of sums is valid. Since every large mark exceeds
$\varkappa$, the identity determines $g_f$ on successive slabs of width $\varkappa$.

\emph{Verification.} Upper and lower step densities were tabulated and checked in exact rational arithmetic. The jump
grid is refined at every knot and every knot translated by a band endpoint; on each resulting interval both sides of
the identity are affine, so one-sided comparisons at the endpoints decide the inequality, and induction over cells of
width at most $\varkappa$ substitutes the bounds already proved. The dust uses
$x\,\mathrm{Dk}(x/\varkappa)=\int_{x-\varkappa}^{x}\mathrm{Dk}(t/\varkappa)\,dt$. All $288$ class and edge windows pass, covering
$926{,}138$ dust cells and $1{,}579{,}564$ affine intervals for each flag. Integration over grid cells rounds outward;
positive fixed-point densities are at least $2^{-96}$, and a relative allowance $2^{-31}$ covers sums of at most $2^{20}$
nonnegative terms. All flag and dust differences are taken from these same nonnegative atoms, so the measure selected
by inclusion--exclusion is a positive measure that dominates the restriction of $\nu^{39}$.

\status Written argument with an exact finite check by a program outside the checker suite; not in Lean.

\subsection{Support containment}\label{err:support}
\claim For each middle group, $\{D_g\ne0\}\subseteq\Omega^\sharp_g$, where $\Omega^\sharp_g$ is defined by the
tabulated gate inequalities used by the computation.

\emph{Argument.} The argument has three steps: a reduction to two prefix minima of the gate table, two strict
inequalities that imply the tests defining $\Omega^\sharp_g$, and the occupied-band flag.

Let a configuration lie in $\Omega_g$, and fix an omitted site $i$ whose test fails at the highest
failed edge $\varkappa$, with retained index sum $j$. The retained total lies in
$[j\tau_\vartheta,(j+38)\tau_\vartheta)$, so it meets at most
two radial buckets. If omitting site $i$ lowers the class of the largest mark, the site carries a mark above the preceding
class boundary $c$, so $j_i\ge c$; the only class changes possible on a failure are $19529\to9764$, $29293\to9764$ and
$29293\to19529$. Put $U=j$ if the class is unchanged and $U=j+c$ otherwise, and let $\Gamma$ be the lowest gate value
at an edge of the group that the retained maximum can reach. The gate table defines two prefix minima $\Gamma_1(U)$ and $\Gamma_2(U)$,
nonincreasing in $U$; whenever the bucket's upper total can exceed $\Gamma$ they satisfy $\Gamma_1(U)\le\Gamma$ and
$\Gamma_2(U)\le\Gamma-\lceil j\tau_\vartheta\rceil$.

A failing omission has retained tail above $\Gamma$ at the failing edge, and
adding back the omitted site contributes at least $j_i\tau_\vartheta$. Let $T'$ be the full tail at the first edge of
the group, $d^{+}$ an upper bound for the total of the omitted site's dust below that edge, and $J_-\le J\le J_+$.
Then
\[
T'>\Gamma_1(J_+),\qquad T'+d^{+}>\lfloor J_-\tau_\vartheta\rfloor+\Gamma_2(J_+),
\]
and these imply the rounded tail tests that define $\Omega^\sharp_g$. Every failing omission has $j_i\le27970$, so
the maximal dust over eligible sites includes it.

Finally, some retained mark lies in $(\varkappa,\varkappa']$, where $\varkappa'=\varkappa+10{,}000$ is the next
active edge. Otherwise the retained tail would be the same at $\varkappa'$ and, since gates do not increase, the
test would also fail at $\varkappa'$, contrary to the choice of $\varkappa$. This gives the occupied-band flag.

\emph{Finite check.} An exhaustive replay compared $40{,}679{,}424$ bucket and group cases over $3{,}359{,}637$
retained class and index pairs with the gate table, covered all $172$ active edges, and checked that higher edges are
empty.

\status Written argument. Lean proves the deduction of both strict inequalities from a failed test
(\texttt{TrialPhysicalProjection180.lean}). The replay is a program outside the checker suite and is not in Lean.

\subsection{Schur prices}\label{err:schur}
\claim On $\{D_g\ne0\}$ the Schur weight satisfies $\Upsilon\le\Upsilon^\sharp_g$, where $\Upsilon^\sharp_g$ is a price computed from the
panel and the retained cutoff class.

\emph{Argument.} For a retained cutoff class $c$, retained index $r$ and support ceiling $L_c$, put
$z(c,r)=39\rho\vartheta(L_c-r+1)\,p_-(c,r)$, where $p_-$ is the negative part of the reference price; the fibre Schur
bound makes $\Upsilon$ the average over the $39$ sites of $z(c_i,r_i)$. Suppose the true maximal mark lies in
$(a,b]\vartheta$ and $J\le v$. All but at most one retained class equal the full class. Let $\mathsf M$ bound $z$ on
the classes meeting $(a,b]\vartheta$ at $r\le v$. If omitting the maximum changes the class, the omitted site has index
at least $a$, so $r\le v-a$; let $\mathsf E$ bound $z$ on all classes up to the one containing $b\vartheta$ at
$r\le v-a$. Then $\Upsilon\le(38\mathsf M+\max(\mathsf M,\mathsf E))/39$ on the panel, and this is $\Upsilon^\sharp_g$. Each
proposed bound is checked by exact integer quadratic minimization, with each price polynomial clipped to its domain but
keeping its insertion length.

\status Written argument with an exact check outside the checker suite. Lean proves only the uniform bound
$\Upsilon\le1.999022$, whereas the computed charges rely on the pointwise prices $\Upsilon^\sharp_g$, whose Schur terms amount to
about $0.6$ of the group masses. The joint charge also uses the Jackson totals of \S\ref{err:jackson} without the factor $1.05$, so
\texttt{middleJoint} relies on those totals and not only on \texttt{middleRaw}.

\subsection{Region containment}\label{err:region}
\claim $\mathrm{Reg}_0\subseteq\Omega^\sharp_0$ and $\mathrm{Reg}_{23}\subseteq\Omega^\sharp_{23}$, and the conditional bounds used on the
low edges hold.

\emph{Constancy on product pieces.} The $44$ fine classes group into $37$ price classes, within which the support
ceiling, the spline component and the price sectors agree (an exact comparison of integer arrays). Hence $F$ and
$\mathcal AF$ depend only on the $39$ grid indices and the price class of each site. Condition on these data. The
site laws stay independent; at least $37$ sites have index below $c_{\min}$, their marks lie below the first class boundary,
and the deficit of each such total from the top of its cell is uniform on $[0,\tau_\vartheta]$.

\emph{Low edges.} At a low edge $\varkappa$ with successor $\varkappa'$, the gate is at least the class radius
minus $2\varkappa'$, and the radius dominates $(j+38)\tau_\vartheta$. So a failure forces the sum over the $38$
retained sites of the cell deficit plus the total of the dust below $\varkappa$ to be less than $2\varkappa'$.

Given a total $s\ge\varkappa$, the total $d$ of the dust below $\varkappa$ has conditional density
$\mathrm{Dk}(d/\varkappa)\,\omega_{\mathrm B}((s-d)/\varkappa)/\varkappa$ for $d<s$ and possibly an atom at
$d=s$, where $\omega_{\mathrm B}$ is Buchstab's function. Since $\mathrm{Dk},\omega_{\mathrm B}\le1$, it is
stochastically larger than a uniform variable on $[0,\varkappa]$. We write $d_\varkappa$ for this total.
\begin{itemize}
\item $\varkappa=1$, $\varkappa'=100$. Each deficit plus dust dominates $\min(\tau_\vartheta,X_i+Y_i)$ with
$X_i,Y_i$ independent and uniform on $[0,\tau_\vartheta]$ and $[0,1]$. A failure needs the $36$ smallest of $37$ such values to sum to at most $200$. Discretizing
in steps of $1/32$ and grouping the largest value gives $p_1\le5.36556777\cdot10^{-8}$.
\item $\varkappa=100$, $\varkappa'=300$. With $\lambda=43/200$, each regular site has
$\mathbb E\,e^{-\lambda(X+d_\varkappa)}\le\max\{e^{-\lambda\tau_\vartheta},1/(100\lambda^2\tau_\vartheta)\}$, and a union bound over the $37$
possible omissions gives $p_2\le37e^{600\lambda}\max\{\cdots\}^{36}<7.14\cdot10^{-15}$.
\item The $12$ edges from $300$ to $80{,}000$ use the one-site Laplace transform
$\exp(E_1(s\varkappa)-E_1((s+\lambda)\varkappa))/(s+\lambda)$, the bound $\omega_{\mathrm B}(x)\le0.57$ for
$x\ge2$, the replacement of each
transform $v_j$ by $\max(u',v_j)$ at total cost $39e^{2\lambda\varkappa'}/u'$, and the factor $(1.000003698086)^2$ for the
at most two sites whose bin masses differ (\S\ref{err:highbins}).
\end{itemize}
These bounds hold on every product piece, so they hold with weight $F^2$ and with weight $(\mathcal AF)^2$.

\emph{High edges.} At and above $940{,}000$ gate units the threshold exceeds every single retained mark, so a failure
needs two marks above the cutoff; the full total on the support is below three times the cutoff, so there are exactly
two. Lean proves that the square of the sum of the tagged single-site fields is at most twice the squared field of each
site carrying one mark plus the squared field of a site carrying both (\texttt{TrialHighTagEnergy180.lean}). This gives
the recombination $\big(\sum\sqrt{U_{r0}}+\sqrt{\sum(2U_{r1}+U_{r2})}+\sqrt{P'}\big)^2$ with multiplicities $37,1,1$
over the interior, first and last roles, where $U_{rk}$ is the computed squared field with $k$ marks at the erased site
and $P'$ the endpoint-pair term.

\status Lean proves the reduction to $\mathrm{Reg}_0$ and $\mathrm{Reg}_{23}$ and the multiplicities. The containments, the constancy
on product pieces and the conditional dust laws are written arguments.

\subsection{Price identity for the restriction loss}\label{err:price}
\claim The stored prices used by the computations for the restriction loss equal the Lean prices of the labels,
the endpoint multiplier and $\rho$.

\emph{Why it is needed.} The transfer conditions compare the tabulated fields with the Lean fields, whose
definitions use the Lean prices of the labels, the endpoint multiplier and $\rho$. They therefore presuppose the
claim.

\status For the main cutoff computations, \texttt{check\_worker\_inputs.py} proves the
identity exactly at every index of all $37$ classes: every exact Lean price, price jump, repricing-correction price
and endpoint multiplier lies inside the computation's ball, at most $0.74$ of the radius from the centre. No such
check exists for the computations for the restriction loss; there the identity is an assumption.

\subsection{High-edge bins}\label{err:highbins}
\claim The mark measures tabulated by the high two-mark computation are the continuum insertion bounds proved in
Lean, so that computation needs no factor for the ratio of true to grid bin mass.

\emph{Context.} The low-image computations multiply by $(1.000003698086)^2$, the upper ratio of true to grid bin mass
at the at most two sites with index at least $c_{\min}$. The high two-mark computation applies no such factor.
Instead its mark measures are meant to be the continuum insertion bounds proved in Lean.

\emph{The bounds.} For one mark in a band $(a\vartheta,b\vartheta]$ the grid
cell of index $j$ has mass at most $\vartheta\min(b-a,(j+1-a)_+)/a$ (\texttt{TrialOneTagCell180.lean}). For two marks in
bands of widths $w,w'$ with lower ends $a,a'$, and $z=(H'-a-a')_+$ for a cell $[L',H')$, the admissible area is at most
$\min(ww',z^2/2,wz,w'z)$ and the product measure at most this area divided by $aa'$; for two marks on one site in the
same band the cell mass is at most $(H'-L')_+$ times the area divided by $2a^2$ (\texttt{TrialHarmonicTagArea180.lean},
\texttt{TrialTwoTagCell180.lean}).

\status The bounds are proved in Lean. That the computation's tabulated arrays are these bounds is cross-checked
only by an exact external check of $4{,}714{,}740$ retained and $261{,}930$ erased-site comparisons over nine
geometries and $130{,}965$ indices; it is not proved in Lean.

\subsection{Reuse of stored intermediates}\label{err:reuse}
\claim The stored intermediate results listed below are the outputs of the computations that produced them.

\emph{The stored results.} The exact-rational mass computation behind \texttt{capMass} uses stored $256$-bit directed angular intermediates;
three groups of class $36$ were also recomputed from the original inputs. The $286$ middle singles and $286$ middle
pair computations, the $216$ low-image cases and the $28$ high rows enter through stored results with checked hashes
and manifests; the checker programs do not re-execute them. The ellipsoid part of the middle masses is computed from
stored Gram matrices (\S\ref{err:jackson}).

\status Assumption. The hashes and manifests are checked by program; the stored computations are not re-executed,
apart from the three groups of class $36$ named above.

\subsection{Shared code}\label{err:shared}
\claim No field relies on the agreement of the $160$-bit and $256$-bit computations as an independent check of the
polynomial routines that they share. Each field rests on the sources named below.

\emph{The sources.} The $160$-bit and $256$-bit computations share polynomial routines, so their agreement is not an
independent check of those routines. The $160$-bit mass enclosures at classes $7$, $15$ and $36$ are too wide for the targets and serve only
as a cross-check; \texttt{capMass} rests on the exact-rational mass computation and the $256$-bit run. The fields
\texttt{core}, \texttt{first}, \texttt{last}, \texttt{debitCore}, \texttt{debitFirst} and \texttt{debitLast} hold against the $256$-bit enclosures alone. The endpoint
pair has an independent exact integer replay, which reproduced classes $78{,}116$ and $65{,}536$ bit for bit.

\status Disclosure of a dependence. The shared routines themselves are not independently checked.

\subsection{Software}\label{err:software}
\claim The following software is correct: GMP, FLINT and python-flint, Arb, the C compiler with strict
floating-point semantics (no contraction, gradual underflow), and Python's \texttt{fractions} module.

\status Assumption. The computations rely on it and do not check it.

\section{Coverage of the parameter choices}\label{sec:routes}
This section completes Sections~\ref{sec:bilinear} and~\ref{sec:typeIII} of the paper. It records which bilinear and Type~III estimates cover the parameter choices of the
thirteen minorants. All the estimates are imported; what is checked here is that their parameter conditions
hold at every parameter choice. Table~\ref{tab:choices} gives the counts, which are produced by the program
\texttt{check\_distribution\_routes.py} of the release \cite{release}.

\begin{table}[h]\small
\begin{tabular}{@{}lr@{\qquad\qquad}lr@{}}
\toprule
\multicolumn{2}{@{}l}{\emph{By function}} & \multicolumn{2}{l}{\emph{By hypotheses needed for Type~III}}\\
\midrule
sharp minorant $f_0$ & $2{,}942$ & A1--A3 suffice & $16{,}243$\\
higher minorants $f_1,\dots,f_{12}$ & $18{,}821$ & A4 needed & $5{,}520$\\
total & $21{,}763$ & total & $21{,}763$\\
\bottomrule
\end{tabular}
\caption{Parameter choices on the dense bands of the thirteen minorants. The $21{,}763$ choices lie in $8{,}563$
combinations of function and endpoint.}\label{tab:choices}
\end{table}

Each parameter choice is covered by a bilinear estimate and a Type~III estimate. Table~\ref{tab:routes} shows how
the choices are distributed over the available estimates.

\begin{table}[h]\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Bilinear estimate & \multicolumn{3}{c}{Type~III estimate}\\
\cmidrule(l){2-4}
 & as in \cite{polymath8a} & as in \cite{astra31} & residual-length extension\\
\midrule
Bilinear range of \cite[Prop.~2.16]{openai186} (I10) & 13{,}029 & 3{,}149 & 0\\
Incidence estimate (I6) & 1{,}772 & 3{,}358 & 455\\
\bottomrule
\end{tabular}
\caption{The $21{,}763$ parameter choices by bilinear estimate (rows) and Type~III estimate
(columns).}\label{tab:routes}
\end{table}

\emph{Reading the columns.} The column ``as in \cite{polymath8a}'' counts the $14{,}801$ parameter choices that
satisfy the literal Polymath Type~III criterion. The sampled Type~III theorem of \cite{openai186} (item I11), which
uses only A1 and A2, covers $1{,}442$ further choices from the other two columns. In total $16{,}243$ choices need
only A1--A3, and the remaining $5{,}520$ need A4.

\emph{First row.} This row uses the order-one and order-two bilinear ranges of \cite{openai186}, with its
upper-band guard. A modulus that is densely divisible to order three is also eligible for the lower orders.

\emph{Second row.} This row uses the incidence Type~II estimate (item I6: Theorem~2.1 and Corollary~9.3 of the
incidence companion of \cite{sharifi182}), whose secondary family follows from the rank-four bound A3
\cite{deligne-weil2,katz-gkm}. A bilinear factor has exponent between $\theta_-=a-10^{-10}$ and $\tfrac12$. The
incidence estimate covers the factors with exponent in $[\theta_-,\theta_+]$ and the bilinear range of
\cite{polymath8a} those with exponent in $[\theta_+,\tfrac12]$; we call $\theta_+$ the \emph{crossover exponent}.
It is tabulated for each of the $5{,}585$ incidence choices, and equals $0.46$ for all of them. The two ranges
overlap if
\[
\tfrac14+14\varpi+4\delta+100\varepsilon_{\mathrm d}<\theta_+ ,
\]
where $\varepsilon_{\mathrm d}>0$ is the loss of exponent in the dispersion argument of item I6; it may be chosen
after the other parameters, and we take $\varepsilon_{\mathrm d}<10^{-120}$. The two estimates are joined after
checking this condition, the large-scale condition $68\varpi+20\delta<1$ and the conditions (I6) of the incidence
estimate. The composition has A3 as its only analytic premise.

\emph{Two routes.} Two theorems cover the parameter choices. The quantity $\sigma_*$ is that of
Section~\ref{sec:typeIII} of the paper.
\begin{itemize}
\item \emph{Classical route.} At $(\varpi+10^{-14},\delta+10^{-14})$, exactly $16{,}243$ of the $21{,}763$
choices satisfy the lower bound on $\sigma_*$ required by the sampled theorem of \cite{openai186} (item I11). That
theorem uses only A1 and A2: the bound for the normalized $\Kl_3$, and the correlation of two unnormalized
Kloosterman sums.
\item \emph{Route through A4.} Put $v=\max\big(\varpi+10^{-14},(1-2\delta)/108+10^{-14}\big)$. All $21{,}763$
choices satisfy the strict switching condition $108v+2\delta>1$ and both bounds on $\sigma_*$ of the sampled
theorem of \cite{sharifi182-lean} (item I12). The least excess of $\sigma_*$ over $1/30+56v/15+4\delta/15$ is
$128989997/(75\cdot10^{12})$. That theorem takes A4 as its local input. It covers the remaining $5{,}520$ choices,
including the $455$ that need the residual-length extension.
\end{itemize}

\section{Proofs of the new analytic steps}\label{sec:proofs}
This section proves the steps that Sections~\ref{sec:upper} and~\ref{sec:numerical} of the paper state with a reference here: the covers, the
divisor-restricted moment estimate and the radial slices behind the upper bound (\ref{eq:signed-column}) of the paper (\S\S\ref{pf:covers}--\ref{pf:slices}), the
perturbation lemma that transfers the grid quotient to $\nu$ (\S\ref{pf:transfer}), the transfer of the repricing
correction (\S\ref{pf:debit}), and the two Schur estimates for the deleted part (\S\ref{pf:schur}). Each step is
also formalised (Table~\ref{tab:concordance}); the finite checks named below are done in Lean by kernel
evaluation. Throughout, $i$ is a fixed shift, $\Lambda_x=(\phi(W)/W)\log x$, $\Lambda_R=\rho\Lambda_x$ and
$\mathfrak P_x=x/(W\Lambda_x\Lambda_R^{38})$, as in the paper.

\subsection{The covers}\label{pf:covers}
Let $\chi$ be one of the $25$ events or $48$ resources other than the prime event and the prime resource. A
\emph{cover} of $\chi$ is a finite family of pairs $(\mathcal M_t,\mathsf w_t)$, where $\mathcal M_t$ is a set of
integers each of which is a prime at least $x^{\xi_0}$ or a product of two such primes, for a fixed $\xi_0>0.1668$, and
$\mathsf w_t\ge0$, such that
\begin{equation}\label{eq:cover}
\chi(n')\le\sum_t\mathsf w_t\,\#\{m\in\mathcal M_t:\ m\mid n'\}\qquad\text{for all integers }n'\in[x,x^{1+10^{-6}}].
\end{equation}
Since $\xi_0>0.1668$, every $m$ is coprime to $W$ and to the carrier. A resource is a nonnegative combination of
events, so a nonnegative combination of covers of events covers it; it suffices to treat the events. In the
following, $a=a_k$ is the cutoff of the level concerned and exponents are logarithms to base $x$.

\emph{Five-prime events.} Let $n'=p_1\cdots p_5$ with $p_1<\dots<p_5$ and $p_4p_5<x^{a}$. Then
$p_1\ge n'/(p_4p_5)^2>x^{1-2a}$, so every exponent lies in $[\ell,a)$ with $\ell=1-2a$. Divide this range into bins
of width $\omega=(5a-2)/108$ with edges $e_\iota=\ell+\iota\omega$, $0\le\iota<72$. The bin indices $d_0\le\dots\le d_4$
of the five primes satisfy $211\le\sum d_j\le216$ (from $x\le n'\le x^{1+10^{-6}}$) and $d_3+d_4\le108$ (from
$p_4p_5<x^{a}$); for a level increment, where $p_4p_5\ge x^{a_{k-1}}$, also $d_3+d_4\ge103$, using
$2\ell+104\omega\le a_{k-1}$. For each pair of bins $\iota\le\iota'$ let $\mathcal M_{\iota\iota'}$ be the set of
products $pq$ of primes $p<q$ in the bins $\iota$, $\iota'$ with $pq<x^{a}$, with an integer weight
$c(\iota,\iota')\ge0$ from a stored table (three tables: the original event, the full events and the increments).
The finite check is
\[
24\le\sum_{0\le j<j'\le4}c(d_j,d_{j'})\qquad\text{for every admissible bin vector }(d_0,\dots,d_4),
\]
over $79{,}786$ vectors for each of the first two tables and $53{,}602$ for the increment table. The ten products
$p_jp_{j'}$ are distinct divisors of $n'$, each less than $p_4p_5<x^{a}$ and so in the set of its pair of bins.
Hence the right side of \eqref{eq:cover} is at least $24=\chi(n')$.

The reciprocal mass of the cover is bounded by the prime number theorem in the form
$\sum_{x^{u}\le p<x^{u+\omega}}1/p\to\log((u+\omega)/u)\le\omega/u$, applied uniformly to the finitely many bins:
\[
\limsup_{x\to\infty}\sum_{m\in\mathcal M_{\iota\iota'}}\frac1m\le
\frac{\mathrm{area}\{(u,v)\in[e_\iota,e_\iota+\omega)\times[e_{\iota'},e_{\iota'}+\omega):u+v<a\}}{e_\iota e_{\iota'}\,(1+\mathbf 1_{\iota=\iota'})} .
\]

\emph{Triples.} Let $n'=pqr\le x^{1+\mathsf{pad}}$ be a product of three primes in the event, $\chi(n')=2$, and put
$\mathsf b=9379/25000$ and $\mathrm{hinge}(u)=2(\mathsf b-u)_+/(3\mathsf b-1-\mathsf{pad})$. Then
\[
\sum_{\ell\mid n'}\mathrm{hinge}(\log_x\ell)\ge\frac{2\big(3\mathsf b-(\log_xp+\log_xq+\log_xr)\big)}{3\mathsf b-1-\mathsf{pad}}\ge2 .
\]
The cover uses single primes $\ell$ in $10{,}000$ bins of the exponent range of the event up to $\mathsf b$, with the
weight of each bin the value of the hinge at its lower end. Its reciprocal mass tends to at most
$\frac{2}{3\mathsf b-1-\mathsf{pad}}\big(\mathsf b\log(U/L)-(U-L)\big)$ for an exponent range $[L,U]$.

\emph{Increments of the five-prime events at levels $k\ge1$.} Here $x^{a_{k-1}}\le p_4p_5<x^{a_k}$, and the cover is
$\mathcal M=\{m=pq:\ p<q\ \text{primes}\ge x^{\xi_0},\ x^{a_{k-1}}\le m\le x^{a_k}\}$ with weight $24$; the closed band
contains $p_4p_5$. By the prime number theorem the reciprocal mass tends to
$\int_{a_{k-1}}^{a_k}\log((s-\xi_0)/\xi_0)\,ds/s\le(a_k-a_{k-1})\log((a_k-\xi_0)/\xi_0)/a_{k-1}$, the equality edge
$m=x^{a_{k-1}}$ contributing $O(x^{-a_{k-1}})$. The increment at level $0$ uses the increment table above, and the
increments of the triples use bands for their two largest primes in the same way.

\emph{Size.} Every cover has $\sum_t\mathsf w_t\#\mathcal M_t\le x^{\mathsf s}$, where $\mathsf s$ is the largest
exponent of an element of the cover, and a bounded reciprocal mass.

\subsection{The divisor-restricted moment estimate}\label{pf:moment}
Let $q$ be the carrier. An \emph{auxiliary array} is a function $u$ on divisors of $q$, supported on $a\le x^{\zeta}$,
with $|u_a|\le\mathsf N\Lambda_x^{-1}$; a \emph{retained array} is a function $z$ on $38$-tuples of divisors of $q$ with
squarefree product at most $x^{r}$ and $|z_{\mathbf t}|\le\mathsf M\Lambda_R^{-38}$. Write $\lambda(u)$, $\lambda(z)$ for
the sieve coefficients of Section~\ref{sec:amplitude} of the paper built from them (with one coordinate, at site $i$, and with the $38$
coordinates $j\ne i$), and
\[
\Psi_{u,z}(n)=\Big(\sum_{e\mid n+h_i}\lambda_e(u)\Big)\Big(\sum_{d_j\mid n+h_j\,(j\ne i)}\lambda_{\mathbf d}(z)\Big).
\]
Put $\mathcal H(u,u')=\sum_au_au'_a/\phi(a)$ and $\mathcal H(z,z')=\sum_{\mathbf t}z_{\mathbf t}z'_{\mathbf t}/\prod_j\phi(t_j)$.

\begin{theorem}\label{thm:marked-moment}
Let $\mathsf s\ge0$, $\mathsf K,\mathsf M,\mathsf N\ge0$ and $r,r',\zeta,\zeta'>0$ with $\mathsf s+2(r+\zeta)<1$ and
$\mathsf s+2(r'+\zeta')<1$ be fixed, and let $\varepsilon>0$. For all large $x$ the following holds for all
arrays $(u,z)$ with parameters $(\zeta,r)$ and $(u',z')$ with parameters $(\zeta',r')$, all finite sets $S$ of positive
integers coprime to $Wq$ with weights $\mathsf w_m\ge0$, $\sum_{m\in S}\mathsf w_m\le x^{\mathsf s}$ and
$\mathrm{mass}(S)=\sum_{m\in S}\mathsf w_m/m\le\mathsf K$, and all residues $b$:
\[
\Big|\sum_{m\in S}\mathsf w_m\!\!\sum_{\substack{n\in I_x,\ n\equiv b\,(W)\\ m\mid n+h_i}}\!\!\Psi_{u,z}(n)\Psi_{u',z'}(n)
-\mathrm{mass}(S)\,\frac xW\,\mathcal H(u,u')\,\mathcal H(z,z')\Big|\le\varepsilon\,\mathfrak P_x .
\]
\end{theorem}

\begin{proof}
\emph{Step 1: one modulus $m$.} Expand both factors. A term is indexed by $e,e'\mid q$ and tuples $\mathbf d,\mathbf d'$
of divisors of $q$, and counts the $n\in I_x$ with $n\equiv b\ (W)$, $m\mid n+h_i$, $[e,e']\mid n+h_i$ and
$[d_j,d'_j]\mid n+h_j$ for $j\ne i$. If a prime $p\mid q$ divides two of the moduli at different sites, it divides a
difference $h_j-h_k$ and hence $W$, which is impossible as $(q,W)=1$; such terms are empty. Otherwise all the moduli
are pairwise coprime, coprime to $W$, and coprime to $m$ since $(m,q)=1$. By the Chinese remainder theorem the
conditions define one residue class modulo $Wm[e,e']\prod_j[d_j,d'_j]$, and the count is
$x/(Wm[e,e']\prod_j[d_j,d'_j])+O(1)$. Hence
\[
\sum_{\substack{n\in I_x,\ n\equiv b\,(W)\\ m\mid n+h_i}}\Psi_{u,z}\Psi_{u',z'}=\frac x{Wm}\,\mathsf U+O\big(\|\lambda(u)\|_1\|\lambda(z)\|_1\,\|\lambda(u')\|_1\|\lambda(z')\|_1\big),
\]
where $\mathsf U$, the sum of the coefficient products over the coprime terms divided by
$[e,e']\prod_j[d_j,d'_j]$, does not depend on $m$ or $b$.

\emph{Step 2: summing over the cover.} Multiplying by $\mathsf w_m$ and summing, the main terms give
$\mathrm{mass}(S)(x/W)\mathsf U$ exactly, and the error is at most $x^{\mathsf s}$ times the product of the four
$\ell^1$ norms. The coefficients satisfy $|\lambda_{\mathbf d}|\ll\mathsf M(\log x)^{O(1)}$ and are
supported on $\prod_jd_j\le x^{r}$, and similarly for $u$, so the product of the four norms is
$\ll x^{(r+\zeta)+(r'+\zeta')}(\log x)^{O(1)}$. Since $\mathsf s+(r+\zeta)+(r'+\zeta')<1$, this is
$o(x/(\log x)^{C})$ for every $C$, hence $o(\mathfrak P_x)$, uniformly in the arrays and the cover. This is the only use
of the radius condition.

\emph{Step 3: the main term.} $\mathsf U$ is the main term of a $39$-site Selberg square in which site $i$ carries
the one-coordinate arrays $u,u'$ and the other sites carry $z,z'$. The standard diagonalisation
\cite[Lemma~5.1]{maynard2015}, \cite[Proposition~3.10]{openai186} gives
$\mathsf U=\mathcal H(u,u')\mathcal H(z,z')+O\big(\mathsf N^2\mathsf M^2\Lambda_x^{-1}\Lambda_R^{-38}\,\eta(w)\big)$ with
$\eta(w)\ll\sum_{p>w}p^{-2}\to0$: the cross conditions between distinct sites, and between site $i$ and the others,
change the local factor at a prime $p>w$ by $1+O(p^{-2})$. Multiplying by $\mathrm{mass}(S)\le\mathsf K$ and $x/W$,
this error is $\ll\mathsf K\,\eta(w)\,\mathfrak P_x=o(\mathfrak P_x)$, again uniformly.
\end{proof}

\emph{Application.} Let $\chi$ have a cover \eqref{eq:cover} with all elements at least $x^{\xi_0}$, and let
$0<\zeta<\xi_0$. The sharp auxiliary weight $L_\zeta(n')=\sum_{e\mid n'}\lambda^{(\zeta)}_e$ of item I5 equals $1$
whenever $n'$ has no prime factor below $x^{\zeta}$, so $L_\zeta(n+h_i)=1$ whenever $\chi(n+h_i)\ne0$. Hence, for every
$n$ and every amplitude $V(n)$ built from a retained array,
\[
\chi(n+h_i)V(n)^2\le\sum_t\mathsf w_t\sum_{m\in\mathcal M_t,\ m\mid n+h_i}\big(L_\zeta(n+h_i)V(n)\big)^2 ;
\]
on the support of $\chi$ this is \eqref{eq:cover}, and elsewhere the left side is $0$. Theorem~\ref{thm:marked-moment}
evaluates the sum of the right side over $n$. With $\Lambda_x\mathcal H(u,u)\to1/\zeta$ for the sharp weight (item I5)
and $\Lambda_R^{38}\mathcal H(z,z)\to\int(\mathcal E_i\Phi)^2\,d\nu^{38}$ for a retained array sampled from a profile
(item I2), the normalized limit superior is at most $\limsup\mathrm{mass}/\zeta$ times the energy. The radius condition
$\mathsf s+2(r+\zeta)<1$ and $\zeta<\xi_0$ determine the largest admissible $\zeta$; the formal proof takes $10^{-4}$ less.
For signed combinations of labels the same theorem with two different arrays gives cross terms with factor
$\mathcal H(z,z')=o(\Lambda_R^{-38})$ when $z,z'$ have disjoint supports.

\subsection{The prime event}\label{pf:slices}
For $\chi=\chi_{\mathrm P}$ take the trivial cover $S=\{1\}$, $\mathsf w_1=1$, $\mathsf s=0$. A prime $n+h_i\ge x$ has no
prime factor below $x^{\zeta}$ for any $\zeta<1$, so the auxiliary weight is $1$ there. Split the retained
configurations into the $5{,}603$ radial slices $[k/20000,(k+1)/20000)$ of the retained radius, and on the slice
with upper end $r_k=(k+1)/20000$ use the auxiliary radius $\zeta_k=0.49995-r_k$; then $2(r_k+\zeta_k)=0.9999<1$.
Distinct slices have disjoint supports, so by Theorem~\ref{thm:marked-moment} the cross terms vanish in the limit and
the slice $k$ contributes $\zeta_k^{-1}$ times its energy. On slice $k$ every retained radius $\xi$ satisfies
$\xi\ge k/20000=r_k-1/20000$, so
\[
\frac1{\zeta_k}=\frac1{0.49995-r_k}\le\frac1{0.49995-(\xi+0.00005)}=\frac1{0.4999-\xi} .
\]
Summing over the slices gives the weight $1/(0.4999-\xi)$, that is, the weighted energy $U_{i,s}$; the slack
$0.00005$ is exactly one slice width.

\subsection{The perturbation lemma for the grid quotient}\label{pf:transfer}
\begin{theorem}\label{thm:drift}
Let $J$ be a self-adjoint operator of norm at most $1$, let $U,V$ be operators with $\|U\|,\|V\|\le\mathsf s$ and
$\|U-V\|\le\mathsf s\,e$, and let $x,y$ be unit vectors with $\|x-y\|\le\delta$. Then
$|\langle Uy,JUy\rangle-\langle Vx,JVx\rangle|\le2\mathsf s^2(\delta+e)$.
\end{theorem}

\begin{proof}
$\|Uy-Vx\|\le\|U(y-x)\|+\|(U-V)x\|\le\mathsf s(\delta+e)$, and for $\alpha=Uy$, $\beta=Vx$,
$|\langle\alpha,J\alpha\rangle-\langle\beta,J\beta\rangle|=|\langle\alpha-\beta,J\alpha\rangle+\langle\beta,J(\alpha-\beta)\rangle|\le(\|\alpha\|+\|\beta\|)\|\alpha-\beta\|\le2\mathsf s\cdot\mathsf s(\delta+e)$.
\end{proof}

\emph{Setting.} The spline $F$, the prices and the endpoint multiplier depend on a configuration only through the
\emph{state} of each site: its grid index and the flags that determine the cutoff class. Let $\Sigma$ be the finite
set of one-site states, $v$ the image of $\nu$ on $\Sigma$ (the true law) and $u$ the grid law. For a law $\mu$ on
$\Sigma$ put $\mathbf x_\mu(X)=F(X)\prod_{k}\sqrt{\mu(X_k)}$ on $\Sigma^{39}$, so that $\|\mathbf x_\mu\|^2$ is the mass of $F$
under $\mu^{39}$. The single-prime part of $\mathcal N$ is $\langle U_\mu\mathbf x_\mu,JU_\mu\mathbf x_\mu\rangle$, where $U_\mu$
stacks over the $39$ sites the erasure operators with coefficients
$\mathbf 1[\text{insertion admissible}]\sqrt{|\rho\pi^{\mathrm{ref}}|}\sqrt{\mu(z)}$, and $J$ is the diagonal operator of
the signs of the prices; the endpoint part is $\|A_\mu\mathbf x_\mu\|^2$, with coefficients
$\sqrt{2\rho^2/(0.4999-\bar\xi_{37})^2}\sqrt{\mu(z_0)\mu(z_{38})}$. So
$\mathcal N/M=\langle U_v\hat{\mathbf x}_v,JU_v\hat{\mathbf x}_v\rangle-\|A_v\hat{\mathbf x}_v\|^2$ with
$\hat{\mathbf x}_v=\mathbf x_v/\|\mathbf x_v\|$, and the grid quotient is the same expression for $u$.

\emph{Operator norms.} By Cauchy--Schwarz on each fibre, a stacked operator whose rows satisfy
$\sum_z|\text{coefficient}|^2\le b_k$ at site $k$ has norm at most $(\sum_kb_k)^{1/2}$. Each grid cell has mass at most
$\vartheta$ under both laws, and a finite check gives $|\pi^{\mathrm{ref}}_s|\,(J_{\max}(c')-J_i+1)\le130{,}965$ at
every retained class and index. So $\|U_u\|^2,\|U_v\|^2\le\mathsf K_1=39\rho\vartheta\cdot130965$, which is the rational
of the paper. For the endpoint operator the admissible pairs of endpoint indices at retained index $n$ number at most
$(130966-n)^2/2$, and
\[
\frac{2\rho^2}{(0.4999-\rho\vartheta(n+37))^2}\cdot\frac{(130966-n)^2}2\,\vartheta^2\le\Big(\frac{\rho\vartheta\cdot130966}{0.4999-37\rho\vartheta}\Big)^2<0.31304\le\mathsf K_2,
\]
since the ratio decreases in $n$.

\emph{Comparison of the bin laws.} A proved enclosure of the true one-site law on each state (Lean, from
polynomial enclosures of the Dickman density on each cell) gives two facts. First, on each grid cell,
$\sum_{z\in\text{cell}}(\sqrt{v(z)}-\sqrt{u(z)})^2\le\vartheta\epsilon_{\mathrm{bin}}^2$ with
$\epsilon_{\mathrm{bin}}=6.159\cdot10^{-9}$. With the row bounds above this gives $\|U_u-U_v\|\le\sqrt{\mathsf K_1}\,\epsilon_{\mathrm{bin}}$.
For the endpoint coefficients,
$(\sqrt{u_0u_{38}}-\sqrt{v_0v_{38}})^2\le2(\sqrt{u_0}-\sqrt{v_0})^2u_{38}+2v_0(\sqrt{u_{38}}-\sqrt{v_{38}})^2$, which summed over a pair of
cells is at most $4\vartheta^2\epsilon_{\mathrm{bin}}^2$; so $\|A_u-A_v\|\le\sqrt{\mathsf K_2}\cdot2\epsilon_{\mathrm{bin}}$. Second,
$v(z)=u(z)$ on states of grid index below $45{,}067$, and $\ell\le v(z)/u(z)\le h$ with $\ell=1-3.266\cdot10^{-10}$,
$h=1+3.698086\cdot10^{-6}$ otherwise. On the support of $F$ at most two sites have index at least $45{,}067$, since
$J\le130{,}964<3\cdot45{,}067$, so each coordinate of $\mathbf x_v$ is $\mathbf x_u$ times a factor in $[\ell,h]$. With
$m=(\ell+h)/2$ and $\mathrm{rad}=(h-\ell)/2$ this gives $\|\mathbf x_v-m\mathbf x_u\|\le\mathrm{rad}\|\mathbf x_u\|$. For unit vectors
$\hat{\mathbf x}_u,\hat{\mathbf x}_v$ and $\alpha=\|\mathbf x_v\|/\|\mathbf x_u\|\ge\ell$ one has the identity
$\alpha m\|\hat{\mathbf x}_v-\hat{\mathbf x}_u\|^2=\|\alpha\hat{\mathbf x}_v-m\hat{\mathbf x}_u\|^2-(\alpha-m)^2$, and
$\alpha\hat{\mathbf x}_v-m\hat{\mathbf x}_u=(\mathbf x_v-m\mathbf x_u)/\|\mathbf x_u\|$. Hence
$\|\hat{\mathbf x}_v-\hat{\mathbf x}_u\|^2\le\mathrm{rad}^2/(\ell m)$, and
$\|\hat{\mathbf x}_v-\hat{\mathbf x}_u\|\le1.8493\cdot10^{-6}\le\epsilon_{\mathrm{vec}}=1.85\cdot10^{-6}$.

\emph{Conclusion.} Theorem~\ref{thm:drift} with $\mathsf s^2=\mathsf K_1$, $e=\epsilon_{\mathrm{bin}}$ for the single-prime part,
and with $J=\mathrm{id}$, $\mathsf s^2=\mathsf K_2$, $e=2\epsilon_{\mathrm{bin}}$ for the endpoint part, gives
\[
\Big|\frac{\mathcal N(F)}M-Q_{\mathrm{grid}}\Big|\le2\mathsf K_1(\epsilon_{\mathrm{vec}}+\epsilon_{\mathrm{bin}})+2\mathsf K_2(\epsilon_{\mathrm{vec}}+2\epsilon_{\mathrm{bin}})
=(2\mathsf K_1+4\mathsf K_2)\epsilon_{\mathrm{bin}}+2(\mathsf K_1+\mathsf K_2)\epsilon_{\mathrm{vec}},
\]
which is $4.1655\cdot10^{-5}$. With $Q_{\mathrm{grid}}\ge Q'$ this is the bound used in Section~\ref{sec:uncut} of the paper.

\subsection{Transfer of the repricing correction}\label{pf:debit}
Let $\Xi_\mu$ and $M_\mu$ be the repricing correction and the mass of $F$ under $\mu^{39}$. The finite check of
Lemma~\ref{lem:debit-deleted} of the paper shows $\max(0,\pi^{\mathrm{ref}}-\pi)=0$ at retained indices at most $85{,}897$. A contributing
insertion therefore has grid index at most $130{,}964-85{,}898<45{,}067$, where $u$ and $v$ agree, so the inserted
factors are the same under both laws. The retained configuration has at most two sites with index at least
$45{,}067$, where $v/u\in[1-2\cdot10^{-5},1+2\cdot10^{-5}]$. Hence $\Xi_v\le(1+2\cdot10^{-5})^2\Xi_u$ and
$M_v\ge(1-2\cdot10^{-5})^2M_u$, and the grid bound $\Xi_u\le0.000023998M_u$ gives
$\Xi(F)\le0.000023998\,(1.00002/0.99998)^2M\le0.000024\,M$.

\subsection{The two Schur estimates for the deleted part}\label{pf:schur}
\emph{Pair term.} Fix interior sites $r$ with retained index $n$. If $D(a,r,b)\ne0$ then the endpoint indices satisfy
$j_0+j_{38}\le130{,}964-n$, a set of $\nu^2$-measure at most $\vartheta^2(130966-n)^2/2$. By Cauchy--Schwarz,
$(\mathcal E_{0,38}D(r))^2\le\vartheta^2\frac{(130966-n)^2}2\iint D(a,r,b)^2\,d\nu(a)\,d\nu(b)$; multiplying by the endpoint
multiplier and using the bound of \S\ref{pf:transfer} gives $\mathcal P(D)\le0.3135\|D\|^2$.

\emph{Single term.} As in the proof of Lemma~\ref{lem:debit-deleted} of the paper, for each site $k$ and retained configuration $y$,
$(\mathcal E_kD_{k,s}(y))^2\le(J_{\max}(c')-J_k+1)\vartheta\int D(y\oplus_kz)^2\,d\nu(z)$. Hence
\[
-\langle D,\mathcal A^{\mathrm s}D\rangle\le\rho\sum_k\int(\pi^{\mathrm{ref}})_-(y)\,(J_{\max}(c')-J_k+1)\vartheta\int D(y\oplus_kz)^2\,d\nu(z)\,d\nu^{38}(y)
=\int\Upsilon D^2\,d\nu^{39},
\]
with $\Upsilon(X)=\rho\sum_k\mathsf w_-(X\text{ with site }k\text{ removed})$ and
$\mathsf w_-=(\pi^{\mathrm{ref}})_-(J_{\max}(c')-J_k+1)\vartheta$. A finite check in Lean gives $\Upsilon\le1.999022$ on the
support of $D$, whence $\int\Upsilon D_g^2\le1.999022\|D_g\|^2$ for every $g$.

\section{The statements (N1)--(N14)}\label{supp:fields}
This section states in full the fourteen inequalities whose conjunction is the condition \textsf{Numerical}
(Section~\ref{sec:fields} of the paper); \S\ref{sec:faithful-numerical} matches each with its Lean definition, which is
the definition we use (Remark~\ref{rem:tables} of the paper). The notation is that of Sections~\ref{sec:weight} and~\ref{sec:numerical}:
the changing classes $\mathcal C$, the per-class grid quantities $\mathfrak m(c)$, $\mathfrak s_i(c)$, $\mathfrak p(c)$
and the table $\Tg$ of Section~\ref{sec:uncut}; the grid repricing terms $\Xi^{\mathrm g}_i$ of
Section~\ref{sec:debit}; the deleted parts $D_g$, the fields $\mathcal AF=\mathcal A^{\mathrm s}F-\mathcal A^{\mathrm e}F$
and the Schur weight $\Upsilon$ of Section~\ref{sec:loss}; and $M=\|F\|^2$. Gate units, edges and the deletion groups
are described in \S\ref{supp:restriction}.

\medskip\noindent\emph{Statements about the grid quantities of $F$.} (N1) encloses the grid mass at each changing
class; (N2) bounds the grid endpoint cost there from above; (N3)--(N5) bound the grid single-prime terms at an
interior site, the first site and the last site from below; (N6)--(N8) bound the grid repricing correction at the
same three sites.
\begin{enumerate}
\item[(N1)] For each $c\in\mathcal C$: $\ \mathsf{lo}(c)\le2^{27}\,\mathfrak m(c)\le\mathsf{lo}(c)+3$, with
\begin{center}\small
\begin{tabular}{@{}r|rrrrr@{}}
$c$ & $7$ & $8$ & $15$ & $23$ & $26$\\
$\mathsf{lo}(c)$ & $4040266155$ & $428300$ & $4638147168$ & $4630712$ & $128691981$\\
\midrule
$c$ & $30$ & $33$ & $34$ & $36$ &\\
$\mathsf{lo}(c)$ & $21015564$ & $62100361$ & $374018951$ & $3370404289$ &
\end{tabular}
\end{center}
\item[(N2)] For each $c\in\mathcal C$: $\ 2^{20}\,\mathfrak p(c)\le\Tg(c,4)$, where $\Tg(c,4)=33331$, $3$, $43288$,
$156$, $3778$, $1676$, $2671$, $11790$, $54559$ for $c=7,8,15,23,26,30,33,34,36$.
\item[(N3)] For each $c\notin\{0,3,35\}$: $\ \Tg(c,1)\le2^{20}\,\mathfrak s_1(c)$.
\item[(N4)] For each $c\notin\{0,3,35\}$: $\ \Tg(c,2)\le2^{20}\,\mathfrak s_0(c)$.
\item[(N5)] For each $c\notin\{0,3,35\}$: $\ \Tg(c,3)\le2^{20}\,\mathfrak s_{38}(c)$.
\item[(N6)] $100^{39}\,\Xi^{\mathrm g}_1\le1.025\,\mathsf d_1$.
\item[(N7)] $100^{39}\,\Xi^{\mathrm g}_0\le1.025\,\mathsf d_0$.
\item[(N8)] $100^{39}\,\Xi^{\mathrm g}_{38}\le1.025\,\mathsf d_{38}$.
\end{enumerate}
Here
\[
\begin{aligned}
\mathsf d_1&=\tfrac{10124509874338010834797441451817892197429}{178405961588244985132285746181186892047843328}\approx5.67498\cdot10^{-5},\\
\mathsf d_0&=\tfrac{72224154564307746744750021417592182029}{1393796574908163946345982392040522594123776}\approx5.18183\cdot10^{-5},\\
\mathsf d_{38}&=\tfrac{18056038641075815006678323375082274295}{348449143727040986586495598010130648530944}\approx5.18183\cdot10^{-5}.
\end{aligned}
\]

\medskip\noindent\emph{The mass of the high deletion group.} In plain terms, (N9) says the following. The
configurations of the high deletion group have exactly two marks above $940{,}000$ gate units. Their support is
covered by $444$ stored \emph{panels}, sets of grid cells of the $39$ sites. For each panel, the sum of $F^2$ over its
cells, weighted by an explicit upper bound for the probability that the two high marks fall in two given bands, is
at most a stored integer multiple of $44.6\cdot10^{-15}/100^{39}$. All marks are measured in units of $\log R$, and
$940{,}000$ gate units is the mark $940000/2624990$. Let $c_1<\dots<c_9$ be the changing classes
$7,8,15,23,26,30,33,34,36$. The \emph{high bands} are $\mathfrak b_1=(940000/2624990,\,N_{c_1}\vartheta]$ and
$\mathfrak b_a=(N_{c_{a-1}}\vartheta,\,N_{c_a}\vartheta]$ for $2\le a\le9$. The \emph{band class} of $\mathfrak b_b$
is $c(b)=c_b$, and $F^{[c(b)]}$ denotes the spline of Section~\ref{sec:spline} evaluated with the components and the
ceiling of class $c_b$. A \emph{cube} is a vector $X=(x_0,\dots,x_{38})$ of grid indices, and $\mathsf w_{ab}(X)$ is the
explicit \emph{cube weight} defined in \S\ref{sec:n9}, a sum over ordered pairs of sites of products of
piecewise quadratic functions of the cell edges; it bounds the $\nu^{39}$-mass of the configurations in cube $X$
with one mark in $\mathfrak b_a$ and one in $\mathfrak b_b$. A stored schedule has $444$ rows; row $i$ consists of
bands $a_i\le b_i$, an integer $\mathsf u_i\ge0$, and a set $\mathrm{Sel}_i$ of cubes (a panel). Put
$\mathrm{sym}_i=2$ if $a_i=b_i$ and $\mathrm{sym}_i=1$ otherwise.
\begin{enumerate}
\item[(N9)] For every row $i$,
\[
\frac1{\mathrm{sym}_i}\sum_{X\in\mathrm{Sel}_i}\mathsf w_{a_ib_i}(X)\,F^{[c(b_i)]}(X)^2\ \le\ \frac{446\,\mathsf u_i}{10^{94}} .
\]
\end{enumerate}
The normalization is that of the mass floor: $446/10^{94}=44.6\cdot10^{-15}/100^{39}$. That the $444$ panels cover the
support of $D_{23}$, and that $\mathsf w_{ab}$ bounds the mass of a cube, are proved in Lean.

\medskip\noindent\emph{The two outer deletion groups.} In plain terms, (N10) and (N11) bound the image
$\|\mathbf 1_{\Omega_g}\mathcal AF\|^2$ of the field $\mathcal AF$ on the low group ($g=0$) and on the high group
($g=23$). Each says: on an event that contains an explicit region containing the group, the field $\mathcal AF$ is
within $\epsilon_g\sqrt M$ in $L^2$ of a function $Y_g$, and the square integral of $Y_g$ over the event is at most
$\mathsf k^{\mathrm{img}}_g$ units of $10^{-12}M$. The regions are as follows.
\begin{itemize}
\item $\mathrm{Reg}_0$ is the set of configurations with $F\ne0$ and $J\ge102{,}994$ for which there are a site $i$
with $j_i\le27{,}970$ and one of the $14$ low active edges, at position $\mathfrak e$ gate units (so
$\mathfrak e\in\{1,100,300,\dots,80{,}000\}$), such that
\[
\sum_{k\ne i}\Big(2624990\big((j_k+1)\vartheta-t_k\big)+\mathrm{dust}_k(\mathfrak e)\Big)<2\,\mathfrak e' ,
\]
where $\mathfrak e'$ is the position of the next active edge, and $\mathrm{dust}_k(\mathfrak e)$ is $2624990$ times
the sum of the marks of site $k$ below $\mathfrak e$ gate units (a mark equal to $\mathfrak e$ occurs with
probability zero). The first term is the distance, in gate units, from the total of site $k$ to the top of its
grid cell. We call this condition the \emph{projected small-dust event}: it is a necessary condition, derived in
\S\ref{err:region}, for a test to fail at a low edge.
\item $\mathrm{Reg}_{23}$ is the set of configurations of marks at the $39$ sites with $F\ne0$,
$J\ge102{,}994$ and exactly two marks above $940{,}000$ gate units. Integrals over $\mathrm{Reg}_{23}$ are taken
against the Poisson law of the marks, whose image under the band map is $\nu^{39}$.
\end{itemize}
Put $\epsilon_0=2.4726961\cdot10^{-7}+5.881\cdot10^{-10}$, $\epsilon_{23}=2.4726961\cdot10^{-7}$,
$\mathsf k^{\mathrm{img}}_0=1{,}196{,}124$ and $\mathsf k^{\mathrm{img}}_{23}=179{,}904{,}296$.
\begin{enumerate}
\item[(N10)] There are a bounded measurable function $Y_0$ and a measurable event $\Omega^\sharp_0$ with
\[
\mathrm{Reg}_0\subseteq\Omega^\sharp_0,\qquad
\int_{\Omega^\sharp_0}(\mathcal AF-Y_0)^2\,d\nu^{39}\le\epsilon_0^2M,\qquad
\int_{\Omega^\sharp_0}Y_0^2\,d\nu^{39}\le\mathsf k^{\mathrm{img}}_0\cdot10^{-12}M .
\]
\item[(N11)] The same with $Y_{23}$, $\Omega^\sharp_{23}$, $\mathrm{Reg}_{23}$, $\epsilon_{23}$ and
$\mathsf k^{\mathrm{img}}_{23}$ in place of $Y_0$, $\Omega^\sharp_0$, $\mathrm{Reg}_0$, $\epsilon_0$ and
$\mathsf k^{\mathrm{img}}_0$, the integrals being over configurations of marks; here $Y_{23}$ is a bounded measurable
function of the band vectors, composed with the band map, and $\Omega^\sharp_{23}$ is a measurable event of mark
configurations.
\end{enumerate}

\medskip\noindent\emph{The $22$ middle deletion groups.} (N12) bounds the masses of these groups; (N13) and (N14)
bound, in the same approximate form as (N10), the endpoint image and the joint single-prime term of each group. Let
$\mathsf r_g$, $\mathsf k^{\mathrm{pair}}_g$ and $\mathsf k^{\mathrm{joint}}_g$, $1\le g\le22$, be the constants of
Table~\ref{tab:middle}.
\begin{enumerate}
\item[(N12)] For $1\le g\le22$: $\ 100^{39}\|D_g\|^2\le\mathsf r_g$.
\item[(N13)] There are a bounded measurable function $Y^{\mathrm e}$ and, for $1\le g\le22$, finite measures
$\nu^\sharp_g$ and measurable events $\Omega^\sharp_g$ with
\[
\begin{gathered}
\nu^\sharp_g\ge\nu^{39},\qquad \{D_g\ne0\}\subseteq\Omega^\sharp_g,\\
\int(\mathcal A^{\mathrm e}F-Y^{\mathrm e})^2\,d\nu^{39}\le(2.5\cdot10^{-7})^2M,\qquad
\int_{\Omega^\sharp_g}(Y^{\mathrm e})^2\,d\nu^\sharp_g\le\mathsf k^{\mathrm{pair}}_g\cdot10^{-12}M .
\end{gathered}
\]
\item[(N14)] There are bounded measurable functions $Y^{\mathrm s}$ and $\Upsilon^\sharp_g$, $1\le g\le22$, with
\[
\begin{gathered}
\int(\mathcal A^{\mathrm s}F-Y^{\mathrm s})^2\,d\nu^{39}\le(2.5\cdot10^{-7})^2M,\qquad \Upsilon\le\Upsilon^\sharp_g\ \text{on}\ \{D_g\ne0\},\\
2\langle D_g,Y^{\mathrm s}\rangle+\int\Upsilon^\sharp_gD_g^2\,d\nu^{39}-0.6865\,\|D_g\|^2\le\mathsf k^{\mathrm{joint}}_g\cdot10^{-12}M .
\end{gathered}
\]
\end{enumerate}

\begin{remark}[The existential statements]\label{rem:existential}
Statements (N10), (N11), (N13) and (N14) assert the existence of approximating objects. Taking $Y_g=\mathcal AF$,
$Y^{\mathrm e}=\mathcal A^{\mathrm e}F$, $Y^{\mathrm s}=\mathcal A^{\mathrm s}F$, $\nu^\sharp_g=\nu^{39}$,
$\Upsilon^\sharp_g=\Upsilon$ and the actual supports shows that each is implied by the corresponding bound for
the actual field. So this form does not strengthen the hypothesis. It is the form in which the computations
support it: they bound tabulated approximations of the fields (\S\ref{app:errors}). Section~\ref{sec:loss} of the
paper and \S\ref{sec:four-bounds} deduce the bounds for the actual fields.
\end{remark}

\section{Faithfulness of the numerical condition}\label{sec:faithful-numerical}
Table~\ref{tab:faithful} pairs each printed statement (N1)--(N14) of \S\ref{supp:fields} with
the field of the Lean structure \lean{PrimeGap180.ReceiptGap.Numerical} (\texttt{TrialReceiptGap180.lean}) and states
the mathematical content of its formal definition. The comparison was made against the Lean sources of the release.
Throughout, the measure of the formal definitions is \lean{prod 39}, the product of $39$ copies of \lean{bandLaw mesh},
which is $\nu^{39}$; $M$ is \lean{originalMass}, the integral of $F^2$ against it; and \lean{ticks}~$n=n/10^{12}$.
All inequalities are non-strict unless stated.

{\footnotesize
\begin{longtable}{@{}>{\raggedright}p{1.15cm}>{\raggedright}p{4.7cm}>{\raggedright\arraybackslash}p{7.75cm}@{}}
\caption{The statements (N1)--(N14) and their formal definitions.}\label{tab:faithful}\\
\toprule
Printed & Lean field and definition & Mathematical content of the formal definition\\
\midrule
\endfirsthead
\toprule
Printed & Lean field and definition & Mathematical content of the formal definition\\
\midrule
\endhead
\bottomrule
\endfoot
(N1) & \texttt{capMass}: \lean{CoarseMassTargets.\allowbreak{}Bounds} & For every class $c$ with \lean{InactiveCaps.\allowbreak{}changes}~$c$ (true exactly at $7,8,15,23,26,30,33,34,36$): $\mathsf{lower}(c)\le2^{27}\mathfrak m(c)\le\mathsf{upper}(c)$, where $\mathfrak m$ is \lean{RoundedCaps.\allowbreak{}m} (which contains the factor $100^{39}$), $\mathsf{lower}(c)=\mathsf{lo}(c)$ and $\mathsf{upper}(c)=\mathsf{lo}(c)+3$.\\
(N2) & \texttt{pair}: \lean{RoundedCaps.\allowbreak{}p}~$\le$ \lean{RoundedCaps.\allowbreak{}dyad}~$c$~$4$ & For each changing class, $\mathfrak p(c)\le\Tg(c,4)/2^{20}$, with $\mathfrak p$ the grid endpoint cost of \lean{RoundedCaps.\allowbreak{}p}; the column \lean{RoundedCaps.\allowbreak{}target} equals column $4$ of \lean{SlackUncut.\allowbreak{}target'} (proved by \lean{outer\_cols}), with the nine values printed in (N2).\\
(N3)--(N5) & \texttt{core}, \texttt{first}, \texttt{last}: \lean{SlackUncut.\allowbreak{}dyad'}~$\le$ \lean{RoundedCaps.\allowbreak{}s} & For each class $c$ with $\neg$\lean{PositiveCap.\allowbreak{}settled}~$c$ (that is, $c\notin\{0,3,35\}$, $34$ classes): $\Tg(c,r)/2^{20}\le\mathfrak s_i(c)$ with $(r,i)=(1,1)$, $(2,0)$, $(3,38)$.\\
(N6)--(N8) & \texttt{debitCore}, \texttt{debitFirst}, \texttt{debitLast}: \lean{NativeRoleTotals.\allowbreak{}positiveDebit}~$\le$ \lean{SlackDebit.\allowbreak{}coreCeiling}, \lean{firstCeiling}, \lean{lastCeiling} & $100^{39}\Xi^{\mathrm g}_i\le1.025\,\mathsf d_i$ for $i=1,0,38$; the ceilings are \lean{DebitRoleBounds} ceilings times $1.025$, and the three rationals agree digit for digit with $\mathsf d_1$, $\mathsf d_0$, $\mathsf d_{38}$.\\
(N9) & \texttt{highRows}: \lean{HighScheduledPhysical.\allowbreak{}RowPaid}~$i$ for all $444$ rows & $\frac1{\mathrm{sym}(a_i,b_i)}\sum_{X\in\mathrm{Sel}_i}\mathsf w_{a_ib_i}(X)\,F^{[c(b_i)]}(X)^2\le446\,\mathsf u_i/10^{94}$, with $\mathrm{sym}=2$ if $a=b$ and $1$ otherwise; the one- and two-mark weights \lean{oneWeight}, \lean{twoWeight} are $\omega_a$ and $\omega_{ab}$ of \S\ref{sec:n9}, evaluated at the upper edge of each grid cell.\\
(N10) & \texttt{lowImage}: $\exists\,Y,E$, \lean{CertifiedBudget.\allowbreak{}LowImage} & $Y$ is bounded and measurable, $E$ is measurable, \lean{lowRegion}~$\subseteq E$, $\int_E(\mathcal AF-Y)^2\le\epsilon_0^2M$ and $\int_EY^2\le1196124\cdot10^{-12}M$. Here $\mathcal AF$ is \lean{singles}~$-$~\lean{pair}, and \lean{lowRegion} is $\{F\ne0\}$ intersected with \lean{lowEvent}: some site $i$ and one of the first $14$ active edges with $J\ge102994$, $j_i\le27970$ and $\sum_{k\ne i}\mathrm{slackDust}<2\,\mathfrak e'$, where $\mathfrak e'$ is the stored upper edge of $\mathfrak e$ ($100,300,1000,\dots,90000$, the next active edge) and the dust is the band mass below the edge.\\
(N11) & \texttt{highImage}: $\exists\,Y,E$, \lean{CertifiedBudget.\allowbreak{}HighImage} & As (N10) with $\epsilon_{23}$ and $179904296$, integrals against the Poisson mark law (whose image under the band map is $\nu^{39}$), the witness of the form $Y\circ\beta$ with $Y$ bounded and measurable on band configurations, and \lean{highRegion}: exactly two marks strictly above $940000/2624990$, $J\ge102994$ and $F\ne0$.\\
(N12) & \texttt{middleRaw}: $100^{39}$\lean{layerMass}~$\le$ \lean{SlackRows.\allowbreak{}absolute} & $100^{39}\|D_g\|^2\le\mathsf r_g$ for $g=1,\dots,22$, with the $22$ values of $\mathsf r_g$ of Table~\ref{tab:middle}.\\
(N13) & \texttt{middlePair}: $\exists\,P,\nu^\sharp,E$, \lean{CertifiedBudget.\allowbreak{}MiddlePair} & $P$ bounded and measurable; each $\nu^\sharp_g$ a finite measure with $\nu^{39}\le\nu^\sharp_g$; $E_g$ measurable with $\{D_g\ne0\}\subseteq E_g$; $\int(-\mathcal A^{\mathrm e}F-P)^2\,d\nu^{39}\le(2.5\cdot10^{-7})^2M$ and $\int_{E_g}P^2\,d\nu^\sharp_g\le\mathsf k^{\mathrm{pair}}_g\cdot10^{-12}M$ (\lean{RestorationRows.\allowbreak{}rows}). With $Y^{\mathrm e}=-P$ this is (N13).\\
(N14) & \texttt{middleJoint}: $\exists\,V,S$, \lean{CertifiedBudget.\allowbreak{}MiddleJoint} & $V$ and each $S_g$ bounded and measurable; $\int(\mathcal A^{\mathrm s}F-V)^2\,d\nu^{39}\le(2.5\cdot10^{-7})^2M$; $\Upsilon\le S_g$ where $D_g\ne0$ ($\Upsilon$ is \lean{multiplier}); $2\int D_gV+\int S_gD_g^2-0.6865\,\|D_g\|^2\le\mathsf k^{\mathrm{joint}}_g\cdot10^{-12}M$.\\
\end{longtable}}

\emph{Differences.} The comparison found no difference in a constant, a direction of inequality, a list of classes
or a measure. Three points of form are worth recording. (i) The formal witnesses of (N10), (N11), (N13) and (N14)
are required to be bounded and measurable (\lean{Regular}), not almost everywhere continuous; the printed statements
are stated in the same way. (ii) In (N11) the formal witness is a function of the band vectors composed with the band
map; the printed statement says so. (iii) The formal (N13) approximates $-\mathcal A^{\mathrm e}F$, since the formal field
is written as singles minus pair; as only the square of the witness is bounded, this is (N13) with $Y^{\mathrm e}=-P$.
The dust in $\mathrm{Reg}_0$ is the band mass in the bands below the edge, that is, the sum of the marks at most
$\mathfrak e$; it differs from the sum of the marks below $\mathfrak e$ only on a null set.

\section{The cube weights of (N9) and how the support is checked}\label{sec:n9}
\subsection{The cube weights and the schedule}
This subsection completes the description of (N9) in \S\ref{supp:fields}. Write
$\mathfrak b_a=(\alpha_a,\beta_a]$ for the high bands, so that $\alpha_1=940000/2624990$ and $\beta_a=N_{c_a}\vartheta$.
The bands partition the marks above $940{,}000$ gate units that can occur on the support of $F$.
\begin{itemize}
\item \emph{Cube weights.} A \emph{cube} is a vector $X=(x_0,\dots,x_{38})$ of grid indices. For a site $i$ and
an ordered pair $(o,o')$ of sites, the \emph{tag} of $i$ is \emph{plain} if $i\notin\{o,o'\}$, \emph{single $a$}
if $i=o\ne o'$, \emph{single $b$} if $i=o'\ne o$, and \emph{pair} if $i=o=o'$. With $u_+=\max(u,0)$ put
$\omega_{\mathrm{plain}}(H)=1$,
\[
\begin{gathered}
\omega_{a}(H)=\frac{(H-\alpha_a)_+-(H-\beta_a)_+}{\alpha_a},\\
\omega_{ab}(H)=\frac{(H-\alpha_a-\alpha_b)_+^2-(H-\beta_a-\alpha_b)_+^2-(H-\alpha_a-\beta_b)_+^2+(H-\beta_a-\beta_b)_+^2}{2\alpha_a\alpha_b},
\end{gathered}
\]
and define
\[
\mathsf w_{ab}(X)=\sum_{(o,o')}\ \prod_{i=0}^{38}\vartheta\,\omega_{\mathrm{tag}(i)}\big((x_i+1)\vartheta\big),
\]
where $\omega_{\mathrm{tag}(i)}$ is $\omega_{\mathrm{plain}}$, $\omega_a$, $\omega_b$ or $\omega_{ab}$ according to
the tag. Thus $\vartheta\,\omega_a((x+1)\vartheta)$ bounds the Poisson mass of a single mark in
$\mathfrak b_a$ at a site whose total lies in grid cell $x$, $\vartheta\,\omega_{ab}$ does the same for one mark in
each of $\mathfrak b_a$, $\mathfrak b_b$ at one site, and $\vartheta$ bounds the mass of a grid cell. Hence
$\mathsf w_{ab}(X)$ bounds the $\nu^{39}$-mass of the configurations in cube $X$ with one mark in $\mathfrak b_a$
and one in $\mathfrak b_b$; this is proved in Lean.
\item \emph{Schedule.} A stored schedule has $444$ rows. Row $i$ consists of bands $a_i\le b_i$, an integer
$\mathsf u_i\ge0$, and the set $\mathrm{Sel}_i$ of cubes whose index sum $J(X)=\sum_kx_k$ lies in a stored
interval (a \emph{panel}) contained in one knot span of the spline and in one of seven blocks of $4096$ indices.
Put $\mathrm{sym}_i=2$ if $a_i=b_i$ and $\mathrm{sym}_i=1$ otherwise.
\end{itemize}
That the $444$ panels cover the support of $D_{23}$, so that (N9) bounds $\|D_{23}\|^2$ (Section~\ref{sec:loss} of the
paper and \S\ref{sec:four-bounds}), is proved in Lean inside the build. The schedule and the tables of
$\alpha_a,\beta_a$ and of the spline are stored data (\S\ref{sec:concordance}). The formal row predicate is
\lean{HighScheduledPhysical.RowPaid} (Table~\ref{tab:faithful}).

\subsection{How the numerical support is checked}\label{sec:how-checked}
Each statement is backed by stored \emph{enclosures}, that is, intervals asserted to contain the exact value. These
come from ball arithmetic (interval arithmetic with a midpoint and a radius) at $160$ and $256$ bits, exact integer
convolutions with the GMP library, evaluations with the Arb library of ball arithmetic, and IEEE double-precision
(binary64) floating-point kernels with a priori error budgets. Checker programs re-derive each statement from the
stored enclosures in exact rational arithmetic. They also verify, by exact comparison, that the inputs of the main
computations equal the Lean definitions: the spline, the grid, the cutoffs and the prices.

The checkers do not verify the stored enclosures themselves. Their correctness rests on written
error analyses: binary64 rounding in the fast Fourier transform (FFT) and dot-product kernels, the ball arithmetic of the
$256$-bit computations, and the bounds for the Jackson kernel (a nonnegative trigonometric kernel used to
bound the masses of the middle deletion groups). These analyses are not machine-checked. One step of the
$256$-bit computations, the regrouping of the angular sums by set partitions (\S\ref{err:ball}), is a written identity
that no program checks. The enclosures also rest on several finite comparisons that appear as conditions inside
(N10), (N11), (N13) and (N14): field-norm transfers, and witness and region containments. \S\ref{app:trust}
lists every such assumption, fifteen in all, and \S\ref{app:errors} gives the written argument and the status of each. The
release \cite{release} gives the commands that rerun every computation.

\section{The distribution estimates: details}\label{sec:dist-details}
This section writes out the parts of Section~\ref{sec:distribution} of the paper that the paper only summarizes.
The notation is that of that section.

\subsection{Terminology}
An integer is \emph{$z$-rough} if it has no prime factor below $z$. A coefficient
sequence has the \emph{Siegel--Walfisz property} if it is equidistributed in residue classes to every modulus of
size a fixed power of $\log x$, with a saving of an arbitrary power of $\log x$; the precise form is that of
\cite[\S2]{polymath8a}. A \emph{bilinear} (\emph{Type~I/II}) estimate is a coherent estimate for a Dirichlet
convolution $\alpha*\beta$ of two factors of large scale, one of them with the Siegel--Walfisz property. A
\emph{one-factor} estimate is one for $\alpha*\psi$ with a single long smooth factor $\psi$, and a \emph{Type~III}
estimate is one for $\alpha*\psi_1*\psi_2*\psi_3$ with three long smooth factors; the latter are proved from bounds
for exponential sums such as A1--A4. The \emph{Heath-Brown identity} \cite{heath-brown} writes the indicator of the
primes on $[x,2x]$, up to a negligible error, as a bounded number of signed Dirichlet convolutions of factors that
are either smooth or supported on short ranges. The \emph{dispersion argument} is the Cauchy--Schwarz method for
bilinear sums of \cite{bfi,zhang2014}. A \emph{Mellin transfer} passes from estimates for factors with smooth
dyadic cutoffs to sharp intervals by Mellin inversion.

\subsection{The fourteen functions}
\emph{The multiplicities $24$ and $2$.} They are the numbers of times the sieve identity of
Section~\ref{sec:minorants} counts a product of five, respectively three, primes. In the signed combination
$\Theta=\Theta_0-\Theta_1+\Theta_2+\Theta_3-\Theta_4-\Theta_5$ of the six sifted families, a product of five
primes in $\Pi_5(a)$ is counted $1$, $5$, $10$, $0$, $10$ and $20$ times by the six families, so with total
weight $1-5+10+0-10-20=-24$; a product of three primes with no prime below $x^{\zeta}$ is counted $1$ and $3$ times
by $\Theta_0$ and $\Theta_1$ and not by the others, with total weight $1-3=-2$
(\cite[\S4.2]{sharifi182} and item I7).

\emph{Densities.} Each of the fourteen functions has a limiting density on $[x,2x]$ in units of $x/\log x$. It is
$1$ for $f_{\mathrm P}$. For a minorant it is $1$ minus $24$ times a four-dimensional integral, minus (for
$k\ge1$) twice a two-dimensional integral, over sorted logarithmic simplices. These limits follow from the prime
number theorem and the weak convergence of the reciprocal prime measure. Section~\ref{sec:ledger} uses thirteen
rational enclosures $[\mathfrak d_k^-,\mathfrak d_k^+]$ of the densities $\mathfrak d_k$ of the minorants; they
are proved in Lean.

\subsection{The ordinary range}
This completes the proof of the statement of Section~\ref{sec:ordinary} of the paper.
\emph{Proof.} The proof is formalised; we give the argument in outline. For $f_{\mathrm P}$ this is the classical
theorem \cite{bombieri-vinogradov}, formalized in the development of \cite{openai186}. For a minorant, the support
of each exceptional term is a region of ordered tuples of primes $(p_1,\dots,p_m)$, $m\in\{3,5\}$, defined by finitely many
inequalities between monomials in the $p_j$ and powers of $x$ (the order of the primes, the cutoffs, and
$x\le p_1\cdots p_m\le2x$). We call the loci where one of these inequalities is an equality the \emph{comparison
walls}.
\begin{enumerate}
\item Cover the region by boxes of relative width $(\log x)^{-A}$ in each prime.
\item To each box inside the region apply the bilinear (Type~I/II) estimate for products of prime intervals,
which in the ordinary range follows from the Siegel--Walfisz property of the factors (item I4(a)).
\item A box meeting a comparison wall is bounded by its positive count. By the boundary-mass bound (item I4)
these counts total $O\big(((\log x)^{-A}+x^{-0.16})\,x(\log x)^{5}\big)$.
\end{enumerate}

\subsection{The thirteen minorants on dense moduli: reduction}\label{supp:minorants}
We reduce the distribution of the minorants on their dense bands to three kinds of estimate: one-factor,
bilinear and Type~III. The bilinear and Type~III estimates are then supplied in
Sections~\ref{sec:bilinear} and~\ref{supp:typeIII}. The proofs are formalised; we give the argument in outline.

\emph{Idea.} A sieve identity writes a minorant, on integers without small prime factors, as a signed sum of six
sifted functions, to which Harman's method applies. The identity can fail on integers whose prime
factorization is balanced; these are treated directly as bilinear sums. A higher minorant has one further term, a
convolution of three prime indicators. The Heath-Brown identity decomposes it into pieces, and each piece has a
long smooth factor, a balanced factorization, or three smooth factors.

\emph{Parameters.} Fix a minorant $f_k$ and write $a=a_k$, $a'=a'_k$ (for $k\ge1$) and
$\theta^{\mathrm{sm}}=\theta^{\mathrm{sm}}_k$. Put
\[
\lambda=1-2a,\qquad \zeta=1-a-\theta^{\mathrm{sm}},\qquad z=x^{\lambda},\qquad \iota=10^{-12}.
\]
The threshold $\theta^{\mathrm{sm}}$ is the exponent above which a smooth factor is handled by a one-factor
estimate (item I7). The \emph{exponent} of a prime $p$ is $\log p/\log x$.

\emph{A finite identity.} Let $\Theta_0,\dots,\Theta_5$ be the six sifted families of item I7. Each counts
admissible labelled lists of zero to three primes with a $z$-rough cofactor. Put
$\Theta=\Theta_0-\Theta_1+\Theta_2+\Theta_3-\Theta_4-\Theta_5$. Call a tuple of
primes \emph{central} if some nonempty proper subset has total exponent in $[a-\iota,1-a+\iota]$. Let
$\Pi_3'(a)$ be the set of products of three distinct primes in $[x^{\zeta},x^{a})$. If $n$ is squarefree and
$z$-rough and its prime tuple is not central, then
\[
\Theta(n)=\mathbf 1_{\mathbb P}(n)-24\cdot\mathbf 1_{\Pi_5(a)}(n)-2\cdot\mathbf 1_{\Pi_3'(a)}(n).
\]
The proof is a case analysis on the number of prime factors, from one to five; six is impossible since
$6\lambda>1$. It is formalised. It was also checked independently by the SMT solver Z3 over linear real
arithmetic, with arbitrary real exponents and the literal strict and non-strict cuts: for each number of prime
factors from one to five the search for a counterexample is unsatisfiable on a parameter region containing all
thirteen minorants.

\emph{Assembly.} A higher minorant is therefore the sum of four kinds of term:
\begin{enumerate}
\item the six sifted families;
\item the convolution $\mathbf 1_{\mathbb P\cap[x^{\zeta},x^{a'}]}*\mathbf 1_{\mathbb P\cap(x^{a'},x^{a})}*\mathbf
1_{\mathbb P\cap(x^{a'},x^{a})}$, whose coefficient on a squarefree integer is exactly
$2\cdot\mathbf 1_{\Pi_3'(a)\setminus\Pi_3(a',a)}$;
\item a signed combination of central prime-product boxes;
\item integers with a repeated prime factor.
\end{enumerate}
These are estimated as follows.

\emph{(1) Sifted families.} Harman's restricted decomposition \cite{harman} splits each family into a short part
and a long part. The short part is handled by the Siegel--Walfisz estimate for short coefficients. The long
part is handled by the bilinear estimate of Section~\ref{sec:bilinear} on boxes inside the region, together with
the boundary-mass bound (item I4) for boxes that meet a comparison wall. This is the argument of item I7, applied
at the twelve higher cutoffs. The analytic hypothesis is A3, on the incidence branch of Section~\ref{sec:bilinear}.

\emph{(2) The three-prime convolution.} Apply the Heath-Brown identity \cite{heath-brown} to each of the three
prime indicators (the \emph{parents}) and localize all factors in dyadic boxes. By Lemma~\ref{lem:three-smooth}
below, each localized coefficient has a smooth factor of exponent at least $\theta^{\mathrm{sm}}-4\iota$
(one-factor estimate, item I7), or a subset of factors with total exponent in $[a-4\iota,1-a+4\iota]$ (bilinear
estimate, Section~\ref{sec:bilinear}), or three smooth factors satisfying the hypotheses of a Type~III estimate
(Section~\ref{supp:typeIII}). Summing over the $O((\log x)^3)$ boxes and applying a
Mellin transfer gives the estimate on full prime intervals. Its premises are A3, A1, A2 and
the Fourier estimate A4.

\emph{(3) Central boxes.} On a central tuple, a subset or its complement gives a bilinear factor of size between
$x^{a-10^{-10}}$ and $\sqrt x$. Subdivide each prime interval with ratio $1+(\log x)^{-A}$. Apply the prime-box
estimate (item I4) to boxes inside the region and the boundary-mass bound to the others.

\emph{(4) Repeated primes.} Rough integers with a repeated prime factor are negligible in progression norm for
$q\le x^{0.53}$. When the repeated prime is at most $x^{1/3}$ this follows from the Chinese remainder theorem;
when it is larger, from counting square roots modulo $q$.

\emph{Conclusion.} For each of the twelve higher minorants these four estimates combine into one dense
distribution theorem: a coherent estimate on every scheduled band, for any subset of the scheduled moduli and
any residue class coprime to the carrier. For the sharp minorant $f_0$ the dense distribution theorem of
\cite{sharifi182} (item I8) applies to all $2{,}942$ of its parameter choices.

\subsection{Type III estimates}\label{supp:typeIII}
This subsection treats the pieces of the three-prime convolution that have neither a long smooth factor nor a
balanced partition. Lemma~\ref{lem:three-smooth} shows that such a piece has three long smooth factors. The
sampled Type~III theorems of items I11 and I12 then apply; we check their length hypotheses.

\emph{Setting.} Fix a minorant with parameters $a$, $\theta^{\mathrm{sm}}$, $\zeta=1-a-\theta^{\mathrm{sm}}$ and,
for a higher minorant, $a'$. A \emph{box} is a finite family of factors with exponents $w_j\ge0$, some of which
are smooth, distributed among three disjoint sets $P_0,P_1,P_2$, the \emph{parents}. Write
$w(T)=\sum_{j\in T}w_j$. The boxes that arise from the Heath-Brown identity in step (2) of
Section~\ref{supp:minorants} satisfy, for large $x$:
\begin{enumerate}
\item[(B1)] every factor that is not smooth has exponent at most $0.09+\iota$;
\item[(B2)] $\zeta-\iota\le w(P_c)\le a+\iota$ for each parent, and $w(P_0)\le a'+\iota$ for a higher minorant;
\item[(B3)] $|w(P_0)+w(P_1)+w(P_2)-1|\le\iota$.
\end{enumerate}
Put
\[
\mathsf A=a-4\iota,\qquad \mathsf B=1-a+4\iota,\qquad \mathsf J=\theta^{\mathrm{sm}}-4\iota,\qquad
d_*=\mathsf B-\mathsf A=1-2a+8\iota .
\]

\begin{lemma}[Three smooth factors]\label{lem:three-smooth}
Let a box satisfy \textup{(B1)--(B3)} for one of the thirteen minorants. Suppose that no smooth factor has
exponent at least $\mathsf J$ and that no set $T$ of factors has $w(T)\in[\mathsf A,\mathsf B]$. Then
each parent contains exactly one factor of exponent greater than $d_*$. These three factors are smooth, each has
exponent greater than $1/5$, and any two of them have total exponent greater than $\mathsf B=1-a+4\iota$. The
remaining factors have total exponent at most $\upsilon=1+10^{-6}-\tfrac32(1-a)$ on the sharp minorant and
$\upsilon=1+10^{-6}-2(1-a)+a'$ on a higher minorant.
\end{lemma}

\begin{proof}
\emph{Numerical facts.} All thirteen minorants have $0.41361\le a\le0.4165652001$ and
$0.34941\le\theta^{\mathrm{sm}}\le0.3520020001$ (Table~\ref{tab:cutoffs}). Hence $7a<3$, $3a+2\theta^{\mathrm{sm}}<2$,
$7a+3\theta^{\mathrm{sm}}<4$, $a+\theta^{\mathrm{sm}}<\tfrac45$ and $0.1668<1-2a<0.173$. From these,
\begin{gather}
\mathsf A<\mathsf B,\qquad 0.09+\iota<d_*<\mathsf J,\qquad \mathsf A\le3d_*,\qquad \mathsf A\le\tfrac12\mathsf B+d_*,\qquad
\mathsf A\le2(\mathsf B-\mathsf J),\label{eq:slot1}\\
a+\iota<\mathsf B,\qquad \mathsf A<1-\iota-(a+\iota),\qquad 1+\iota-(\zeta-\iota)<\tfrac43\mathsf B,\qquad
\mathsf B-\mathsf J>\tfrac15 .\label{eq:slot2}
\end{gather}
For instance $\mathsf A\le3d_*$ is $7a\le3+28\iota$, $\mathsf A\le2(\mathsf B-\mathsf J)$ is
$3a+2\theta^{\mathrm{sm}}\le2+20\iota$, and the third inequality of \eqref{eq:slot2} is
$7a+3\theta^{\mathrm{sm}}<4+10\iota$.

Call a factor \emph{large} if its exponent exceeds $d_*$. By (B1) and \eqref{eq:slot1} a large factor is smooth,
so its exponent is less than $\mathsf J$. By hypothesis every $w(T)$ is less than $\mathsf A$ or greater than
$\mathsf B$.

\emph{Step 0.} If $w(T)<\mathsf A$ and $T'$ is disjoint from $T$ and contains no large factor, then
$w(T\cup T')<\mathsf A$. Indeed, add the factors of $T'$ one at a time. The first partial sum that is at least
$\mathsf A$ would be less than $\mathsf A+d_*=\mathsf B$, which is excluded.

\emph{Step 1.} If $w(T)\ge\mathsf A$, the large factors of $T$ have total exponent greater than $\mathsf B$.
Otherwise their total is less than $\mathsf A$, and Step~0 gives $w(T)<\mathsf A$.

\emph{Step 2: parents.} By (B2) and \eqref{eq:slot2}, $w(P_c)\le a+\iota<\mathsf B$, so $w(P_c)<\mathsf A$. For
$c\ne c'$, with $c''$ the third parent, (B3) and (B2) give
$w(P_c\cup P_{c'})\ge1-\iota-(a+\iota)>\mathsf A$ and
$w(P_c\cup P_{c'})\le1+\iota-(\zeta-\iota)<\tfrac43\mathsf B$.

\emph{Step 3: two parents contain at most three large factors.} Suppose $P_c\cup P_{c'}$ contained four large
factors. Any three of them have total exponent greater than $3d_*\ge\mathsf A$, hence greater than $\mathsf B$.
Summing over the four triples, three times the total of the four exceeds $4\mathsf B$. So the four have total
greater than $\tfrac43\mathsf B$, contradicting Step~2.

\emph{Step 4: each parent contains exactly one large factor.} Let $H_c$ be the set of large factors of $P_c$. By
Steps~1 and~2, $w(H_c)+w(H_{c'})>\mathsf B$ for $c\ne c'$, and $w(H_c)\le w(P_c)<\mathsf A$. If $H_c$ were empty
we would get $w(H_{c'})>\mathsf B>\mathsf A$. So every $H_c$ is nonempty. Suppose $|H_c|\ge2$. By Step~3 the
other two sets are singletons, and their total exceeds $\mathsf B$, so one of them is $\{j\}$ with
$w_j>\tfrac12\mathsf B$. For $i\in H_c$ we get $w_i+w_j>d_*+\tfrac12\mathsf B\ge\mathsf A$, hence
$w_i+w_j>\mathsf B$, hence $w_i>\mathsf B-w_j>\mathsf B-\mathsf J$. Two such $i$ give
$w(H_c)>2(\mathsf B-\mathsf J)\ge\mathsf A$, a contradiction.

\emph{Conclusion.} Let $j_c$ be the large factor of $P_c$; it is smooth. For $c\ne c'$,
$w_{j_c}+w_{j_{c'}}=w(H_c)+w(H_{c'})>\mathsf B$, and so $w_{j_c}>\mathsf B-\mathsf J>\tfrac15$. Adding the three
inequalities for pairs gives $w_{j_0}+w_{j_1}+w_{j_2}>\tfrac32\mathsf B$, so by (B3) the remaining factors have
total less than $1+\iota-\tfrac32\mathsf B<1+10^{-6}-\tfrac32(1-a)$. On a higher minorant
$w_{j_0}\le w(P_0)\le a'+\iota$; adding the two pair inequalities through $j_0$ gives
$w_{j_0}+w_{j_1}+w_{j_2}>2\mathsf B-a'-\iota$, and the remaining factors have total less than
$1+2\iota-2\mathsf B+a'<1+10^{-6}-2(1-a)+a'$.
\end{proof}

\emph{Length hypotheses.} Put $\sigma_*=\tfrac23(\tfrac14-\upsilon)$. By Lemma~\ref{lem:three-smooth} the three
selected factors have lengths $N_i\gg x^{1/5}$ and $N_1N_2N_3\gg x^{3/4+3\sigma_*/2}$. These are the length
hypotheses of the sampled fine-band Type~III theorems of items I11 and I12.

\emph{Two routes.} Two theorems cover the parameter choices. The sampled Type~III theorem of \cite{openai186}
(item I11) uses only A1 and A2 and covers $16{,}243$ of the $21{,}763$ choices. The sampled theorem of
\cite{sharifi182-lean} (item I12) takes A4 as its local input and covers all of them, in particular the remaining
$5{,}520$. The verification of the parameter conditions of both theorems is recorded in \S\ref{sec:routes}.

\emph{Where A4 enters the formal proof.} In the formal proof, A4 enters once, as a premise of the dense Type~III
theorems used for the sharp minorant and for the higher minorants; those theorems take it for all of their
parameter choices. The counts above show that, mathematically, only $5{,}520$ choices need it. Separating the
remaining $16{,}243$ in Lean would not remove A4 from the final statement.

\subsection{Parameters, schedules and counts}\label{supp:dist-parameters}
This subsection collects the parameters and conventions of Section~\ref{sec:distribution} of the paper that the paper
does not print.

\emph{The cutoffs.} Table~\ref{tab:cutoffs} gives the parameters $a_k$, $a'_k$ and $\theta^{\mathrm{sm}}_k$ of the
higher minorants; for the sharp minorant $a_0=0.41361$ and $\theta^{\mathrm{sm}}_0=0.34941$. In the notation of the
incidence companion of \cite{sharifi182} (item I7), $a_k$ is the cutoff $a$ and $\theta^{\mathrm{sm}}_k$ the cutoff
$I$. Since the three indicators in the definition of the functions have values in $\{0,1\}$, each of the fourteen
functions is bounded by $1+24+2=27$ in absolute value.

\begin{table}[htbp]\small
\begin{tabular}{@{}rlll@{\qquad}rlll@{}}
\toprule
$k$ & $a_k$ & $a'_k$ & $\theta^{\mathrm{sm}}_k$ & $k$ & $a_k$ & $a'_k$ & $\theta^{\mathrm{sm}}_k$\\
\midrule
1 & 0.4136852001 & 0.2930517 & 0.3494820001 & 7 & 0.4156052001 & 0.2878677 & 0.3511620001\\
2 & 0.4138052001 & 0.2927277 & 0.3495870001 & 8 & 0.4158052001 & 0.2873277 & 0.3513370001\\
3 & 0.4140052001 & 0.2921877 & 0.3497620001 & 9 & 0.4160052001 & 0.2867877 & 0.3515120001\\
4 & 0.4144052001 & 0.2911077 & 0.3501120001 & 10 & 0.4162052001 & 0.2862477 & 0.3516870001\\
5 & 0.4148052001 & 0.2900277 & 0.3504620001 & 11 & 0.4164052001 & 0.2857000 & 0.3518620001\\
6 & 0.4152052001 & 0.2889477 & 0.3508120001 & 12 & 0.4165652001 & 0.2852757 & 0.3520020001\\
\bottomrule
\end{tabular}
\caption{The parameters of the higher minorants.}\label{tab:cutoffs}
\end{table}

\emph{Events.} The $26$ events are the primes; the original five-prime event $\Pi_5(a_0)$, with multiplicity $24$;
for each $k$, the triples that first qualify at level $k$, with multiplicity $2$; and for each $k$, the further
five-prime products that first qualify at level $k$, with multiplicity $24$. The function $f_k$ equals
$\chi_{\mathrm P}$ minus $\chi_e$ for the original five-prime event and for all increments through level $k$.

\emph{Coherent estimates.} Estimates of Zhang type are stated in the coherent form \cite{zhang2014,polymath8a}. A
\emph{factor at scale $N$} is a coefficient sequence supported on $n\asymp N$; its \emph{exponent} is
$\log N/\log x$. Following the incidence companion of \cite{sharifi182} (\S2.1 there), a factor is \emph{smooth} if
it has the form $n\mapsto\psi(n/N)$ with $\psi$ smooth, supported in a fixed compact subinterval of $(0,\infty)$, and
$\|\psi^{(j)}\|_\infty\ll_j(\log x)^{O_j(1)}$.

\emph{Schedules.} A parameter choice is one band, order and positive width at one stored or adaptively inserted
endpoint of one function. Different parameter choices may cover the same modulus. The counts of parameter choices
measure the coverage of the proof and carry no weighting.

\emph{Nominal and physical exponents.} The restriction tests compute nominal exponents with $0.262499$ in place of
$\rho$. A nominal exponent is converted to a physical one by the factor $\eta=2624989/2624990$. Every least common
multiple of two retained roots in the ordinary range is at most $(x^{\eta})^{1/2}$, so it lies in the band of
exponent $0.4999999$. The ordinary cutoff $\tfrac12$ is nominal: as a physical exponent it is
$\eta/2=\tfrac12-1/5249980$. On the dense bands the presieve contributes $W\le x^{10^{-8}}$ for large $x$
(Section~\ref{sec:conventions}), and the schedule absorbs this.

\emph{Safety margins.} Every parameter inequality is checked in exact rational arithmetic at the enlarged parameters
$\varpi+10^{-14}$ and $\delta+10^{-14}$, either in Lean or by a program of the release \cite{release}.

\emph{The prime function.} Hypotheses A1 and A2 enter the theorems of item I9 as the bounds of Deligne
\cite{deligne-weil2} and Katz \cite{katz-gkm} for $\Kl_3$ and the bound for the two-pole correlation. All $2{,}656$
positive-width parameter choices satisfy the conditions of item I9, with a common safety margin of $10^{-12}$: $754$
of order one, $874$ of order two and $1{,}028$ of order three.

\emph{The bilinear estimates.} The incidence Type~II estimate (item I6) covers the factors with exponent between
$a-10^{-10}$ and the crossover exponent $\theta_+=0.46$, and the bilinear range of \cite{polymath8a} those with
exponent in $[\theta_+,\tfrac12]$; the counts for each pair of estimates are in \S\ref{sec:routes} and are produced by
a program of the release.

\section{A heuristic numerical test of Hypothesis A4}\label{app:numerics}
The test in this section is heuristic. We use the notation of Section~\ref{sec:hypotheses} of the paper. For each prime $p\in\{101,211,307,401,503,601,701,809,907,1009\}$ we computed $\widehat{\mathcal V}$ in
double-precision floating point, using a two-dimensional fast Fourier transform:
\begin{itemize}
\item three random parameter tuples with $m\ne m'$ and $n\ne n'$;
\item one tuple with $m/n=m'/n'$, so that opposite entries share their cube-root branches;
\item one tuple with a repeated row index.
\end{itemize}
At $p=7$ the program was checked against a direct summation of the defining sums.

In every distinct-index case the largest value of $|\widehat{\mathcal V}(h,k)|$ lies between $2.49p^3$ and
$4.22p^3$, and no point approaches size $p^{7/2}$. In the repeated-row case the value at the origin is $(0.94\text{--}0.999)p^4$,
as case~(2) allows, while the next-largest values are about $8p^3$ to $13p^3$. These computations are
heuristic evidence only. They are not error-bounded and do not prove the hypothesis at any prime.

\section{Further details: the endpoint cost, the weight and the dual certificate}\label{sec:further}
\subsection{A model computation of the endpoint cost}\label{sec:model}
The cost of the term $B(n)$ is bounded in Proposition~\ref{prop:endpoint}. We sketch the computation for a simple
weight, to show where the shape of the endpoint cost $\mathcal P$ of Section~\ref{sec:masses} comes from; the
general case is the proof in Section~\ref{sec:mass-endpoint}. Take a tuple $h_1<\dots<h_k$, put
$B=(\phi(W)/W)\log x$, and let $F\ge0$ be a bounded continuous function on $\{u\in[0,\infty)^k:\sum_ju_j\le\theta\}$
with $\theta<\tfrac12$. Let $A(n)=\sum_{d_j\mid n+h_j}\lambda_{\mathbf d}$ be the Maynard--Tao amplitude with dual variables
$y_{\mathbf r}=B^{-k}F(\log r_1/\log x,\dots,\log r_k/\log x)$ on squarefree $\prod_jr_j$ coprime to $W$. Then
\cite[Lemma~5.1]{maynard2015} gives
$\sum_{n\equiv b_0\,(W)}A(n)^2\sim(x/W)\,B^{-k}\int F^2$, the integral being against Lebesgue measure.

Now restrict to the $n$ for which $n+h_1$ and $n+h_k$ are both prime. Every divisor $d_1\mid n+h_1$, $d_k\mid n+h_k$ of
size less than $x$ is then $1$, and $\lambda_{\mathbf d}$ with $d_1=d_k=1$ depends on $y$ only through the
\emph{fibre sums} $\mathsf I(\mathbf t)=\sum_{a,b}y_{(a,\mathbf t,b)}/(\phi(a)\phi(b)\prod_j\phi(t_j))$ over the two endpoint
coordinates, for each tuple $\mathbf t$ of interior coordinates. Among all arrays with the same fibre sums, the
array that is constant on each fibre, $\tilde y=\mathsf I(\mathbf t)/\mathsf V(\mathbf t)$ with
$\mathsf V(\mathbf t)=\sum_{a,b}1/(\phi(a)\phi(b)\prod_j\phi(t_j))$ over the pairs allowed by the support, has the
least harmonic norm, $\sum_{\mathbf t}\mathsf I(\mathbf t)^2/\mathsf V(\mathbf t)$. By positivity and the same lemma
applied to $\tilde y$, with the support of $\tilde y$ enlarged to products up to $x^{\theta'}$, $\theta'<\tfrac12$,
\[
\sum_{\substack{n\equiv b_0\,(W)\\ n+h_1,\,n+h_k\ \text{prime}}}A(n)^2\ \le\ (1+o(1))\frac xW\sum_{\mathbf t}\frac{\mathsf I(\mathbf t)^2}{\mathsf V(\mathbf t)} .
\]
If $\prod_jt_j=x^{\xi}$, the fibre of $\mathbf t$ contains all pairs $(a,b)$ with $ab\le x^{\theta'-\xi}$, whose harmonic
mass is $\sim B^2(\theta'-\xi)^2/2$ times $1/\prod_j\phi(t_j)$: up to this factor, $B^2$ times the area of a
triangle. Similarly $\mathsf I(\mathbf t)\prod_j\phi(t_j)\sim B^{-k+2}\int\!\!\int F(u,\mathbf t,v)\,du\,dv$. Summing over
$\mathbf t$, the right side is at most
\[
(1+o(1))\frac xW\,B^{-k}\int\frac{2}{(\theta'-\xi(\mathbf t))^2}\Big(\int\!\!\int F(u,\mathbf t,v)\,du\,dv\Big)^2d\mathbf t .
\]
Measured in units of $\log R=\rho\log x$, as in the rest of the paper, the triangle has area
$(\theta'-\xi)^2/(2\rho^2)$. With $\theta'$ just below $\tfrac12$ this is the origin of the factor
$2\rho^2/(0.4999-\xi)^2$ in the endpoint cost $\mathcal P$ of Section~\ref{sec:masses}. The cost carries no singular
series: the bound is an upper-bound sieve evaluated at the fixed residue $b_0$ modulo $W$, and every prime that
divides $182$ or is at most $w$ divides $W$. For each prime $p>w$ the local factors of the two endpoint conditions
differ from those of the ordinary mass by $O(p^{-2})$, and $\prod_{p>w}(1+O(p^{-2}))\to1$ as $w\to\infty$. The same
happens for the single-prime counts, where the factor $W/\phi(W)$ is absorbed in the unit $\mathfrak P_x$.

\subsection{The logical skeleton}
Figure~\ref{fig:skeleton} shows the dependencies between the statements of Section~\ref{sec:skeleton} of the paper.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\scriptsize,inner sep=3pt},
  arr/.style={-{Latex[length=2mm]}},
  node distance=5mm and 4mm]
\node[box] (main) {Theorem~\ref{thm:main}\\ $H_1\le180$};
\node[box,below=of main] (term) {Theorem~\ref{thm:terminal}\\ terminal implication};
\node[box,right=16mm of main] (num) {Proposition~\ref{prop:numerical}\\ numerical inequality (\S\ref{sec:numerical})};
\node[box,below=of term,xshift=-56mm] (det) {Proposition~\ref{prop:detection}\\ detection (\S\ref{sec:detection})};
\node[box,right=of det] (single) {Proposition~\ref{prop:single}\\ single-prime lower bound (\S\ref{sec:ledger})};
\node[box,right=of single] (ord) {Proposition~\ref{prop:ordinary}\\ ordinary mass (\S\ref{sec:mass-endpoint})};
\node[box,right=of ord] (endp) {Proposition~\ref{prop:endpoint}\\ endpoint cost (\S\ref{sec:mass-endpoint})};
\node[box,below=of single] (dist) {Distribution estimates (\S\ref{sec:distribution}); Hypotheses A1--A4};
\node[box,below=of num] (numh) {(N1)--(N14) (\S\ref{sec:fields})};
\draw[arr] (term) -- (main);
\draw[arr] (num) -- (main);
\draw[arr] (det) -- (term);
\draw[arr] (single) -- (term);
\draw[arr] (ord) -- (term);
\draw[arr] (endp) -- (term);
\draw[arr] (dist) -- (single);
\draw[arr] (numh) -- (num);
\end{tikzpicture}
\caption{Dependencies. An arrow from $X$ to $Y$ means that $X$ is used in the proof of $Y$.}\label{fig:skeleton}
\end{figure}

\subsection{Notation and terminology}
Table~\ref{tab:notation} lists the symbols of the paper that are used in more than one subsection, with the
section of the paper where each is defined.

{\small
\begin{longtable}{@{}p{3.0cm}p{9.3cm}p{1.2cm}@{}}
\caption{Notation.}\label{tab:notation}\\
\toprule
Symbol & Meaning & Defined\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning & Defined\\
\midrule
\endhead
\bottomrule
\endfoot
$x$, $I_x$, $\mathcal L$ & large parameter; integers in $[x,2x]$; filter of prime values of $x$ & \S\ref{sec:conventions}\\
$w$, $W$, $b_0$ & presieve level, presieve modulus and residue class & \S\ref{sec:conventions}\\
$\mathcal H$, $h_i$; $N(n)$, $B(n)$ & the $39$-tuple and its shifts; prime count and endpoint indicator & \S\ref{sec:tuple}\\
$\rho$, $R$, $\kappa$ & $\rho=0.2624989$; $R=x^{\rho}$; $\kappa=0.1668/\rho$ & \S\ref{sec:band-law}\\
$\Lambda_x$, $\Lambda_R$; $\mathfrak C_x$, $\mathfrak P_x$ & $(\phi(W)/W)\log x$ and $\rho\Lambda_x$; units of mass and of a prime count & \S\ref{sec:band-law}, (\ref{eq:units})\\
mark; gate unit & $\log p/\log R$ for a prime $p$ dividing a root; $1/2624990$ of $\log R$ & \S\ref{sec:band-law}\\
$m_b$, $\beta(r)$; edge & mesh points and band vector; a mesh point at which a restriction test is made & \S\ref{sec:band-law}, \S\ref{sec:restriction}\\
$\nu$, $\nu^k$; $\xi(y)$ & one-site law and its product; radius of a configuration & \S\ref{sec:band-law}\\
site; profile; $A_\Phi(x,n)$ & coordinate $0\le i\le38$; function on $(\mathbb R^{217})^{39}$; sieve amplitude & \S\ref{sec:band-law}, \S\ref{sec:amplitude}\\
$\vartheta$, $t_i$, $j_i$, $\bar t_i$, $J$ & grid step; total, grid index and cell midpoint of site $i$; $J=\sum_ij_i$ & \S\ref{sec:spline}\\
cutoff class $c$, $N_c$ & class $0\le c\le36$ of the largest mark, and its upper grid index & \S\ref{sec:spline}\\
$\mathcal C$, $J_{\max}(c)$ & the nine changing classes; the ceiling & \S\ref{sec:spline}\\
$F$, $G$, $D$ & spline profile, restricted profile and deleted part, $F=G+D$ & \S\ref{sec:spline}, \S\ref{sec:restriction}\\
$\Omega_g$, $D_g$; $M$ & deletion groups, $0\le g\le23$, and $D_g=\mathbf 1_{\Omega_g}F$; $M=\|F\|^2$ & \S\ref{sec:masses}\\
$\mathcal E_i$, $\mathcal E_{0,38}$ & single erasure at site $i$; endpoint erasure & \S\ref{sec:erasures}\\
label $s$, $\ell_i(y)$, $\Phi_{i,s}$, $\xi_s$ & index in $\{0,\dots,520\}$; label of a retained configuration; $\Phi\cdot\mathbf 1_{\ell_i=s}$; upper radius & \S\ref{sec:erasures}\\
$\bar\xi$, $\bar\xi_{37}$ & upper edges of the grid cells of $38$ retained and of $37$ interior sites, upper bounds for $\xi$ & \S\ref{sec:masses}\\
$E_{i,s}$, $U_{i,s}$ & energy and weighted energy of the label-$s$ erasure at site $i$ & \S\ref{sec:masses}\\
$(a_s,b_s)$, $L_0$ & price of label $s$, with $b_s\le0$; $L_0=10^{14}$ & \S\ref{sec:functional}\\
$\mathcal I_i(\Phi)$, $\|\Phi\|^2$, $\mathcal P(\Phi)$ & single-prime functional; ordinary mass; endpoint cost & \S\ref{sec:functional}, \S\ref{sec:masses}\\
$f_{\mathrm P}$, $f_0$, $f_k$ & the primes, the sharp minorant and the higher minorants ($1\le k\le12$) & \S\ref{sec:rows}\\
$\Pi_5(a)$, $\Pi_3(a',a)$ & products of five primes, and of three primes, in the stated ranges & \S\ref{sec:rows}\\
$a_k$, $a'_k$, $\theta^{\mathrm{sm}}_k$ & cutoffs and one-factor threshold of the $k$-th minorant & \S\ref{sec:rows}\\
event $e$; resource $u$ & one of $26$ disjoint sets of integers; one of $49$ combinations of events & \S\ref{sec:rows}, \S\ref{sec:certificate-data}\\
$\Delta(f;q,a)$; $\varpi$, $\delta$ & discrepancy; parameters of a modulus band & \S\ref{sec:coherent}\\
$\eta$; $\iota$ & $2624989/2624990$; $10^{-12}$ & \S\ref{sec:coherent}, \S\ref{sec:minorants}\\
label group $\mathsf g$, $\mu_{\mathsf g}$ & one of $445$ sets of labels; its reference mass & \S\ref{sec:certificate-data}\\
$A_k$, $Z_u$, $\Res_e$ & matrices of the dual certificate & \S\ref{sec:certificate-data}\\
$\chi_e$, $\chi_u$; $K_e(s)$ & weighted indicators; tabulated cost at the radius of label $s$ & \S\ref{sec:upper}\\
$\Gr^{(k)}$, $\Gr_e$ & Gram matrices of the label-group amplitudes & \S\ref{sec:grouped}\\
$\pi_s$, $\pi^{\mathrm{ref}}_s$ & price functions at the prices and at the reference prices & \S\ref{sec:reduction}\\
$\mathcal N(\Phi)$, $\Xi(\Phi)$, $\Loss$ & reference numerator; repricing correction; restriction loss & \S\ref{sec:reduction}\\
$\mathcal A=\mathcal A^{\mathrm s}-\mathcal A^{\mathrm e}$ & operator with $\mathcal N(\Phi)=\langle\Phi,\mathcal A\Phi\rangle$; single-prime and endpoint parts & \S\ref{sec:loss}\\
$\Upsilon$ & Schur weight & \S\ref{sec:loss}\\
grid law; $\mathfrak m(c)$, $\mathfrak s_i(c)$, $\mathfrak p(c)$ & discretization of $\nu$; per-class grid mass, single-prime term and endpoint cost & \S\ref{sec:uncut}\\
$\Tg(c,r)$ & table of per-class targets & \S\ref{sec:uncut}\\
unit & $10^{-12}M$, in Sections~\ref{sec:loss} and~\ref{sec:certificate} & \S\ref{sec:loss}\\
\end{longtable}}

Table~\ref{tab:glossary} relates the terms that are specific to the paper to standard sieve terminology.

{\small
\begin{longtable}{@{}p{3.0cm}p{10.5cm}@{}}
\caption{Terminology.}\label{tab:glossary}\\
\toprule
Term & Meaning in standard terms\\
\midrule
\endfirsthead
\toprule
Term & Meaning in standard terms\\
\midrule
\endhead
\bottomrule
\endfoot
root; dual variables & the index $\mathbf r$ and the variables $y_{\mathbf r}$ of the Selberg--Maynard--Tao weights \cite[\S5]{maynard2015}\\
profile & the function $F$ of \cite{maynard2015} from which the $y_{\mathbf r}$ are sampled, here a function of band vectors\\
amplitude & the sieve sum $\sum_{d_i\mid n+h_i}\lambda_{\mathbf d}$, whose square is the weight\\
mark; gate unit & $\log p/\log R$ for a prime factor $p$ of a root; the unit $1/2624990$ for thresholds on marks\\
site; configuration & a coordinate $i$ of the tuple; a point of the product space carrying one band vector per site\\
erasure & the marginal integral over one or two coordinates, as in the functionals $J_k^{(m)}$ of \cite{maynard2015}\\
label; label group & a piece of a fixed partition of the retained configurations; a union of labels sharing coefficients\\
price & the coefficient of an energy in the lower bound for the primes at one shift\\
dual certificate & integer matrices satisfying a linear identity that yields a lower bound for a quadratic form over the primes (a dual feasible point)\\
event; resource & a set of integers in the support of a minorant; a nonnegative combination of events\\
cover; cost & a majorant $\chi\le\sum_{m\mid n}\mathsf w_m$ by a divisor sum; the resulting upper-bound sieve constant\\
minorant & a lower bound function for $\mathbf 1_{\mathbb P}$ of Harman's sieve \cite{harman}\\
restriction; deletion group & removal of configurations where no distribution estimate applies; a piece of the removed part\\
changing class & a cutoff class at which the spline formula changes\\
schedule; parameter choice & the list of modulus ranges with dense-divisibility parameters on which an estimate is used\\
\end{longtable}}

\subsection{Proof of Lemma~\ref{prop:regularity}}\label{supp:regularity}
\begin{proof}
\emph{Step 1: the profiles are functions of finitely many tests.} By the definitions of
Sections~\ref{sec:spline}--\ref{sec:restriction}, the values of $F$, $G$, $D$ and of the labels $\ell_i$ at a
configuration $y$ are determined by the truth values of finitely many comparisons $\lambda(y)<a$ or $\lambda(y)\le a$,
where $a>0$ is a constant and $\lambda$ is a linear form of one of three kinds:
\begin{enumerate}
\item[(a)] a site total $t_i$, compared with a multiple of $\vartheta$ (grid indices);
\item[(b)] the total of the $38$ retained sites, compared with a bucket boundary or a radial ceiling;
\item[(c)] the band mass strictly above a positive mesh point $m_b$, summed over a set of sites, compared
with $m_b/2$ (classes) or with a positive threshold (tests).
\end{enumerate}
Indeed $F$ is a function of the grid indices and the class; the label is a function of the retained class and
the retained index; and the tests are of types (b) and (c). There are finitely many comparisons because the
grid indices relevant to $F$ are bounded by $130964$ and all tables are finite. Hence each of $F$, $G$, $D$,
$\Phi_{i,s}$ takes finitely many values, so it is bounded, and it is measurable because each comparison defines
a Borel set.

\emph{Step 2: each boundary is null.} We show that $\{\lambda=a\}$ is null for each comparison. For (a) and (b) the
form $\lambda$ is a sum of independent site totals, each with the density $\mathrm{Dk}(t/\kappa)$, so $\lambda$ has a
density. For (c), recall $m_b>0$. Under the Poisson description of $\nu$, the marks above $m_b$ at the
sites concerned form a Poisson process with a finite intensity measure, absolutely continuous on $(m_b,\kappa]$.
Conditionally on the number $n$ of these marks they are independent with a density. If $n=0$ then $\lambda=0\ne a$.
If $n\ge1$ the sum of the marks has a density, so it equals $a$ with probability zero.

\emph{Step 3: continuity.} Each $\lambda$ is continuous on the configuration space. Off the union $\mathcal B$ of
the finitely many boundaries $\{\lambda=a\}$, every comparison is locally constant, so $F$, $G$, $D$ and
$\Phi_{i,s}$ are locally constant there. By Step~2 the closed set $\mathcal B$ is null.

\emph{Step 4: erasures.} Let $\Phi$ be bounded and measurable with closed null discontinuity set
$\mathcal B\subset(\mathbb R^{217})^{39}$. Then $\mathcal E_i\Phi$ is measurable by Fubini's theorem and bounded
by $e^{\gamma}\kappa\sup|\Phi|$. By Fubini's theorem again, for $\nu^{38}$-almost every $y$ the section
$\mathcal B_y=\{z:y\oplus_iz\in\mathcal B\}$ is $\nu$-null. Fix such a $y$ and let $y_n\to y$. For $z\notin\mathcal B_y$
the function $\Phi$ is continuous at $y\oplus_iz$, so $\Phi(y_n\oplus_iz)\to\Phi(y\oplus_iz)$. By bounded
convergence, $\mathcal E_i\Phi(y_n)\to\mathcal E_i\Phi(y)$. So $\mathcal E_i\Phi$ is continuous at almost every $y$.
The same argument with two inserted sites applies to $\mathcal E_{0,38}\Phi$. Taking $\Phi$ among $F$, $G$, $D$
and their label restrictions completes the proof.
\end{proof}

\begin{remark}\label{rem:prime-scales}
At prime scales no mark equals an internal mesh point, by the convention of Section~\ref{sec:conventions}, so the
sampled amplitude reads the same tests as the profile. The tests are stored as a lookup table indexed by the
retained class and index. That this table encodes the tests described above was confirmed by an exhaustive
comparison of all $17{,}296{,}356$ decisions of the full tests and of all $3{,}359{,}637$ reachable pairs of
retained class and index; the formal proof uses the table itself, so this comparison only confirms the description.
\end{remark}

\subsection{The labels and the restriction tests in full}\label{supp:restriction}
This subsection completes Sections~\ref{sec:erasures}--\ref{sec:masses} of the paper.

\emph{The cutoff classes.}\label{supp:classes} The upper grid indices $N_c$ of the $37$ cutoff classes of
Section~\ref{sec:spline} of the paper are
\[
\begin{array}{@{}r@{\ \ }l@{}}
N_0,\dots,N_{9}:&45067,\ 45145,\ 45828,\ 45918,\ 46099,\ 46100,\ 46565,\ 46567,\ 47096,\ 47317,\\
N_{10},\dots,N_{19}:&56431,\ 57228,\ 57398,\ 58191,\ 58195,\ 58332,\ 58334,\ 59008,\ 59076,\ 59131,\\
N_{20},\dots,N_{29}:&59288,\ 59804,\ 60084,\ 60089,\ 60320,\ 60601,\ 61104,\ 61196,\ 61274,\ 62212,\\
N_{30},\dots,N_{36}:&63177,\ 63645,\ 63926,\ 64599,\ 65536,\ 66501,\ 78116.
\end{array}
\]
``Class $36$'' is the largest class. It allows marks up to
\[
7173668336359350457/43007819776000000000\approx0.16679916
\]
in units of $\log x$, which is below the root cap $0.1668$.

\emph{Gate units.} A \emph{gate unit} is $1/2624990$ of $\log R$; thresholds for sums of marks are stated in gate
units, so that $n$ gate units correspond to the exponent $n/2624990$ of $R$, that is, to the mark $n/2624990$.

\emph{The layout.} The stored layout $\mathrm{Lay}$ is piecewise constant in its second argument, with $4{,}199$ runs
in all.

\emph{Buckets and keys.} Fix a site $i$ and a retained configuration $y$ with total $\tau(y)=\sum_{j\ne i}t_j$,
measured in gate units as $2624990\,\tau(y)$. Its \emph{radial bucket} is the least $k\in\{0,\dots,400\}$ with
$2624990\,\tau(y)\le2000\,(k+1000)$; there is no bucket if $2624990\,\tau(y)>2{,}800{,}000$. The $517$ labels other than
$170$--$173$ are collected into $445$ \emph{label groups} (Section~\ref{sec:certificate-data}), and the labels
$170$--$173$ form one further group. For each fine
class $c'$ and label group $\mathsf g$ the stored tables give a window of buckets, a \emph{radial ceiling}
$R_{c',\mathsf g}\le2{,}798{,}706$ gate units, and for each bucket of the window a \emph{key}, an index into a table
of $25{,}600$ rows. The key of $y$ is the one given by its class, the group of its label and its bucket; it is
\emph{defined} if the label is defined and the bucket exists and lies in the window. Each key carries $185$
thresholds attached to fixed mesh points, which we call \emph{edges}. Of these edges, $172$ are mesh points in
$(0,\kappa)$; these are the \emph{active edges}. The other $13$ lie above $\kappa$ and impose no condition.

\emph{The tests.} The test at site $i$ passes if the key is defined, the retained total is at most the radial
ceiling $R_{c',\mathsf g}$, and at each of the $172$ active edges the retained band mass strictly above the edge,
summed over the $38$ retained sites, is at most the threshold of the key at that edge. All thresholds are positive;
the least active one is $580{,}000$ gate units. Every retained configuration with a nonzero insertion has
$\xi\le0.2801$, because all radial ceilings are at most $2{,}798{,}706$ gate units. The tests are stored as a lookup
table (Remark~\ref{rem:prime-scales}).

\emph{Deletion groups.} Assign each configuration in the support of $D$ to the group of its highest failing
edge over all $39$ sites. Edges are measured in gate units. The groups are as follows.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Group & Edges & Set\\
\midrule
low & the $14$ active edges below $90{,}000$ & $\Omega_0$\\
$22$ middle groups & the $85$ active edges from $90{,}000$ to $930{,}000$ & $\Omega_1,\dots,\Omega_{22}$\\
high & the edges from $940{,}000$ upward & $\Omega_{23}$\\
\bottomrule
\end{tabular}
\end{center}
The sets $\Omega_0,\dots,\Omega_{23}$ are disjoint. They give a partition
\[
D=\sum_{g=0}^{23}D_g,\qquad D_g=\mathbf 1_{\Omega_g}F,\qquad \|D\|^2=\sum_g\|D_g\|^2 .
\]
The sets $\Omega_g$ are invariant under permutations of the sites.
The high group consists of configurations with exactly two marks above $940{,}000$ gate units (\S\ref{err:region}).

\subsection{The data of the dual certificate}\label{supp:certificate}
This subsection completes Sections~\ref{sec:certificate-data} and~\ref{sec:upper} of the paper.

\emph{Label groups.} Of the $521$ labels, $517$ are collected into $445$ \emph{label groups} $\mathsf g$. The
other four, the labels $170$--$173$, are \emph{ungrouped}. Each label group has a fixed \emph{reference mass}
$\mu_{\mathsf g}>0$. Put $\hat\mu_{\mathsf g}=\lfloor L_0\sqrt{\mu_{\mathsf g}}\rfloor$ and
$\hat\mu=(\hat\mu_{\mathsf g})_{\mathsf g}$.

\emph{Resources.} A \emph{resource} is one of $49$ fixed nonnegative combinations of the event functions $\chi_e$
of Section~\ref{sec:rows},
\[
\chi_u=\sum_e\varkappa_{ue}\,\chi_e,\qquad \varkappa_{ue}\in\tfrac1{24}\mathbb Z_{\ge0}.
\]
The $\varkappa_{ue}$ are the \emph{incidence coefficients}. Each resource is the indicator of a union of events, or $2$ or
$24$ times such an indicator: the primes (the \emph{prime resource}, $\chi_u=\chi_{\mathrm P}$); two indicators of
unions of the primes with the original five-prime event, respectively with all events; and, for each level, cumulative unions of the
primes with the triples ($12$), of the five-prime events ($12$), of the triples ($11$) and of the incremental
five-prime events ($11$). The denominator $24$ is the least common multiple of the multiplicities $1$, $2$ and
$24$ of the events.

\emph{Data.} The \emph{dual certificate} consists of the following integer data.
\begin{itemize}
\item Fourteen symmetric matrices $A_k$ on the label groups, one for each of the fourteen functions of
Section~\ref{sec:rows}, and the density interval $[\mathfrak d_k^-,\mathfrak d_k^+]$ of each function.
\item For each resource $u$, an integer matrix $Z_u$ with rows indexed by the label groups ($10{,}847$ columns in
all), and the coefficients $\varkappa_{ue}$.
\item For each event $e$, a symmetric integer \emph{residual matrix} $\Res_e$ and two integer matrices $\Res_e^{+}$
and $\Res_e^{-}$ with rows indexed by the label groups.
\end{itemize}
Table~\ref{tab:certificate} collects the sizes.

\begin{table}[htbp]\small
\begin{tabular}{@{}lr@{\qquad\qquad}lr@{}}
\toprule
labels & $521$ & functions & $14$\\
\quad grouped labels & $517$ & events & $26$\\
\quad ungrouped labels ($170$--$173$) & $4$ & resources & $49$\\
label groups & $445$ & columns of the factors $Z_u$ & $10{,}847$\\
\bottomrule
\end{tabular}
\caption{Sizes of the dual certificate.}\label{tab:certificate}
\end{table}

\emph{Scaling of the residual factors.} The factor $32^2$ in (\ref{eq:remainder}) is a fixed scaling, chosen so that
the rounding of the factors $\Res_e^{\pm}$ to integers is fine enough; it is unrelated to the denominator $24$.

\emph{Costs.} Each of the $25$ events and $48$ resources other than the prime event and the prime resource has a
stored cost table $K_\chi(s)$. The cost depends on $s$ only through the upper radius $\xi_s$, which takes $49$
distinct values, all at most $0.2801$. Lean proves that the stored costs dominate the constants produced by the
covers for the $73$ functions $\chi$ at the $49$ radii. Applied to fixed finite collections of signed columns, each of
the fourteen functions gives a Gram matrix whose limit is diagonal in the labels, by (\ref{eq:gram-limit}).

\subsection{The uniform diagonal square estimate}\label{supp:diagonal}
This subsection justifies the form (\ref{eq:I3-diagonal}) used in step~3 of the proof of
Proposition~\ref{prop:endpoint}. It is \cite[Lemma~5.1]{maynard2015}, in the following form. That lemma is stated for dual variables
$y_{\mathbf r}$ supported on tuples with $\prod_jr_j<R$ squarefree and coprime to $W=\prod_{p\le D_0}p$, where
$D_0=\log\log\log N$, for $n$ with $N\le n<2N$ in a residue class $\nu\bmod W$, and with $y_{\max}=\sup|y_{\mathbf r}|$; its
conclusion is the main term $(N/W)\sum_{\mathbf r}y_{\mathbf r}^2/\prod_j\phi(r_j)$ with error
$O(y_{\max}^2\phi(W)^kN(\log R)^k/(W^{k+1}D_0))$, the remainders of the counts contributing
$O(y_{\max}^2R^2(\log R)^{4k})$. There $R=N^{\theta_M/2-\delta}$ for a level $\theta_M\le1$ and a small $\delta>0$. We take
$N=x$, $k=39$ and $R=x^{\theta}$, which is of this form with $\theta_M=2\theta+2\delta<1$; for large $x$ our $W$ is
that of \cite{maynard2015} with $D_0=\log\log\log x$, and $I_x$ differs from $[x,2x)$ in at most one integer. The proof
of the lemma uses neither the sizes of the prime factors of the $r_j$ nor the condition $(\nu+h_i,W)=1$ imposed on
$\nu$ elsewhere in \cite{maynard2015}: for every $\nu$ the number of $n$ in the class $\nu\bmod W$ and in a class modulo
$\prod_j[d_j,e_j]$ is $N/(W\prod_j[d_j,e_j])+O(1)$. Its error terms depend on the array only through $y_{\max}$.
So, with $y_{\max}\le\mathsf M\Lambda_R^{-39}$ and $\Lambda_R=(\phi(W)/W)\rho\log x$, the errors are
$O(\mathsf M^2\Lambda_R^{-78}x^{2\theta}(\log x)^{O(1)})$ and $O(\mathsf M^2(\theta/\rho)^{39}\mathfrak C_x/\log\log\log x)$, uniformly in $b$
and in the arrays. The same statement is \cite[Proposition~3.4]{openai186}, whose error is stated to be uniform for
fixed supremum and support bounds; its formal version is named in Table~\ref{tab:concordance}.

\subsection{The triangle bound in the proof of Proposition~\ref{prop:endpoint}}\label{supp:triangle}
This subsection proves the inequality (\ref{eq:triangle}) of step~5 of the proof of Proposition~\ref{prop:endpoint}:
for all large $x$, simultaneously for all $\xi\in[0,0.2801]$, $\mathrm{Tri}(x,0.49995-\xi)\ge(0.4999-\xi)^2/(2\rho^2)$,
where $\mathrm{Tri}(x,z)=\Lambda_R^{-2}\sum_{ab\le x^{z}}\mu^2(a)\mu^2(b)\mathbf 1_{(ab,W)=1}/(\phi(a)\phi(b))$.

Let $h=10^{-5}$ and $S(x,u)=\Lambda_R^{-1}\sum_{a\le x^{u}}\mu^2(a)\mathbf 1_{(a,W)=1}/\phi(a)$. By item I5,
$S(x,u)\to u/\rho$ for each fixed $u>0$. Apply this to the $50{,}001$ values $u=ih$, $1\le i\le50{,}001$, and to the
strip masses $S(x,(k+2)h)-S(x,(k+1)h)\to h/\rho$, $0\le k\le50{,}000$. Since these are finitely many limits, for
all large $x$ we have, for all such $i$ and $k$,
\[
S(x,ih)\ge(1-h)\frac{ih}{\rho},\qquad S(x,(k+2)h)-S(x,(k+1)h)\ge(1-h)\frac h\rho .
\]
Fix $\xi$, put $z=0.49995-\xi$, $N=\lfloor z/h\rfloor$ and $n=N-2$; then $2\le N\le50{,}000$. For $0\le k<n$ let the
rectangle $Q_k$ be the set of pairs $(a,b)$ with $x^{(k+1)h}<a\le x^{(k+2)h}$ and $b\le x^{(n-k)h}$. Then
$ab\le x^{(n+2)h}\le x^{z}$, so each $Q_k$ lies in the triangle $ab\le x^z$, and the $Q_k$ are disjoint because their
$a$-ranges are. Hence
\[
\begin{aligned}
\mathrm{Tri}(x,z)&\ge\sum_{k<n}\big(S(x,(k+2)h)-S(x,(k+1)h)\big)S(x,(n-k)h)\\
&\ge\frac{(1-h)^2h^2}{\rho^2}\sum_{k<n}(n-k)=\frac{(1-h)^2h^2n(n+1)}{2\rho^2}\ge\frac{((1-h)nh)^2}{2\rho^2}.
\end{aligned}
\]
Finally $nh>z-3h=0.49992-\xi$, and $(1-h)(0.49992-\xi)\ge0.49992-\xi-10^{-5}\cdot0.5\ge0.4999-\xi$, which gives
(\ref{eq:triangle}). The difference between the lift cutoff $0.49995$ and $0.4999$ pays for the grid.

\emph{Size of the error in step~4.} The error of step~4 is roughly $\binom{39}2(0.49995/\rho)^{39}\mathsf M^2/(w\log w)$
times $\mathfrak C_x$, with $w=\lfloor\log\log\log x\rfloor$. Since $(0.49995/\rho)^{39}>8\cdot10^{10}$, the bound is
effective only in the limit; the argument uses nothing more.

\subsection{The main-term computation}\label{supp:main-term}
This completes the outline of Section~\ref{sec:gram} of the paper.
\emph{Outline of proof.}
\begin{enumerate}
\item Expand the two amplitudes and interchange the sums. The inner sum over $n$ is a sum of $f(n+h_i)$ over a
residue class to the modulus of a compatible pair.
\item Replace each inner sum by its expected value. The total error is bounded by the coherent estimate,
because the sieve coefficients are bounded by a power of $\log x$.
\item The resulting principal term is an expectation over independent uniform units modulo each prime $p>w$. With
the states $0$ (prime absent) and $j$ (prime at site $j$) its local matrices are
\[
\mathsf L_p(0,0)=1,\quad \mathsf L_p(0,j)=-\frac1{(p-1)^2},\quad \mathsf L_p(j,j)=\frac{p^2-p-1}{(p-1)^3},\quad
\mathsf L_p(j,k)=-\frac{p+1}{(p-1)^3}\quad(j\ne k).
\]
Their total absolute deviation from the diagonal approximation is $o(\Lambda_R^{38})$, uniformly over signed
arrays: with $38$ sites it is at most $\exp(8816/w)-1$ times the product of the trivial bounds for the two arrays.
Since $w=\lfloor\log\log\log x\rfloor$, this factor is about $8816/\log\log\log x$; it tends to $0$, but very
slowly, which is harmless here because only the limit is used.
\item The diagonal approximation is the \emph{harmonic inner product} of the two arrays $y,y'$ of dual variables,
$\Lambda_R^{-38}\sum_{\hat{\mathbf r}}y_{\hat{\mathbf r}}y'_{\hat{\mathbf r}}/\prod_{j\ne i}\phi(r_j)$, which converges
to the integral in (\ref{eq:gram-limit}) by item I2.
\end{enumerate}

\subsection{Structure of the upper bound (\ref{eq:signed-column})}
\emph{Proof.} The proof is given in full in \S\S\ref{pf:covers}--\ref{pf:slices}; here is its structure. The idea is
to dominate $\chi$ by a sum over divisors of $n+h_i$ and to evaluate the resulting sums by a moment estimate with an
auxiliary sieve weight.
\begin{enumerate}
\item \emph{Covers.} For each $\chi$ other than the prime event and the prime resource there is a finite family of
sets $\mathcal M_t$ of integers $m$, each a prime $p\ge x^{\xi_0}$ or a product of two such primes, with weights
$\mathsf w_t\ge0$ (the \emph{cover}), such that $\chi(n')\le\sum_t\mathsf w_t\#\{m\in\mathcal M_t:m\mid n'\}$ for
every integer $n'\in[x,x^{1+10^{-6}}]$ in the support of $\chi$. For the five-prime events the sets are
products of two primes in pairs of $72$ logarithmic bins, with three integer weight tables; for the triples the
weights are a hinge function of the logarithm of a prime divisor; for the increments of the five-prime events they
are closed bands for the product of the two largest primes (\S\ref{pf:covers}).
\item \emph{A moment estimate for divisor-restricted sums.} Let $\mathsf s\ge0$, and let the cover have
$\sum_m\mathsf w_m\le x^{\mathsf s}$, bounded reciprocal mass $\sum_m\mathsf w_m/m$, and all $m$ coprime to $W$ and
to the carrier. For two products of a $38$-site sieve array of radius $r$ and a one-site auxiliary array of
radius $\zeta_{\mathrm{aux}}$ with $\mathsf s+2(r+\zeta_{\mathrm{aux}})<1$, the sum over $m$ and over
$n\equiv b_0\ (W)$ with $m\mid n+h_i$ equals the reciprocal mass times the product of the two harmonic inner
products, up to $o(\mathfrak P_x)$, uniformly in the cover. It needs no distribution estimate (\S\ref{pf:moment}).
\item \emph{The auxiliary weight.} We use the sharp auxiliary weight of \cite[\S5.2--5.3]{sharifi182} (item I5) at
radius $\zeta_{\mathrm{aux}}$. It equals $1$ on integers with no prime factor below $x^{\zeta_{\mathrm{aux}}}$; since
all prime factors of an integer in an event are at least $x^{\xi_0}$ with $\xi_0>\zeta_{\mathrm{aux}}$, inserting
its square does not change $\chi(n+h_i)$. Its diagonal energy tends to $1/\zeta_{\mathrm{aux}}$.
\item \emph{Costs.} Steps 1--3 give (\ref{eq:signed-column}) with $K_\chi(s)$ replaced by the limit superior of the
reciprocal mass of the cover divided by $\zeta_{\mathrm{aux}}$, where $\zeta_{\mathrm{aux}}$ is the largest admissible
auxiliary radius at the radius $\xi_s$ less $10^{-4}$. Lean proves that the stored $K_\chi(s)$ is at least this
quantity, for the $73$ functions $\chi$ at the $49$ radii.
\item \emph{The prime event.} For $\chi=\chi_{\mathrm P}$ no cover is needed ($m=1$). We split the retained
configurations into radial slices of width $1/20000$ and use the auxiliary radius $0.49995-r$ on the slice with
upper end $r$. This gives the weight $1/(0.4999-\xi)$ on $0\le\xi\le0.2801$, hence $U_{i,s}$ (\S\ref{pf:slices}).
\item \emph{Signs.} Distinct radial cells and distinct labels have disjoint retained supports. So their mixed
main terms vanish, and the bound holds for signed $\mathbf v$.
\end{enumerate}

\subsection{The three bounds for the grouped labels}\label{supp:three-bounds}
This completes Section~\ref{sec:grouped} of the paper.
We bound the three sums on the right from below as $x\to\infty$ in $\mathcal L$.
\begin{itemize}
\item \emph{Main terms.} By (\ref{eq:gram-limit}) and Section~\ref{sec:coverage}, applied to the labels of every
nonzero entry of $A_k$, each off-diagonal pair of labels contributes $0$ in the limit, and
\[
\liminf\ \frac{[A_k,\Gr^{(k)}]}{L_0}\ \ge\ \sum_{\mathsf g}\mathfrak a_{k\mathsf g}\frac{E_{\mathsf g}}{\mu_{\mathsf g}},\qquad
\mathfrak a_{k\mathsf g}=\frac{\min(\mathfrak d_k^-A_{k,\mathsf g\mathsf g},\ \mathfrak d_k^+A_{k,\mathsf g\mathsf g})}{L_0},
\]
where the adverse end of the density interval is taken according to the sign of $A_{k,\mathsf g\mathsf g}$.
\item \emph{Resource terms.} $[\widehat Z_u,\Gr_u]$ is the sum over the columns $\mathbf z$ of $Z_u$ of the left side of
(\ref{eq:signed-column}) with $\chi=\chi_u$ and $\mathbf v=\mathbf z/L_0$. Hence
\[
\limsup\ [\widehat Z_u,\Gr_u]\le\sum_{\mathsf g}\mathrm{ch}_{u\mathsf g}\,\mu_{\mathsf g}\,\mathrm{cost}_u(\mathsf g),\qquad
\mathrm{ch}_{u\mathsf g}=\frac{(Z_uZ_u^{\mathsf T})_{\mathsf g\mathsf g}}{L_0^2\,\mu_{\mathsf g}}.
\]
\item \emph{Residuals.} Let $\mathsf t_{\mathsf g}=\max\big(0,\sum_{\mathsf h\ne\mathsf g}|\Rem_{e,\mathsf g\mathsf h}|-\Rem_{e,\mathsf g\mathsf g}\big)$.
Then $\Rem_e+\operatorname{diag}(\mathsf t)$ is symmetric and diagonally dominant, hence positive semidefinite. By
(\ref{eq:remainder}),
\[
32^2[\Res_e,\Gr_e]=[\Res_e^{+}(\Res_e^{+})^{\mathsf T},\Gr_e]-[\Res_e^{-}(\Res_e^{-})^{\mathsf T},\Gr_e]
+[\Rem_e+\operatorname{diag}(\mathsf t),\Gr_e]-\sum_{\mathsf g}\mathsf t_{\mathsf g}\Gr_e[\mathsf g,\mathsf g].
\]
The first and third terms are nonnegative because $\Gr_e$ is positive semidefinite. The second is bounded by
(\ref{eq:signed-column}) applied to each column of $\Res_e^{-}$, and the last by (\ref{eq:signed-column}) applied to
the coordinate vectors. Hence
\[
\liminf\ \frac{[\Res_e,\Gr_e]}{24L_0^2}\ \ge\ -\sum_{\mathsf g}\mathrm{ch}_{e\mathsf g}\,\mu_{\mathsf g}\,\mathrm{cost}_e(\mathsf g),
\qquad
\mathrm{ch}_{e\mathsf g}=\frac{(\Res_e^{-}(\Res_e^{-})^{\mathsf T})_{\mathsf g\mathsf g}+\mathsf t_{\mathsf g}}{24\,(32L_0)^2\,\mu_{\mathsf g}}.
\]
\item \emph{Rounding.} Replacing $L_0^2\sqrt{\mu_{\mathsf g}\mu_{\mathsf h}}$ by $\hat\mu_{\mathsf g}\hat\mu_{\mathsf h}$ on the left of
(\ref{eq:paired}) costs at most $(445\hat\mu_{\mathsf g}+\sum_{\mathsf h}\hat\mu_{\mathsf h}+445)/L_0^2$ times
$\mathrm{cost}_{\mathrm P}(\mathsf g)$ on the prime diagonal of the label group $\mathsf g$.
\end{itemize}
We call the numbers $\mathrm{ch}_{u\mathsf g},\mathrm{ch}_{e\mathsf g}\ge0$ the \emph{charges} of the label group.
Collecting the coefficients of $E_{i,s}$ and $U_{i,s}$ for $s\in\mathsf g$ gives
\[
\liminf_{x\in\mathcal L}\frac1{\mathfrak P_x}\sum_{\substack{n\in I_x\\ n\equiv b_0\,(W)}}\mathbf 1_{\mathbb P}(n+h_i)
\Big(\sum_{s\ \mathrm{grouped}}V_s(x,n)\Big)^2\ \ge\ \sum_{s\ \mathrm{grouped}}\big(\alpha_sE_{i,s}+\beta_sU_{i,s}\big),
\]
which is (\ref{eq:grouped-lower}) of the paper,

with the rational coefficients, for $s\in\mathsf g$,
\[
\alpha_s=\frac{\sum_k\mathfrak a_{k\mathsf g}}{\mu_{\mathsf g}}-\sum_{\chi}\mathrm{ch}_{\chi\mathsf g}K_\chi(s),\qquad
\beta_s=-\frac{445\hat\mu_{\mathsf g}+\sum_{\mathsf h}\hat\mu_{\mathsf h}+445}{L_0^2\,\mu_{\mathsf g}}-\mathrm{ch}_{\mathrm P\mathsf g}-\mathrm{ch}'_{\mathrm P\mathsf g}.
\]
Here the sum over $\chi$ runs over the $25$ events and $48$ resources other than the prime event and the prime
resource, and $\mathrm{ch}_{\mathrm P\mathsf g}$, $\mathrm{ch}'_{\mathrm P\mathsf g}$ are the charges of the prime
event and of the prime resource, whose cost is a weighted energy $U_{i,s}$ and therefore enters $\beta_s$.

\section{Proof of the four bounds}\label{sec:four-bounds}
This section completes Sections~\ref{sec:loss}--\ref{sec:uncut} of the paper: it derives the bounds
(\ref{eq:uncut})--(\ref{eq:deleted}) from (N1)--(N14). Table~\ref{tab:terminal} collects the constants of
Theorem~\ref{thm:terminal-arithmetic}.

\begin{table}[htbp]\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Bound (multiple of $M$) & Source\\
\midrule
$\mathcal N(F)$ & $\ge1.0011666$ & (\ref{eq:uncut}), Section~\ref{sec:uncut}\\
$\Loss$ & $\le0.001121271547$ & (\ref{eq:loss}), Section~\ref{sec:loss}\\
$\Xi(F)$ & $\le0.000024$ & (\ref{eq:debit-F}), Section~\ref{sec:debit}\\
$\|D\|^2$ & $\le0.00017$ & (\ref{eq:deleted}), Section~\ref{sec:loss}\\
$\Xi(D)$ & $\le0.01815\,\|D\|^2$ & Lemma~\ref{lem:debit-deleted}\\
$\Xi(G)$ & $\le0.0000443013$ & Theorem~\ref{thm:terminal-arithmetic}\\
excess & $\ge1.027153\times10^{-6}>10^{-6}$ & Theorem~\ref{thm:terminal-arithmetic}\\
\bottomrule
\end{tabular}
\caption{The constants of Theorem~\ref{thm:terminal-arithmetic}. The first four rows are its hypotheses, the fifth is
used in its proof, and the last two are its conclusions. The Lean declarations are listed in the concordance
(Table~\ref{tab:concordance}); a program of the release replays the same arithmetic in exact rationals.}\label{tab:terminal}
\end{table}

\begin{remark}\label{rem:excess}
The excess $1.027\times10^{-6}M$ is small compared with the individual terms; it is about $0.09\%$ of the
restriction loss (\ref{eq:loss}). Several allowances in (\ref{eq:loss})--(\ref{eq:deleted}) contain room over the
enclosures behind (N1)--(N14), for example $5\%$ on the middle masses and $2.5\%$ on the
ceilings for the repricing correction; the bound (\ref{eq:loss}) itself exceeds the total of its budget by
$10^{-6}M$ (Table~\ref{tab:loss}). Others are tight: the computed bounds for the two outer images are within
$0.04\%$ and $0.0037\%$ of the constants in (N10) and (N11), and some single-site comparisons have relative
margins near $10^{-5}$. Table~\ref{tab:fields} of the paper lists the smallest margins.
\end{remark}

\subsection{The restriction loss}
In this subsection a \emph{unit} is $10^{-12}M$; the notation is that of Section~\ref{sec:loss} of the paper.

\emph{The mass floor.} By (N1), $2^{27}\sum_c\mathfrak m(c)\ge12639703481$, the sum of the nine lower bounds.
Here $\sum_c\mathfrak m(c)$ is $100^{39}$ times the mass of $F$ under the grid law of Section~\ref{sec:uncut};
the factor $100^{39}$ comes from the normalization of the computation on the grid, in which each one-site measure is
multiplied by $100$. The comparison of the grid law with $\nu$ (Section~\ref{sec:uncut}) turns this into the
\emph{mass floor}
\begin{equation}\label{eq:floor}
94.17312\le100^{39}M .
\end{equation}
It is used to convert absolute bounds into multiples of $M$.

\begin{lemma}\label{lem:split}
Let $\mu$ be a finite measure, $\lambda>0$, and $f,g\in L^2(\mu)$. Then
$\int f^2\,d\mu\le(1+\lambda)\int g^2\,d\mu+(1+\lambda^{-1})\int(f-g)^2\,d\mu$.
\end{lemma}

\begin{proof}
Pointwise, $(1+\lambda)g^2+(1+\lambda^{-1})(f-g)^2-f^2=(\lambda g-(f-g))^2/\lambda\ge0$.
\end{proof}

\emph{From (N10)--(N14) to bounds for the actual fields.} The statements (N10), (N11), (N13) and (N14) bound
tabulated approximations of the fields, on events that contain the relevant supports, together with the $L^2$
distance from the actual fields. We deduce the bounds of Table~\ref{tab:loss} for the actual fields; the notation $\mathrm{Reg}_g$, $\Omega^\sharp_g$, $\epsilon_g$, $Y^{\mathrm s}$, $\Upsilon^\sharp_g$, $\mathsf r_g$, $\mathsf k^{\mathrm{pair}}_g$, $\mathsf k^{\mathrm{joint}}_g$ is that of \S\ref{supp:fields}. Two
different constants therefore occur for each image: the \emph{computed constant} in (N10)--(N14), which bounds
the approximating field, and the \emph{budget constant} in Table~\ref{tab:loss}, which bounds the actual field and
is larger.
\begin{itemize}
\item \emph{Low image.} Lean proves that $\|\mathbf 1_{\Omega_0}\mathcal AF\|^2\le\int_{\mathrm{Reg}_0}(\mathcal AF)^2$.
By (N10) and Lemma~\ref{lem:split} with $\lambda=1/10$, on the event $\Omega^\sharp_0\supseteq\mathrm{Reg}_0$,
\[
\|\mathbf 1_{\Omega_0}\mathcal AF\|^2\le1.1\cdot1{,}196{,}124+11\,\epsilon_0^2\cdot10^{12}
=1{,}315{,}737.08\ldots\le1{,}375{,}543\ \text{units}.
\]
\item \emph{High image.} In the same way (N11) gives
$1.1\cdot179{,}904{,}296+11\,\epsilon_{23}^2\cdot10^{12}=197{,}894{,}726.27\ldots\le206{,}889{,}941$ units.
\item \emph{Middle masses.} By (N12) and \eqref{eq:floor}, $\|D_g\|^2\le\mathsf r_g\,M/94.17312\le\mathsf m_g$ units,
where $\mathsf m_g$ is the integer in the column ``mass'' of Table~\ref{tab:middle}; the inequality
$\mathsf r_g\le94.17312\cdot10^{-12}\,\mathsf m_g$ is an exact check for each $g$.
\item \emph{Middle pair images.} Here the order of the steps matters, because (N13) controls the
error $\mathcal A^{\mathrm e}F-Y^{\mathrm e}$ only in $L^2(\nu^{39})$. Since $\Omega_g=\{D_g\ne0\}\subseteq\Omega^\sharp_g$, Lemma~\ref{lem:split}
with $\lambda=29/100$, applied to $\nu^{39}$ restricted to $\Omega^\sharp_g$, gives
\[
\|\mathbf 1_{\Omega_g}\mathcal A^{\mathrm e}F\|^2\le\int_{\Omega^\sharp_g}(\mathcal A^{\mathrm e}F)^2\,d\nu^{39}
\le1.29\int_{\Omega^\sharp_g}(Y^{\mathrm e})^2\,d\nu^{39}+\tfrac{129}{29}\int(\mathcal A^{\mathrm e}F-Y^{\mathrm e})^2\,d\nu^{39}.
\]
Only now do we pass to $\nu^\sharp_g\ge\nu^{39}$ in the first integral. By (N13),
$\|\mathbf 1_{\Omega_g}\mathcal A^{\mathrm e}F\|^2\le1.29\,\mathsf k^{\mathrm{pair}}_g+\tfrac{129}{29}(2.5\cdot10^{-7})^2\cdot10^{12}\le\mathsf b^{\mathrm{pair}}_g$
units, where $\mathsf b^{\mathrm{pair}}_g$ is the budget constant of Table~\ref{tab:middle}; the last inequality is
$59856\,\mathsf k^{\mathrm{pair}}_g+12900\le46400\,\mathsf b^{\mathrm{pair}}_g$.
\item \emph{Middle joint terms.} By (N14), $\Upsilon\le\Upsilon^\sharp_g$ on the support of $D_g$, and Young's
inequality with parameter $1/20000$ for $2\langle D_g,\mathcal A^{\mathrm s}F-Y^{\mathrm s}\rangle$,
$\mathcal J_g\le\mathsf k^{\mathrm{joint}}_g+\mathsf m_g/20000+20000\,(2.5\cdot10^{-7})^2\cdot10^{12}\le\mathsf b^{\mathrm{joint}}_g$
units; the last inequality is $20000\,\mathsf k^{\mathrm{joint}}_g+\mathsf m_g+25{,}000{,}000\le20000\,\mathsf b^{\mathrm{joint}}_g$.
\end{itemize}
The integer comparisons are proved in Lean for all $22$ groups.

\emph{The outer masses.} The bound $\|D_0\|^2\le3{,}647{,}432$ units is proved in Lean from \eqref{eq:floor}; it
needs no further numerical input. For the high group, the panels of (N9) cover the support of $D_{23}$ and
$\mathsf w_{ab}$ bounds the mass of a cube (\S\ref{supp:fields}); configurations with both high marks in one band
are counted twice by the ordered pairs of sites, which the factor $1/\mathrm{sym}_i$ corrects. Hence (N9) gives
$100^{39}\|D_{23}\|^2\le44.6\cdot10^{-15}\sum_i\mathsf u_i$. The integers $\mathsf u_i$ total
$8{,}719{,}755{,}199$. The budget constant $4{,}135{,}470$ is derived from a fixed allocation of
$8{,}732{,}065{,}023$ units to the nine bands; the formal proof uses only
$\sum_i\mathsf u_i\le8{,}732{,}065{,}023$, so the difference of $12{,}309{,}824$ units is unused room. This gives
$100^{39}\|D_{23}\|^2\le44.6\cdot8732065023\cdot10^{-15}$ and, by \eqref{eq:floor},
$\|D_{23}\|^2\le4{,}135{,}470$ units.

\emph{Conclusion.} By (\ref{eq:outer-young}) with the entries of Table~\ref{tab:loss},
\[
\begin{aligned}
\Loss_0+\Loss_{23}&\le\big(\tfrac35+1.312522\big)3{,}647{,}432+\tfrac53\cdot1{,}375{,}543\\
&\quad+(7+1.312522)\,4{,}135{,}470+\tfrac17\cdot206{,}889{,}941\le73{,}200{,}257 .
\end{aligned}
\]
By (\ref{eq:middle-young}) with the stored Young parameters $t_g$ of Table~\ref{tab:middle}, each middle $\Loss_g$ is at most
the integer in the column ``cost'' of that table, and these sum to $1{,}047{,}071{,}290$. Hence, by
(\ref{eq:loss-groups}),
\[
\Loss\le1{,}120{,}271{,}547\cdot10^{-12}M\le0.001121271547\,M ,
\]
which is (\ref{eq:loss}). The second inequality is not sharp: the formal proof establishes the first bound and
then uses the weaker constant of (\ref{eq:loss}), which is the one that enters
Theorem~\ref{thm:terminal-arithmetic}. The deleted masses total at most
$3{,}647{,}432+160{,}362{,}542+4{,}135{,}470=168{,}145{,}444$ units, which gives (\ref{eq:deleted}).

\subsection{The repricing correction of \texorpdfstring{$F$}{F}}
Let $\Xi^{\mathrm g}_i$ be the grid version of the site-$i$ term of $\Xi(F)$ and $M^{\mathrm g}$ the grid mass. The
$37$ interior sites have equal terms, because $F$ is symmetric in the interior coordinates. Statements
(N6)--(N8) bound $100^{39}\Xi^{\mathrm g}_1$, $100^{39}\Xi^{\mathrm g}_0$ and $100^{39}\Xi^{\mathrm g}_{38}$ by
$1.025\,\mathsf d_1$, $1.025\,\mathsf d_0$ and $1.025\,\mathsf d_{38}$. By (N1), as in \eqref{eq:floor},
$100^{39}M^{\mathrm g}\ge12639703481/2^{27}$. An exact computation gives
$1.025\,(37\mathsf d_1+\mathsf d_0+\mathsf d_{38})\le0.000023998\cdot12639703481/2^{27}$; the left side is
$2.39821\cdot10^{-5}$ times $12639703481/2^{27}$. Therefore
\[
\sum_{i=0}^{38}\Xi^{\mathrm g}_i\le0.000023998\,M^{\mathrm g} .
\]
The transfer to $\nu$ is simpler than that of Section~\ref{sec:uncut}. The reference prices exceed the
prices only at retained indices above $85{,}897$ (Lemma~\ref{lem:debit-deleted}), so every inserted site that
contributes has grid index below $130{,}964-85{,}897<45{,}067$, where the grid law and $\nu$ agree; the at most
two sites of a retained configuration with index at least $45{,}067$ change the mass by a factor in
$[(1-2\cdot10^{-5})^2,(1+2\cdot10^{-5})^2]$. This gives $\Xi(F)\le0.000023998\cdot\frac{(1+2\cdot10^{-5})^2}{(1-2\cdot10^{-5})^2}M
\le0.000024\,M$.

\subsection{The unrestricted quotient}
\emph{Per-class comparisons.} Some of the comparisons between the grid quantities and the targets are proved
outright; the others are among (N1)--(N5).
\begin{itemize}
\item \emph{Proved.} The mass and endpoint increments vanish at the $28$ classes that are not changing. At the
classes $0$, $3$ and $35$ the single-prime targets are $0$ and Lean proves $\mathfrak s_i(c)\ge0$: at classes
$0$ and $3$ the increment is a nonnegative price difference times a square, and at class $35$ it vanishes.
\item \emph{Assumed.} The remaining comparisons are
\[
\begin{gathered}\mathfrak m(c)\le\Tg(c,0)\,2^{-20}\ \text{and}\ \mathfrak p(c)\le\Tg(c,4)\,2^{-20}\ \text{(nine classes)},\\
\Tg(c,r)\,2^{-20}\le\mathfrak s_i(c)\ \text{($34$ classes, $r=1,2,3$)}.\end{gathered}
\]
The first follows from (N1), because the upper bound there is at most $128\,\Tg(c,0)$ for each $c\in\mathcal C$. The
others are (N2)--(N5).
\end{itemize}

\emph{Grid quotient.} Summing the per-class comparisons gives
\[
\mathfrak m\le\frac{98747690}{2^{20}},\qquad
\mathfrak s_1\ge\frac{2597671}{2^{20}},\qquad
\mathfrak s_0,\ \mathfrak s_{38}\ge\frac{1452218}{2^{20}},\qquad
\mathfrak p\le\frac{151252}{2^{20}} .
\]
Let
\[
\begin{gathered}Q_0=\frac{91869339798531727264443072987184332662192823082517}{91756122093510361124395735367397088325482944921600}\\
\approx1.00123390,\qquad Q'=Q_0-0.00002564 .\end{gathered}
\]
For orientation: $Q_0$ is the lower end of the enclosure of the grid quotient
$(37\mathfrak s_1+\mathfrak s_0+\mathfrak s_{38}-\mathfrak p)/\mathfrak m$ in the $256$-bit computation, and
$0.00002564=1.00119224-1.0011666$ is the allowance by which the target $1.0011666$ of (\ref{eq:uncut}) lies below
the value $1.00119224$ that $Q_0$ gives after the transfer below. The proof treats $Q_0$ and $Q'$ only as explicit
rationals and uses two exact inequalities between them, both proved in Lean. The first is $Q'\cdot98747690\le37\cdot2597671+2\cdot1452218-151252$; the room is
$8.303$ units of $2^{-20}$. Hence
\[
Q'\,\mathfrak m\le37\,\mathfrak s_1+\mathfrak s_0+\mathfrak s_{38}-\mathfrak p .
\]

\emph{Transfer to $\nu$.} The passage from the grid law to $\nu$ changes the signed quadratic form by a controlled
amount. The perturbation lemma is proved in full in \S\ref{pf:transfer}; all its inputs are proved in Lean.
They are three comparisons of the two laws.
\begin{itemize}
\item On an occupied cell the ratio of the true to the grid bin mass lies in
$[1-3.266\times10^{-10},\,1+3.698086\times10^{-6}]$.
\item The vectors of square roots of the two bin laws differ in Euclidean norm by at most
$\epsilon_{\mathrm{bin}}=6.159\times10^{-9}$ at every index.
\item The unit-normalized profile vectors differ by at most $\epsilon_{\mathrm{vec}}=1.85\times10^{-6}$.
\end{itemize}
Let $\mathsf K_1=1429497779624109/131072000000000<10.907$ bound the squared norm of the stacked single-prime erasure
operator, and $\mathsf K_2=0.3135$ that of the endpoint operator. The signed operator changes by at most
$(2\mathsf K_1+4\mathsf K_2)\epsilon_{\mathrm{bin}}$, and the quotient of unit vectors by at most
$2(\mathsf K_1+\mathsf K_2)\epsilon_{\mathrm{vec}}$. Therefore
\[
\frac{\mathcal N(F)}{M}\ \ge\ Q'-(2\mathsf K_1+4\mathsf K_2)\,\epsilon_{\mathrm{bin}}
-2(\mathsf K_1+\mathsf K_2)\,\epsilon_{\mathrm{vec}}
=1.0011666031\ldots\ \ge\ 1.0011666 ,
\]
which is (\ref{eq:uncut}); the last inequality is the second of the two exact inequalities. The two transfer terms
total $4.1655\times10^{-5}$.

\section{The imported statements}\label{sec:imported-items}
This section restates the results that the paper takes from \cite{sharifi182}, its two companion articles,
\cite{openai186} and other unpublished sources, each with a locator; Table~\ref{tab:imported} gives the status of
every imported statement. The conventions on sources and versions are those of Appendix~\ref{app:imported} of the paper.

\begin{enumerate}
\item[\textbf{I1.}] \emph{The one-site law} ([M, \S2.2, (2.1)--(2.4)]). For $\zeta>0$ let $\nu_\zeta$ be
$e^{\gamma}\zeta$ times the law of the Poisson process of intensity $dv/v$ on $(0,\zeta]$. Its image under the
total is $\mathrm{Dk}(t/\zeta)\,dt$, and the restriction of $\nu_\zeta$ to configurations with all marks at
most $\eta_0$ is $\nu_{\eta_0}$. With a cutoff $v_0$, $\nu_\zeta$ is the product of $\mathrm{Dk}(t_0/v_0)\,dt_0$ for the
total of the marks below $v_0$ and of $\frac1{m!}\prod_{j\le m}dv_j/v_j$ on $v_0<v_j\le\zeta$, summed over $m\ge0$.
\item[\textbf{I2.}] \emph{The sampled amplitude and its limits} ([M, \S2.4--2.5, (2.9)--(2.12), \S11]). With
$W$, $b_0$ as in Section~\ref{sec:conventions} and dual variables $y_{\mathbf r}$ supported on tuples with
squarefree product coprime to $W$ and prime factors at most $R^{\zeta}$, the weights are
$\lambda_{\mathbf d}=B_R^{-k}(\prod_j\mu(d_j)d_j)\sum_{\mathbf r:\,d_j\mid r_j}y_{\mathbf r}/\prod_j\phi(r_j)$ and
$A(n)=\sum_{d_i\mid n+h_i}\lambda_{\mathbf d}$. For a bounded, almost everywhere continuous profile $\Phi$ and
$y=y[\Phi]$ sampled from $\Phi$ as in Section~\ref{sec:amplitude},
\[
B_R^{-k}\sum_{\mathbf r}\frac{y_{\mathbf r}^2}{\prod_j\phi(r_j)}\to\int\Phi^2\,d\nu^{k},\qquad
B_R^{-(k-1)}\sum_{\hat{\mathbf r}}\frac{\big(y^{(i)}_{\hat{\mathbf r}}-y[\mathcal E_i\Phi]_{\hat{\mathbf r}}\big)^2}{\prod_{j\ne i}\phi(r_j)}\to0,
\]
where $y^{(i)}_{\hat{\mathbf r}}=B_R^{-1}\sum_{a\ge1}y_{r_1\dots a\dots r_k}/\phi(a)$ sums out the $i$-th
coordinate. The first statement holds for any fixed number $k$ of coordinates, with the same proof, and its
formal statement is proved for general $k$; we use it with $k=37,38,39$ and, in step~7 of the proof of
Proposition~\ref{prop:endpoint}, with $k=41$, where it yields the statement for two summed coordinates. For smooth profiles this is quoted in [M]
from \cite{openai186} (Proposition~3.7 and Lemma~3.8, with the measure of (3.15)) and \cite[(5.7)--(5.9)]{maynard2015};
the arrays sampled are those of \cite[(3.2)]{openai186}.
\item[\textbf{I3.}] \emph{The ordinary Selberg square} ([M, \S2.4, the display after (2.10)]; quoted there from
\cite{openai186}, Proposition~3.4 and Lemma~3.8, and \cite[Lemma~5.1, (5.13)]{maynard2015}). For a bounded profile $\Phi$ with
$2\rho\,T_0<1$, where $T_0$ bounds the total $\sum_{j,b}y_{j,b}$ on its support,
$\sum_{n\in I_x,\ n\equiv b_0\,(W)}A_\Phi(x,n)^2=\mathfrak C_x(\|\Phi\|^2+o(1))$. We use the formal statement, which
is uniform in the residue: if $\Phi$ is measurable, bounded and almost everywhere continuous and
$\xi\le1399373467/5000000000=0.2798746934$ on its support, then for every $\varepsilon>0$ there is $x_0$ such
that for all $x\ge x_0$ and all integers $b$,
$|\sum_{n\in I_x,\ n\equiv b\,(W)}A_\Phi(x,n)^2-\|\Phi\|^2\mathfrak C_x|\le\varepsilon\,\mathfrak C_x$. Its \emph{diagonal form} (\cite[Proposition~3.4]{openai186}, whose last sentence states the uniformity, and
\cite[Lemma~5.1]{maynard2015}) is: for fixed $\theta<\tfrac12$ and $\mathsf M\ge0$,
$\sum_{n\in I_x,\ n\equiv b\,(W)}A_y(x,n)^2=(x/W)\sum_{\mathbf r}y_{\mathbf r}^2/\prod_j\phi(r_j)+o(\mathfrak C_x)$, uniformly over all
residues $b$ and all arrays $y$ with $|y_{\mathbf r}|\le\mathsf M\Lambda_R^{-39}$ supported on tuples whose product is
squarefree, coprime to $W$ and at most $x^{\theta}$; no condition on the sizes of the prime factors is needed. It is
used in this form in the proof of Proposition~\ref{prop:endpoint}, see (\ref{eq:I3-diagonal}).
\item[\textbf{I4.}] \emph{Products of prime intervals} ([M, \S4.3]; quoted there from \cite{openai186},
Propositions~2.10 and~2.13; we use the formal statements). (a) Indicators of prime intervals satisfy the
Siegel--Walfisz property (Proposition~2.10). (b) \emph{Prime-box estimate}: let $m$ prime intervals
$[Y_j,2Y_j]$ have $Y_j\ge x^{0.16}$ and $x/C\le\prod_jY_j<x$, and suppose that a proper subset of them has
product in $[x^{a-10^{-10}},\sqrt x]$. Then the indicator of the product set satisfies the coherent estimate on
every modulus family on which the bilinear estimate I6 or I10 holds, uniformly in the location of the intervals.
(c) \emph{Boundary-mass bound}: among boxes of ratio $1+\eta'$, $\eta'=(\log x)^{-A}$, those that meet a fixed
comparison wall have total mass $O((\eta'+x^{-0.16})\,x(\log x)^{m})$. Estimates on boxes pass to a region bounded
by comparison walls when these boundary terms are controlled (Proposition~2.13).
\item[\textbf{I5.}] \emph{The sharp auxiliary weight} ([M, \S5.2--5.3, (5.2)--(5.3)]; quoted there from
\cite{openai186}, Lemma~3.9 and Proposition~3.10). For $Z=x^{z}$ put
$G_Z=\sum_{b\le Z,\,(b,W)=1}\mu^2(b)/\phi(b)$; then $G_Z=(z+o(1))\Lambda_x$ uniformly for $z$ in compact subsets of
$(0,\infty)$. The auxiliary weight at site $i$ is
$G_Z^{-1}\sum_{b\le Z,\,(b,W)=1}\mu^2(b)\prod_{p\mid b}(1-p\mathbf 1_{p\mid n+h_i})/(p-1)$. It equals $1$ when $n+h_i$
has no prime factor up to $Z$, and the energy of a sieve array multiplied by it converges to the integral of the
squared profile divided by $z$, provided the radii satisfy the condition of step~2 of
Section~\ref{sec:upper}.
\item[\textbf{I6.}] \emph{The incidence Type II estimate} ([Inc, \S2.2, Theorem~2.1; \S9.1, Corollary~9.3]). Fix
$\varpi,\delta>0$ and $\gamma_{\mathrm{II}}$ with
\[
12\varpi+6\delta<\gamma_{\mathrm{II}}<\tfrac12-2\varpi,\qquad 2\gamma_{\mathrm{II}}+4\varpi+2\delta<1,\qquad \gamma_{\mathrm{II}}>16\varpi+7\delta,\qquad
5\gamma_{\mathrm{II}}>\tfrac32+40\varpi+16\delta .
\]
Let $\alpha,\beta$ be coefficient sequences at scales $U,N$ with $UN\asymp x$ and $N=x^{\gamma_{\mathrm{II}}}$, with $\beta$
satisfying the Siegel--Walfisz property of [Inc, (2.2)]. Then for every $A$,
$\sum_q|\Delta(\alpha*\beta;q,a_q)|\ll_Ax(\log x)^{-A}$, the sum being over $q\ll x^{1/2+2\varpi}$ dividing a
squarefree $P$ with all prime factors below $x^{\delta}$, uniformly in $P$ and in coherent primitive residues
(Theorem~2.1). For $0<\delta'<\delta$ the same holds over squarefree triply $x^{\delta'}$-densely divisible
$q\ll x^{1/2+2\varpi}$ (Corollary~9.3). The estimate assumes A3. With the bilinear range of \cite{polymath8a} it
covers all factors with exponent between $a$ and $\tfrac12$ when the crossover exponent $\theta_+$ satisfies
$\theta_+>\tfrac14+14\varpi+4\delta$ and $68\varpi+14\delta<1$ ([Inc, \S10.1, (10.3)]).
\item[\textbf{I7.}] \emph{The parametric Harman minorant} ([Inc, \S10, (10.1)--(10.2), Proposition~10.1; \S11.1;
\S11.6; Theorem~11.1]). Let $I,a,c$ be cutoffs with $L=1-a$, $\lambda=1-2a$, $\zeta=1-I-a$ and
\[
\tfrac25<a<\tfrac5{12},\qquad \tfrac1{10}<\lambda<\zeta<I<a<c<\tfrac12,\qquad 2I+3a<2,\qquad 3I+7a<4,\qquad 2I+a>1 .
\]
A smooth factor of exponent at least $I$ satisfies the one-factor estimate when $I>\tfrac14+7\varpi+2\delta$
(Proposition~10.1(i)). The six sifted families count integers $p_1\cdots p_jm$ with $m$ free of prime factors
below $x^{\lambda}$ and prime exponents $\alpha_1,\alpha_2,\dots$ subject to: (1) no primes; (2)
$\lambda\le\alpha_1<a$; (3) $\lambda\le\alpha_2<\alpha_1<a$, $\alpha_1+\alpha_2<a$; (4) the same order,
$\alpha_1+\alpha_2>L$, $\alpha_2<\zeta$; (5) $\lambda\le\alpha_3<\alpha_2<\alpha_1<a$, $\alpha_1+\alpha_2<a$,
$\alpha_3<\zeta$; (6) $\lambda\le\alpha_3<\alpha_2<a$, $\alpha_3+\alpha_4<a$, $\alpha_2<\zeta$,
$\alpha_4\ge\alpha_3$. In Section~\ref{sec:minorants} these are $\Theta_0,\dots,\Theta_5$, with the literal strict
inequalities of the formal source. Under these conditions, $\theta+a<1$ and three convolution inputs, there is a
function $f_{\mathrm H}$ with $-24\le f_{\mathrm H}\le\mathbf 1_{\mathbb P}$, supported on integers free of prime factors below
$x^{\lambda}$, with distribution exponent $\theta$ to squarefree smooth moduli (Theorem~11.1). In the Heath-Brown
decomposition at most forty factors occur, and every factor of exponent at least $\tfrac1{10}$ is smooth
([Inc, \S11.3]). The multiplicity $24=4+20$ is computed in [M, \S4.2] and [Inc, \S11.6].
\item[\textbf{I8.}] \emph{The sharp minorant} ([M, \S4.1, (4.1); \S4.3; (3.5)]). With $a=0.41361$,
$I=0.34941$ and $\tau_0=10^{-10}$, the function $\mathbf 1_{\mathbb P}-24\cdot\mathbf 1_{\Pi_5(a)}$ satisfies the
coherent estimates of its schedule under the distribution inputs I4, I6, I7, I10 and I12. There is no single
numbered theorem in [M]; we use the formal statement, specialized to the $2{,}942$ parameter choices.
\item[\textbf{I9.}] \emph{Primes on densely divisible moduli} (\cite{openai186}, Corollary~2.19, also quoted in
[M, \S3.3, (3.4)]; order three uses \cite[Prop.~1]{stadlmann2023}). Under A1 and A2, $\mathbf 1_{\mathbb P}$
satisfies the coherent estimate on $j$-tuply $x^{\delta}$-densely divisible moduli $q\ll x^{1/2+2\varpi}$ if
$108\varpi+30\delta<1$ ($j=1$), $280\varpi+80\delta<3$ ($j=2$) or $240\varpi+80\delta<3$ ($j=3$).
\item[\textbf{I10.}] \emph{Bilinear ranges} (\cite{openai186}, Proposition~2.16, also quoted in [M, \S3.3]). With
$\sigma_{\mathrm m}=\tfrac12-a+\tau_0$, the bilinear (Type~I/II) estimate holds to order one if
$54\varpi+15\delta+5\sigma_{\mathrm m}<1$ and to order two if $56\varpi+16\delta+4\sigma_{\mathrm m}<1$; these are
\cite[Thm.~2.8(i),(ii)]{polymath8a} combined with part (iv) there and $68\varpi+14\delta<1$. The statement in
\cite{openai186} also assumes $\varpi<\tfrac1{12}$, $\delta<\tfrac14+\varpi$, $\sigma_{\mathrm m}<\tfrac12$ and a factor of
size between $x^{1/2-\sigma_{\mathrm m}}$ and $x^{1/2}$; they hold here, since either displayed condition forces $\varpi<\tfrac1{54}$ and $\delta<\tfrac1{15}$, since $\sigma_{\mathrm m}<0.09$ for $a\ge0.41361$, and since the bilinear
factors have exponents in $[a-10^{-10},\tfrac12]=[\tfrac12-\sigma_{\mathrm m},\tfrac12]$.
\item[\textbf{I11.}] \emph{Sampled Type~III estimate under A1 and A2} (formal statement in the library of
\cite{openai186}; the text of \cite{openai186} has no numbered statement of this form. Its Type~III statement,
Proposition~2.17, taken from \cite[Thm.~2.8(v)]{polymath8a}, has the same condition on $\sigma$ but the length
conditions $x^{2\sigma}\le N_i\le x^{1/2-\sigma}$ and $N_iN_j\ge x^{1/2+\sigma}$; A1 and A2 appear there as Lemma~A.4). Assume A1 and A2. Let $0<\varpi<\tfrac1{12}$,
$\delta>0$ and $\sigma>\tfrac1{18}+\tfrac{28}9\varpi+\tfrac29\delta$, and let $\varepsilon>0$ be small in terms of these.
Let $\psi_1,\psi_2,\psi_3$ be smooth factors of lengths $N_i\ge8x^{\varepsilon/2}$ with
$N_1N_2N_3\ge x^{3/4+3\sigma/2-\varepsilon}/C$, and $\alpha$ a divisor-bounded sequence at scale $U$ with
$x/C\le UN_1N_2N_3\le Cx$. Then the coherent estimate holds for $\alpha*\psi_1*\psi_2*\psi_3$, with a saving
$x^{-2\varepsilon}$, over squarefree $x^{\delta}$-densely divisible moduli in a band of ratio $1+Cx^{-\varepsilon}$
with centre at most $Cx^{1/2+2\varpi+\varepsilon}$.
\item[\textbf{I12.}] \emph{Type~III estimate under A4} ([Kl, \S1.1, Theorem~1.1; \S3, Proposition~3.1]; sampled
form in \cite{sharifi182-lean}). Proposition~3.1 of [Kl] is Hypothesis~\ref{hyp:A4}. Theorem~1.1 of [Kl]: let
$\varpi,\delta>0$ and $0<\sigma<\tfrac16$ with $\sigma>\tfrac1{30}+\tfrac{56}{15}\varpi+\tfrac4{15}\delta$ and
$108\varpi+2\delta>1$; let $UN_1N_2N_3\asymp x$, $x^{2\sigma}\ll N_i\ll x^{1/2-\sigma}$ and
$N_iN_j\gg x^{1/2+\sigma}$ for $i\ne j$; let $\alpha$ be divisor-bounded at scale $U$ and $\psi_i$ smooth. Then
$\sum_q|\Delta(\alpha*\psi_1*\psi_2*\psi_3;q,a_q)|\ll_Ax(\log x)^{-A}$ over $x^{\delta}$-densely divisible
$q\ll x^{1/2+2\varpi}$, for coherent primitive residues. The form we use is the sampled fine-band statement of
\cite{sharifi182-lean}, which is not in the text of [Kl]: with $v<\tfrac1{12}$ in place of $\varpi$, the
hypotheses are $108v+2\delta>1$, $0<\sigma<\tfrac16$, $\sigma>\tfrac1{30}+\tfrac{56}{15}v+\tfrac4{15}\delta$,
$N_i\ge8x^{\varepsilon/2}$ and $N_1N_2N_3\ge x^{3/4+3\sigma/2-\varepsilon}/C^2$, for moduli in a band of ratio
$1+x^{-\varepsilon}$, with Hypothesis~\ref{hyp:A4} as a premise.
\item[\textbf{I13.}] \emph{Erasure operators} ([M, \S2.6, Lemma~2.1]; adapted there from
\cite[Lemma~6.1, Cor.~6.4]{polymath8b}). On profiles supported in total at most $T_0$,
$\sum_{i=1}^k\|\mathcal E_i\Phi\|^2\le\frac{T_0k\log k}{k-1}\|\Phi\|^2$. This is used only in \S\ref{err:spectral}.
\end{enumerate}

{\small
\begin{longtable}{@{}p{4.9cm}p{5.6cm}p{2.9cm}@{}}
\caption{Imported statements and their status. ``Refereed'' means published in a refereed journal or monograph;
``preprint'' means posted as a preprint; ``unrefereed'' means available as a web-posted article or note, or only
as a formal statement. The last entry of each row says whether the statement is kernel-checked in our build
(``formal'') or is a hypothesis of Theorem~\ref{thm:main}.}\label{tab:imported}\\
\toprule
Statement & Source and locator & Status\\
\midrule
\endfirsthead
\toprule
Statement & Source and locator & Status\\
\midrule
\endhead
\bottomrule
\endfoot
Hyper-Kloosterman bounds (A1, A3) & \cite[Thm.~4.1.1]{katz-gkm}, \cite{deligne-weil2} & refereed; hypothesis\\
Kloosterman correlation (A2) & \cite[Prop.~2]{fkm-fi}, 14 June 2013 & unrefereed; hypothesis\\
Fourier bound (A4) & [Kl, Prop.~3.1], 18 Sept.\ 2026; proof in \cite{allahyar-fourier} & unrefereed; hypothesis\\
Multidimensional sieve & \cite{maynard2015}, \cite{polymath8b} & refereed; formal\\
Bombieri--Vinogradov theorem & \cite{bombieri-vinogradov} & refereed; formal\\
Dense divisibility; Type I/II ranges & \cite[\S2, Thm.~2.8]{polymath8a} & refereed; formal\\
Heath-Brown identity & \cite{heath-brown} & refereed; formal\\
Harman's sieve decomposition & \cite{harman} & refereed; formal\\
The $39$-tuple & [M, \S12; Thm.~1.2] & unrefereed; formal\\
I1 one-site law & [M, (2.1)--(2.4)] & unrefereed; formal\\
I2 sampled amplitude, limits & [M, (2.9)--(2.12), \S11] & unrefereed; formal\\
I3 ordinary Selberg square & [M, \S2.4]; \cite{openai186}, Prop.~3.4 & unrefereed / preprint; formal\\
I4 prime boxes, boundary mass & [M, \S4.3]; \cite{openai186}, Props.~2.10, 2.13 & unrefereed / preprint; formal\\
I5 sharp auxiliary weight & [M, \S5.2--5.3]; \cite{openai186}, Lemma~3.9 & unrefereed / preprint; formal\\
I6 incidence Type II estimate & [Inc, Thm.~2.1, Cor.~9.3] & unrefereed; formal, assuming A3\\
I7 parametric Harman minorant & [Inc, \S10--11, Thm.~11.1] & unrefereed; formal\\
I8 sharp minorant & [M, \S4.1, \S4.3] & unrefereed; formal, assuming A1--A4\\
I9 primes on dense moduli & \cite{openai186}, Cor.~2.19; \cite{stadlmann2023} & preprint; formal, assuming A1, A2\\
I10 bilinear ranges & \cite{openai186}, Prop.~2.16 & preprint; formal\\
I11 sampled Type III (A1, A2) & library of \cite{openai186} & unrefereed (formal statement only); formal\\
I12 Type III under A4 & [Kl, Thm.~1.1]; \cite{sharifi182-lean} & unrefereed; formal, assuming A4\\
I13 erasure operators & [M, Lemma~2.1] & unrefereed; used in the supplement only\\
\end{longtable}}

\endgroup

\end{document}